\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,needspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\definecolor{glowblue}{HTML}{24576C}
\definecolor{glowgold}{HTML}{BE771E}
\definecolor{sea}{HTML}{14847F}
\definecolor{violetink}{HTML}{674588}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    pdftitle={Hadamard magnetism IV: Fourier measurements and detector losses},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{theoremG}{Theorem G}
\newtheorem*{theoremH}{Theorem H}

\newtheorem*{theoremI}{Theorem I}
\newtheorem*{theoremJ}{Theorem J}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{definition}[theorem]{Definition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem{conjecture}[theorem]{Conjecture}

\begin{document}
\predisplaypenalty=10000
\postdisplaypenalty=10000

\begin{center}
{\LARGE Hadamard magnetism\\
IV: Fourier measurements and detector losses\par}
\bigskip
{\large T. Banica and S. Pineda Montoya\par}
\end{center}

\setlength{\skip\footins}{18pt plus 2pt minus 1pt}
\insert\footins{\hsize=\textwidth\footnotesize
\kern 3pt
\noindent\textit{2020 Mathematics Subject Classification.} Primary 42A38. Secondary 42C15, 05B35, 94A12, 81P50.\par
\par}

\begin{abstract}
Which spin correlations survive a detector failure? We study measurements of amplitudes and mean intensities of spin combinations in Hadamard bases. A phase mask is fixed at each setting before any losses are known. With complete Fourier settings, one partial setting and individual Hadamard readings, we compute the smallest possible number of undetermined parameters. For the cyclic Fourier table the minimum rank of $m$ readings on the off-diagonal covariance of known trace is $\min(n(n-1),m-[m/n])$ with suitable phases. We extend this result to arbitrary Hadamard matrices through order $60$ and obtain bounds in every order. On prescribed supports the actual rank can be a quarter below the prediction based on independent phases on pairs. We obtain stable recovery of covariances with $O(n)$ Fourier settings under losses of a fixed fraction of whole settings. For vectors and star contrasts we use $O(\log^2(2n))$ masked Hadamard bases with a fixed fraction of individual losses. For vectors on a Walsh table at least a logarithmic number of bases is necessary.
\end{abstract}

\begingroup
\hypersetup{linkcolor=linkred}
\color{linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\linespread{1.025}\selectfont
\setlength{\parskip}{1.0pt plus 4pt}
\setlength{\abovedisplayskip}{9.0pt plus 10pt minus 4pt}
\setlength{\belowdisplayskip}{9.0pt plus 10pt minus 4pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Turn one planar spin through an angle $\theta$ and keep the other fixed. Starting from parallel spins, we obtain the same intensity of their sum whether we turn clockwise or counterclockwise. Measuring the difference as well leaves this ambiguity intact. What should we measure to distinguish the two rotations, and how many detectors can we afford to lose?

Let us recall how this question arises. In the crossed arrays of \cite{Rotators,Designs,Ising}, a matrix $H$ of order $N$ couples horizontal spins $a$ to vertical spins $b$. For Hadamard couplings, with $HH^*=NI$ and entries of modulus one, the energy is
$$-\operatorname{Re}(a^*Hb)/\sqrt N$$
so the components of $Hb/\sqrt N$ are the fields acting on the horizontal wires. We can freeze the spins $b$ and read the fields, or repeat the preparation and read their mean intensities. In the latter experiment we can also use a separate Hadamard matrix in the measuring device, keeping the couplings of the sample fixed.

This distinction is important in \cite{HM1}. For example, at order $20$, $3$ inequivalent Ising arrays give identical specific heats at every temperature. In zero field, even $3$ spins of a single layer are independent fair signs. There one needs higher correlations to recover the wiring from that layer. Our question here is different. Given a spin signal with unknown pair correlations, how much of this information can pass through an incomplete set of detectors?

Consider the $2$ normalized Hadamard matrices
$$U_z=\frac1{\sqrt2}\begin{pmatrix}1&z\\
1&-z\end{pmatrix},\qquad z\in\{1,i\}$$
Any $2$ of the $4$ rows are linearly independent. Hence any $2$ coordinates chosen from $U_1v$ and $U_iv$ determine the vector $v$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!35,fill=white] (0,1.13) circle (0.77);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.13) to (0.72,1.13);
\filldraw[draw=black!35,fill=white] (1.91,1.13) circle (0.77);
\draw[glowgold,line width=1.1pt,->,>=stealth] (1.91,1.13) to (2.3906,1.6661);
\node[] at (0.955,-0.04) {$+\theta$};
\filldraw[draw=black!35,fill=white] (4.75,1.13) circle (0.77);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.75,1.13) to (5.47,1.13);
\filldraw[draw=black!35,fill=white] (6.66,1.13) circle (0.77);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.66,1.13) to (7.1406,0.5939);
\node[] at (5.705,-0.04) {$-\theta$};
\filldraw[draw=black!35,fill=white] (9.5,1.13) circle (0.77);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.5,1.13) to (10.22,1.13);
\filldraw[draw=black!35,fill=white] (11.41,1.13) circle (0.77);
\draw[glowgold,line width=1.1pt,->,>=stealth] (11.41,1.13) to (10.69,1.13);
\node[] at (10.455,-0.04) {$\pi$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 1.}} Fix the blue spin and turn the gold one. The squared sum is unchanged on reversing the angle. At half a turn it vanishes.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Now take $C=C^*$ of known trace with upper off-diagonal entry $a+ib$. Direct multiplication gives
$$\operatorname{diag}(U_zCU_z^*)=\frac{Tr\,C}{2}\binom11+\operatorname{Re}\big(\bar z(a+ib)\big)\binom{1}{-1}$$
One reading from each basis gives both $a$ and $b$. Both readings from the first basis give only $a$. Even in dimension $2$ the positions of the lost readings matter.

For Ising spins $v_0,v_1$ with energy $-Jv_0v_1$ at inverse temperature $\beta$, the relative sign is positive or negative with weights $e^{\beta J},e^{-\beta J}$. Thus $a=\tanh(\beta J)$ and $b=0$. For a planar pair with $v_0=e^{i\theta}v_1$ and $v_1$ uniform on the unit circle, we have $a+ib=e^{i\theta}$. Measuring with $z=1$ leaves the ambiguity between $\theta$ and $-\theta$. A single additional reading with $z=i$ resolves it.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.8,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.2) to (8.8,1.2);
\node[anchor=east] at (-0.025,1.2) {$1$};
\draw[black!17] (0,2.4) to (8.8,2.4);
\node[anchor=east] at (-0.025,2.4) {$2$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-3$};
\draw[black!55] (1.4667,0) to (1.4667,-0.065);
\node[anchor=north] at (1.4667,-0.07) {$-2$};
\draw[black!55] (2.9333,0) to (2.9333,-0.065);
\node[anchor=north] at (2.9333,-0.07) {$-1$};
\draw[black!55] (4.4,0) to (4.4,-0.065);
\node[anchor=north] at (4.4,-0.07) {$0$};
\draw[black!55] (5.8667,0) to (5.8667,-0.065);
\node[anchor=north] at (5.8667,-0.07) {$1$};
\draw[black!55] (7.3333,0) to (7.3333,-0.065);
\node[anchor=north] at (7.3333,-0.07) {$2$};
\draw[black!55] (8.8,0) to (8.8,-0.065);
\node[anchor=north] at (8.8,-0.07) {$3$};
\draw[black!55] (0,0) to (8.8,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.82,0) {$\beta J$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.0059) (0.0489,0.0063) (0.0978,0.0068) (0.1467,0.0072) (0.1956,0.0077) (0.2444,0.0083) (0.2933,0.0088) (0.3422,0.0094) (0.3911,0.0101) (0.44,0.0108) (0.4889,0.0115) (0.5378,0.0123) (0.5867,0.0132) (0.6356,0.0141) (0.6844,0.015) (0.7333,0.0161) (0.7822,0.0172) (0.8311,0.0183) (0.88,0.0196) (0.9289,0.0209) (0.9778,0.0224) (1.0267,0.0239) (1.0756,0.0255) (1.1244,0.0273) (1.1733,0.0291) (1.2222,0.0311) (1.2711,0.0332) (1.32,0.0355) (1.3689,0.0379) (1.4178,0.0404) (1.4667,0.0432) (1.5156,0.0461) (1.5644,0.0492) (1.6133,0.0525) (1.6622,0.0561) (1.7111,0.0598) (1.76,0.0638) (1.8089,0.0681) (1.8578,0.0727) (1.9067,0.0775) (1.9556,0.0827) (2.0044,0.0882) (2.0533,0.094) (2.1022,0.1002) (2.1511,0.1068) (2.2,0.1138) (2.2489,0.1213) (2.2978,0.1292) (2.3467,0.1376) (2.3956,0.1465) (2.4444,0.1559) (2.4933,0.1659) (2.5422,0.1765) (2.5911,0.1877) (2.64,0.1996) (2.6889,0.2122) (2.7378,0.2254) (2.7867,0.2394) (2.8356,0.2542) (2.8844,0.2697) (2.9333,0.2861) (2.9822,0.3033) (3.0311,0.3214) (3.08,0.3404) (3.1289,0.3604) (3.1778,0.3813) (3.2267,0.4032) (3.2756,0.426) (3.3244,0.4499) (3.3733,0.4748) (3.4222,0.5007) (3.4711,0.5276) (3.52,0.5555) (3.5689,0.5845) (3.6178,0.6145) (3.6667,0.6455) (3.7156,0.6774) (3.7644,0.7103) (3.8133,0.7441) (3.8622,0.7787) (3.9111,0.8142) (3.96,0.8504) (4.0089,0.8874) (4.0578,0.925) (4.1067,0.9631) (4.1556,1.0018) (4.2044,1.0409) (4.2533,1.0804) (4.3022,1.1201) (4.3511,1.16) (4.4,1.2) (4.4489,1.24) (4.4978,1.2799) (4.5467,1.3196) (4.5956,1.3591) (4.6444,1.3982) (4.6933,1.4369) (4.7422,1.475) (4.7911,1.5126) (4.84,1.5496) (4.8889,1.5858) (4.9378,1.6213) (4.9867,1.6559) (5.0356,1.6897) (5.0844,1.7226) (5.1333,1.7545) (5.1822,1.7855) (5.2311,1.8155) (5.28,1.8445) (5.3289,1.8724) (5.3778,1.8993) (5.4267,1.9252) (5.4756,1.9501) (5.5244,1.974) (5.5733,1.9968) (5.6222,2.0187) (5.6711,2.0396) (5.72,2.0596) (5.7689,2.0786) (5.8178,2.0967) (5.8667,2.1139) (5.9156,2.1303) (5.9644,2.1458) (6.0133,2.1606) (6.0622,2.1746) (6.1111,2.1878) (6.16,2.2004) (6.2089,2.2123) (6.2578,2.2235) (6.3067,2.2341) (6.3556,2.2441) (6.4044,2.2535) (6.4533,2.2624) (6.5022,2.2708) (6.5511,2.2787) (6.6,2.2862) (6.6489,2.2932) (6.6978,2.2998) (6.7467,2.306) (6.7956,2.3118) (6.8444,2.3173) (6.8933,2.3225) (6.9422,2.3273) (6.9911,2.3319) (7.04,2.3362) (7.0889,2.3402) (7.1378,2.3439) (7.1867,2.3475) (7.2356,2.3508) (7.2844,2.3539) (7.3333,2.3568) (7.3822,2.3596) (7.4311,2.3621) (7.48,2.3645) (7.5289,2.3668) (7.5778,2.3689) (7.6267,2.3709) (7.6756,2.3727) (7.7244,2.3745) (7.7733,2.3761) (7.8222,2.3776) (7.8711,2.3791) (7.92,2.3804) (7.9689,2.3817) (8.0178,2.3828) (8.0667,2.3839) (8.1156,2.385) (8.1644,2.3859) (8.2133,2.3868) (8.2622,2.3877) (8.3111,2.3885) (8.36,2.3892) (8.4089,2.3899) (8.4578,2.3906) (8.5067,2.3912) (8.5556,2.3917) (8.6044,2.3923) (8.6533,2.3928) (8.7022,2.3932) (8.7511,2.3937) (8.8,2.3941)};
\draw[glowblue,line width=1.1pt] (9.45,1.59) to (10.12,1.59);
\node[anchor=west] at (10.25,1.59) {Sum};
\draw[glowgold,dashed,line width=1.1pt] plot coordinates {(0,2.3941) (0.0489,2.3937) (0.0978,2.3932) (0.1467,2.3928) (0.1956,2.3923) (0.2444,2.3917) (0.2933,2.3912) (0.3422,2.3906) (0.3911,2.3899) (0.44,2.3892) (0.4889,2.3885) (0.5378,2.3877) (0.5867,2.3868) (0.6356,2.3859) (0.6844,2.385) (0.7333,2.3839) (0.7822,2.3828) (0.8311,2.3817) (0.88,2.3804) (0.9289,2.3791) (0.9778,2.3776) (1.0267,2.3761) (1.0756,2.3745) (1.1244,2.3727) (1.1733,2.3709) (1.2222,2.3689) (1.2711,2.3668) (1.32,2.3645) (1.3689,2.3621) (1.4178,2.3596) (1.4667,2.3568) (1.5156,2.3539) (1.5644,2.3508) (1.6133,2.3475) (1.6622,2.3439) (1.7111,2.3402) (1.76,2.3362) (1.8089,2.3319) (1.8578,2.3273) (1.9067,2.3225) (1.9556,2.3173) (2.0044,2.3118) (2.0533,2.306) (2.1022,2.2998) (2.1511,2.2932) (2.2,2.2862) (2.2489,2.2787) (2.2978,2.2708) (2.3467,2.2624) (2.3956,2.2535) (2.4444,2.2441) (2.4933,2.2341) (2.5422,2.2235) (2.5911,2.2123) (2.64,2.2004) (2.6889,2.1878) (2.7378,2.1746) (2.7867,2.1606) (2.8356,2.1458) (2.8844,2.1303) (2.9333,2.1139) (2.9822,2.0967) (3.0311,2.0786) (3.08,2.0596) (3.1289,2.0396) (3.1778,2.0187) (3.2267,1.9968) (3.2756,1.974) (3.3244,1.9501) (3.3733,1.9252) (3.4222,1.8993) (3.4711,1.8724) (3.52,1.8445) (3.5689,1.8155) (3.6178,1.7855) (3.6667,1.7545) (3.7156,1.7226) (3.7644,1.6897) (3.8133,1.6559) (3.8622,1.6213) (3.9111,1.5858) (3.96,1.5496) (4.0089,1.5126) (4.0578,1.475) (4.1067,1.4369) (4.1556,1.3982) (4.2044,1.3591) (4.2533,1.3196) (4.3022,1.2799) (4.3511,1.24) (4.4,1.2) (4.4489,1.16) (4.4978,1.1201) (4.5467,1.0804) (4.5956,1.0409) (4.6444,1.0018) (4.6933,0.9631) (4.7422,0.925) (4.7911,0.8874) (4.84,0.8504) (4.8889,0.8142) (4.9378,0.7787) (4.9867,0.7441) (5.0356,0.7103) (5.0844,0.6774) (5.1333,0.6455) (5.1822,0.6145) (5.2311,0.5845) (5.28,0.5555) (5.3289,0.5276) (5.3778,0.5007) (5.4267,0.4748) (5.4756,0.4499) (5.5244,0.426) (5.5733,0.4032) (5.6222,0.3813) (5.6711,0.3604) (5.72,0.3404) (5.7689,0.3214) (5.8178,0.3033) (5.8667,0.2861) (5.9156,0.2697) (5.9644,0.2542) (6.0133,0.2394) (6.0622,0.2254) (6.1111,0.2122) (6.16,0.1996) (6.2089,0.1877) (6.2578,0.1765) (6.3067,0.1659) (6.3556,0.1559) (6.4044,0.1465) (6.4533,0.1376) (6.5022,0.1292) (6.5511,0.1213) (6.6,0.1138) (6.6489,0.1068) (6.6978,0.1002) (6.7467,0.094) (6.7956,0.0882) (6.8444,0.0827) (6.8933,0.0775) (6.9422,0.0727) (6.9911,0.0681) (7.04,0.0638) (7.0889,0.0598) (7.1378,0.0561) (7.1867,0.0525) (7.2356,0.0492) (7.2844,0.0461) (7.3333,0.0432) (7.3822,0.0404) (7.4311,0.0379) (7.48,0.0355) (7.5289,0.0332) (7.5778,0.0311) (7.6267,0.0291) (7.6756,0.0273) (7.7244,0.0255) (7.7733,0.0239) (7.8222,0.0224) (7.8711,0.0209) (7.92,0.0196) (7.9689,0.0183) (8.0178,0.0172) (8.0667,0.0161) (8.1156,0.015) (8.1644,0.0141) (8.2133,0.0132) (8.2622,0.0123) (8.3111,0.0115) (8.36,0.0108) (8.4089,0.0101) (8.4578,0.0094) (8.5067,0.0088) (8.5556,0.0083) (8.6044,0.0077) (8.6533,0.0072) (8.7022,0.0068) (8.7511,0.0063) (8.8,0.0059)};
\draw[glowgold,dashed,line width=1.1pt] (9.45,1.05) to (10.12,1.05);
\node[anchor=west] at (10.25,1.05) {Difference};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 2.}} Mean intensities of the sum and difference of $2$ Ising spins, divided by $2$. Their total is fixed even as the preferred alignment changes.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

In general a measurement at time $t$ is specified by a unitary $U_t$. A detector is simply an index $x$ of the output vector. With $e_x$ the corresponding coordinate vector, put
$$u_{tx}=U_t^*e_x,\qquad P_{tx}=u_{tx}u_{tx}^*$$
The amplitude is $u_{tx}^*v$. For a centered random vector of covariance $C$, the mean intensity is
$$E(|u_{tx}^*v|^2)=u_{tx}^*Cu_{tx}=Tr(CP_{tx})$$
Thus the first question concerns the span of vectors in $\mathbb C^N$. The second concerns the real span of rank-one projections in the space of self-adjoint matrices, restricted as linear functionals to the unknown part of $C$.

How can we change the basis while leaving the spin law alone? We multiply each input by a phase, called a mask entry. In \cite{HM1}, dividing all columns of a Hadamard matrix by one chosen column gives precisely such a change of basis, up to the convention of writing the measured vectors as rows or columns. With the rows as above, all readings together give the diagonal reconstruction
$$C\longmapsto\sum_x Tr(CP_{tx})P_{tx}$$
and averaging over the choice of column gives the pair transfer in the corresponding convention. Here we retain the labels $t,x$ and allow a different choice of surviving detectors at each setting.

With a Fourier table as in \cite{HM3}, the product of a character and the conjugate of another depends only on their difference. Summing a complete list of intensities against a character therefore isolates a single shifted diagonal of $C$. Once a detector fails, different shifts can contribute to the same data. The masks have to work before we know which detectors will fail.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.68,1.29) rectangle (-1.1396,1.7049);
\fill[glowblue] (-1.12,1.29) rectangle (-0.5796,1.7049);
\fill[glowblue] (-0.56,1.29) rectangle (-0.0196,1.7049);
\fill[glowblue] (0,1.29) rectangle (0.5404,1.7049);
\fill[glowblue] (0.56,1.29) rectangle (1.1004,1.7049);
\fill[glowblue] (1.12,1.29) rectangle (1.6604,1.7049);
\fill[glowblue] (-1.68,0.86) rectangle (-1.1396,1.275);
\fill[glowblue] (-1.12,0.86) rectangle (-0.5796,1.275);
\fill[glowblue] (-0.56,0.86) rectangle (-0.0196,1.275);
\fill[glowblue] (0,0.86) rectangle (0.5404,1.275);
\fill[glowblue] (0.56,0.86) rectangle (1.1004,1.275);
\fill[glowblue] (1.12,0.86) rectangle (1.6604,1.275);
\fill[black!9] (-1.68,0.43) rectangle (-1.1396,0.8449);
\fill[black!9] (-1.12,0.43) rectangle (-0.5796,0.8449);
\fill[black!9] (-0.56,0.43) rectangle (-0.0196,0.8449);
\fill[black!9] (0,0.43) rectangle (0.5404,0.8449);
\fill[black!9] (0.56,0.43) rectangle (1.1004,0.8449);
\fill[black!9] (1.12,0.43) rectangle (1.6604,0.8449);
\fill[glowblue] (-1.68,0) rectangle (-1.1396,0.4149);
\fill[glowblue] (-1.12,0) rectangle (-0.5796,0.4149);
\fill[glowblue] (-0.56,0) rectangle (-0.0196,0.4149);
\fill[glowblue] (0,0) rectangle (0.5404,0.4149);
\fill[glowblue] (0.56,0) rectangle (1.1004,0.4149);
\fill[glowblue] (1.12,0) rectangle (1.6604,0.4149);
\node[] at (0,-0.35) {One setting lost};
\fill[glowblue] (2.8867,1.29) rectangle (3.4271,1.7049);
\fill[black!9] (3.4467,1.29) rectangle (3.9871,1.7049);
\fill[glowblue] (4.0067,1.29) rectangle (4.5471,1.7049);
\fill[black!9] (4.5667,1.29) rectangle (5.1071,1.7049);
\fill[glowblue] (5.1267,1.29) rectangle (5.6671,1.7049);
\fill[black!9] (5.6867,1.29) rectangle (6.2271,1.7049);
\fill[black!9] (2.8867,0.86) rectangle (3.4271,1.275);
\fill[glowblue] (3.4467,0.86) rectangle (3.9871,1.275);
\fill[black!9] (4.0067,0.86) rectangle (4.5471,1.275);
\fill[glowblue] (4.5667,0.86) rectangle (5.1071,1.275);
\fill[black!9] (5.1267,0.86) rectangle (5.6671,1.275);
\fill[glowblue] (5.6867,0.86) rectangle (6.2271,1.275);
\fill[glowblue] (2.8867,0.43) rectangle (3.4271,0.8449);
\fill[glowblue] (3.4467,0.43) rectangle (3.9871,0.8449);
\fill[glowblue] (4.0067,0.43) rectangle (4.5471,0.8449);
\fill[glowblue] (4.5667,0.43) rectangle (5.1071,0.8449);
\fill[glowblue] (5.1267,0.43) rectangle (5.6671,0.8449);
\fill[glowblue] (5.6867,0.43) rectangle (6.2271,0.8449);
\fill[glowblue] (2.8867,0) rectangle (3.4271,0.4149);
\fill[glowblue] (3.4467,0) rectangle (3.9871,0.4149);
\fill[glowblue] (4.0067,0) rectangle (4.5471,0.4149);
\fill[glowblue] (4.5667,0) rectangle (5.1071,0.4149);
\fill[glowblue] (5.1267,0) rectangle (5.6671,0.4149);
\fill[glowblue] (5.6867,0) rectangle (6.2271,0.4149);
\node[] at (4.5667,-0.35) {Two incomplete};
\fill[glowblue] (7.4533,1.29) rectangle (7.9937,1.7049);
\fill[glowblue] (8.0133,1.29) rectangle (8.5537,1.7049);
\fill[black!9] (8.5733,1.29) rectangle (9.1137,1.7049);
\fill[glowblue] (9.1333,1.29) rectangle (9.6737,1.7049);
\fill[glowblue] (9.6933,1.29) rectangle (10.2337,1.7049);
\fill[glowblue] (10.2533,1.29) rectangle (10.7937,1.7049);
\fill[glowblue] (7.4533,0.86) rectangle (7.9937,1.275);
\fill[black!9] (8.0133,0.86) rectangle (8.5537,1.275);
\fill[glowblue] (8.5733,0.86) rectangle (9.1137,1.275);
\fill[glowblue] (9.1333,0.86) rectangle (9.6737,1.275);
\fill[glowblue] (9.6933,0.86) rectangle (10.2337,1.275);
\fill[black!9] (10.2533,0.86) rectangle (10.7937,1.275);
\fill[glowblue] (7.4533,0.43) rectangle (7.9937,0.8449);
\fill[glowblue] (8.0133,0.43) rectangle (8.5537,0.8449);
\fill[glowblue] (8.5733,0.43) rectangle (9.1137,0.8449);
\fill[glowblue] (9.1333,0.43) rectangle (9.6737,0.8449);
\fill[glowblue] (9.6933,0.43) rectangle (10.2337,0.8449);
\fill[glowblue] (10.2533,0.43) rectangle (10.7937,0.8449);
\fill[glowblue] (7.4533,0) rectangle (7.9937,0.4149);
\fill[black!9] (8.0133,0) rectangle (8.5537,0.4149);
\fill[black!9] (8.5733,0) rectangle (9.1137,0.4149);
\fill[glowblue] (9.1333,0) rectangle (9.6737,0.4149);
\fill[black!9] (9.6933,0) rectangle (10.2337,0.4149);
\fill[glowblue] (10.2533,0) rectangle (10.7937,0.4149);
\node[] at (9.1333,-0.35) {Dispersed losses};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 3.}} Rows are settings and columns are detectors. In each record $18$ of $24$ readings survive in blue. Only the first has $3$ complete settings.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The finite masks of \cite{HM2} also allow a single surviving detector to give information on a prescribed space of unknowns. What can we recover if some settings are complete, one is partially observed and each of the others has only one surviving detector? After separating the shifts in the complete settings, we restrict the remaining characters to the detectors of the partial setting. The rank of this small matrix gives the exact gain attainable there. For example, on $6$ sites with only modes $1,2,3$ present and their variances known, one complete setting and $2$ adjacent detectors at the next setting suffice with suitable masks. $2$ opposite detectors leave one real parameter, which one further reading can determine.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!32,fill=white] (0,1.26) circle (1.07);
\filldraw[glowblue] (0,2.33) circle (0.118);
\filldraw[glowblue] (0.9266,1.795) circle (0.118);
\filldraw[black!21] (0.9266,0.725) circle (0.083);
\filldraw[black!21] (0,0.19) circle (0.083);
\filldraw[black!21] (-0.9266,0.725) circle (0.083);
\filldraw[black!21] (-0.9266,1.795) circle (0.083);
\node[] at (0,1.26) {$0,1$};
\filldraw[draw=black!32,fill=white] (4.5,1.26) circle (1.07);
\filldraw[glowgold] (4.5,2.33) circle (0.118);
\filldraw[black!21] (5.4266,1.795) circle (0.083);
\filldraw[black!21] (5.4266,0.725) circle (0.083);
\filldraw[glowgold] (4.5,0.19) circle (0.118);
\filldraw[black!21] (3.5734,0.725) circle (0.083);
\filldraw[black!21] (3.5734,1.795) circle (0.083);
\node[] at (4.5,1.26) {$0,3$};
\filldraw[draw=black!32,fill=white] (9,1.26) circle (1.07);
\filldraw[black!21] (9,2.33) circle (0.083);
\filldraw[black!21] (9.9266,1.795) circle (0.083);
\filldraw[black!21] (9.9266,0.725) circle (0.083);
\filldraw[black!21] (9,0.19) circle (0.083);
\filldraw[black!21] (8.0734,0.725) circle (0.083);
\filldraw[sea] (8.0734,1.795) circle (0.118);
\node[] at (9,1.26) {$5$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 4.}} After one complete setting on $6$ sites, an adjacent pair can suffice. An opposite pair can require a further setting, with any surviving detector.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

In the gadolinium problem of \cite{Gd}, a ground state amplitude can be invisible to a given choice of laser polarizations. Which losses of excitation amplitudes can create such a dark state? The Sutherland model of \cite{Yb} has $6$ spin populations for $^{173}\mathrm{Yb}$. For a preparation with fixed total density one can ask for the covariance of the $5$ independent population differences. We also consider spin correlations measured with Walsh matrices. We assume that the indicated linear combinations of amplitudes or their second moments can be measured. Ordinary spectroscopic data alone do not provide this information.

A simple constraint illustrates the role of a reference. If the population fluctuations of the $6$ components sum to zero, their uniform Fourier mode vanishes. The remaining $5$ complex coordinates obey conjugation relations for real populations. A count for unrestricted complex amplitudes can therefore be larger than necessary for such a sample.

Take a finite set $\mathcal T$ of distinct positive rational times. For $N\ge2$ choose real algebraic numbers $\lambda_0,\ldots,\lambda_{N-1}$ linearly independent over $\mathbb Q$. At time $t$ use
$$D_t=\operatorname{Diag}(e^{it\lambda_0},\ldots,e^{it\lambda_{N-1}}),\qquad U_t=H_tD_t$$
where $H_t$ is a normalized complex Hadamard matrix, that is, a unitary with all entries of modulus $1/\sqrt N$. Here $\operatorname{Diag}$ forms a diagonal matrix from a list and $\operatorname{diag}$ extracts the diagonal of a matrix.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremA}[Recovery of a vector]
Assume that all entries of the $H_t$ are algebraic. Choose any $N$ distinct pairs $(t_1,x_1),\ldots,(t_N,x_N)$ of times and row indices. Then
$$\det\big((H_{t_k}D_{t_k})_{x_k j}\big)_{1\le k\le N,\ 0\le j<N}\ne0$$
Thus the corresponding $N$ rows form a basis of $\mathbb C^N$. In particular, the $N$ numbers $(U_{t_k}v)_{x_k}$ determine $v$. This holds also after right multiplication of all $U_t$ by the same unitary. For any fixed family of normalized Hadamard matrices with arbitrary complex entries the conclusions hold for almost every choice of the real frequencies.
\end{theoremA}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The row labels $x_k$ may repeat at different times, and several rows may come from the same time. Independence of every $N$ rows is called the full spark property in frame theory \cite{ACM,MO}. Individual Hadamard matrices can still have vanishing minors of smaller sizes. For instance, the first $2$ rows of a Walsh matrix of order $4$ agree on $2$ columns.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.16,1.53) rectangle (-0.6003,2.0221);
\fill[glowblue] (-0.58,1.53) rectangle (-0.0203,2.0221);
\fill[glowblue] (0,1.53) rectangle (0.5597,2.0221);
\fill[glowblue] (0.58,1.53) rectangle (1.1397,2.0221);
\fill[glowblue] (-1.16,1.02) rectangle (-0.6003,1.5122);
\fill[glowgold] (-0.58,1.02) rectangle (-0.0203,1.5122);
\fill[glowblue] (0,1.02) rectangle (0.5597,1.5122);
\fill[glowgold] (0.58,1.02) rectangle (1.1397,1.5122);
\fill[glowblue] (-1.16,0.51) rectangle (-0.6003,1.0021);
\fill[glowblue] (-0.58,0.51) rectangle (-0.0203,1.0021);
\fill[glowgold] (0,0.51) rectangle (0.5597,1.0021);
\fill[glowgold] (0.58,0.51) rectangle (1.1397,1.0021);
\fill[glowblue] (-1.16,0) rectangle (-0.6003,0.4921);
\fill[glowgold] (-0.58,0) rectangle (-0.0203,0.4921);
\fill[glowgold] (0,0) rectangle (0.5597,0.4921);
\fill[glowblue] (0.58,0) rectangle (1.1397,0.4921);
\node[] at (0,-0.35) {$2H$};
\fill[glowblue] (6.27,0.51) rectangle (6.8297,1.0021);
\fill[glowblue] (6.85,0.51) rectangle (7.4097,1.0021);
\fill[glowblue] (6.27,0) rectangle (6.8297,0.4921);
\fill[glowblue] (6.85,0) rectangle (7.4097,0.4921);
\node[] at (6.85,-0.35) {Restricted block};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 5.}} Signs of the Walsh table in binary order, blue for $+1$ and gold for $-1$. Restricting to rows $0,1$ and columns $0,2$ gives the singular block on the right.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Now let $G$ be a finite abelian group of order $N$. With the characters indexed by $\widehat G$ we use
$$F_G=(\chi_j(x))_{x\in G,\ j\in\widehat G},\qquad F=\frac1{\sqrt N}F_G$$
Take $H_t=F$ and index the frequencies by $\widehat G$. At each time retained we first assume that the whole diagonal of $FD_tCD_t^*F^*$ is available. The diagonal of $C=C^*$ is given. Among its other entries let $m_s$ count the unknown positions $(j,j+s)$ for each $s\ne0$, counting both orders of each unknown pair.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremB}[Complete settings]
For any $\ell$ retained times, the real dimension of the space of changes in the unknown entries leaving all readings unchanged is
$$\sum_{s\ne0}(m_s-\ell)_+,\qquad a_+=\max(a,0)$$
Thus the least number of complete measurements needed for recovery is $\max_{s\ne0}m_s$. For real symmetric matrices on any finite abelian group the corresponding threshold is $\max_{s\ne0}\lceil m_s/2\rceil$. On $G=\mathbb F_2^r$ the real nullity is obtained by replacing $m_s$ by $m_s/2$ in the sum.
\end{theoremB}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For real data, a shift distinct from its opposite supplies a complex equation on real unknowns. A shift of order $2$ supplies a single real equation, with each unknown occurring twice. This is the distinction used in \cite{HM3}.

For instance, on a ring with only nearest-neighbor correlations, shifts $1$ and $-1$ suffice. A whole ring of detectors measures a sum over the bonds in each direction. Changing the phase of a single site modifies the contributions of both incident bonds. This is the reason for distinguishing phases on sites from phases on pairs.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!9] (-1.29,2.15) rectangle (-0.8751,2.565);
\fill[glowblue] (-0.86,2.15) rectangle (-0.4451,2.565);
\fill[glowgold] (-0.43,2.15) rectangle (-0.0151,2.565);
\fill[sea] (0,2.15) rectangle (0.4149,2.565);
\fill[violetink] (0.43,2.15) rectangle (0.8449,2.565);
\fill[glowblue!47] (0.86,2.15) rectangle (1.2749,2.565);
\fill[glowblue!47] (-1.29,1.72) rectangle (-0.8751,2.1349);
\fill[black!9] (-0.86,1.72) rectangle (-0.4451,2.1349);
\fill[glowblue] (-0.43,1.72) rectangle (-0.0151,2.1349);
\fill[glowgold] (0,1.72) rectangle (0.4149,2.1349);
\fill[sea] (0.43,1.72) rectangle (0.8449,2.1349);
\fill[violetink] (0.86,1.72) rectangle (1.2749,2.1349);
\fill[violetink] (-1.29,1.29) rectangle (-0.8751,1.7049);
\fill[glowblue!47] (-0.86,1.29) rectangle (-0.4451,1.7049);
\fill[black!9] (-0.43,1.29) rectangle (-0.0151,1.7049);
\fill[glowblue] (0,1.29) rectangle (0.4149,1.7049);
\fill[glowgold] (0.43,1.29) rectangle (0.8449,1.7049);
\fill[sea] (0.86,1.29) rectangle (1.2749,1.7049);
\fill[sea] (-1.29,0.86) rectangle (-0.8751,1.275);
\fill[violetink] (-0.86,0.86) rectangle (-0.4451,1.275);
\fill[glowblue!47] (-0.43,0.86) rectangle (-0.0151,1.275);
\fill[black!9] (0,0.86) rectangle (0.4149,1.275);
\fill[glowblue] (0.43,0.86) rectangle (0.8449,1.275);
\fill[glowgold] (0.86,0.86) rectangle (1.2749,1.275);
\fill[glowgold] (-1.29,0.43) rectangle (-0.8751,0.8449);
\fill[sea] (-0.86,0.43) rectangle (-0.4451,0.8449);
\fill[violetink] (-0.43,0.43) rectangle (-0.0151,0.8449);
\fill[glowblue!47] (0,0.43) rectangle (0.4149,0.8449);
\fill[black!9] (0.43,0.43) rectangle (0.8449,0.8449);
\fill[glowblue] (0.86,0.43) rectangle (1.2749,0.8449);
\fill[glowblue] (-1.29,0) rectangle (-0.8751,0.4149);
\fill[glowgold] (-0.86,0) rectangle (-0.4451,0.4149);
\fill[sea] (-0.43,0) rectangle (-0.0151,0.4149);
\fill[violetink] (0,0) rectangle (0.4149,0.4149);
\fill[glowblue!47] (0.43,0) rectangle (0.8449,0.4149);
\fill[black!9] (0.86,0) rectangle (1.2749,0.4149);
\node[] at (0,-0.35) {All modes};
\fill[black!9] (3.2767,2.15) rectangle (3.6916,2.565);
\fill[black!9] (3.7067,2.15) rectangle (4.1216,2.565);
\fill[black!9] (4.1367,2.15) rectangle (4.5516,2.565);
\fill[black!9] (4.5667,2.15) rectangle (4.9816,2.565);
\fill[black!9] (4.9967,2.15) rectangle (5.4116,2.565);
\fill[black!9] (5.4267,2.15) rectangle (5.8416,2.565);
\fill[black!9] (3.2767,1.72) rectangle (3.6916,2.1349);
\fill[black!9] (3.7067,1.72) rectangle (4.1216,2.1349);
\fill[glowblue] (4.1367,1.72) rectangle (4.5516,2.1349);
\fill[glowgold] (4.5667,1.72) rectangle (4.9816,2.1349);
\fill[sea] (4.9967,1.72) rectangle (5.4116,2.1349);
\fill[violetink] (5.4267,1.72) rectangle (5.8416,2.1349);
\fill[black!9] (3.2767,1.29) rectangle (3.6916,1.7049);
\fill[glowblue!47] (3.7067,1.29) rectangle (4.1216,1.7049);
\fill[black!9] (4.1367,1.29) rectangle (4.5516,1.7049);
\fill[glowblue] (4.5667,1.29) rectangle (4.9816,1.7049);
\fill[glowgold] (4.9967,1.29) rectangle (5.4116,1.7049);
\fill[sea] (5.4267,1.29) rectangle (5.8416,1.7049);
\fill[black!9] (3.2767,0.86) rectangle (3.6916,1.275);
\fill[violetink] (3.7067,0.86) rectangle (4.1216,1.275);
\fill[glowblue!47] (4.1367,0.86) rectangle (4.5516,1.275);
\fill[black!9] (4.5667,0.86) rectangle (4.9816,1.275);
\fill[glowblue] (4.9967,0.86) rectangle (5.4116,1.275);
\fill[glowgold] (5.4267,0.86) rectangle (5.8416,1.275);
\fill[black!9] (3.2767,0.43) rectangle (3.6916,0.8449);
\fill[sea] (3.7067,0.43) rectangle (4.1216,0.8449);
\fill[violetink] (4.1367,0.43) rectangle (4.5516,0.8449);
\fill[glowblue!47] (4.5667,0.43) rectangle (4.9816,0.8449);
\fill[black!9] (4.9967,0.43) rectangle (5.4116,0.8449);
\fill[glowblue] (5.4267,0.43) rectangle (5.8416,0.8449);
\fill[black!9] (3.2767,0) rectangle (3.6916,0.4149);
\fill[glowgold] (3.7067,0) rectangle (4.1216,0.4149);
\fill[sea] (4.1367,0) rectangle (4.5516,0.4149);
\fill[violetink] (4.5667,0) rectangle (4.9816,0.4149);
\fill[glowblue!47] (4.9967,0) rectangle (5.4116,0.4149);
\fill[black!9] (5.4267,0) rectangle (5.8416,0.4149);
\node[] at (4.5667,-0.35) {Uniform mode absent};
\fill[black!9] (7.8433,2.15) rectangle (8.2583,2.565);
\fill[black!9] (8.2733,2.15) rectangle (8.6883,2.565);
\fill[black!9] (8.7033,2.15) rectangle (9.1183,2.565);
\fill[black!9] (9.1333,2.15) rectangle (9.5483,2.565);
\fill[black!9] (9.5633,2.15) rectangle (9.9783,2.565);
\fill[black!9] (9.9933,2.15) rectangle (10.4083,2.565);
\fill[black!9] (7.8433,1.72) rectangle (8.2583,2.1349);
\fill[black!9] (8.2733,1.72) rectangle (8.6883,2.1349);
\fill[glowblue] (8.7033,1.72) rectangle (9.1183,2.1349);
\fill[glowgold] (9.1333,1.72) rectangle (9.5483,2.1349);
\fill[black!9] (9.5633,1.72) rectangle (9.9783,2.1349);
\fill[black!9] (9.9933,1.72) rectangle (10.4083,2.1349);
\fill[black!9] (7.8433,1.29) rectangle (8.2583,1.7049);
\fill[glowblue!47] (8.2733,1.29) rectangle (8.6883,1.7049);
\fill[black!9] (8.7033,1.29) rectangle (9.1183,1.7049);
\fill[glowblue] (9.1333,1.29) rectangle (9.5483,1.7049);
\fill[black!9] (9.5633,1.29) rectangle (9.9783,1.7049);
\fill[black!9] (9.9933,1.29) rectangle (10.4083,1.7049);
\fill[black!9] (7.8433,0.86) rectangle (8.2583,1.275);
\fill[violetink] (8.2733,0.86) rectangle (8.6883,1.275);
\fill[glowblue!47] (8.7033,0.86) rectangle (9.1183,1.275);
\fill[black!9] (9.1333,0.86) rectangle (9.5483,1.275);
\fill[black!9] (9.5633,0.86) rectangle (9.9783,1.275);
\fill[black!9] (9.9933,0.86) rectangle (10.4083,1.275);
\fill[black!9] (7.8433,0.43) rectangle (8.2583,0.8449);
\fill[black!9] (8.2733,0.43) rectangle (8.6883,0.8449);
\fill[black!9] (8.7033,0.43) rectangle (9.1183,0.8449);
\fill[black!9] (9.1333,0.43) rectangle (9.5483,0.8449);
\fill[black!9] (9.5633,0.43) rectangle (9.9783,0.8449);
\fill[black!9] (9.9933,0.43) rectangle (10.4083,0.8449);
\fill[black!9] (7.8433,0) rectangle (8.2583,0.4149);
\fill[black!9] (8.2733,0) rectangle (8.6883,0.4149);
\fill[black!9] (8.7033,0) rectangle (9.1183,0.4149);
\fill[black!9] (9.1333,0) rectangle (9.5483,0.4149);
\fill[black!9] (9.5633,0) rectangle (9.9783,0.4149);
\fill[black!9] (9.9933,0) rectangle (10.4083,0.4149);
\node[] at (9.1333,-0.35) {Modes $1,2,3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 6.}} Off-diagonal entries grouped by displacement on $6$ sites. Gray denotes known positions. The largest shift counts are $6,4,2$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For individual losses take $G=\mathbb F_2^r$, so that $F_G$ is the Walsh matrix with entries $(-1)^{x\cdot j}$. Join $i$ to $j$ when the entry $C_{ij}$ is unknown. Suppose that this graph has no cycles, and subtract the contribution of the known entries. The pair $\{i,j\}$ contributes one real parameter for a real entry and $2$ for a complex entry. For each $s\ne0$ let $k_s$ count these parameters over pairs with $i+j=s$. For complex entries suppose also that the nonzero ordered differences $t-u$ of times are distinct.

Let $R_t$ be the set of available detector indices at time $t$. Given a set $J$ of nonzero shifts, put
$$r_t(J)=\operatorname{rank}\big((-1)^{x\cdot s}\big)_{x\in R_t,\ s\in J}$$
Thus only submatrices of the ordinary Walsh matrix enter the answer.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremC}[Individual losses]
For a graph without cycles the real dimension of the kernel of the measurements on the unknown entries is
$$\max_J\left(\sum_{s\in J}k_s-\sum_{t\in\mathcal T}r_t(J)\right)$$
For any graph and any diagonal unitaries $D_t$ this expression is a lower bound.
\end{theoremC}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For example, to isolate one row and column of $C$, reverse the sign of the corresponding input coordinate. Half the difference of the readings before and after this change keeps exactly the off-diagonal terms involving that coordinate. We call such a difference a contrast. The corresponding graph is a star.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.15pt] (0,2.51) to (1.0046,1.93);
\draw[glowblue,line width=1.15pt] (0,2.51) to (1.0046,0.77);
\draw[glowblue,line width=1.15pt] (0,2.51) to (0,0.19);
\draw[glowblue,line width=1.15pt] (0,2.51) to (-1.0046,0.77);
\draw[glowblue,line width=1.15pt] (0,2.51) to (-1.0046,1.93);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (0,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (1.0046,1.93) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (1.0046,0.77) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (0,0.19) {$3$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (-1.0046,0.77) {$4$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (-1.0046,1.93) {$5$};
\node[] at (0,-0.38) {Center $0$};
\draw[glowgold,line width=1.15pt] (5.4879,1.93) to (4.4833,2.51);
\draw[glowgold,line width=1.15pt] (5.4879,1.93) to (5.4879,0.77);
\draw[glowgold,line width=1.15pt] (5.4879,1.93) to (4.4833,0.19);
\draw[glowgold,line width=1.15pt] (5.4879,1.93) to (3.4787,0.77);
\draw[glowgold,line width=1.15pt] (5.4879,1.93) to (3.4787,1.93);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (4.4833,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (5.4879,1.93) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (5.4879,0.77) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (4.4833,0.19) {$3$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (3.4787,0.77) {$4$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (3.4787,1.93) {$5$};
\node[] at (4.4833,-0.38) {Center $1$};
\draw[sea,line width=1.15pt] (7.9621,0.77) to (8.9667,2.51);
\draw[sea,line width=1.15pt] (7.9621,0.77) to (9.9713,1.93);
\draw[sea,line width=1.15pt] (7.9621,0.77) to (9.9713,0.77);
\draw[sea,line width=1.15pt] (7.9621,0.77) to (8.9667,0.19);
\draw[sea,line width=1.15pt] (7.9621,0.77) to (7.9621,1.93);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (8.9667,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (9.9713,1.93) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (9.9713,0.77) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (8.9667,0.19) {$3$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (7.9621,0.77) {$4$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (7.9621,1.93) {$5$};
\node[] at (8.9667,-0.38) {Center $4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 7.}} The interference terms left by reversing a single site on $6$ inputs. This cancellation works for any mixing matrix.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremD}[Number of contrasts]
Under the preceding assumptions for a graph without cycles, suppose that the shifts present are the nonzero elements of a subgroup of order $q\ge2$. If every such shift has $k$ parameters and $\#\mathcal T\ge k$, the least number of scalar readings guaranteeing recovery for every choice of their positions is
$$kN-\frac{2N}{q}+1$$
For a star joining one site to all the others this gives $N-1$ contrasts for real correlations and $2N-1$ for complex correlations.
\end{theoremD}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For a translation invariant real spin system $C_{ij}=c_{i+j}$. One row and the known local second moment $c_0$ therefore suffice to determine the entire matrix. The $N-1$ contrasts can be distributed arbitrarily among the settings.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Sites $N$} & \textcolor{glowblue}{Real parameters} & \textcolor{glowblue}{Real contrasts} & \textcolor{glowblue}{Complex parameters} & \textcolor{glowblue}{Complex contrasts}\\
\hline
$4$ & $3$ & $3$ & $6$ & $7$\\
\hline
$8$ & $7$ & $7$ & $14$ & $15$\\
\hline
$16$ & $15$ & $15$ & $30$ & $31$\\
\hline
$32$ & $31$ & $31$ & $62$ & $63$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 1.}} Sharp thresholds for a Walsh star with arbitrary contrast losses. In the complex case one more contrast than the number of real parameters is required.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We turn to all the off-diagonal entries of a self-adjoint matrix of order $n$. A coordinate measurement gives the diagonal in the reconstruction of Xiao et al.\ \cite{Xiao}. For the off-diagonal problem it suffices to know the trace. Indeed, given a flat unitary $U$, meaning that $|U_{ij}|=1/\sqrt n$, we have
$$(UCU^*)_{xx}=\frac{Tr\,C}{n}+(UAU^*)_{xx}$$
where $A$ is obtained from $C$ by setting the diagonal equal to zero. Write $\mathcal V$ for the real space of such self-adjoint matrices $A$. Its dimension is $d=n(n-1)$.

For this problem we use a second choice of diagonal unitaries. Given $L$ settings let $\rho=2^{1/(nL)}$ and put
$$D_t=\operatorname{Diag}\big(e^{i\rho^{nt+j}}\big)_{0\le j<n},\qquad U_t=H_tD_t,\qquad 0\le t<L$$
Here $H_t$ is any normalized complex Hadamard matrix with algebraic entries. For a family $R=(R_t)$ of retained row indices let $q(R)$ be the real rank of
$$A\longmapsto\big((U_t A U_t^*)_{xx}\big)_{t,\ x\in R_t},\qquad A\in\mathcal V$$
Denote this linear map by $\Phi_R$. The sum of all $n$ readings at any time is zero. Thus at most $n-1$ of them are independent. Put $c(R)=\sum_t\min(\#R_t,n-1)$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremE}[Prime order]
For prime $n$ and $H_t=F_{\mathbb Z_n}/\sqrt n$ at every time we have
$$q(R)=\min(d,c(R))$$
for every choice of the sets $R_t$. At $n=4$ the formula can fail for the cyclic Fourier matrix whatever phases are chosen.
\end{theoremE}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For instance, take detectors $0,2$ at each of $6$ settings in order $4$. The $12$ readings have rank at most $10$, although $d=c(R)=12$. Several recovery results hold without a restriction on the order.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.34,2.05) rectangle (-0.6935,2.4456);
\fill[black!9] (-0.67,2.05) rectangle (-0.0234,2.4456);
\fill[glowblue] (0,2.05) rectangle (0.6466,2.4456);
\fill[black!9] (0.67,2.05) rectangle (1.3166,2.4456);
\fill[glowblue] (-1.34,1.64) rectangle (-0.6935,2.0356);
\fill[black!9] (-0.67,1.64) rectangle (-0.0234,2.0356);
\fill[glowblue] (0,1.64) rectangle (0.6466,2.0356);
\fill[black!9] (0.67,1.64) rectangle (1.3166,2.0356);
\fill[glowblue] (-1.34,1.23) rectangle (-0.6935,1.6256);
\fill[black!9] (-0.67,1.23) rectangle (-0.0234,1.6256);
\fill[glowblue] (0,1.23) rectangle (0.6466,1.6256);
\fill[black!9] (0.67,1.23) rectangle (1.3166,1.6256);
\fill[glowblue] (-1.34,0.82) rectangle (-0.6935,1.2156);
\fill[black!9] (-0.67,0.82) rectangle (-0.0234,1.2156);
\fill[glowblue] (0,0.82) rectangle (0.6466,1.2156);
\fill[black!9] (0.67,0.82) rectangle (1.3166,1.2156);
\fill[glowblue] (-1.34,0.41) rectangle (-0.6935,0.8056);
\fill[black!9] (-0.67,0.41) rectangle (-0.0234,0.8056);
\fill[glowblue] (0,0.41) rectangle (0.6466,0.8056);
\fill[black!9] (0.67,0.41) rectangle (1.3166,0.8056);
\fill[glowblue] (-1.34,0) rectangle (-0.6935,0.3956);
\fill[black!9] (-0.67,0) rectangle (-0.0234,0.3956);
\fill[glowblue] (0,0) rectangle (0.6466,0.3956);
\fill[black!9] (0.67,0) rectangle (1.3166,0.3956);
\node[] at (0,-0.35) {Opposite};
\fill[glowblue] (3.2267,2.05) rectangle (3.8732,2.4456);
\fill[glowblue] (3.8967,2.05) rectangle (4.5432,2.4456);
\fill[black!9] (4.5667,2.05) rectangle (5.2132,2.4456);
\fill[black!9] (5.2367,2.05) rectangle (5.8832,2.4456);
\fill[glowblue] (3.2267,1.64) rectangle (3.8732,2.0356);
\fill[glowblue] (3.8967,1.64) rectangle (4.5432,2.0356);
\fill[black!9] (4.5667,1.64) rectangle (5.2132,2.0356);
\fill[black!9] (5.2367,1.64) rectangle (5.8832,2.0356);
\fill[glowblue] (3.2267,1.23) rectangle (3.8732,1.6256);
\fill[glowblue] (3.8967,1.23) rectangle (4.5432,1.6256);
\fill[black!9] (4.5667,1.23) rectangle (5.2132,1.6256);
\fill[black!9] (5.2367,1.23) rectangle (5.8832,1.6256);
\fill[glowblue] (3.2267,0.82) rectangle (3.8732,1.2156);
\fill[glowblue] (3.8967,0.82) rectangle (4.5432,1.2156);
\fill[black!9] (4.5667,0.82) rectangle (5.2132,1.2156);
\fill[black!9] (5.2367,0.82) rectangle (5.8832,1.2156);
\fill[glowblue] (3.2267,0.41) rectangle (3.8732,0.8056);
\fill[glowblue] (3.8967,0.41) rectangle (4.5432,0.8056);
\fill[black!9] (4.5667,0.41) rectangle (5.2132,0.8056);
\fill[black!9] (5.2367,0.41) rectangle (5.8832,0.8056);
\fill[glowblue] (3.2267,0) rectangle (3.8732,0.3956);
\fill[glowblue] (3.8967,0) rectangle (4.5432,0.3956);
\fill[black!9] (4.5667,0) rectangle (5.2132,0.3956);
\fill[black!9] (5.2367,0) rectangle (5.8832,0.3956);
\node[] at (4.5667,-0.35) {Adjacent};
\fill[glowblue] (7.7933,2.05) rectangle (8.4399,2.4456);
\fill[glowblue] (8.4633,2.05) rectangle (9.1099,2.4456);
\fill[glowblue] (9.1333,2.05) rectangle (9.7799,2.4456);
\fill[glowblue] (9.8033,2.05) rectangle (10.4499,2.4456);
\fill[glowblue] (7.7933,1.64) rectangle (8.4399,2.0356);
\fill[glowblue] (8.4633,1.64) rectangle (9.1099,2.0356);
\fill[glowblue] (9.1333,1.64) rectangle (9.7799,2.0356);
\fill[glowblue] (9.8033,1.64) rectangle (10.4499,2.0356);
\fill[glowblue] (7.7933,1.23) rectangle (8.4399,1.6256);
\fill[glowblue] (8.4633,1.23) rectangle (9.1099,1.6256);
\fill[glowblue] (9.1333,1.23) rectangle (9.7799,1.6256);
\fill[glowblue] (9.8033,1.23) rectangle (10.4499,1.6256);
\fill[black!9] (7.7933,0.82) rectangle (8.4399,1.2156);
\fill[black!9] (8.4633,0.82) rectangle (9.1099,1.2156);
\fill[black!9] (9.1333,0.82) rectangle (9.7799,1.2156);
\fill[black!9] (9.8033,0.82) rectangle (10.4499,1.2156);
\fill[black!9] (7.7933,0.41) rectangle (8.4399,0.8056);
\fill[black!9] (8.4633,0.41) rectangle (9.1099,0.8056);
\fill[black!9] (9.1333,0.41) rectangle (9.7799,0.8056);
\fill[black!9] (9.8033,0.41) rectangle (10.4499,0.8056);
\fill[black!9] (7.7933,0) rectangle (8.4399,0.3956);
\fill[black!9] (8.4633,0) rectangle (9.1099,0.3956);
\fill[black!9] (9.1333,0) rectangle (9.7799,0.3956);
\fill[black!9] (9.8033,0) rectangle (10.4499,0.3956);
\node[] at (9.1333,-0.35) {Complete};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 8.}} At order $4$ all $3$ records contain $12$ intensities. The complete settings on the right give at most $9$ independent values for known trace.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremF}[Arbitrary Hadamard matrices]
For the above $D_t$ and any algebraic normalized Hadamard matrices $H_t$, the following statements hold whenever the indicated measurements are available.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item Any $n$ rows of the matrices $U_t$ with distinct labels $(t,x)$ form a basis of $\mathbb C^n$.
\item The readings at any $n$ settings with at least $n-1$ detectors each determine $A\in\mathcal V$.
\item Let $A$ belong to a real subspace of $\mathcal V$ of dimension $b>0$ with a basis of matrices having algebraic entries. One reading at each of any $b$ distinct settings determines $A$, for any known choices of detector indices. A known additive term may be subtracted. With one detector at each of $L\ge b$ settings, the least number of readings on which $2$ distinct inputs differ is $L-b+1$.
\end{enumerate}
\end{theoremF}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

When $H_t=H$ is fixed, all relative matrices $U_tU_u^*=HD_tD_u^*H^*$ commute. Requiring the $U_t$ themselves to commute leads to a different conclusion.

For a fixed input field one may undo a common unitary change of the input basis without losing information about that field. For correlations the same operation can mix the known diagonal with the unknown entries. This explains why the distinction between the two kinds of commutation matters.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremG}[Commuting measurements]
Let $n\ge2$ and let the $U_t$ be pairwise commuting flat unitaries. If the readings use only $k$ distinct detector labels, then on the real space $\mathcal V$ of zero-diagonal self-adjoint matrices we have
$$\dim_{\mathbb R}\ker\Phi_R\ge n-1-k$$
In particular one fixed detector cannot suffice for $n\ge3$. If the $U_t$ have a common orthonormal eigenbasis with all entries of modulus $1/\sqrt n$, then $\dim_{\mathbb R}\ker\Phi_R\ge n-1$ even with every detector at every setting.
\end{theoremG}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Distinct detector labels $k$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$}\\
\hline
Kernel dimension at least & $6$ & $5$ & $4$ & $3$ & $2$ & $1$\\
\hline
With a flat common eigenbasis & $7$ & $7$ & $7$ & $7$ & $7$ & $7$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 2.}} Commuting flat unitaries at order $8$. Repeating the same labels cannot remove these lower bounds.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Returning to the cyclic Fourier matrix, suppose that we know only the total number $m$ of available readings. How small can their rank be?

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremH}[Cyclic Fourier matrices]
For $H_t=F_{\mathbb Z_n}/\sqrt n$ and the phases given by $\rho$, the least rank over all choices of $m$ readings is
$$\min_{\sum_t\#R_t=m}q(R)=\min\{n(n-1),m-[m/n]\}$$
where $[\,\cdot\,]$ denotes the integer part. For $L\ge n$ any $n^2-1$ readings determine $A$. Equivalently, the least number of deletions that can prevent recovery is $n(L-n)+2$. No choice of $L$ flat unitaries can increase this number.
\end{theoremH}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (3.46,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,2.28) to (3.46,2.28);
\node[anchor=east] at (-0.025,2.28) {$2$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (3.46,0) to (3.46,-0.065);
\node[anchor=north] at (3.46,-0.07) {$4$};
\draw[black!55] (0,0) to (3.46,0);
\draw[black!55] (0,0) to (0,2.28);
\node[anchor=west] at (3.48,0) {$m$};
\draw[glowblue,thick] plot coordinates {(0,0) (0.865,1.14) (1.73,1.14) (2.595,2.28) (3.46,2.28)};
\filldraw[glowgold] (0,0) circle (0.06);
\filldraw[glowgold] (1.73,1.14) circle (0.06);
\filldraw[glowgold] (3.46,2.28) circle (0.06);
\node[] at (1.61,2.65) {$n=2$};
\draw[black!17] (4.68,0) to (8.14,0);
\node[anchor=east] at (4.655,0) {$0$};
\draw[black!17] (4.68,2.28) to (8.14,2.28);
\node[anchor=east] at (4.655,2.28) {$12$};
\draw[black!55] (4.68,0) to (4.68,-0.065);
\node[anchor=north] at (4.68,-0.07) {$0$};
\draw[black!55] (8.14,0) to (8.14,-0.065);
\node[anchor=north] at (8.14,-0.07) {$16$};
\draw[black!55] (4.68,0) to (8.14,0);
\draw[black!55] (4.68,0) to (4.68,2.28);
\node[anchor=west] at (8.16,0) {$m$};
\draw[glowblue,thick] plot coordinates {(4.68,0) (4.8962,0.19) (5.1125,0.38) (5.3287,0.57) (5.545,0.57) (5.7612,0.76) (5.9775,0.95) (6.1937,1.14) (6.41,1.14) (6.6262,1.33) (6.8425,1.52) (7.0587,1.71) (7.275,1.71) (7.4912,1.9) (7.7075,2.09) (7.9238,2.28) (8.14,2.28)};
\filldraw[glowgold] (4.68,0) circle (0.06);
\filldraw[glowgold] (5.545,0.57) circle (0.06);
\filldraw[glowgold] (6.41,1.14) circle (0.06);
\filldraw[glowgold] (7.275,1.71) circle (0.06);
\filldraw[glowgold] (8.14,2.28) circle (0.06);
\node[] at (6.29,2.65) {$n=4$};
\draw[black!17] (9.36,0) to (12.82,0);
\node[anchor=east] at (9.335,0) {$0$};
\draw[black!17] (9.36,2.28) to (12.82,2.28);
\node[anchor=east] at (9.335,2.28) {$30$};
\draw[black!55] (9.36,0) to (9.36,-0.065);
\node[anchor=north] at (9.36,-0.07) {$0$};
\draw[black!55] (12.82,0) to (12.82,-0.065);
\node[anchor=north] at (12.82,-0.07) {$36$};
\draw[black!55] (9.36,0) to (12.82,0);
\draw[black!55] (9.36,0) to (9.36,2.28);
\node[anchor=west] at (12.84,0) {$m$};
\draw[glowblue,thick] plot coordinates {(9.36,0) (9.4561,0.076) (9.5522,0.152) (9.6483,0.228) (9.7444,0.304) (9.8406,0.38) (9.9367,0.38) (10.0328,0.456) (10.1289,0.532) (10.225,0.608) (10.3211,0.684) (10.4172,0.76) (10.5133,0.76) (10.6094,0.836) (10.7056,0.912) (10.8017,0.988) (10.8978,1.064) (10.9939,1.14) (11.09,1.14) (11.1861,1.216) (11.2822,1.292) (11.3783,1.368) (11.4744,1.444) (11.5706,1.52) (11.6667,1.52) (11.7628,1.596) (11.8589,1.672) (11.955,1.748) (12.0511,1.824) (12.1472,1.9) (12.2433,1.9) (12.3394,1.976) (12.4356,2.052) (12.5317,2.128) (12.6278,2.204) (12.7239,2.28) (12.82,2.28)};
\filldraw[glowgold] (9.36,0) circle (0.06);
\filldraw[glowgold] (9.9367,0.38) circle (0.06);
\filldraw[glowgold] (10.5133,0.76) circle (0.06);
\filldraw[glowgold] (11.09,1.14) circle (0.06);
\filldraw[glowgold] (11.6667,1.52) circle (0.06);
\filldraw[glowgold] (12.2433,1.9) circle (0.06);
\filldraw[glowgold] (12.82,2.28) circle (0.06);
\node[] at (10.97,2.65) {$n=6$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 9.}} The minimum rank in the cyclic case. Gold dots mark multiples of the number of sites. At each such point a full setting can cost one equation.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For general abelian groups we can often compute the rank from the restrictions of the characters to the retained detectors. With all off-diagonal entries unknown, we prove the resulting formula in prime order, for both groups of order $4$ and for several families of detector cosets. Allowing an arbitrary support of unknown entries introduces another difficulty. On $\mathbb Z_2\times\mathbb Z_2\times\mathbb Z_3$ take only the $4$ complex entries connecting the $2$ sets
$$\{(i,0,0):i\in\mathbb Z_2\},\qquad \{(0,j,1):j\in\mathbb Z_2\}$$
and their conjugates. $4$ detectors at one setting can separate the $2$ rows of this block. $4$ at another can separate its columns. These measurements have one complex number in common, leaving rank $6$, although independent phases on the ordered pairs would give rank $8$. The phase at each site enters every pair containing that site.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.15,0.84) rectangle (-0.0403,1.6506);
\fill[glowblue] (0,0.84) rectangle (1.1097,1.6506);
\fill[glowgold] (-1.15,0) rectangle (-0.0403,0.8106);
\fill[glowgold] (0,0) rectangle (1.1097,0.8106);
\node[] at (0,-0.35) {Row weights};
\fill[glowblue] (3.4167,0.84) rectangle (4.5264,1.6506);
\fill[glowgold] (4.5667,0.84) rectangle (5.6764,1.6506);
\fill[glowblue] (3.4167,0) rectangle (4.5264,0.8106);
\fill[glowgold] (4.5667,0) rectangle (5.6764,0.8106);
\node[] at (4.5667,-0.35) {Column weights};
\fill[glowblue] (7.9833,0.84) rectangle (9.0931,1.6506);
\fill[glowblue] (9.1333,0.84) rectangle (10.2431,1.6506);
\fill[glowblue] (7.9833,0) rectangle (9.0931,0.8106);
\fill[glowblue] (9.1333,0) rectangle (10.2431,0.8106);
\node[] at (9.1333,-0.35) {Common combination};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 10.}} The $2$ by $2$ block of unknown complex correlations. The first experiment sums along rows, the second along columns, with suitable phase weights. One scalar combination is common to both.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

When only the total number of readings is specified, the minimum for the cyclic table extends to many situations where the tables can even change from one setting to the next.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremI}[Varying Hadamard matrices]
Fix arbitrary normalized Hadamard matrices of order $n$ and choose generic diagonal phases. For algebraic tables one can use the explicit phases given by $\rho$. Put $r_t=\#R_t$ and $m=\sum_t r_t$. Then
$$q(R)\ge\min\{n(n-1),m-[m/n]\}$$
in each of the following cases.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item We have $2\le n\le60$, without any condition on the counts.
\item All positive counts are equal.
\item Each count is at most $s$ or at least $n-1$, where $s=6$ or $s(s-1)^2<n$ for some positive integer $s$.
\end{enumerate}
In the first case this gives the exact minimum at every total $m$.
\end{theoremI}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The proof uses the directed pairs leaving each site. A large exponent at one site can force a whole list of pairs in a determinant. The issue is to fit the counts into these lists without losing rank when a setting meets $2$ lists. Small counts give a direct estimate in every order. The proof through order $60$ uses finite integer computations.

How many settings suffice if the readings contain errors? We now choose the masks independently, with all entries independent and uniform among the $Q$th roots of unity. We measure the energy of the retained data in the Euclidean norm.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremJ}[Stability under losses]
There are absolute constants $K,\delta>0$ with the following properties, each holding with probability at least $1-N^{-2}$.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item For the normalized Fourier matrix $F$ of any abelian group of order $N$, let $Q\ge3$ and $L\ge KN$. After losing up to $\delta L$ whole settings the surviving set $S$ satisfies
$$\frac L{2N}\|A\|_F^2\le\sum_{t\in S}\|\operatorname{diag}(FD_t A D_t^* F^*)\|_2^2\le\frac{5L}{4N}\|A\|_F^2$$
for all zero-diagonal self-adjoint matrices $A$.
\item For arbitrary prescribed normalized Hadamard matrices $H_t$, let $Q\ge2$ and $L\ge K\log^2(2N)$. After losing up to $NL/65536$ individual amplitudes we have
$$\sum_t\sum_{x\in R_t}|(H_tD_t v)_x|^2\ge\frac{7L}8\|v\|_2^2$$
for every $v\in\mathbb C^N$.
\end{enumerate}
The losses may be chosen after all the masks are known.
\end{theoremJ}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The first estimate has optimal order in $N$ by the dimension of the unknown space. In the second, even for one repeated Walsh table a fixed positive loss fraction and a fixed positive retained energy fraction require at least a constant times $\log N$ settings. We also obtain a corresponding stability result for contrasts on a star, using the same masks for all centers.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Data} & \textcolor{glowblue}{Unit of loss} & \textcolor{glowblue}{Phase orders} & \textcolor{glowblue}{Sufficient settings}\\
\hline
All correlations & Whole basis & $Q\ge3$ & $KN$\\
\hline
Amplitudes & One amplitude & $Q\ge2$ & $K\log^2(2N)$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 3.}} Uniform stability for random phase masks. The absolute constant $K$ need not be the same in both estimates.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The paper is organized as follows. Sections 1-3 treat vector coordinates, Fourier measurements and individual Walsh contrasts. Sections 4-5 deal with magnetic modes, finite phases and stability. Sections 6-8 give rank and recovery results for arbitrary bases and cyclic Fourier matrices. Section 9 examines subgroups, individual loss patterns and prescribed supports. Section 10 gives bounds from the counts. Section 11 treats coset unions, finite controls and mixtures of detector sets. Section 12 describes the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Coordinates in Hadamard bases}

Suppose that a layer of $N$ wires carries amplitudes $v_j$. A normalized Hadamard matrix mixes the signals with coefficients of modulus $1/\sqrt N$. For instance, before any phases are applied to an Ising pair, the two outputs are $(v_0+v_1)/\sqrt 2$ and $(v_0-v_1)/\sqrt 2$. Their mean squares are $1+E(v_0v_1)$ and $1-E(v_0v_1)$. More generally, if the layer is coupled to a second one by an energy $-\operatorname{Re}(a^*Uv)$, the output $Uv$ is the field on this second layer. In the measurement problem we vary the mixing matrix on the recorded signals and use the same preparation for all settings.

Let $v\in\mathbb C^N$ and let $U_t$ be a unitary matrix for each $t$ in a finite set $\mathcal T$. We first ask which complex amplitudes suffice to recover a fixed vector $v$. For mean intensities we use repeated preparations with the same second moments.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
A setting is a choice of $U_t$ and a detector is an output index $x$. For $R_t\subset\{0,\ldots,N-1\}$ the set of indices retained at time $t$, put
$$B_R:\mathbb C^N\to\bigoplus_{t\in\mathcal T}\mathbb C^{R_t},\qquad (B_R v)_{tx}=(U_tv)_x\quad(x\in R_t)$$
Thus the row of $B_R$ labeled by $(t,x)$ is row $x$ of $U_t$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

Recovery means $\ker B_R=0$. If $\sum_t\#R_t=N$, this is equivalent to $\det B_R\ne0$, in any ordering of the retained rows. Repeating the index $x$ at a different time supplies another row of the matrix. All ranks are taken in exact arithmetic.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.44,1.18) rectangle (-0.7452,1.7493);
\fill[glowblue] (-0.72,1.18) rectangle (-0.0252,1.7493);
\fill[glowblue] (0,1.18) rectangle (0.6948,1.7493);
\fill[glowblue] (0.72,1.18) rectangle (1.4148,1.7493);
\fill[black!9] (-1.44,0.59) rectangle (-0.7452,1.1593);
\fill[black!9] (-0.72,0.59) rectangle (-0.0252,1.1593);
\fill[black!9] (0,0.59) rectangle (0.6948,1.1593);
\fill[black!9] (0.72,0.59) rectangle (1.4148,1.1593);
\fill[black!9] (-1.44,0) rectangle (-0.7452,0.5693);
\fill[black!9] (-0.72,0) rectangle (-0.0252,0.5693);
\fill[black!9] (0,0) rectangle (0.6948,0.5693);
\fill[black!9] (0.72,0) rectangle (1.4148,0.5693);
\node[] at (0,-0.35) {One full setting};
\fill[glowblue] (3.1267,1.18) rectangle (3.8215,1.7493);
\fill[black!9] (3.8467,1.18) rectangle (4.5415,1.7493);
\fill[glowblue] (4.5667,1.18) rectangle (5.2615,1.7493);
\fill[black!9] (5.2867,1.18) rectangle (5.9815,1.7493);
\fill[glowblue] (3.1267,0.59) rectangle (3.8215,1.1593);
\fill[black!9] (3.8467,0.59) rectangle (4.5415,1.1593);
\fill[black!9] (4.5667,0.59) rectangle (5.2615,1.1593);
\fill[black!9] (5.2867,0.59) rectangle (5.9815,1.1593);
\fill[glowblue] (3.1267,0) rectangle (3.8215,0.5693);
\fill[black!9] (3.8467,0) rectangle (4.5415,0.5693);
\fill[black!9] (4.5667,0) rectangle (5.2615,0.5693);
\fill[black!9] (5.2867,0) rectangle (5.9815,0.5693);
\node[] at (4.5667,-0.35) {Repeating $0$};
\fill[black!9] (7.6933,1.18) rectangle (8.3881,1.7493);
\fill[glowblue] (8.4133,1.18) rectangle (9.1081,1.7493);
\fill[black!9] (9.1333,1.18) rectangle (9.8281,1.7493);
\fill[black!9] (9.8533,1.18) rectangle (10.5481,1.7493);
\fill[black!9] (7.6933,0.59) rectangle (8.3881,1.1593);
\fill[glowblue] (8.4133,0.59) rectangle (9.1081,1.1593);
\fill[black!9] (9.1333,0.59) rectangle (9.8281,1.1593);
\fill[black!9] (9.8533,0.59) rectangle (10.5481,1.1593);
\fill[black!9] (7.6933,0) rectangle (8.3881,0.5693);
\fill[glowblue] (8.4133,0) rectangle (9.1081,0.5693);
\fill[glowblue] (9.1333,0) rectangle (9.8281,0.5693);
\fill[black!9] (9.8533,0) rectangle (10.5481,0.5693);
\node[] at (9.1333,-0.35) {Repeating $1$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 11.}} Equal numbers of amplitudes at different positions. A detector label may occur at several times, always giving a separate row of $B_R$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

There is a related linear problem on matrices. Put $u_{tx}=U_t^*e_x$ for the standard unit vectors $e_x$. If $C=E(vv^*)$ then
$$E\big(|(U_tv)_x|^2\big)=(U_tCU_t^*)_{xx}=Tr(CP_{tx}),\qquad P_{tx}=u_{tx}u_{tx}^*$$
At each time the $P_{tx}$ are mutually orthogonal rank-one projections with sum $I$. In particular the sum of the mean intensities is $Tr\,C$. If $\Delta_N\subset M_N(\mathbb C)$ is the algebra of diagonal matrices, these projections are precisely the minimal projections of
$$U_t^*\Delta_N U_t=\operatorname{span}_{\mathbb C}\{P_{tx}:0\le x<N\}$$
Thus a complete measurement gives the restriction of the functional $A\mapsto Tr(CA)$ to a maximal abelian subalgebra. Losing detector $x$ removes the value on $P_{tx}$.

Thus one missing intensity can be restored by subtraction if the total power is known. In the spin language this power is $\sum_j E|v_j|^2$. For unit spins it is $N$ even if the means do not vanish. Throughout, the linear rank is computed on the specified space of perturbations. A kernel direction at a positive definite second moment gives nearby positive definite matrices with identical readings, by taking a sufficiently small multiple in either direction. A particular spin model can impose further constraints.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{projections}
Let $\mathcal W$ be a real subspace of the self-adjoint matrices and let $Q$ be the orthogonal projection onto $\mathcal W$ for the scalar product $\langle A,B\rangle=Tr(AB)$. The real rank of the map on $\mathcal W$ given by the retained intensities is
$$\dim_{\mathbb R}\operatorname{span}_{\mathbb R}\{Q(P_{tx}):t\in\mathcal T,\ x\in R_t\}$$
In particular, for unitaries with all entries of modulus $1/\sqrt N$ and $\mathcal W$ the space of self-adjoint matrices with zero diagonal, the spanning matrices are $P_{tx}-I/N$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For $A\in\mathcal W$ we have $Tr(AP_{tx})=\langle A,Q(P_{tx})\rangle$. Hence the kernel is the orthogonal complement of the displayed span inside $\mathcal W$. In the stated special case the projection removes the diagonal and each diagonal entry of $P_{tx}$ is $1/N$.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!6] (-1.04,1.53) rectangle (-0.5382,2.0221);
\fill[glowblue] (-0.52,1.53) rectangle (-0.0182,2.0221);
\fill[glowblue] (0,1.53) rectangle (0.5018,2.0221);
\fill[glowblue] (0.52,1.53) rectangle (1.0218,2.0221);
\fill[glowblue] (-1.04,1.02) rectangle (-0.5382,1.5122);
\fill[black!6] (-0.52,1.02) rectangle (-0.0182,1.5122);
\fill[glowblue] (0,1.02) rectangle (0.5018,1.5122);
\fill[glowblue] (0.52,1.02) rectangle (1.0218,1.5122);
\fill[glowblue] (-1.04,0.51) rectangle (-0.5382,1.0021);
\fill[glowblue] (-0.52,0.51) rectangle (-0.0182,1.0021);
\fill[black!6] (0,0.51) rectangle (0.5018,1.0021);
\fill[glowblue] (0.52,0.51) rectangle (1.0218,1.0021);
\fill[glowblue] (-1.04,0) rectangle (-0.5382,0.4921);
\fill[glowblue] (-0.52,0) rectangle (-0.0182,0.4921);
\fill[glowblue] (0,0) rectangle (0.5018,0.4921);
\fill[black!6] (0.52,0) rectangle (1.0218,0.4921);
\node[] at (0,-0.35) {$x=0$};
\fill[black!6] (2.385,1.53) rectangle (2.8868,2.0221);
\fill[glowgold] (2.905,1.53) rectangle (3.4068,2.0221);
\fill[glowblue] (3.425,1.53) rectangle (3.9268,2.0221);
\fill[glowgold] (3.945,1.53) rectangle (4.4468,2.0221);
\fill[glowgold] (2.385,1.02) rectangle (2.8868,1.5122);
\fill[black!6] (2.905,1.02) rectangle (3.4068,1.5122);
\fill[glowgold] (3.425,1.02) rectangle (3.9268,1.5122);
\fill[glowblue] (3.945,1.02) rectangle (4.4468,1.5122);
\fill[glowblue] (2.385,0.51) rectangle (2.8868,1.0021);
\fill[glowgold] (2.905,0.51) rectangle (3.4068,1.0021);
\fill[black!6] (3.425,0.51) rectangle (3.9268,1.0021);
\fill[glowgold] (3.945,0.51) rectangle (4.4468,1.0021);
\fill[glowgold] (2.385,0) rectangle (2.8868,0.4921);
\fill[glowblue] (2.905,0) rectangle (3.4068,0.4921);
\fill[glowgold] (3.425,0) rectangle (3.9268,0.4921);
\fill[black!6] (3.945,0) rectangle (4.4468,0.4921);
\node[] at (3.425,-0.35) {$x=1$};
\fill[black!6] (5.81,1.53) rectangle (6.3118,2.0221);
\fill[glowblue] (6.33,1.53) rectangle (6.8318,2.0221);
\fill[glowgold] (6.85,1.53) rectangle (7.3518,2.0221);
\fill[glowgold] (7.37,1.53) rectangle (7.8718,2.0221);
\fill[glowblue] (5.81,1.02) rectangle (6.3118,1.5122);
\fill[black!6] (6.33,1.02) rectangle (6.8318,1.5122);
\fill[glowgold] (6.85,1.02) rectangle (7.3518,1.5122);
\fill[glowgold] (7.37,1.02) rectangle (7.8718,1.5122);
\fill[glowgold] (5.81,0.51) rectangle (6.3118,1.0021);
\fill[glowgold] (6.33,0.51) rectangle (6.8318,1.0021);
\fill[black!6] (6.85,0.51) rectangle (7.3518,1.0021);
\fill[glowblue] (7.37,0.51) rectangle (7.8718,1.0021);
\fill[glowgold] (5.81,0) rectangle (6.3118,0.4921);
\fill[glowgold] (6.33,0) rectangle (6.8318,0.4921);
\fill[glowblue] (6.85,0) rectangle (7.3518,0.4921);
\fill[black!6] (7.37,0) rectangle (7.8718,0.4921);
\node[] at (6.85,-0.35) {$x=2$};
\fill[black!6] (9.235,1.53) rectangle (9.7368,2.0221);
\fill[glowgold] (9.755,1.53) rectangle (10.2568,2.0221);
\fill[glowgold] (10.275,1.53) rectangle (10.7768,2.0221);
\fill[glowblue] (10.795,1.53) rectangle (11.2968,2.0221);
\fill[glowgold] (9.235,1.02) rectangle (9.7368,1.5122);
\fill[black!6] (9.755,1.02) rectangle (10.2568,1.5122);
\fill[glowblue] (10.275,1.02) rectangle (10.7768,1.5122);
\fill[glowgold] (10.795,1.02) rectangle (11.2968,1.5122);
\fill[glowgold] (9.235,0.51) rectangle (9.7368,1.0021);
\fill[glowblue] (9.755,0.51) rectangle (10.2568,1.0021);
\fill[black!6] (10.275,0.51) rectangle (10.7768,1.0021);
\fill[glowgold] (10.795,0.51) rectangle (11.2968,1.0021);
\fill[glowblue] (9.235,0) rectangle (9.7368,0.4921);
\fill[glowgold] (9.755,0) rectangle (10.2568,0.4921);
\fill[glowgold] (10.275,0) rectangle (10.7768,0.4921);
\fill[black!6] (10.795,0) rectangle (11.2968,0.4921);
\node[] at (10.275,-0.35) {$x=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 12.}} The $4$ projected Walsh detectors at order $4$. Blue and gold entries are $1/4$ and $-1/4$. They cancel entry by entry in the sum.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We start with the vector problem. A complex Hadamard matrix of order $N$ has entries of modulus one and pairwise orthogonal rows. We use its normalization $H$ obtained by dividing by $\sqrt N$. Thus $H$ is a flat unitary, meaning that all entries have modulus $1/\sqrt N$.

For comparison with the transfer of \cite{HM1}, start with any normalized Hadamard matrix $H$ and choose a reference column $h$. The vectors $q_j=\sqrt N H_{:j}\overline h$, with products taken entrywise, form an orthonormal basis. With $U$ having rows $q_j^*$, its detectors return $q_j^*Cq_j$. The diagonal reconstruction is the orthogonal projection onto the span of the $q_jq_j^*$. Varying $h$ and averaging gives the quotient transfer. A single complete setting gives one projection before averaging. A partial setting allows us to use just the surviving linear functionals.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
Fix $N\ge2$ and real algebraic numbers $\lambda_0,\ldots,\lambda_{N-1}$ linearly independent over $\mathbb Q$. At distinct positive rational times $t\in\mathcal T$ put
$$D_t=\operatorname{Diag}(e^{it\lambda_0},\ldots,e^{it\lambda_{N-1}}),\qquad U_t=H_tD_t$$
where $H_t$ is a normalized complex Hadamard matrix. We say that the directed differences of times are distinct when $t-u=t'-u'\ne0$ implies $t=t'$ and $u=u'$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

Here $\operatorname{Diag}$ forms a diagonal matrix. Right multiplication by $D_t$ multiplies column $j$ by $e^{it\lambda_j}$. For example, take $\lambda_j=2^{j/N}$. These numbers lie in $[1,2)$ and are linearly independent over $\mathbb Q$ by Eisenstein's criterion applied to $X^N-2$. The times $1,2,4,8,\ldots$ have distinct directed differences, since the highest power of $2$ dividing a difference gives the smaller of the $2$ times. We may rescale all times by a common positive rational. At integer times $D_t=D_1^t$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!35] (0,1) circle (1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1) to (0.96,1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1) to (0.9429,1.1806);
\draw[sea,line width=1.1pt,->,>=stealth] (0,1) to (0.8788,1.3864);
\draw[violetink,line width=1.1pt,->,>=stealth] (0,1) to (0.7454,1.605);
\node[] at (0,-0.35) {$t=1$};
\filldraw[fill=white,draw=black!35] (3.45,1) circle (1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.45,1) to (4.41,1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (3.45,1) to (4.3421,1.3547);
\draw[sea,line width=1.1pt,->,>=stealth] (3.45,1) to (4.099,1.7074);
\draw[violetink,line width=1.1pt,->,>=stealth] (3.45,1) to (3.6475,1.9395);
\node[] at (3.45,-0.35) {$t=2$};
\filldraw[fill=white,draw=black!35] (6.9,1) circle (1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (6.9,1) to (7.86,1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.9,1) to (7.5979,1.6592);
\draw[sea,line width=1.1pt,->,>=stealth] (6.9,1) to (6.8175,1.9564);
\draw[violetink,line width=1.1pt,->,>=stealth] (6.9,1) to (6.0213,1.3866);
\node[] at (6.9,-0.35) {$t=4$};
\filldraw[fill=white,draw=black!35] (10.35,1) circle (1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (10.35,1) to (11.31,1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.35,1) to (10.4048,1.9584);
\draw[sea,line width=1.1pt,->,>=stealth] (10.35,1) to (9.4042,0.8356);
\draw[violetink,line width=1.1pt,->,>=stealth] (10.35,1) to (10.9987,0.2923);
\node[] at (10.35,-0.35) {$t=8$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 13.}} Four phase factors for $\lambda_j=2^{j/4}$ with the phase of site $0$ removed. The blue ray stays fixed. The other $3$ angular velocities are distinct.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

To compute a determinant of $B_R$, group its rows by time and expand along the groups of rows. For example, with $2$ rows from $H_tD_t$ and one from $H_uD_u$ in dimension $3$, each term assigns $2$ columns to $t$ and the remaining column to $u$. Its coefficient is, up to sign, the product of a minor of order $2$ of $H_t$ and an entry of $H_u$. We need to know when the columns can be distributed so that none of the chosen minors vanish. This use of a determinant expansion also occurs in the construction of Malikiosis and Oussa \cite{MO}.

For any matrix $A$, write $A[I,J]$ for the submatrix on rows $I$ and columns $J$, using $*$ in either position to keep all indices there. Let $A_t$ be matrices with the same column labels $\Omega$ and possibly different numbers of rows. We call a family of disjoint subsets $I_t\subset\Omega$ admissible if the columns of $A_t[*,I_t]$ are linearly independent for each $t$. The following form of Rado's theorem \cite{Rado} is related to the partition problem of Edmonds and Fulkerson \cite{EF}.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{rado}
The largest number of columns that can be assigned to the times is
$$\max_{(I_t)}\sum_t\#I_t=\#\Omega-\max_{J\subset\Omega}\left(\#J-\sum_t\operatorname{rank}A_t[*,J]\right)$$
where the maximum on the left runs over admissible families. In particular, all columns can be assigned precisely when $\sum_t\operatorname{rank}A_t[*,J]\ge\#J$ for every $J\subset\Omega$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Write $a_{tj}$ for column $j$ of $A_t$, regarded as a vector in its own summand of the direct sum of the output spaces. For each column index $j$ form the subspace $L_j=\bigoplus_t\mathbb C a_{tj}$. Then
$$\dim\sum_{j\in J}L_j=\sum_t\operatorname{rank}A_t[*,J]$$
for every $J\subset\Omega$, including when some of the columns are zero.

Assume first that this dimension is at least $\#J$ for every $J$. We can choose linearly independent vectors $v_j\in L_j$ by induction on $\#\Omega$. The case of at most one index is immediate. Suppose there is equality for a nonempty proper subset $J$. Choose the vectors for $J$ first. They form a basis of $W=\sum_{j\in J}L_j$. For any subset $K$ of the remaining indices the sum of the images of $L_j$, $j\in K$, in the quotient by $W$ has dimension at least
$$\#(J\cup K)-\dim W=\#K$$
by the hypothesis on $J\cup K$. Choose independent vectors in the quotient by induction and lift them. If all the inequalities for nonempty proper subsets are strict, choose any nonzero vector in one $L_j$. Quotienting by its span decreases each remaining dimension by at most one, so induction again applies.

In general let $d$ be the maximum on the right in the statement. Add a common auxiliary summand $\mathbb C^d$ to the ambient space and replace $L_j$ by $L_j\oplus\mathbb C^d$. The dimension inequalities now hold. Projecting the independent vectors back to the original space gives a family of rank at least $\#\Omega-d$. Take that many independent projections and expand their nonzero exterior product. Each factor is a linear combination of the $a_{tj}$ for its own $j$. A nonzero term selects one $t$ for each such $j$, with independent columns within each summand. This gives the required assignment. Conversely, at most $\sum_t\operatorname{rank}A_t[*,J]$ indices from $J$ can be assigned. Taking a maximizing $J$ proves the opposite inequality.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Columns $J$} & \textcolor{glowblue}{$\{0\}$} & \textcolor{glowblue}{$\{1\}$} & \textcolor{glowblue}{$\{0,1\}$} & \textcolor{glowblue}{$\{0,1,2\}$}\\
\hline
Rank at $t$ & $1$ & $1$ & $2$ & $2$\\
\hline
Rank at $u$ & $1$ & $1$ & $1$ & $1$\\
\hline
Sum of the ranks & $2$ & $2$ & $3$ & $3$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 4.}} Dimension $3$, with $2$ rows of the cyclic table at $t$ and one at $u$. Every pair of columns at $t$ is independent. The final column shows equality in the assignment condition.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The rule for assigning columns is the matroid union formula, see Edmonds and Fulkerson \cite{EF} and Murota \cite{Mur}. With separate variables on the columns at each time it computes the generic rank. To obtain the same formula along one evolution we use the following consequence of the Lindemann-Weierstrass theorem \cite{LW}. If $\alpha_1,\ldots,\alpha_m$ are distinct algebraic numbers then $e^{\alpha_1},\ldots,e^{\alpha_m}$ are linearly independent over the field of algebraic numbers.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{assignedrank}
Let the matrices $A_t$ have algebraic entries and $N$ columns. The rank of the map
$$v\longmapsto (A_tD_t v)_{t\in\mathcal T}$$
is the largest number of columns that can be assigned as in Lemma~\ref{rado}.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Take a square minor with column set $J$ and row sets $S_t$ at the various times. Expanding along these sets of rows gives a sum over partitions $J=\bigsqcup_t I_t$ with $\#I_t=\#S_t$. The summand associated to such a partition is
$$\pm\left(\prod_t\det A_t[S_t,I_t]\right)\exp\left(i\sum_t t\sum_{j\in I_t}\lambda_j\right)$$
where the sign comes from permuting the columns. The coefficient of $\lambda_j$ in the real phase is exactly the time assigned to $j$. Distinct assignments therefore have distinct phases by rational independence. The theorem just recalled shows that the minor is nonzero if and only if one product of determinants is nonzero. This gives an admissible assignment. Conversely, given an admissible assignment, choose the rows $S_t$ at each time so that every factor is nonzero.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowgold] (-1.53,0) rectangle (-0.5457,1.0615);
\fill[glowblue] (-0.51,0) rectangle (0.4743,1.0615);
\fill[glowblue] (0.51,0) rectangle (1.4943,1.0615);
\node[] at (0,-0.35) {$u\lambda_0+t(\lambda_1+\lambda_2)$};
\fill[glowblue] (3.0367,0) rectangle (4.021,1.0615);
\fill[glowgold] (4.0567,0) rectangle (5.041,1.0615);
\fill[glowblue] (5.0767,0) rectangle (6.061,1.0615);
\node[] at (4.5667,-0.35) {$u\lambda_1+t(\lambda_0+\lambda_2)$};
\fill[glowblue] (7.6033,0) rectangle (8.5876,1.0615);
\fill[glowblue] (8.6233,0) rectangle (9.6076,1.0615);
\fill[glowgold] (9.6433,0) rectangle (10.6276,1.0615);
\node[] at (9.1333,-0.35) {$u\lambda_2+t(\lambda_0+\lambda_1)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 14.}} The $3$ determinant contributions for row counts $2,1$ at times $t,u$. A blue column is assigned to $t$ and the gold column to $u$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The independence of any $N$ selected rows for suitable finite phase masks is established in \cite{HM2}, using the same assignment criterion and the squared Frobenius norm bound. Here one list of frequencies must work at all the prescribed times. No condition on the smaller minors of the individual matrices is needed.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Recovery of a vector]\label{A}
Let $H_t$ be normalized complex Hadamard matrices of order $N$ with algebraic entries. For the diagonal unitaries $D_t$ at the prescribed rational times, any $N$ rows of the matrices $H_tD_t$, with distinct labels $(t,x)$, form a basis of $\mathbb C^N$. Equivalently,
$$\sum_t\#R_t=N\quad\Longrightarrow\quad\det B_R\ne0$$
The conclusion still holds for $H_tD_tU$ with any fixed unitary $U$. For any fixed family of normalized Hadamard matrices, with no algebraicity assumption, it holds for almost every $(\lambda_0,\ldots,\lambda_{N-1})\in\mathbb R^N$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Take $A_t=H_t[R_t,*]$, with $n_t=\#R_t$ and $\sum_t n_t=N$. For a set $J$ of $h$ columns, $A_t[*,J]$ is a submatrix of a unitary, so its singular values are at most one. The sum of their squares equals the sum of the squared moduli of the entries. Consequently
$$\operatorname{rank}A_t[*,J]\ge\|A_t[*,J]\|_F^2=\frac{n_th}{N}$$
Summing over $t$ gives at least $h$. Lemma~\ref{rado} assigns all $N$ columns, and Proposition~\ref{assignedrank} gives $\operatorname{rank}B_R=N$. Common right multiplication replaces $B_R$ by $B_RU$, preserving the rank.

For arbitrary fixed $H_t$ the same argument gives a nonzero coefficient in the determinant expansion. As functions of the real variables $\lambda_j$, the exponentials in that expansion are distinct characters of $\mathbb R^N$. The determinant is therefore a nonzero trigonometric polynomial with rational frequencies. Its zero set has Lebesgue measure zero. Indeed, clear the denominators and multiply by a monomial to obtain a polynomial on the torus. Induction and Fubini's theorem apply, starting with the finitely many roots of a nonzero polynomial in one variable. Finally there are only finitely many choices of $N$ rows.
\end{proof}

The program \texttt{vectors.py} tests $6000$ choices of $6$ rows from deformations of Hadamard matrices of order $6$, with independently chosen column phases.

For a prescribed countable family of bases at distinct positive rational times the same conclusions follow by taking all finite subfamilies. In the last assertion of Theorem~\ref{A} this uses a countable union of null sets.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}
For $T=\#\mathcal T\ge1$ settings as in Theorem~\ref{A}, any $2$ distinct input vectors give different coordinates in at least $TN-N+1$ positions. This number is attained. If deleting position $(t,x)$ costs $c_{tx}>0$, the least cost that can prevent recovery is the sum of the $TN-N+1$ smallest costs.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
A nonzero difference vector can be annihilated by at most $N-1$ rows. Conversely, any $N-1$ chosen rows have a common nonzero vector in their kernels. Thus losing any $TN-N+1$ positions can prevent recovery and losing fewer never does. This proves the cost assertion.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Number of settings} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$}\\
\hline
Recorded amplitudes & $6$ & $12$ & $18$ & $24$\\
\hline
Minimum number differing & $1$ & $7$ & $13$ & $19$\\
\hline
Arbitrary losses allowed & $0$ & $6$ & $12$ & $18$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 5.}} For $6$ components with the prescribed frequencies, distinct input vectors can agree in at most $5$ positions.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

With a fixed table $H_t=H$ and integer times we can put $f=Hv$ and $A=HD_1H^*$. Then
$$(HD_tv)_x=(A^t f)_x$$
so we are sampling an evolving signal at selected sites and times. This is the dynamical sampling problem of Aldroubi, Cabrelli, Molter and Tang \cite{ACMT}. For a given evolution they ask which samples suffice. Here we choose the frequencies so that any $N$ samples suffice, and we can even change the table at each time.

In an excitation experiment one often starts with a linear map $D:X\to\mathbb C^N\otimes Y$ between finite dimensional Hilbert spaces, where the $N$ components are vectors in $Y$. Assume $D$ injective. For a matrix $B$ of retained rows the observation is $(B\otimes I_Y)Dx$. A dark state here means a nonzero $x$ for which this vector vanishes. With $H_t=H$ the matrices $HD_t$ describe a fixed measurement following a diagonal evolution. This is the setting of dynamical tomography. Kech \cite{Kech} studies the number of times needed to distinguish states in a prescribed model for generic measurements. Peruzzo, Grigoletto and Ticozzi \cite{PGT} treat the recovery of states and expectations. Here the flat measurement bases are prescribed and the surviving detectors may be chosen after the evolution is fixed.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Suppose $D X_0\subset\mathbb C^N\otimes Y_0$ for subspaces $X_0\subset X$, $Y_0\subset Y$ with $h=\dim Y_0>0$ and $\dim X_0>(N-1)h$. The minimum and maximum of
$$\frac{\|(B\otimes I_Y)Dx\|^2}{\|Dx\|^2},\qquad x\ne0$$
are the least and greatest eigenvalues of $B^*B$. In particular the same deletion counts and costs apply to the appearance of a dark state for the rows of Theorem~\ref{A}.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The operator bounds on $B^*B\otimes I_Y$ give the inequalities. For every eigenvector $v$ of $B^*B$ we have $\dim D X_0+\dim(v\otimes Y_0)>Nh$. Hence $D X_0$ meets $v\otimes Y_0$ in a nonzero vector, realizing the eigenvalue. In particular a dark state exists exactly when $\ker B\ne0$.
\end{proof}

For example, suppose an optical frequency uses indices $j,k$ for its $2$ circular polarizations, with coefficients $\alpha,\beta$ satisfying $|\alpha|^2+|\beta|^2=1$. At row $x$ of $U_t=H_tD_t$ the corresponding amplitudes can be chosen as
$$\sqrt N\alpha(U_t)_{xj},\qquad \sqrt N\beta(U_t)_{xk}$$
Their squared moduli sum to one by flatness. This interpretation assumes independent control of the complex amplitudes.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.05) to (9,1.05);
\node[anchor=east] at (-0.025,1.05) {$0.5$};
\draw[black!17] (0,2.1) to (9,2.1);
\node[anchor=east] at (-0.025,2.1) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$0.25$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$0.5$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$0.75$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$1$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.1);
\node[anchor=west] at (9.02,0) {$s$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.1) (0.15,2.0986) (0.3,2.0942) (0.45,2.0871) (0.6,2.0771) (0.75,2.0642) (0.9,2.0486) (1.05,2.0303) (1.2,2.0092) (1.35,1.9856) (1.5,1.9593) (1.65,1.9306) (1.8,1.8995) (1.95,1.866) (2.1,1.8303) (2.25,1.7925) (2.4,1.7526) (2.55,1.7108) (2.7,1.6672) (2.85,1.6219) (3,1.575) (3.15,1.5267) (3.3,1.4771) (3.45,1.4263) (3.6,1.3745) (3.75,1.3218) (3.9,1.2683) (4.05,1.2143) (4.2,1.1598) (4.35,1.105) (4.5,1.05) (4.65,0.995) (4.8,0.9402) (4.95,0.8857) (5.1,0.8317) (5.25,0.7782) (5.4,0.7255) (5.55,0.6737) (5.7,0.6229) (5.85,0.5733) (6,0.525) (6.15,0.4781) (6.3,0.4328) (6.45,0.3892) (6.6,0.3474) (6.75,0.3075) (6.9,0.2697) (7.05,0.234) (7.2,0.2005) (7.35,0.1694) (7.5,0.1407) (7.65,0.1144) (7.8,0.0908) (7.95,0.0697) (8.1,0.0514) (8.25,0.0358) (8.4,0.0229) (8.55,0.0129) (8.7,0.0058) (8.85,0.0014) (9,0)};
\draw[glowblue,line width=1.1pt] (9.65,1.425) to (10.32,1.425);
\node[anchor=west] at (10.45,1.425) {$|\alpha|^2$};
\draw[glowgold,dashed,line width=1.1pt] plot coordinates {(0,0) (0.15,0.0014) (0.3,0.0058) (0.45,0.0129) (0.6,0.0229) (0.75,0.0358) (0.9,0.0514) (1.05,0.0697) (1.2,0.0908) (1.35,0.1144) (1.5,0.1407) (1.65,0.1694) (1.8,0.2005) (1.95,0.234) (2.1,0.2697) (2.25,0.3075) (2.4,0.3474) (2.55,0.3892) (2.7,0.4328) (2.85,0.4781) (3,0.525) (3.15,0.5733) (3.3,0.6229) (3.45,0.6737) (3.6,0.7255) (3.75,0.7782) (3.9,0.8317) (4.05,0.8857) (4.2,0.9402) (4.35,0.995) (4.5,1.05) (4.65,1.105) (4.8,1.1598) (4.95,1.2143) (5.1,1.2683) (5.25,1.3218) (5.4,1.3745) (5.55,1.4263) (5.7,1.4771) (5.85,1.5267) (6,1.575) (6.15,1.6219) (6.3,1.6672) (6.45,1.7108) (6.6,1.7526) (6.75,1.7925) (6.9,1.8303) (7.05,1.866) (7.2,1.8995) (7.35,1.9306) (7.5,1.9593) (7.65,1.9856) (7.8,2.0092) (7.95,2.0303) (8.1,2.0486) (8.25,2.0642) (8.4,2.0771) (8.55,2.0871) (8.7,2.0942) (8.85,2.0986) (9,2.1)};
\draw[glowgold,dashed,line width=1.1pt] (9.65,0.885) to (10.32,0.885);
\node[anchor=west] at (10.45,0.885) {$|\beta|^2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 15.}} Power in the $2$ circular polarizations for $\alpha=\cos(\pi s/2)$ and $\beta=\sin(\pi s/2)$. The phase controls preserve their sum.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

There are $2$ natural choices of coordinates for a fixed normalized Hadamard matrix $H$. The matrices $HD_t$ are flat. The matrices $V_t=HD_tH^*$ commute because the $D_t$ do. Right multiplication by $H^*$ preserves the rank of every collection of rows, but it can change the moduli of the entries.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
At distinct positive rational times $t,u$ the matrices $HD_t,HD_u$ do not commute. If $H$ has algebraic entries, no entry of $HD_tH^*$ has modulus $1/\sqrt N$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Commutativity would imply $D_tD_u^*H=HD_tD_u^*$. A diagonal matrix commuting with $H$ is scalar, since all $H_{ij}$ are nonzero. For $j\ne k$ this would give $e^{i(t-u)(\lambda_j-\lambda_k)}=1$, contrary to Lindemann-Weierstrass.

For the second assertion put $b_j=H_{xj}\overline{H_{yj}}$. Expanding the squared modulus gives
$$|(HD_tH^*)_{xy}|^2=\frac1N+\sum_{j\ne k} b_j\bar b_k e^{it(\lambda_j-\lambda_k)}$$
The exponents in the sum are distinct algebraic numbers by rational independence. All the coefficients are nonzero algebraic numbers, so the sum cannot vanish. Thus this change of coordinates need not preserve the normalization of the polarization amplitudes.
\end{proof}

Equality in the Frobenius norm estimate of Theorem~\ref{A} imposes orthogonality across the chosen columns and their complement.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Restricted columns]\label{strict}
Let $H$ be a normalized complex Hadamard matrix of order $N$. Fix a set $R$ of $r$ rows with $0<r<N$, and write $h_j$ for column $j$ restricted to $R$. For a set $J$ of $c$ columns suppose that $N$ divides $rc$. If $i\in J$, $j\notin J$ and $h_j^*h_i\ne0$, then
$$\operatorname{rank} H[R,J]\ge\frac{rc}{N}+1$$
For each $j$ the number of indices $i\ne j$ with $h_j^*h_i\ne0$ is at least $\max(r,N-r)/\min(r,N-r)$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Since $\sum_a h_ah_a^*=I_r$, the matrix $P=\sum_{a\in J}h_ah_a^*$ satisfies $0\le P\le I_r$ and $Tr\,P=rc/N$. Its rank equals the rank of $H[R,J]$. If that rank equals the trace, all its nonzero eigenvalues are $1$. Thus $P$ and $I_r-P$ are complementary projections. Their ranges contain respectively the columns indexed by $J$ and by its complement, contradicting $h_j^*h_i\ne0$.

For the second assertion, applying the identity for the sum to $h_j$ gives
$$\sum_{i\ne j}|h_j^*h_i|^2=\frac rN\left(1-\frac rN\right)$$
For $i\ne j$ the scalar product over $R$ is the negative of that over the remaining rows. Each has modulus at most $\min(r,N-r)/N$ by flatness. Dividing by the square of this bound gives the claim.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.4,2.45) rectangle (-1.0622,2.7877);
\fill[glowblue] (-1.05,2.45) rectangle (-0.7122,2.7877);
\fill[glowblue] (-0.7,2.45) rectangle (-0.3622,2.7877);
\fill[glowblue] (-0.35,2.45) rectangle (-0.0123,2.7877);
\fill[glowblue] (0,2.45) rectangle (0.3377,2.7877);
\fill[glowblue] (0.35,2.45) rectangle (0.6878,2.7877);
\fill[glowblue] (0.7,2.45) rectangle (1.0377,2.7877);
\fill[glowblue] (1.05,2.45) rectangle (1.3877,2.7877);
\fill[glowblue] (-1.4,2.1) rectangle (-1.0622,2.4377);
\fill[glowblue] (-1.05,2.1) rectangle (-0.7122,2.4377);
\fill[glowblue] (-0.7,2.1) rectangle (-0.3622,2.4377);
\fill[glowblue] (-0.35,2.1) rectangle (-0.0123,2.4377);
\fill[glowblue] (0,2.1) rectangle (0.3377,2.4377);
\fill[glowblue] (0.35,2.1) rectangle (0.6878,2.4377);
\fill[glowblue] (0.7,2.1) rectangle (1.0377,2.4377);
\fill[glowblue] (1.05,2.1) rectangle (1.3877,2.4377);
\fill[glowblue] (-1.4,1.75) rectangle (-1.0622,2.0877);
\fill[glowblue] (-1.05,1.75) rectangle (-0.7122,2.0877);
\fill[glowblue] (-0.7,1.75) rectangle (-0.3622,2.0877);
\fill[glowblue] (-0.35,1.75) rectangle (-0.0123,2.0877);
\fill[glowblue] (0,1.75) rectangle (0.3377,2.0877);
\fill[glowblue] (0.35,1.75) rectangle (0.6878,2.0877);
\fill[glowblue] (0.7,1.75) rectangle (1.0377,2.0877);
\fill[glowblue] (1.05,1.75) rectangle (1.3877,2.0877);
\fill[glowblue] (-1.4,1.4) rectangle (-1.0622,1.7377);
\fill[glowblue] (-1.05,1.4) rectangle (-0.7122,1.7377);
\fill[glowblue] (-0.7,1.4) rectangle (-0.3622,1.7377);
\fill[glowblue] (-0.35,1.4) rectangle (-0.0123,1.7377);
\fill[glowblue] (0,1.4) rectangle (0.3377,1.7377);
\fill[glowblue] (0.35,1.4) rectangle (0.6878,1.7377);
\fill[glowblue] (0.7,1.4) rectangle (1.0377,1.7377);
\fill[glowblue] (1.05,1.4) rectangle (1.3877,1.7377);
\fill[glowblue] (-1.4,1.05) rectangle (-1.0622,1.3877);
\fill[glowblue] (-1.05,1.05) rectangle (-0.7122,1.3877);
\fill[glowblue] (-0.7,1.05) rectangle (-0.3622,1.3877);
\fill[glowblue] (-0.35,1.05) rectangle (-0.0123,1.3877);
\fill[glowblue] (0,1.05) rectangle (0.3377,1.3877);
\fill[glowblue] (0.35,1.05) rectangle (0.6878,1.3877);
\fill[glowblue] (0.7,1.05) rectangle (1.0377,1.3877);
\fill[glowblue] (1.05,1.05) rectangle (1.3877,1.3877);
\fill[glowblue] (-1.4,0.7) rectangle (-1.0622,1.0377);
\fill[glowblue] (-1.05,0.7) rectangle (-0.7122,1.0377);
\fill[glowblue] (-0.7,0.7) rectangle (-0.3622,1.0377);
\fill[glowblue] (-0.35,0.7) rectangle (-0.0123,1.0377);
\fill[glowblue] (0,0.7) rectangle (0.3377,1.0377);
\fill[glowblue] (0.35,0.7) rectangle (0.6878,1.0377);
\fill[glowblue] (0.7,0.7) rectangle (1.0377,1.0377);
\fill[glowblue] (1.05,0.7) rectangle (1.3877,1.0377);
\fill[glowblue] (-1.4,0.35) rectangle (-1.0622,0.6877);
\fill[glowblue] (-1.05,0.35) rectangle (-0.7122,0.6877);
\fill[glowblue] (-0.7,0.35) rectangle (-0.3622,0.6877);
\fill[glowblue] (-0.35,0.35) rectangle (-0.0123,0.6877);
\fill[glowblue] (0,0.35) rectangle (0.3377,0.6877);
\fill[glowblue] (0.35,0.35) rectangle (0.6878,0.6877);
\fill[glowblue] (0.7,0.35) rectangle (1.0377,0.6877);
\fill[glowblue] (1.05,0.35) rectangle (1.3877,0.6877);
\fill[glowblue] (-1.4,0) rectangle (-1.0622,0.3377);
\fill[glowblue] (-1.05,0) rectangle (-0.7122,0.3377);
\fill[glowblue] (-0.7,0) rectangle (-0.3622,0.3377);
\fill[glowblue] (-0.35,0) rectangle (-0.0123,0.3377);
\fill[glowblue] (0,0) rectangle (0.3377,0.3377);
\fill[glowblue] (0.35,0) rectangle (0.6878,0.3377);
\fill[glowblue] (0.7,0) rectangle (1.0377,0.3377);
\fill[glowblue] (1.05,0) rectangle (1.3877,0.3377);
\node[] at (0,-0.35) {$r=1$};
\fill[glowblue] (3.1667,2.45) rectangle (3.5044,2.7877);
\fill[black!9] (3.5167,2.45) rectangle (3.8544,2.7877);
\fill[glowblue] (3.8667,2.45) rectangle (4.2044,2.7877);
\fill[black!9] (4.2167,2.45) rectangle (4.5544,2.7877);
\fill[glowblue] (4.5667,2.45) rectangle (4.9044,2.7877);
\fill[black!9] (4.9167,2.45) rectangle (5.2544,2.7877);
\fill[glowblue] (5.2667,2.45) rectangle (5.6044,2.7877);
\fill[black!9] (5.6167,2.45) rectangle (5.9544,2.7877);
\fill[black!9] (3.1667,2.1) rectangle (3.5044,2.4377);
\fill[glowblue] (3.5167,2.1) rectangle (3.8544,2.4377);
\fill[black!9] (3.8667,2.1) rectangle (4.2044,2.4377);
\fill[glowblue] (4.2167,2.1) rectangle (4.5544,2.4377);
\fill[black!9] (4.5667,2.1) rectangle (4.9044,2.4377);
\fill[glowblue] (4.9167,2.1) rectangle (5.2544,2.4377);
\fill[black!9] (5.2667,2.1) rectangle (5.6044,2.4377);
\fill[glowblue] (5.6167,2.1) rectangle (5.9544,2.4377);
\fill[glowblue] (3.1667,1.75) rectangle (3.5044,2.0877);
\fill[black!9] (3.5167,1.75) rectangle (3.8544,2.0877);
\fill[glowblue] (3.8667,1.75) rectangle (4.2044,2.0877);
\fill[black!9] (4.2167,1.75) rectangle (4.5544,2.0877);
\fill[glowblue] (4.5667,1.75) rectangle (4.9044,2.0877);
\fill[black!9] (4.9167,1.75) rectangle (5.2544,2.0877);
\fill[glowblue] (5.2667,1.75) rectangle (5.6044,2.0877);
\fill[black!9] (5.6167,1.75) rectangle (5.9544,2.0877);
\fill[black!9] (3.1667,1.4) rectangle (3.5044,1.7377);
\fill[glowblue] (3.5167,1.4) rectangle (3.8544,1.7377);
\fill[black!9] (3.8667,1.4) rectangle (4.2044,1.7377);
\fill[glowblue] (4.2167,1.4) rectangle (4.5544,1.7377);
\fill[black!9] (4.5667,1.4) rectangle (4.9044,1.7377);
\fill[glowblue] (4.9167,1.4) rectangle (5.2544,1.7377);
\fill[black!9] (5.2667,1.4) rectangle (5.6044,1.7377);
\fill[glowblue] (5.6167,1.4) rectangle (5.9544,1.7377);
\fill[glowblue] (3.1667,1.05) rectangle (3.5044,1.3877);
\fill[black!9] (3.5167,1.05) rectangle (3.8544,1.3877);
\fill[glowblue] (3.8667,1.05) rectangle (4.2044,1.3877);
\fill[black!9] (4.2167,1.05) rectangle (4.5544,1.3877);
\fill[glowblue] (4.5667,1.05) rectangle (4.9044,1.3877);
\fill[black!9] (4.9167,1.05) rectangle (5.2544,1.3877);
\fill[glowblue] (5.2667,1.05) rectangle (5.6044,1.3877);
\fill[black!9] (5.6167,1.05) rectangle (5.9544,1.3877);
\fill[black!9] (3.1667,0.7) rectangle (3.5044,1.0377);
\fill[glowblue] (3.5167,0.7) rectangle (3.8544,1.0377);
\fill[black!9] (3.8667,0.7) rectangle (4.2044,1.0377);
\fill[glowblue] (4.2167,0.7) rectangle (4.5544,1.0377);
\fill[black!9] (4.5667,0.7) rectangle (4.9044,1.0377);
\fill[glowblue] (4.9167,0.7) rectangle (5.2544,1.0377);
\fill[black!9] (5.2667,0.7) rectangle (5.6044,1.0377);
\fill[glowblue] (5.6167,0.7) rectangle (5.9544,1.0377);
\fill[glowblue] (3.1667,0.35) rectangle (3.5044,0.6877);
\fill[black!9] (3.5167,0.35) rectangle (3.8544,0.6877);
\fill[glowblue] (3.8667,0.35) rectangle (4.2044,0.6877);
\fill[black!9] (4.2167,0.35) rectangle (4.5544,0.6877);
\fill[glowblue] (4.5667,0.35) rectangle (4.9044,0.6877);
\fill[black!9] (4.9167,0.35) rectangle (5.2544,0.6877);
\fill[glowblue] (5.2667,0.35) rectangle (5.6044,0.6877);
\fill[black!9] (5.6167,0.35) rectangle (5.9544,0.6877);
\fill[black!9] (3.1667,0) rectangle (3.5044,0.3377);
\fill[glowblue] (3.5167,0) rectangle (3.8544,0.3377);
\fill[black!9] (3.8667,0) rectangle (4.2044,0.3377);
\fill[glowblue] (4.2167,0) rectangle (4.5544,0.3377);
\fill[black!9] (4.5667,0) rectangle (4.9044,0.3377);
\fill[glowblue] (4.9167,0) rectangle (5.2544,0.3377);
\fill[black!9] (5.2667,0) rectangle (5.6044,0.3377);
\fill[glowblue] (5.6167,0) rectangle (5.9544,0.3377);
\node[] at (4.5667,-0.35) {$r=2$};
\fill[glowblue] (7.7333,2.45) rectangle (8.0711,2.7877);
\fill[black!9] (8.0833,2.45) rectangle (8.4211,2.7877);
\fill[black!9] (8.4333,2.45) rectangle (8.7711,2.7877);
\fill[black!9] (8.7833,2.45) rectangle (9.1211,2.7877);
\fill[glowblue] (9.1333,2.45) rectangle (9.4711,2.7877);
\fill[black!9] (9.4833,2.45) rectangle (9.8211,2.7877);
\fill[black!9] (9.8333,2.45) rectangle (10.1711,2.7877);
\fill[black!9] (10.1833,2.45) rectangle (10.5211,2.7877);
\fill[black!9] (7.7333,2.1) rectangle (8.0711,2.4377);
\fill[glowblue] (8.0833,2.1) rectangle (8.4211,2.4377);
\fill[black!9] (8.4333,2.1) rectangle (8.7711,2.4377);
\fill[black!9] (8.7833,2.1) rectangle (9.1211,2.4377);
\fill[black!9] (9.1333,2.1) rectangle (9.4711,2.4377);
\fill[glowblue] (9.4833,2.1) rectangle (9.8211,2.4377);
\fill[black!9] (9.8333,2.1) rectangle (10.1711,2.4377);
\fill[black!9] (10.1833,2.1) rectangle (10.5211,2.4377);
\fill[black!9] (7.7333,1.75) rectangle (8.0711,2.0877);
\fill[black!9] (8.0833,1.75) rectangle (8.4211,2.0877);
\fill[glowblue] (8.4333,1.75) rectangle (8.7711,2.0877);
\fill[black!9] (8.7833,1.75) rectangle (9.1211,2.0877);
\fill[black!9] (9.1333,1.75) rectangle (9.4711,2.0877);
\fill[black!9] (9.4833,1.75) rectangle (9.8211,2.0877);
\fill[glowblue] (9.8333,1.75) rectangle (10.1711,2.0877);
\fill[black!9] (10.1833,1.75) rectangle (10.5211,2.0877);
\fill[black!9] (7.7333,1.4) rectangle (8.0711,1.7377);
\fill[black!9] (8.0833,1.4) rectangle (8.4211,1.7377);
\fill[black!9] (8.4333,1.4) rectangle (8.7711,1.7377);
\fill[glowblue] (8.7833,1.4) rectangle (9.1211,1.7377);
\fill[black!9] (9.1333,1.4) rectangle (9.4711,1.7377);
\fill[black!9] (9.4833,1.4) rectangle (9.8211,1.7377);
\fill[black!9] (9.8333,1.4) rectangle (10.1711,1.7377);
\fill[glowblue] (10.1833,1.4) rectangle (10.5211,1.7377);
\fill[glowblue] (7.7333,1.05) rectangle (8.0711,1.3877);
\fill[black!9] (8.0833,1.05) rectangle (8.4211,1.3877);
\fill[black!9] (8.4333,1.05) rectangle (8.7711,1.3877);
\fill[black!9] (8.7833,1.05) rectangle (9.1211,1.3877);
\fill[glowblue] (9.1333,1.05) rectangle (9.4711,1.3877);
\fill[black!9] (9.4833,1.05) rectangle (9.8211,1.3877);
\fill[black!9] (9.8333,1.05) rectangle (10.1711,1.3877);
\fill[black!9] (10.1833,1.05) rectangle (10.5211,1.3877);
\fill[black!9] (7.7333,0.7) rectangle (8.0711,1.0377);
\fill[glowblue] (8.0833,0.7) rectangle (8.4211,1.0377);
\fill[black!9] (8.4333,0.7) rectangle (8.7711,1.0377);
\fill[black!9] (8.7833,0.7) rectangle (9.1211,1.0377);
\fill[black!9] (9.1333,0.7) rectangle (9.4711,1.0377);
\fill[glowblue] (9.4833,0.7) rectangle (9.8211,1.0377);
\fill[black!9] (9.8333,0.7) rectangle (10.1711,1.0377);
\fill[black!9] (10.1833,0.7) rectangle (10.5211,1.0377);
\fill[black!9] (7.7333,0.35) rectangle (8.0711,0.6877);
\fill[black!9] (8.0833,0.35) rectangle (8.4211,0.6877);
\fill[glowblue] (8.4333,0.35) rectangle (8.7711,0.6877);
\fill[black!9] (8.7833,0.35) rectangle (9.1211,0.6877);
\fill[black!9] (9.1333,0.35) rectangle (9.4711,0.6877);
\fill[black!9] (9.4833,0.35) rectangle (9.8211,0.6877);
\fill[glowblue] (9.8333,0.35) rectangle (10.1711,0.6877);
\fill[black!9] (10.1833,0.35) rectangle (10.5211,0.6877);
\fill[black!9] (7.7333,0) rectangle (8.0711,0.3377);
\fill[black!9] (8.0833,0) rectangle (8.4211,0.3377);
\fill[black!9] (8.4333,0) rectangle (8.7711,0.3377);
\fill[glowblue] (8.7833,0) rectangle (9.1211,0.3377);
\fill[black!9] (9.1333,0) rectangle (9.4711,0.3377);
\fill[black!9] (9.4833,0) rectangle (9.8211,0.3377);
\fill[black!9] (9.8333,0) rectangle (10.1711,0.3377);
\fill[glowblue] (10.1833,0) rectangle (10.5211,0.3377);
\node[] at (9.1333,-0.35) {$r=4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 16.}} Support of the Gram matrix of columns of the restricted Walsh table in binary order at $N=8$. The first $r$ rows give blocks after reordering.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\section{Complete and partial settings}\label{blocks}

Let $G$ be a finite abelian group of order $N$, with dual group $\widehat G$ written additively. Write $F_G=(\chi_j(x))_{x\in G,\ j\in\widehat G}$ and use the unitary Fourier matrix $F=F_G/\sqrt N$, indexing the frequencies $\lambda_j$ by $\widehat G$ in any order. We now pass from a vector of amplitudes to a self-adjoint covariance matrix $C$ in the input coordinates of $FD_t$. At time $t$ we measure
$$y_t(x)=(FD_t C D_t^* F^*)_{xx},\qquad x\in G$$
A complete setting gives the entire diagonal at this time. The diagonal of $C$ itself is fixed or supplied by a separate reference measurement.

As a physical example, suppose the sites are arranged around a ring and we read the intensities of the traveling waves. With no mask, translating both ends of a bond leaves its phase in each intensity unchanged. We learn the sum of the correlations over all bonds of a given displacement. If we first multiply the site amplitudes by $z_j$, each correlation $C_{jk}$ acquires the relative phase $z_j\bar z_k$. We can now weight the bonds differently even at the same displacement.

Let $\mathcal E$ be the set of unknown off-diagonal positions in $C$. Since $C=C^*$, a position $(j,k)$ belongs to $\mathcal E$ precisely when $(k,j)$ does. For $s\ne0$ put
$$m_s=\#\{j:(j,j+s)\in\mathcal E\}$$
Thus $m_s$ counts the unknown entries on the diagonal of shift $s$. We ask which self-adjoint perturbations supported on $\mathcal E$ leave all the measured diagonals unchanged.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,thick] (0,0.51) to (0,1.61);
\node[draw=glowblue,circle,minimum size=5.1mm] at (0,1.61) {$0$};
\node[draw=glowgold,circle,minimum size=5.1mm] at (0,0.51) {$1$};
\node[] at (0,-0.16) {$C_{01}$};
\draw[glowblue,thick] (2.18,0.51) to (2.18,1.61);
\node[draw=glowblue,circle,minimum size=5.1mm] at (2.18,1.61) {$1$};
\node[draw=glowgold,circle,minimum size=5.1mm] at (2.18,0.51) {$2$};
\node[] at (2.18,-0.16) {$C_{12}$};
\draw[glowblue,thick] (4.36,0.51) to (4.36,1.61);
\node[draw=glowblue,circle,minimum size=5.1mm] at (4.36,1.61) {$2$};
\node[draw=glowgold,circle,minimum size=5.1mm] at (4.36,0.51) {$3$};
\node[] at (4.36,-0.16) {$C_{23}$};
\draw[glowblue,thick] (6.54,0.51) to (6.54,1.61);
\node[draw=glowblue,circle,minimum size=5.1mm] at (6.54,1.61) {$3$};
\node[draw=glowgold,circle,minimum size=5.1mm] at (6.54,0.51) {$4$};
\node[] at (6.54,-0.16) {$C_{34}$};
\draw[glowblue,thick] (8.72,0.51) to (8.72,1.61);
\node[draw=glowblue,circle,minimum size=5.1mm] at (8.72,1.61) {$4$};
\node[draw=glowgold,circle,minimum size=5.1mm] at (8.72,0.51) {$5$};
\node[] at (8.72,-0.16) {$C_{45}$};
\draw[glowblue,thick] (10.9,0.51) to (10.9,1.61);
\node[draw=glowblue,circle,minimum size=5.1mm] at (10.9,1.61) {$5$};
\node[draw=glowgold,circle,minimum size=5.1mm] at (10.9,0.51) {$0$};
\node[] at (10.9,-0.16) {$C_{50}$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 17.}} One shift of a $6$-site ring opened out into its $6$ bonds. The last column closes the ring. Their relative phases multiply to one.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Loss of complete settings]\label{B}
For any $\ell$ complete settings at distinct times in $\mathcal T$, the real dimension of the kernel on these perturbations is
$$\sum_{s\ne0}(m_s-\ell)_+,\qquad a_+=\max(a,0)$$
Thus $\max_{s\ne0}m_s$ complete settings are necessary and sufficient for recovery with the Fourier matrix and diagonal phases. For real symmetric matrices take one representative $s$ from each pair $\{s,-s\}$ with $s\ne-s$, forming a set $S$, and put $D=\{s\ne0:2s=0\}$. The real nullity is
$$\sum_{s\in S}(m_s-2\ell)_++\sum_{s\in D}(m_s/2-\ell)_+$$
so the corresponding threshold is $\max_{s\ne0}\lceil m_s/2\rceil$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Subtract the contributions of all known entries, writing $C$ and $y_t$ for the remaining matrix and readings. Xiao et al.\ \cite{Xiao} separate the cyclic shifts in full state tomography. The same calculation in Fourier coordinates is used in \cite{HM3} for a prescribed support. Here character orthogonality separates the shifts for any set of unknown entries. Indeed $\chi_s\chi_j\overline{\chi_k}=\chi_{s+j-k}$, so for $s\ne0$ we obtain
$$\sum_{x\in G}\chi_s(x)y_t(x)=\sum_{j:\,(j,j+s)\in\mathcal E} e^{it(\lambda_j-\lambda_{j+s})} C_{j,j+s}$$
The zeroth shift gives only the trace, now zero. For fixed $s\ne0$ the displayed frequency differences are distinct by rational independence.

For distinct real algebraic numbers $\omega_j$ and distinct real algebraic times, every square minor of $(e^{it\omega_j})_{t,j}$ is nonzero. Order the selected times and frequencies increasingly. Among the sums $\sum_i t_i\omega_{\pi(i)}$ in the determinant expansion there is a unique maximum, obtained by matching the orders, since removing an inversion strictly increases the sum. The corresponding exponential thus has coefficient $1$ or $-1$. Group equal arguments and apply Lindemann-Weierstrass. Taking $\omega_j=\lambda_j-\lambda_{j+s}$ proves that the equations for shift $s$ have rank $\min(\ell,m_s)$.

On complexifying the real space of self-adjoint matrices supported on $\mathcal E$, the entries at opposite positions become independent complex variables. The complex rank of the extended map is its original real rank. As the Fourier transform on the readings is invertible, the kernel dimensions $m_s-\min(\ell,m_s)$ add over the shifted diagonals.

The real formula on arbitrary abelian groups was obtained in \cite{HM3} with a common mask of prime order and its powers. For the present frequencies, when $s\ne-s$ the $m_s$ selected entries on the shift are distinct real unknowns. Taking real and imaginary parts and then complexifying gives exactly the rows for the $2\ell$ times $t,-t$. These are distinct by positivity. The same exponential minor argument gives rank $\min(m_s,2\ell)$, accounting for both shifts since the opposite equations are conjugate.

For $s\in D$ the shift exchanges $j$ and $j+s$. For real symmetric $C$ the $2$ terms for this pair combine into $2\cos(t\omega_j)C_{j,j+s}$. There are $m_s/2$ such pairs, with distinct positive absolute frequencies by rational independence. In a determinant expansion the largest argument now uses all positive signs since every time is positive, and again matches increasing orders. This proves the real formula. For arbitrary masks the same upper bounds on rank follow from the number of real equations on each pair of shifts.

For arbitrary diagonal phases the same Fourier transform gives at most one equation per shift and per time. This proves necessity. If the prescribed entries admit a positive definite covariance, nonzero kernel directions also obstruct recovery among covariances, since small self-adjoint perturbations preserve positive definiteness.
\end{proof}

The reference measurement is counted separately. For instance, suppose that $C$ is supported on $D\times D$ for a known $D\subset\widehat G$, and all off-diagonal entries there can vary. Then
$$m_s=|D\cap(D-s)|$$
and positive definiteness is understood on $D$. With just one Fourier coordinate excluded, say $a$, every nonzero shift loses exactly two pairs. The missing starting points are $a$ and $a-s$. Thus the complex threshold is $N-2$. The same family of phases works for every $D$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Support $D$ in $\mathbb Z_6$} & \textcolor{glowblue}{$m_1$} & \textcolor{glowblue}{$m_2$} & \textcolor{glowblue}{$m_3$} & \textcolor{glowblue}{$m_4$} & \textcolor{glowblue}{$m_5$} & \textcolor{glowblue}{Complex threshold}\\
\hline
$\{0,1,2,3,4,5\}$ & $6$ & $6$ & $6$ & $6$ & $6$ & $6$\\
\hline
$\{0,1,2,3,4\}$ & $4$ & $4$ & $4$ & $4$ & $4$ & $4$\\
\hline
$\{0,2,4\}$ & $0$ & $3$ & $0$ & $3$ & $0$ & $3$\\
\hline
$\{1,2,3\}$ & $2$ & $1$ & $0$ & $1$ & $2$ & $2$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 6.}} Equal numbers of occupied modes can give different thresholds. The evenly spaced triple has all its ordered bonds in $2$ shifts.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For the last two triples the number of ordered pairs is the same. In the first triple all three starting points survive translation by $2$. In the second no nonzero translation preserves the triple, but translation by $1$ retains two points.

Suppose that $T=|\mathcal T|\ge M=\max_{s\ne0}m_s>0$. Any $2$ distinct self-adjoint matrices with the prescribed entries must give different measured diagonals at no fewer than $T-M+1$ times. Indeed agreement at $M$ times implies equality, while at $M-1$ times there is a nonzero kernel. The bound is therefore attained. For real symmetric matrices use $M=\max_{s\ne0}\lceil m_s/2\rceil$. If the diagonal is unknown, its trace is all that these measurements can determine about it, since every traceless diagonal matrix gives zero.

One often has complete readings at some settings, a few surviving detectors in another, and a single detector in each remaining setting. The $2$ extreme cases suggest different ways to count the information. A complete Fourier setting gives one equation on each shift, as in \cite{HM3}. A single detector with a freely chosen mask can probe any remaining subspace, as in \cite{HM2}. The intermediate setting depends on the positions of its surviving detectors.

One useful way to see the last assertion is to fix a nonzero Hermitian perturbation $A$ with zero diagonal. At one detector of a flat basis its response as a function of the mask $z$ is
$$\sum_{j\ne k}H_{xj}\overline{H_{xk}}z_j\bar z_k A_{jk}$$
with distinct characters of the phase torus and at least one nonzero coefficient. Some choice of the phase therefore detects $A$. On a given remaining space this drops the dimension of the kernel by one. The issue for a whole list of loss patterns is to achieve all these reductions with the same masks.

Keep the known diagonal and the set $\mathcal E$ of unknown positions. Allow a separate phase at each input and setting, without the common frequency constraint. Use Fourier matrices at the complete and partially observed settings. At each setting with just one reading we may even prescribe a different normalized complex Hadamard matrix of order $N$. Fix all the tables before choosing the masks.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Complete and partial settings]\label{mixedsupport}
Keep $\ell$ complete Fourier settings, the detectors $R\subset G$ at one more Fourier setting, and one known detector at each of $r$ further settings. Allow $R=\emptyset$. Put
$$d_\ell=\sum_{s\ne0}(m_s-\ell)_+,\qquad S_\ell=\{s\ne0:m_s>\ell\},\qquad a=\operatorname{rank}_{\mathbb C}\left(\chi_{-s}(x)\right)_{x\in R,\ s\in S_\ell}$$
with rank zero for an empty matrix. The smallest possible real nullity on the self-adjoint perturbations supported on $\mathcal E$ is
$$\left(d_\ell-a-r\right)_+$$
and one family of masks attains the respective minima simultaneously for any prescribed collection of $P$ such loss patterns on a common list of fixed tables. Each table used for a complete or partial setting must be Fourier. Roots of unity of order $Q>2(N-1)P$ suffice.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Complexify the space of perturbations. Both orientations of each unknown pair now vary independently. The complex nullity is the original real nullity because the measurements on the self-adjoint space are real. After $\ell$ complete settings, each shift retains a kernel of dimension at least $(m_s-\ell)_+$. Choose a subspace of exactly this dimension on each shift. Their direct sum has dimension $d_\ell$. At the partial setting the contribution from shift $s$ is a scalar times the restriction of $\chi_{-s}$ to $R$. Hence the partial readings have rank at most $a$ on this sum. The remaining $r$ readings each cost at most one dimension.

For attainment fix the pattern first. Choose the phases of Theorem~\ref{B} at the first $\ell+1$ Fourier settings, temporarily observing every detector. The kernel after the first $\ell$ has dimension $d_\ell$. On every shift in $S_\ell$ the next equation is nonzero on the surviving kernel, since one more complete setting reduces that shift's nullity by one. The shifts vary independently. Thus the image at the partial setting is exactly the span of the indicated restricted characters. The remaining real kernel has dimension $d_\ell-a$.

We use the finite design of \cite{HM2}. On any fixed real space of zero-diagonal self-adjoint matrices of dimension $b$, one may mask $b$ prescribed Hadamard tables so that one detector per table suffices for recovery, whatever the known labels. Take $b=\min(r,d_\ell-a)$ and apply this to a $b$-dimensional subspace of the remaining kernel, using $b$ of the last settings. When $b=0$ nothing is required. This gives the claimed rank for the fixed pattern.

Finally choose one minor of the attained rank for each pattern in fixed real coordinates. These minors are Laurent polynomials in the mask entries, with conjugation represented by inversion. Their product is nonzero. No minor needs more than $N-1$ rows from any setting, since the sum of all outputs on a perturbation is zero. Each row has exponents between $-1$ and $1$ in each variable. After clearing negative powers the product has degree at most $2(N-1)P$ in each variable separately. Interpolation in one variable at a time gives a point of the $Q$th root grid where all the chosen minors survive.
\end{proof}

For the spin covariance problem with one missing mode we can give a counting rule independent of detector positions. Take $D=\widehat G-\{0\}$ and all off-diagonal positions in $D\times D$ as unknowns. Thus $m_s=N-2$ at every nonzero shift. If $\ell\le N-3$, then $a=\min(|R|,N-1)$. Indeed the only relation among all the rows of the Fourier matrix with the constant column deleted is their sum. Consequently the recovery condition becomes
$$(N-1)\ell+\min(|R|,N-1)+r\ge (N-1)(N-2)$$
and it remains valid when $\ell\ge N-2$, since the complete settings alone suffice.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.65,1.22) rectangle (-1.1193,1.8087);
\fill[glowblue] (-1.1,1.22) rectangle (-0.5693,1.8087);
\fill[glowblue] (-0.55,1.22) rectangle (-0.0192,1.8087);
\fill[glowblue] (0,1.22) rectangle (0.5308,1.8087);
\fill[glowblue] (0.55,1.22) rectangle (1.0808,1.8087);
\fill[glowblue] (1.1,1.22) rectangle (1.6307,1.8087);
\fill[glowblue] (-1.65,0.61) rectangle (-1.1193,1.1986);
\fill[glowblue] (-1.1,0.61) rectangle (-0.5693,1.1986);
\fill[black!9] (-0.55,0.61) rectangle (-0.0192,1.1986);
\fill[black!9] (0,0.61) rectangle (0.5308,1.1986);
\fill[black!9] (0.55,0.61) rectangle (1.0808,1.1986);
\fill[black!9] (1.1,0.61) rectangle (1.6307,1.1986);
\fill[black!9] (-1.65,0) rectangle (-1.1193,0.5887);
\fill[black!9] (-1.1,0) rectangle (-0.5693,0.5887);
\fill[glowblue] (-0.55,0) rectangle (-0.0192,0.5887);
\fill[black!9] (0,0) rectangle (0.5308,0.5887);
\fill[black!9] (0.55,0) rectangle (1.0808,0.5887);
\fill[black!9] (1.1,0) rectangle (1.6307,0.5887);
\node[] at (0,-0.35) {Adjacent pair};
\fill[glowblue] (2.9167,1.22) rectangle (3.4474,1.8087);
\fill[glowblue] (3.4667,1.22) rectangle (3.9974,1.8087);
\fill[glowblue] (4.0167,1.22) rectangle (4.5474,1.8087);
\fill[glowblue] (4.5667,1.22) rectangle (5.0974,1.8087);
\fill[glowblue] (5.1167,1.22) rectangle (5.6474,1.8087);
\fill[glowblue] (5.6667,1.22) rectangle (6.1974,1.8087);
\fill[glowblue] (2.9167,0.61) rectangle (3.4474,1.1986);
\fill[black!9] (3.4667,0.61) rectangle (3.9974,1.1986);
\fill[black!9] (4.0167,0.61) rectangle (4.5474,1.1986);
\fill[glowblue] (4.5667,0.61) rectangle (5.0974,1.1986);
\fill[black!9] (5.1167,0.61) rectangle (5.6474,1.1986);
\fill[black!9] (5.6667,0.61) rectangle (6.1974,1.1986);
\fill[black!9] (2.9167,0) rectangle (3.4474,0.5887);
\fill[black!9] (3.4667,0) rectangle (3.9974,0.5887);
\fill[glowblue] (4.0167,0) rectangle (4.5474,0.5887);
\fill[black!9] (4.5667,0) rectangle (5.0974,0.5887);
\fill[black!9] (5.1167,0) rectangle (5.6474,0.5887);
\fill[black!9] (5.6667,0) rectangle (6.1974,0.5887);
\node[] at (4.5667,-0.35) {Opposite pair};
\fill[glowblue] (7.4833,1.22) rectangle (8.0141,1.8087);
\fill[glowblue] (8.0333,1.22) rectangle (8.5641,1.8087);
\fill[glowblue] (8.5833,1.22) rectangle (9.1141,1.8087);
\fill[glowblue] (9.1333,1.22) rectangle (9.6641,1.8087);
\fill[glowblue] (9.6833,1.22) rectangle (10.2141,1.8087);
\fill[glowblue] (10.2333,1.22) rectangle (10.7641,1.8087);
\fill[black!9] (7.4833,0.61) rectangle (8.0141,1.1986);
\fill[black!9] (8.0333,0.61) rectangle (8.5641,1.1986);
\fill[black!9] (8.5833,0.61) rectangle (9.1141,1.1986);
\fill[glowblue] (9.1333,0.61) rectangle (9.6641,1.1986);
\fill[black!9] (9.6833,0.61) rectangle (10.2141,1.1986);
\fill[black!9] (10.2333,0.61) rectangle (10.7641,1.1986);
\fill[black!9] (7.4833,0) rectangle (8.0141,0.5887);
\fill[black!9] (8.0333,0) rectangle (8.5641,0.5887);
\fill[black!9] (8.5833,0) rectangle (9.1141,0.5887);
\fill[black!9] (9.1333,0) rectangle (9.6641,0.5887);
\fill[glowblue] (9.6833,0) rectangle (10.2141,0.5887);
\fill[black!9] (10.2333,0) rectangle (10.7641,0.5887);
\node[] at (9.1333,-0.35) {Two single readings};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 18.}} Examples of mixed losses. Each row represents a distinct setting. The last row may use an arbitrary normalized Hadamard matrix.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

A smaller support gives a different answer even on $6$ sites. Take $G=\mathbb Z_6$ and $D=\{1,2,3\}$. Then $m_{\pm1}=2$, $m_{\pm2}=1$ and $m_3=0$. One complete setting leaves the $2$ shifts $1,-1$. At the partial setting the $2$ possible restrictions, for $R=\{0,1\}$ and $R=\{0,3\}$ respectively, are
$$\begin{pmatrix}1&1\\
\bar w&w\end{pmatrix},\qquad
\begin{pmatrix}1&1\\
-1&-1\end{pmatrix},\qquad w=e^{2\pi i/6}$$
with ranks $2$ and $1$. Thus adjacent detectors suffice, whereas opposite detectors leave one real parameter. Any one reading at a third setting recovers it with the same simultaneous choice of masks.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!28,fill=white] (0,1.22) circle (1.03);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.22) to (0.99,1.22);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1.22) to (0.495,0.3626);
\node[] at (0,-0.27) {$R=\{0,1\}$};
\filldraw[draw=black!28,fill=white] (4.38,1.22) circle (1.03);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.38,1.22) to (5.37,1.22);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.38,1.22) to (3.885,0.3626);
\node[] at (4.38,-0.27) {$R=\{0,2\}$};
\filldraw[draw=black!28,fill=white] (8.76,1.22) circle (1.03);
\draw[glowblue,line width=1.1pt,->,>=stealth] (8.76,1.22) to (9.75,1.22);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.76,1.22) to (7.77,1.22);
\node[] at (8.76,-0.27) {$R=\{0,3\}$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 19.}} Rows of the real plane measurement for one residual complex amplitude, up to scale and orientation. Only the opposite pair on the right gives collinear rows.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Here the order of the phase group can be made very small. Write $\mu_Q$ for the $Q$th roots of unity and keep the Fourier table at all $3$ settings.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[$6$ sites]
On the support $D=\{1,2,3\}$ with known diagonal, use one complete setting, an arbitrary opposite pair of detectors at a second setting and any one detector at a third setting. The smallest $Q$ for which masks in $\mu_Q$ can guarantee recovery for every such pattern is $4$. On $D$ we can use
$$(1,1,1),\qquad (1,1,-1),\qquad (1,1,i)$$
in this order. With these masks any $2$ distinct nonopposite detectors at the second setting already suffice after the complete setting.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Absorb the first mask into the unknown covariance by diagonal conjugation. This preserves the support, the diagonal and the allowed group of relative phases. Fourier inversion at the first setting leaves precisely the perturbations with
$$C_{13}=0,\qquad C_{12}=-C_{23}=h\in\mathbb C$$
and their conjugate entries. For a mask $z$ on $D$, put $u=z_1\bar z_2$ and $v=z_2\bar z_3$. The reading at $x$ on this kernel is
$$\frac13\operatorname{Re}\big((u-v)w^{-x}h\big)$$
so opposite detectors give negatives of one another. The displayed masks give coefficients $2$ and $1+i$ before the detector factors. $2$ distinct nonopposite labels in the second setting therefore separate the real and imaginary parts. For any labels $x,y$ in the second and third settings the angle between the coefficients is $\pi/4+(x-y)\pi/3$ modulo $2\pi$, never zero modulo $\pi$. This proves sufficiency.

For $Q\le3$ a zero difference at either setting precludes recovery. Otherwise the ratio of the $2$ differences is a sixth root of unity. Indeed for $Q=2$ the differences are $\pm2$, and for $Q=3$ each is a signed cube root of unity times $1-e^{2\pi i/3}$. Thus the third detector can be chosen to repeat the real direction of the opposite pair.
\end{proof}

The program \texttt{mixed.py} verifies the $6$-site calculation by exact arithmetic.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!26,fill=white] (0,1.1) circle (1.07);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.1) to (1.04,1.1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1.1) to (0.76,1.1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.1) to (0.52,2.0007);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1.1) to (0.38,1.7582);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.1) to (-0.52,2.0007);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1.1) to (-0.38,1.7582);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.1) to (-1.04,1.1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1.1) to (-0.76,1.1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.1) to (-0.52,0.1993);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1.1) to (-0.38,0.4418);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.1) to (0.52,0.1993);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1.1) to (0.38,0.4418);
\node[] at (0,-0.34) {Coincident};
\filldraw[draw=black!26,fill=white] (4.61,1.1) circle (1.07);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.61,1.1) to (5.65,1.1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.61,1.1) to (4.99,1.7582);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.61,1.1) to (5.13,2.0007);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.61,1.1) to (4.23,1.7582);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.61,1.1) to (4.09,2.0007);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.61,1.1) to (3.85,1.1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.61,1.1) to (3.57,1.1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.61,1.1) to (4.23,0.4418);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.61,1.1) to (4.09,0.1993);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.61,1.1) to (4.99,0.4418);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.61,1.1) to (5.13,0.1993);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.61,1.1) to (5.37,1.1);
\node[] at (4.61,-0.34) {Shift by $\pi/3$};
\filldraw[draw=black!26,fill=white] (9.22,1.1) circle (1.07);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.22,1.1) to (10.26,1.1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.22,1.1) to (9.7574,1.6374);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.22,1.1) to (9.74,2.0007);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.22,1.1) to (9.0233,1.8341);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.22,1.1) to (8.7,2.0007);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.22,1.1) to (8.4859,1.2967);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.22,1.1) to (8.18,1.1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.22,1.1) to (8.6826,0.5626);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.22,1.1) to (8.7,0.1993);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.22,1.1) to (9.4167,0.3659);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.22,1.1) to (9.74,0.1993);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.22,1.1) to (9.9541,0.9033);
\node[] at (9.22,-0.34) {Shift by $\pi/4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 20.}} Possible directions of a second and third reading as the detector labels vary. The quarter turn of one input phase gives a shift of $\pi/4$ between the resulting sets on the right.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\section{Walsh contrasts on a forest}\label{forest}

We now allow several partially observed settings and consider differences between readings. We can no longer separate the shifts by Fourier inversion. On $G=\mathbb F_2^r$, of order $N=2^r$, write
$$w_s(x)=(-1)^{s\cdot x},\qquad F_{xj}=N^{-1/2}w_j(x)$$
Since $w_i(x)w_j(x)=w_{i+j}(x)$, the dependence of a matrix entry $C_{ij}$ on the detector $x$ is through the single Walsh character $w_{i+j}$. This suggests grouping together all unknown pairs with the same sum.

The sign reversal at a site is the measurement version of throwing a row switch on a board of junctions \cite{Designs}. Here it reverses the interference terms involving that site while preserving the other terms. Taking the difference of the mean intensities in the two runs removes the background.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
Represent the unknown pairs $C_{ij},C_{ji}=\overline{C_{ij}}$ by the edges $e=\{i,j\}$ of a graph on $G$. Give $e$ the color $s_e=i+j$ and put $k_e=1$ for a real entry and $k_e=2$ for a complex entry. Thus
$$k_s=\sum_{e:\,s_e=s} k_e,\qquad \mathcal C=\{s:k_s>0\}$$
count the real parameters of each color and specify the colors present. A forest is a graph without cycles. A star is a forest whose edges join one fixed vertex, called the center, to the other vertices.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

Write $E$ for the edge set. At each detector we subtract all known contributions, or isolate the desired entries by a linear combination of readings, called a contrast. Let $R_t\subset G$ be the set of detectors retained at time $t$. For $J\subset\mathcal C$ put
$$r_t(J)=\operatorname{rank}(w_s(x))_{x\in R_t,\,s\in J}$$
This is the dimension of the span of the characters in $J$ after restriction to $R_t$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.15pt] (0,2.51) to (1.16,1.35);
\draw[glowblue,line width=1.15pt] (0,0.19) to (-1.16,1.35);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (0,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (1.16,1.35) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (0,0.19) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (-1.16,1.35) {$3$};
\node[] at (0,-0.38) {$s=1$};
\draw[glowgold,line width=1.15pt] (4.4833,2.51) to (4.4833,0.19);
\draw[glowgold,line width=1.15pt] (5.6433,1.35) to (3.3233,1.35);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (4.4833,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (5.6433,1.35) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (4.4833,0.19) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (3.3233,1.35) {$3$};
\node[] at (4.4833,-0.38) {$s=2$};
\draw[sea,line width=1.15pt] (8.9667,2.51) to (7.8067,1.35);
\draw[sea,line width=1.15pt] (10.1267,1.35) to (8.9667,0.19);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (8.9667,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (10.1267,1.35) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (8.9667,0.19) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (7.8067,1.35) {$3$};
\node[] at (8.9667,-0.38) {$s=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 21.}} The $3$ Walsh colors on $4$ sites in binary order. Bonds of a given color have identical detector signs.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Choose an orientation $e=(i,j)$ of each edge and put $\omega_e=\lambda_i-\lambda_j$. For a forest the $\omega_e$ are linearly independent over $\mathbb Q$. In a rational relation, the coefficient of $\lambda_i$ at a vertex of degree one is, up to sign, the weight of the unique edge there. Rational independence of the $\lambda_i$ forces that weight to vanish. Remove the edge and continue.

After isolating $E$ and multiplying by $N$, we obtain the measurements
$$\sum_{e=(i,j)} w_{s_e}(x)\left(C_{ij}e^{it\omega_e}+\overline{C_{ij}}e^{-it\omega_e}\right),\qquad x\in R_t$$
A real entry gives one column with factor $e^{it\omega_e}+e^{-it\omega_e}$. For a complex entry $C_{ij}=a+ib$, complexify the real linear map and change variables from $(a,b)$ to $(a+ib,a-ib)$. This gives $2$ columns with factors $e^{it\omega_e}$ and $e^{-it\omega_e}$. At a fixed time all measurement columns of color $s$ are multiples of the same vector $(w_s(x))_{x\in R_t}$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Individual losses]\label{C}
Suppose the graph is a forest. If any unknown entry is allowed to be complex, assume also that every nonzero difference $t-u$ determines the ordered pair of times $(t,u)$. The real dimension of the kernel of the retained measurements is
$$\max_{J\subset\mathcal C} \left(\sum_{s\in J} k_s-\sum_{t\in\mathcal T}r_t(J)\right)$$
For an arbitrary graph and arbitrary diagonal phases followed by the Walsh matrix, this expression is a lower bound.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Restrict to the parameters of colors in $J$. Their images have dimension at most $r_t(J)$ at time $t$. Subtracting the sum of these bounds from the number of parameters proves the lower bound without any hypothesis on the phases or the graph.

For each $t$ form the matrix whose columns are the restricted Walsh characters, repeating the column of color $s$ exactly $k_s$ times. Apply Lemma~\ref{rado} to this family of matrices. In the maximum there one may take all copies of each character already represented, since this increases the number of columns without changing any rank. Thus the maximum number of columns we can assign to times while keeping the columns at each time linearly independent is $\sum_s k_s$ minus the displayed bound.

Choose such an assignment. At each time take rows giving a nonzero minor on the assigned columns. Expand the corresponding minor of the measurement matrix by groups of rows of equal time. If $2$ columns of the same color are assigned to one time, its Walsh minor vanishes. For each remaining assignment expand the $2$ exponentials of each real entry. The argument of the resulting exponential is $i\sum_e c_e\omega_e$ with rational $c_e$. For the fixed set of selected columns, these coefficients determine the assignment.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item A selected real entry contributes $t$ or $-t$, giving both its time and sign since $t>0$.
\item A complex entry with one column selected contributes its time with the fixed sign of that column.
\item A complex entry with both columns selected contributes $t-u$, with the positive exponential at $t$ and the negative one at $u$. These times are distinct since the $2$ Walsh columns coincide. The difference determines both times.
\end{enumerate}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

Unselected edges have coefficient zero. Independence of the $\omega_e$ shows that different assignments with nonzero Walsh minors and different sign choices give distinct arguments. In particular the coefficient from the chosen assignment cannot cancel. Lindemann-Weierstrass makes the minor nonzero and proves the reverse bound.
\end{proof}

The condition on time differences is sufficient for complex entries. Its necessity does not follow from the proof. A cycle gives a signed sum of the $\omega_e$ equal to zero, so the argument for independence can fail. Theorem~\ref{B} still applies to complete settings. The program \texttt{vectors.py} checks the kernel formula on $1900$ forests with losses at orders $4,8$. In $1271$ cases the kernel is nonzero.

Take the real bonds $01,23$ in binary coordinates on $4$ sites. Both have color $1$. Keeping all $4$ detectors at one time gives only one linear combination of the $2$ bonds. Keeping just one detector at each of $2$ distinct times is enough, since each nonempty set of rows already has rank one on this color.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.6,0.69) rectangle (-0.828,1.3558);
\fill[glowblue] (-0.8,0.69) rectangle (-0.028,1.3558);
\fill[glowblue] (0,0.69) rectangle (0.772,1.3558);
\fill[glowblue] (0.8,0.69) rectangle (1.572,1.3558);
\fill[black!9] (-1.6,0) rectangle (-0.828,0.6658);
\fill[black!9] (-0.8,0) rectangle (-0.028,0.6658);
\fill[black!9] (0,0) rectangle (0.772,0.6658);
\fill[black!9] (0.8,0) rectangle (1.572,0.6658);
\node[] at (0,-0.35) {Rank $1$};
\fill[glowblue] (2.9667,0.69) rectangle (3.7387,1.3558);
\fill[black!9] (3.7667,0.69) rectangle (4.5387,1.3558);
\fill[black!9] (4.5667,0.69) rectangle (5.3387,1.3558);
\fill[black!9] (5.3667,0.69) rectangle (6.1387,1.3558);
\fill[glowblue] (2.9667,0) rectangle (3.7387,0.6658);
\fill[black!9] (3.7667,0) rectangle (4.5387,0.6658);
\fill[black!9] (4.5667,0) rectangle (5.3387,0.6658);
\fill[black!9] (5.3667,0) rectangle (6.1387,0.6658);
\node[] at (4.5667,-0.35) {Rank $2$};
\fill[glowblue] (7.5333,0.69) rectangle (8.3053,1.3558);
\fill[black!9] (8.3333,0.69) rectangle (9.1053,1.3558);
\fill[black!9] (9.1333,0.69) rectangle (9.9053,1.3558);
\fill[black!9] (9.9333,0.69) rectangle (10.7053,1.3558);
\fill[black!9] (7.5333,0) rectangle (8.3053,0.6658);
\fill[black!9] (8.3333,0) rectangle (9.1053,0.6658);
\fill[glowblue] (9.1333,0) rectangle (9.9053,0.6658);
\fill[black!9] (9.9333,0) rectangle (10.7053,0.6658);
\node[] at (9.1333,-0.35) {Rank $2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 22.}} Real correlations on bonds $01,23$. Taking data at a second time can be more useful than keeping all detectors at the first time.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

To isolate a star centered at zero in the presence of arbitrary other entries, compare the original reading with the reading obtained by negating just the phase at zero. Half the difference keeps exactly the terms involving one index equal to zero. This contrast requires $2$ intensities, each of which can itself require averaging.

For any forest there is a direct procedure using more readings. Replace $D_t$ by $D_t\operatorname{Diag}(\varepsilon_i)$ for all vectors $\varepsilon\in\{1,-1\}^N$. Multiply each intensity by
$$\sum_{\{i,j\}\in E}\varepsilon_i\varepsilon_j$$
and average over the sign vectors. Orthogonality of the sign characters keeps precisely the desired edges and cancels the diagonal. The contrast is the sum over the selected edges divided by $N$. A missing contrast counts as one loss, regardless of how many intensities enter its definition.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[glowgold] (0,1.75) circle (0.129);
\node[white] at (0,1.75) {$-$};
\filldraw[glowblue] (0.435,1.75) circle (0.129);
\filldraw[glowblue] (0.87,1.75) circle (0.129);
\filldraw[glowblue] (1.305,1.75) circle (0.129);
\filldraw[glowblue] (1.74,1.75) circle (0.129);
\filldraw[glowblue] (2.175,1.75) circle (0.129);
\filldraw[glowblue] (2.61,1.75) circle (0.129);
\filldraw[glowblue] (3.045,1.75) circle (0.129);
\filldraw[glowblue] (0,1.06) circle (0.129);
\filldraw[glowblue] (0.435,1.06) circle (0.129);
\filldraw[glowgold] (0.87,1.06) circle (0.129);
\node[white] at (0.87,1.06) {$-$};
\filldraw[glowblue] (1.305,1.06) circle (0.129);
\filldraw[glowblue] (1.74,1.06) circle (0.129);
\filldraw[glowblue] (2.175,1.06) circle (0.129);
\filldraw[glowblue] (2.61,1.06) circle (0.129);
\filldraw[glowblue] (3.045,1.06) circle (0.129);
\node[] at (0,0.36) {$0$};
\node[] at (0.435,0.36) {$1$};
\node[] at (0.87,0.36) {$2$};
\node[] at (1.305,0.36) {$3$};
\node[] at (1.74,0.36) {$4$};
\node[] at (2.175,0.36) {$5$};
\node[] at (2.61,0.36) {$6$};
\node[] at (3.045,0.36) {$7$};
\node[] at (1.5225,-0.18) {$\varepsilon_0\varepsilon_2$};
\filldraw[glowblue] (4.35,1.75) circle (0.129);
\filldraw[glowgold] (4.785,1.75) circle (0.129);
\node[white] at (4.785,1.75) {$-$};
\filldraw[glowblue] (5.22,1.75) circle (0.129);
\filldraw[glowblue] (5.655,1.75) circle (0.129);
\filldraw[glowblue] (6.09,1.75) circle (0.129);
\filldraw[glowblue] (6.525,1.75) circle (0.129);
\filldraw[glowblue] (6.96,1.75) circle (0.129);
\filldraw[glowblue] (7.395,1.75) circle (0.129);
\filldraw[glowblue] (4.35,1.06) circle (0.129);
\filldraw[glowblue] (4.785,1.06) circle (0.129);
\filldraw[glowblue] (5.22,1.06) circle (0.129);
\filldraw[glowblue] (5.655,1.06) circle (0.129);
\filldraw[glowgold] (6.09,1.06) circle (0.129);
\node[white] at (6.09,1.06) {$-$};
\filldraw[glowblue] (6.525,1.06) circle (0.129);
\filldraw[glowblue] (6.96,1.06) circle (0.129);
\filldraw[glowblue] (7.395,1.06) circle (0.129);
\node[] at (4.35,0.36) {$0$};
\node[] at (4.785,0.36) {$1$};
\node[] at (5.22,0.36) {$2$};
\node[] at (5.655,0.36) {$3$};
\node[] at (6.09,0.36) {$4$};
\node[] at (6.525,0.36) {$5$};
\node[] at (6.96,0.36) {$6$};
\node[] at (7.395,0.36) {$7$};
\node[] at (5.8725,-0.18) {$\varepsilon_1\varepsilon_4$};
\filldraw[glowblue] (8.7,1.75) circle (0.129);
\filldraw[glowblue] (9.135,1.75) circle (0.129);
\filldraw[glowgold] (9.57,1.75) circle (0.129);
\node[white] at (9.57,1.75) {$-$};
\filldraw[glowblue] (10.005,1.75) circle (0.129);
\filldraw[glowblue] (10.44,1.75) circle (0.129);
\filldraw[glowblue] (10.875,1.75) circle (0.129);
\filldraw[glowblue] (11.31,1.75) circle (0.129);
\filldraw[glowblue] (11.745,1.75) circle (0.129);
\filldraw[glowblue] (8.7,1.06) circle (0.129);
\filldraw[glowblue] (9.135,1.06) circle (0.129);
\filldraw[glowblue] (9.57,1.06) circle (0.129);
\filldraw[glowblue] (10.005,1.06) circle (0.129);
\filldraw[glowblue] (10.44,1.06) circle (0.129);
\filldraw[glowgold] (10.875,1.06) circle (0.129);
\node[white] at (10.875,1.06) {$-$};
\filldraw[glowblue] (11.31,1.06) circle (0.129);
\filldraw[glowblue] (11.745,1.06) circle (0.129);
\node[] at (8.7,0.36) {$0$};
\node[] at (9.135,0.36) {$1$};
\node[] at (9.57,0.36) {$2$};
\node[] at (10.005,0.36) {$3$};
\node[] at (10.44,0.36) {$4$};
\node[] at (10.875,0.36) {$5$};
\node[] at (11.31,0.36) {$6$};
\node[] at (11.745,0.36) {$7$};
\node[] at (10.2225,-0.18) {$\varepsilon_2\varepsilon_5$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 23.}} A sign flip at either endpoint negates the corresponding weight in the sign average. The $2$ rows in each example show a single flip, in gold, at the first or the second endpoint.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Number of contrasts]\label{D}
Under the assumptions of Theorem~\ref{C}, suppose $\mathcal C=\Gamma-\{0\}$ for a subgroup $\Gamma$ of order $q\ge2$, with $k_s=k$ for each $s\in\mathcal C$ and $|\mathcal T|\ge k$. The least number of contrasts guaranteeing recovery regardless of their positions is
$$K_*=kN-\frac{2N}{q}+1$$
For a star joining one site to every other site this gives $N-1$ contrasts for real correlations and $2N-1$ for complex ones.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
On the columns indexed by $\Gamma$ the Walsh rows restrict to the $q$ characters of $\Gamma$, each repeated $a=N/q$ times, since the restriction map has kernel $\Gamma^\perp$. Let $b_t$ count the distinct restricted rows retained at time $t$. The matrix of all $q$ distinct rows divided by $\sqrt q$ is unitary. Its submatrix on the $b_t$ rows and columns in $J\subset \Gamma-\{0\}$ has operator norm at most one, so its rank dominates its squared Frobenius norm. Hence
$$r_t(J)\ge b_t|J|/q$$
More than $kN-2a$ contrasts force $a\sum_t b_t>kN-2a$, so $\sum_t b_t\ge kq-1$. Thus $\sum_t r_t(J)\ge k|J|-|J|/q$. The sum is an integer and $|J|<q$, so it is at least $k|J|$. Theorem~\ref{C} proves recovery.

Conversely, take $k-1$ complete times, all copies of $q-2$ distinct restricted rows at one further time, and no other rows. The total is $kN-2a$, but the rank is at most $(k-1)(q-1)+(q-2)=k(q-1)-1$. Thus the bound is sharp. For a star centered at zero each nonzero color occurs once and $q=N$, giving the $2$ stated counts.
\end{proof}

Other examples arise by choosing stars in distinct cosets of $\Gamma$, each star spanning its own coset. Each real star adds one parameter per nonzero color of $\Gamma$ and each complex star adds $2$. The union remains a forest.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{$N$} & \textcolor{glowblue}{Subgroup order $q$} & \textcolor{glowblue}{Real stars} & \textcolor{glowblue}{Unknowns} & \textcolor{glowblue}{Threshold}\\
\hline
$8$ & $8$ & $1$ & $7$ & $7$\\
\hline
$8$ & $4$ & $2$ & $6$ & $13$\\
\hline
$8$ & $2$ & $4$ & $4$ & $25$\\
\hline
$16$ & $8$ & $2$ & $14$ & $29$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 7.}} Disjoint real stars filling the cosets of a subgroup, with at least as many settings as stars. Shorter stars repeat the same colors.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For any forest in Corollary~\ref{D}, consider all $TN$ contrasts at $T$ times. The least number of coordinates in which the data of $2$ distinct inputs differ, called their minimum Hamming distance, is
$$d_{\min}=TN-K_*+1=(T-k)N+\frac{2N}{q}$$
Indeed, a nonzero difference can vanish at most on $K_*-1$ coordinates, and the example in the proof realizes that many zeros.

Suppose $e$ readings are missing at known positions and at most $s$ of the other values have been changed at unknown positions. Unique recovery for every such choice is possible exactly when $2s+e<d_{\min}$. For sufficiency, $2$ possible inputs could disagree only at the $e$ missing positions and in the union of their $2$ sets of changed positions. Conversely, take $2$ inputs with exactly $d_{\min}$ disagreements. If $2s+e\ge d_{\min}$, remove up to $e$ disagreements and partition the rest into $2$ sets of size at most $s$. Keeping the first input's values on one set and the second input's values on the other makes both inputs possible. In the unique case one can test every possible set of changed positions, although this can require many linear systems.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{question}[Graphs with cycles]\label{cycles}
For an arbitrary graph of unknown entries, choose the diagonal phases independently at each vertex and each time. For almost every such choice, is the dimension of the kernel equal to
$$\max_{J\subset\mathcal C}\left(\sum_{s\in J}k_s-\sum_t r_t(J)\right)$$
for every family of retained detector sets?
\end{question}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

In this question the phases need not come from a single list of frequencies. For a fixed graph and fixed losses, one nonzero minor of the required size suffices. Its determinant is a Laurent polynomial in the phases and its zero set on the torus has measure zero. There are only finitely many loss patterns for fixed $N$ and $\mathcal T$.

The program \texttt{cycles.py} gives equality in $1500$ tests at order $4$ and $500$ at order $8$. Of these graphs, $1390$ and $500$ respectively contain cycles. In $482$ of the cases with cycles the lower bound is strictly larger than the one obtained by subtracting the number of readings from the number of unknowns and taking the positive part.

\smallskip
\noindent\textit{Cycles which can be removed.} For a real normalized Hadamard matrix $H_t$, possibly different at each time, replace the Walsh characters by the columns
$$a_t(e)=\big(H_t(x,i)H_t(x,j)\big)_{x\in R_t},\qquad e=\{i,j\}$$
Write $\rho_t(A)$ for the rank of these columns on an edge set $A$. In a graph we allow the following deletions, updating the degrees at each step.
\par\nobreak
\noindent\begin{minipage}{\linewidth}
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item Delete any bridge.
\item Delete a chain of $3$ distinct successive edges whose $2$ internal vertices have degree $2$. Its endpoints may coincide.
\item Delete an edge which belongs to no simple cycle coverable by $2$ $\rho_t$-independent sets for some common $t$. The $2$ sets may depend on the cycle.
\end{enumerate}
\end{minipage}\par
Here a set is independent when its rank equals its cardinality. In particular the last rule applies if every simple cycle through this edge has length greater than $2\max_t\rho_t(E)$, or in the Walsh case if every such cycle has some color occurring at least $3$ times.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.15pt] (0,2.51) to (1.1032,1.7085);
\draw[glowblue,line width=1.15pt] (1.1032,1.7085) to (0.6818,0.4115);
\draw[glowblue,line width=1.15pt] (0.6818,0.4115) to (0,2.51);
\draw[glowgold,line width=1.15pt] (0.6818,0.4115) to (-0.6818,0.4115);
\draw[glowgold,line width=1.15pt] (-0.6818,0.4115) to (-1.1032,1.7085);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (0,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (1.1032,1.7085) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (0.6818,0.4115) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (-0.6818,0.4115) {$3$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (-1.1032,1.7085) {$4$};
\node[] at (0,-0.38) {Bridges};
\draw[glowblue,line width=1.15pt] (4.4833,2.51) to (5.4879,1.93);
\draw[glowgold,line width=1.15pt] (5.4879,1.93) to (5.4879,0.77);
\draw[glowgold,line width=1.15pt] (5.4879,0.77) to (4.4833,0.19);
\draw[glowgold,line width=1.15pt] (4.4833,0.19) to (3.4787,0.77);
\draw[glowblue,line width=1.15pt] (3.4787,0.77) to (3.4787,1.93);
\draw[glowblue,line width=1.15pt] (3.4787,1.93) to (4.4833,2.51);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (4.4833,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (5.4879,1.93) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (5.4879,0.77) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (4.4833,0.19) {$3$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (3.4787,0.77) {$4$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (3.4787,1.93) {$5$};
\node[] at (4.4833,-0.38) {Chain in a cycle};
\draw[glowgold,line width=1.15pt] (8.9667,2.51) to (9.9713,1.93);
\draw[glowblue,line width=1.15pt] (9.9713,1.93) to (9.9713,0.77);
\draw[glowgold,line width=1.15pt] (9.9713,0.77) to (8.9667,0.19);
\draw[glowblue,line width=1.15pt] (8.9667,0.19) to (7.9621,0.77);
\draw[glowgold,line width=1.15pt] (7.9621,0.77) to (7.9621,1.93);
\draw[glowblue,line width=1.15pt] (7.9621,1.93) to (8.9667,2.51);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (8.9667,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (9.9713,1.93) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (9.9713,0.77) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (8.9667,0.19) {$3$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (7.9621,0.77) {$4$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (7.9621,1.93) {$5$};
\node[] at (8.9667,-0.38) {Repeated color};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 24.}} Examples on subsets of an array of order $8$ for the deletion rules. Gold marks bridges, a chain with $2$ internal vertices, and $3$ edges of Walsh color $1$ on sites labeled in binary.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Removable cycles]\label{chains}
If the graph can be emptied by these rules, then for almost every list of independent diagonal phases the real kernel dimension is
$$\max_{A\subset E}\left(\sum_{e\in A} k_e-\sum_t\rho_t(A)\right)$$
For Walsh matrices this answers Question~\ref{cycles} affirmatively on these graphs. The first $2$ rules alone include all cactus graphs, in which each edge lies on at most one simple cycle.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The lower bound and the assignment of a maximum number of columns follow as in Theorem~\ref{C}, repeating each spatial column $k_e$ times. In the Walsh case one can include all edges of each color present in $A$. At each time choose rows giving a nonzero minor on the assigned columns. Fix a direction on every edge. A real entry permits either sign in expanding its column. For a complex entry with only one selected column we are free to select either of the $2$ columns instead. If both are selected, we can interchange their times without affecting spatial independence. They necessarily occur at distinct times.

Thus, for each used edge, we can independently choose the sign of its vector $v_e$ of exponents at the initial vertex. Up to sign this vector is either $f_t$ or $f_t-f_u$, where $f_t$ are the unit vectors in time coordinates and $t\ne u$. For unused edges put $v_e=0$. In a competing term on the same minor with nonzero product of spatial determinants the corresponding vector $v'_e$ satisfies $\|v'_e\|^2=\|v_e\|^2$. If the $2$ terms have equal monomials, then $v_e-v'_e$ has zero divergence at every vertex, coordinate by coordinate.

Use a fixed deletion sequence. At each chain direct the $3$ edges successively. If any vector is zero, choose signs arbitrarily. Otherwise, if $2$ vectors have intersecting supports, their inner product may vanish only if both are differences on the same $2$ coordinates with opposite products on the $2$ coordinates, which is impossible. Choose signs making their inner product at most $-1$, then choose the third sign so that the inner product with their sum is $\le0$. This gives $\|v_1+v_2+v_3\|^2\le4$. For disjoint supports use any signs. The chains deleted at distinct steps share no edge, so we may make all choices before fixing the minor.

Suppose the differences vanish on all previously deleted edges. They vanish on a bridge by summing the divergence on one side. Under the third rule, a nonzero difference at time $t$ lies on a simple cycle of the support of this scalar circulation, since its support has no bridge. This cycle is covered by the edges used at $t$ in the $2$ terms, each set independent at that time, a contradiction.

On a chain the differences equal one common vector $w$. A zero vector on an unused edge forces $w=0$. Otherwise equal norms give $2\langle v_j,w\rangle=\|w\|^2$ for all $3$ edges. If $w\ne0$, its squared norm is a positive even integer and
$$\|v_1+v_2+v_3\|^2\ge 9\|w\|^2/4$$
by Cauchy-Schwarz. This is impossible in the intersecting case. In the disjoint case $w$ must meet all $3$ supports, hence $\|w\|^2\ge4$, while the left side is at most $6$. This proves the induction.

Equality of all vectors determines all assignments and real signs on the chosen minor. The chosen coefficient is nonzero, proving the generic claim. Finally, after deleting bridges, a nonempty cactus has a cycle meeting the others at at most one vertex. Indeed its cycles and their shared vertices form a bipartite incidence forest, since a circuit there would give another simple cycle sharing an edge with one of them. Shared vertices have incidence degree at least $2$. A leaf cycle has $3$ successive edges with the required internal degrees. Deleting them and continuing proves the assertion.
\end{proof}

The sign argument only requires that the $2$ oriented spatial columns on each edge at each time be proportional when nonzero, with both present or both zero. This allows real Hadamard matrices multiplied by diagonal phases on either side. More generally, for arbitrary complex $H_t$ and only real unknown entries, put $a_t(e)=(H_t(x,i)\overline{H_t(x,j)})_{x\in R_t}$ and define $\rho_t(A)$ using both $a_t(e)$ and its conjugate for every edge in $A$. In rule $3$ now call a set $B$ independent if $\rho_t(C)\ge |C|$ for every $C\subset B$, equivalently if one can choose an independent representative in each of its $2$-column spans by Lemma~\ref{rado}. The conclusion still holds using rules one and $3$ alone. Indeed the representative spaces in Lemma~\ref{rado} now contain both choices in each time block. Multilinearity selects one orientation and one time per chosen edge. Independence implies independence in the enlarged rank, so the same circulation proof applies without changing signs. The upper bound on the rank follows from the same spaces. In particular this covers every forest with real unknowns. The program \texttt{extensions.py} checks the sign argument on all triples of the indicated vector types on $6$ coordinates, enough to include every support pattern up to relabeling.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[All graphs at order $4$]\label{allfour}
Question~\ref{cycles} has an affirmative answer for $N=4$, for any mixture of real and complex unknown entries, with no bound on the number of times.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Start from a maximizing assignment as in Theorem~\ref{chains}. It prescribes a set of distinct colors at each time. We are free to reassign the selected columns among occurrences of the same color, preserving spatial independence. For each of the $6$ edges record multiplicity $0,1$ or $2$ according to the number of selected columns. Multiplicity one permits either direction, by choosing the sign for a real entry or the column for a complex one. Multiplicity $2$ requires both directions.

Identify the sites with $0,1,2,3$ under binary addition. There are $4$ types of times with at least $2$ assigned colors,
$$\{1,2\},\quad\{1,3\},\quad\{2,3\},\quad\{1,2,3\}$$
Write their multiplicities as $a,b,c,d$. Each color has $2$ edges and at most $4$ columns. Thus it suffices to test $0\le a,b,c,d\le4$ with $a+b+d,a+c+d,b+c+d$ at most the respective totals of selected columns of colors $1,2,3$. All leftover occurrences are singletons. Zero-size times require no action.

Here is the finite check in \texttt{extensions.py}. For each nonempty list of these $4$ types try reserving any one member until last. Process the others in the listed order. At each step try every center $i$ and both common directions, using for each required color $u$ the edge $\{i,i+u\}$, directed all out or all in. Reject a choice if any required direction is unavailable. Remove both options on using an initially flexible single occurrence, or just the chosen direction on an initially double edge. Recurse until only the reserved time and singletons remain. Then match the remaining occurrences of each color arbitrarily to their slots. No time needs $2$ occurrences of the same color.

Of the $8936$ profiles, $8932$ admit this construction, including the trivial lists with no multiple times. In a competing term of the same monomial each star is forced since its center exponent has modulus the full block size. Each singleton is forced as well. The remaining columns belong to the reserved time. To avoid ambiguity of signs there, choose the directions of its real entries in increasing numerical order of endpoints. Reversing a nonempty subset cannot preserve divergence, since the least incident vertex loses outgoing arrows. Complex columns have fixed directions once the minor is chosen. This proves noncancellation.

The $4$ remaining profiles have $2$ times of all $3$ colors, with exactly the $3$ edges of a triangle selected twice each. The selected columns alone form a cactus, so the sign argument of Theorem~\ref{chains} applies to this assignment, regardless of the unselected columns. This completes the finite proof.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{Graphs tested} & \textcolor{glowblue}{With cycles} & \textcolor{glowblue}{Forests}\\
\hline
$4$ & $1500$ & $1390$ & $110$\\
\hline
$8$ & $500$ & $500$ & $0$\\
\hline
Total & $2000$ & $1890$ & $110$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 8.}} The cycle tests with independently chosen phases. In $482$ cyclic examples the spatial lower bound exceeds the one from the total number of readings.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\section{Recovery of magnetic modes}\label{magnet}

Let $S_j$ be self-adjoint spin observables on the $N=2^r$ sites of $\mathbb F_2^r$, commuting at distinct sites. In a translation-invariant state with finite second moments, the real symmetric positive semidefinite moment matrix has the form
$$C_{ij}=\langle S_i S_j\rangle=c_{i+j}$$
We need not subtract the means. Translation invariance determines the whole matrix from its row at zero. For $u\in\mathbb F_2^r$ the order parameter of the Walsh mode $u$ is
$$Q_u=N^{-2}\left\langle\left(\sum_iw_u(i)S_i\right)^2\right\rangle =\frac1N\sum_j w_u(j)c_j$$
There are $N$ pairs at each displacement, giving the second equality.

For unit Ising spins with equal probability on a configuration $w_u$ and its reversal, $Q_u=1$ and the other modes have weight zero. For independent fair signs every mode has weight $1/N$. In general the sum of the $Q_u$ is $c_0$ by orthogonality. We can thus ask which fraction of the local fluctuation lies in a selected mode, even when the mean spin vanishes at every site.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.43) to (0,2.19);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.459,1.43) to (0.459,2.19);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.918,1.43) to (0.918,2.19);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.377,1.43) to (1.377,2.19);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.836,1.43) to (1.836,2.19);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.295,1.43) to (2.295,2.19);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.754,1.43) to (2.754,2.19);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.213,1.43) to (3.213,2.19);
\fill[sea] (-0.1841,0.22) rectangle (0.1831,1.11);
\draw[black!55] (-0.23,0.22) to (3.442,0.22);
\node[] at (1.61,-0.19) {$u=0$};
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.63,1.43) to (4.63,2.19);
\draw[glowgold,line width=1.1pt,->,>=stealth] (5.089,2.19) to (5.089,1.43);
\draw[glowblue,line width=1.1pt,->,>=stealth] (5.548,1.43) to (5.548,2.19);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.007,2.19) to (6.007,1.43);
\draw[glowblue,line width=1.1pt,->,>=stealth] (6.466,1.43) to (6.466,2.19);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.925,2.19) to (6.925,1.43);
\draw[glowblue,line width=1.1pt,->,>=stealth] (7.384,1.43) to (7.384,2.19);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.843,2.19) to (7.843,1.43);
\fill[sea] (4.9049,0.22) rectangle (5.2721,1.11);
\draw[black!55] (4.4,0.22) to (8.072,0.22);
\node[] at (6.24,-0.19) {$u=1$};
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.26,1.43) to (9.26,2.19);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.719,2.19) to (9.719,1.43);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.178,2.19) to (10.178,1.43);
\draw[glowblue,line width=1.1pt,->,>=stealth] (10.637,1.43) to (10.637,2.19);
\draw[glowblue,line width=1.1pt,->,>=stealth] (11.096,1.43) to (11.096,2.19);
\draw[glowgold,line width=1.1pt,->,>=stealth] (11.555,2.19) to (11.555,1.43);
\draw[glowgold,line width=1.1pt,->,>=stealth] (12.014,2.19) to (12.014,1.43);
\draw[glowblue,line width=1.1pt,->,>=stealth] (12.473,1.43) to (12.473,2.19);
\fill[sea] (10.4529,0.22) rectangle (10.8201,1.11);
\draw[black!55] (9.03,0.22) to (12.702,0.22);
\node[] at (10.87,-0.19) {$u=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 25.}} Spin patterns of $8$ sites in binary order with their reversals equally likely. The single peak gives the occupied mode in a measurement of $Q$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Suppose we can measure $\langle Z_{tx}^*Z_{tx}\rangle$ for
$$Z_{tx}=N^{-1/2}\sum_j w_j(x)e^{it\lambda_j}S_j$$
and also for the sum obtained by negating the term at zero. Write $d_t(x)$ for half the first reading minus half the second. For the available pairs $(t,x)$ let $A$ be the real matrix with entries
$$A_{(t,x),j}=\frac2Nw_j(x)\cos\!\left(t(\lambda_0-\lambda_j)\right),\qquad j\ne0$$
Thus the unknowns besides the local second moment $c_0$ are the $N-1$ correlations $c_j$ with site zero.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.61,2.45) rectangle (-1.1661,2.7877);
\fill[glowblue] (-1.15,2.45) rectangle (-0.7061,2.7877);
\fill[glowblue] (-0.69,2.45) rectangle (-0.2461,2.7877);
\fill[glowblue] (-0.23,2.45) rectangle (0.2139,2.7877);
\fill[glowblue] (0.23,2.45) rectangle (0.6739,2.7877);
\fill[glowblue] (0.69,2.45) rectangle (1.1339,2.7877);
\fill[glowblue] (1.15,2.45) rectangle (1.5939,2.7877);
\fill[glowgold] (-1.61,2.1) rectangle (-1.1661,2.4377);
\fill[glowblue] (-1.15,2.1) rectangle (-0.7061,2.4377);
\fill[glowgold] (-0.69,2.1) rectangle (-0.2461,2.4377);
\fill[glowblue] (-0.23,2.1) rectangle (0.2139,2.4377);
\fill[glowgold] (0.23,2.1) rectangle (0.6739,2.4377);
\fill[glowblue] (0.69,2.1) rectangle (1.1339,2.4377);
\fill[glowgold] (1.15,2.1) rectangle (1.5939,2.4377);
\fill[glowblue] (-1.61,1.75) rectangle (-1.1661,2.0877);
\fill[glowgold] (-1.15,1.75) rectangle (-0.7061,2.0877);
\fill[glowgold] (-0.69,1.75) rectangle (-0.2461,2.0877);
\fill[glowblue] (-0.23,1.75) rectangle (0.2139,2.0877);
\fill[glowblue] (0.23,1.75) rectangle (0.6739,2.0877);
\fill[glowgold] (0.69,1.75) rectangle (1.1339,2.0877);
\fill[glowgold] (1.15,1.75) rectangle (1.5939,2.0877);
\fill[glowgold] (-1.61,1.4) rectangle (-1.1661,1.7377);
\fill[glowgold] (-1.15,1.4) rectangle (-0.7061,1.7377);
\fill[glowblue] (-0.69,1.4) rectangle (-0.2461,1.7377);
\fill[glowblue] (-0.23,1.4) rectangle (0.2139,1.7377);
\fill[glowgold] (0.23,1.4) rectangle (0.6739,1.7377);
\fill[glowgold] (0.69,1.4) rectangle (1.1339,1.7377);
\fill[glowblue] (1.15,1.4) rectangle (1.5939,1.7377);
\fill[glowblue] (-1.61,1.05) rectangle (-1.1661,1.3877);
\fill[glowblue] (-1.15,1.05) rectangle (-0.7061,1.3877);
\fill[glowblue] (-0.69,1.05) rectangle (-0.2461,1.3877);
\fill[glowgold] (-0.23,1.05) rectangle (0.2139,1.3877);
\fill[glowgold] (0.23,1.05) rectangle (0.6739,1.3877);
\fill[glowgold] (0.69,1.05) rectangle (1.1339,1.3877);
\fill[glowgold] (1.15,1.05) rectangle (1.5939,1.3877);
\fill[glowgold] (-1.61,0.7) rectangle (-1.1661,1.0377);
\fill[glowblue] (-1.15,0.7) rectangle (-0.7061,1.0377);
\fill[glowgold] (-0.69,0.7) rectangle (-0.2461,1.0377);
\fill[glowgold] (-0.23,0.7) rectangle (0.2139,1.0377);
\fill[glowblue] (0.23,0.7) rectangle (0.6739,1.0377);
\fill[glowgold] (0.69,0.7) rectangle (1.1339,1.0377);
\fill[glowblue] (1.15,0.7) rectangle (1.5939,1.0377);
\fill[glowblue] (-1.61,0.35) rectangle (-1.1661,0.6877);
\fill[glowgold] (-1.15,0.35) rectangle (-0.7061,0.6877);
\fill[glowgold] (-0.69,0.35) rectangle (-0.2461,0.6877);
\fill[glowgold] (-0.23,0.35) rectangle (0.2139,0.6877);
\fill[glowgold] (0.23,0.35) rectangle (0.6739,0.6877);
\fill[glowblue] (0.69,0.35) rectangle (1.1339,0.6877);
\fill[glowblue] (1.15,0.35) rectangle (1.5939,0.6877);
\fill[glowgold] (-1.61,0) rectangle (-1.1661,0.3377);
\fill[glowgold] (-1.15,0) rectangle (-0.7061,0.3377);
\fill[glowblue] (-0.69,0) rectangle (-0.2461,0.3377);
\fill[glowgold] (-0.23,0) rectangle (0.2139,0.3377);
\fill[glowblue] (0.23,0) rectangle (0.6739,0.3377);
\fill[glowblue] (0.69,0) rectangle (1.1339,0.3377);
\fill[glowgold] (1.15,0) rectangle (1.5939,0.3377);
\node[] at (0,-0.35) {$t=1$};
\fill[glowblue] (2.9567,2.45) rectangle (3.4006,2.7877);
\fill[glowblue] (3.4167,2.45) rectangle (3.8606,2.7877);
\fill[glowblue] (3.8767,2.45) rectangle (4.3206,2.7877);
\fill[glowblue] (4.3367,2.45) rectangle (4.7806,2.7877);
\fill[glowgold] (4.7967,2.45) rectangle (5.2406,2.7877);
\fill[glowgold] (5.2567,2.45) rectangle (5.7006,2.7877);
\fill[glowgold] (5.7167,2.45) rectangle (6.1606,2.7877);
\fill[glowgold] (2.9567,2.1) rectangle (3.4006,2.4377);
\fill[glowblue] (3.4167,2.1) rectangle (3.8606,2.4377);
\fill[glowgold] (3.8767,2.1) rectangle (4.3206,2.4377);
\fill[glowblue] (4.3367,2.1) rectangle (4.7806,2.4377);
\fill[glowblue] (4.7967,2.1) rectangle (5.2406,2.4377);
\fill[glowgold] (5.2567,2.1) rectangle (5.7006,2.4377);
\fill[glowblue] (5.7167,2.1) rectangle (6.1606,2.4377);
\fill[glowblue] (2.9567,1.75) rectangle (3.4006,2.0877);
\fill[glowgold] (3.4167,1.75) rectangle (3.8606,2.0877);
\fill[glowgold] (3.8767,1.75) rectangle (4.3206,2.0877);
\fill[glowblue] (4.3367,1.75) rectangle (4.7806,2.0877);
\fill[glowgold] (4.7967,1.75) rectangle (5.2406,2.0877);
\fill[glowblue] (5.2567,1.75) rectangle (5.7006,2.0877);
\fill[glowblue] (5.7167,1.75) rectangle (6.1606,2.0877);
\fill[glowgold] (2.9567,1.4) rectangle (3.4006,1.7377);
\fill[glowgold] (3.4167,1.4) rectangle (3.8606,1.7377);
\fill[glowblue] (3.8767,1.4) rectangle (4.3206,1.7377);
\fill[glowblue] (4.3367,1.4) rectangle (4.7806,1.7377);
\fill[glowblue] (4.7967,1.4) rectangle (5.2406,1.7377);
\fill[glowblue] (5.2567,1.4) rectangle (5.7006,1.7377);
\fill[glowgold] (5.7167,1.4) rectangle (6.1606,1.7377);
\fill[glowblue] (2.9567,1.05) rectangle (3.4006,1.3877);
\fill[glowblue] (3.4167,1.05) rectangle (3.8606,1.3877);
\fill[glowblue] (3.8767,1.05) rectangle (4.3206,1.3877);
\fill[glowgold] (4.3367,1.05) rectangle (4.7806,1.3877);
\fill[glowblue] (4.7967,1.05) rectangle (5.2406,1.3877);
\fill[glowblue] (5.2567,1.05) rectangle (5.7006,1.3877);
\fill[glowblue] (5.7167,1.05) rectangle (6.1606,1.3877);
\fill[glowgold] (2.9567,0.7) rectangle (3.4006,1.0377);
\fill[glowblue] (3.4167,0.7) rectangle (3.8606,1.0377);
\fill[glowgold] (3.8767,0.7) rectangle (4.3206,1.0377);
\fill[glowgold] (4.3367,0.7) rectangle (4.7806,1.0377);
\fill[glowgold] (4.7967,0.7) rectangle (5.2406,1.0377);
\fill[glowblue] (5.2567,0.7) rectangle (5.7006,1.0377);
\fill[glowgold] (5.7167,0.7) rectangle (6.1606,1.0377);
\fill[glowblue] (2.9567,0.35) rectangle (3.4006,0.6877);
\fill[glowgold] (3.4167,0.35) rectangle (3.8606,0.6877);
\fill[glowgold] (3.8767,0.35) rectangle (4.3206,0.6877);
\fill[glowgold] (4.3367,0.35) rectangle (4.7806,0.6877);
\fill[glowblue] (4.7967,0.35) rectangle (5.2406,0.6877);
\fill[glowgold] (5.2567,0.35) rectangle (5.7006,0.6877);
\fill[glowgold] (5.7167,0.35) rectangle (6.1606,0.6877);
\fill[glowgold] (2.9567,0) rectangle (3.4006,0.3377);
\fill[glowgold] (3.4167,0) rectangle (3.8606,0.3377);
\fill[glowblue] (3.8767,0) rectangle (4.3206,0.3377);
\fill[glowgold] (4.3367,0) rectangle (4.7806,0.3377);
\fill[glowgold] (4.7967,0) rectangle (5.2406,0.3377);
\fill[glowgold] (5.2567,0) rectangle (5.7006,0.3377);
\fill[glowblue] (5.7167,0) rectangle (6.1606,0.3377);
\node[] at (4.5667,-0.35) {$t=3$};
\fill[glowblue] (7.5233,2.45) rectangle (7.9672,2.7877);
\fill[glowblue] (7.9833,2.45) rectangle (8.4272,2.7877);
\fill[glowgold] (8.4433,2.45) rectangle (8.8872,2.7877);
\fill[glowgold] (8.9033,2.45) rectangle (9.3472,2.7877);
\fill[glowgold] (9.3633,2.45) rectangle (9.8072,2.7877);
\fill[glowblue] (9.8233,2.45) rectangle (10.2672,2.7877);
\fill[glowblue] (10.2833,2.45) rectangle (10.7272,2.7877);
\fill[glowgold] (7.5233,2.1) rectangle (7.9672,2.4377);
\fill[glowblue] (7.9833,2.1) rectangle (8.4272,2.4377);
\fill[glowblue] (8.4433,2.1) rectangle (8.8872,2.4377);
\fill[glowgold] (8.9033,2.1) rectangle (9.3472,2.4377);
\fill[glowblue] (9.3633,2.1) rectangle (9.8072,2.4377);
\fill[glowblue] (9.8233,2.1) rectangle (10.2672,2.4377);
\fill[glowgold] (10.2833,2.1) rectangle (10.7272,2.4377);
\fill[glowblue] (7.5233,1.75) rectangle (7.9672,2.0877);
\fill[glowgold] (7.9833,1.75) rectangle (8.4272,2.0877);
\fill[glowblue] (8.4433,1.75) rectangle (8.8872,2.0877);
\fill[glowgold] (8.9033,1.75) rectangle (9.3472,2.0877);
\fill[glowgold] (9.3633,1.75) rectangle (9.8072,2.0877);
\fill[glowgold] (9.8233,1.75) rectangle (10.2672,2.0877);
\fill[glowgold] (10.2833,1.75) rectangle (10.7272,2.0877);
\fill[glowgold] (7.5233,1.4) rectangle (7.9672,1.7377);
\fill[glowgold] (7.9833,1.4) rectangle (8.4272,1.7377);
\fill[glowgold] (8.4433,1.4) rectangle (8.8872,1.7377);
\fill[glowgold] (8.9033,1.4) rectangle (9.3472,1.7377);
\fill[glowblue] (9.3633,1.4) rectangle (9.8072,1.7377);
\fill[glowgold] (9.8233,1.4) rectangle (10.2672,1.7377);
\fill[glowblue] (10.2833,1.4) rectangle (10.7272,1.7377);
\fill[glowblue] (7.5233,1.05) rectangle (7.9672,1.3877);
\fill[glowblue] (7.9833,1.05) rectangle (8.4272,1.3877);
\fill[glowgold] (8.4433,1.05) rectangle (8.8872,1.3877);
\fill[glowblue] (8.9033,1.05) rectangle (9.3472,1.3877);
\fill[glowblue] (9.3633,1.05) rectangle (9.8072,1.3877);
\fill[glowgold] (9.8233,1.05) rectangle (10.2672,1.3877);
\fill[glowgold] (10.2833,1.05) rectangle (10.7272,1.3877);
\fill[glowgold] (7.5233,0.7) rectangle (7.9672,1.0377);
\fill[glowblue] (7.9833,0.7) rectangle (8.4272,1.0377);
\fill[glowblue] (8.4433,0.7) rectangle (8.8872,1.0377);
\fill[glowblue] (8.9033,0.7) rectangle (9.3472,1.0377);
\fill[glowgold] (9.3633,0.7) rectangle (9.8072,1.0377);
\fill[glowgold] (9.8233,0.7) rectangle (10.2672,1.0377);
\fill[glowblue] (10.2833,0.7) rectangle (10.7272,1.0377);
\fill[glowblue] (7.5233,0.35) rectangle (7.9672,0.6877);
\fill[glowgold] (7.9833,0.35) rectangle (8.4272,0.6877);
\fill[glowblue] (8.4433,0.35) rectangle (8.8872,0.6877);
\fill[glowblue] (8.9033,0.35) rectangle (9.3472,0.6877);
\fill[glowblue] (9.3633,0.35) rectangle (9.8072,0.6877);
\fill[glowblue] (9.8233,0.35) rectangle (10.2672,0.6877);
\fill[glowblue] (10.2833,0.35) rectangle (10.7272,0.6877);
\fill[glowgold] (7.5233,0) rectangle (7.9672,0.3377);
\fill[glowgold] (7.9833,0) rectangle (8.4272,0.3377);
\fill[glowgold] (8.4433,0) rectangle (8.8872,0.3377);
\fill[glowblue] (8.9033,0) rectangle (9.3472,0.3377);
\fill[glowgold] (9.3633,0) rectangle (9.8072,0.3377);
\fill[glowblue] (9.8233,0) rectangle (10.2672,0.3377);
\fill[glowgold] (10.2833,0) rectangle (10.7272,0.3377);
\node[] at (9.1333,-0.35) {$t=8$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 26.}} Signs of the contrast coefficients $A$ at $N=8$ and $\lambda_j=2^{j/8}$. Blue indicates a positive coefficient and gold a negative one. Columns correspond to the $7$ neighbors.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Any $N-1$ contrasts, together with $c_0$, determine all $Q_u$. Given at least this many contrasts, let $\widehat Q$ be obtained by least squares from the observed values $\widehat d$ and $\widehat c_0$. Then
$$\|\widehat Q-Q\|_2\le \frac1{\sqrt N} \left(|\widehat c_0-c_0|^2+ \frac{\|\widehat d-d\|_2^2}{\sigma_{\min}(A)^2}\right)^{1/2}$$
where $\sigma_{\min}(A)$ is the least singular value of $A$ and the norms are Euclidean.
\end{proposition}

\begin{proof}
Expanding the $2$ second moments and canceling the terms away from zero gives
$$d_t(x)=\frac2N\sum_{j\ne0} w_j(x)c_j \cos\!\left(t(\lambda_0-\lambda_j)\right)$$
By Corollary~\ref{D}, $A$ has linearly independent columns. Thus the least squares inverse $(A^tA)^{-1}A^t$ has norm $1/\sigma_{\min}(A)$. Include the error at zero and apply the Walsh transform divided by $N$, whose norm is $1/\sqrt N$.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Sites $N$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$16$} & \textcolor{glowblue}{$32$}\\
\hline
Modes & $4$ & $8$ & $16$ & $32$\\
\hline
Contrasts & $3$ & $7$ & $15$ & $31$\\
\hline
Mean intensities & $6$ & $14$ & $30$ & $62$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 9.}} A reconstruction using the minimum number of contrasts with the local second moment already known. Each contrast involves $2$ mean intensities.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

With translation invariance and no losses, measuring all Walsh modes without phases would suffice. The contrasts allow arbitrary losses across settings as long as $N-1$ contrasts remain. Without translation invariance one star still recovers the central row, which generally does not determine the global order.

For a star on all sites, how small can we make the effect of one missing contrast on the accuracy of recovery? Take one time for real entries and $2$ times for complex entries. Use arbitrary diagonal unitaries followed by the Walsh matrix, keeping the factor $2/N$ in the data. Use the Euclidean norm on the $N-1$ real entries or on the $2(N-1)$ real and imaginary parts. For each possible deletion take the least singular value of the remaining real linear map. Denote the minimum over deletions by $g$. If $g>0$ the largest norm of the least squares inverse over these deletions is $1/g$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}
The maximum of $g$ is $2/N$ in both cases. For a real star equality holds exactly when every phase relative to the center is an integer multiple of $\pi$. For a complex star it holds exactly when every relative phase changes by $\pi/2$ modulo $\pi$ between the $2$ times.

For every $\eta>0$ one can choose algebraic frequencies giving $g>2/N-\eta$ simultaneously at time $2$ for the real star and times $2,3$ for the complex star, while preserving Theorems~\ref{A}, \ref{B} and \ref{C} at the prescribed times.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Temporarily remove the factor $2/N$. Let $\theta_{tj}$ be the phase angle at zero minus that at $j$. For the entry $C_{0j}$ the coefficient at $(t,x)$ is $w_j(x)$ times $\cos\theta_{tj}$ in the real case and times the unit row $(\cos\theta_{tj},-\sin\theta_{tj})$ in the complex case.

Suppose the reading at $x_0$ is lost at one time. In the complex case restrict each pair of real coordinates to the line orthogonal to its unit row at the intact time. All readings at that time vanish. In a unit basis of each line the remaining time gives one coefficient $a_j$ per edge, with absolute value the absolute sine of the angle change. In the real case simply take $a_j=\cos\theta_{tj}$.

If any $a_j=0$, this restriction has a nonzero kernel. Otherwise choose the scalar input $w_j(x_0)/a_j$ at edge $j$. Its squared norm summed over the edges is at least $N-1$, with equality only if all $|a_j|=1$. At each remaining detector $x\ne x_0$ the reading is $\sum_{j\ne0}w_j(x)w_j(x_0)=-1$ by Walsh orthogonality. The squared output norm is $N-1$. Thus the least singular value is at most one, with the stated phase conditions necessary for equality.

Conversely, under those conditions an orthogonal change of coordinates at each edge gives one or $2$ copies of the Walsh matrix of signs with the constant column removed. One copy loses one row $v^t$. Its Gram matrix becomes $NI-vv^t$, with $\|v\|^2=N-1$, so its least eigenvalue is one. Restoring the factor $2/N$ proves optimality.

The ideal relative frequency $\lambda_0-\lambda_j=\pi/2$ realizes both maxima. To approximate it choose
$$\lambda_0=\delta,\qquad \lambda_j=-a+\delta\rho^j\quad(j\ne0)$$
with $a$ rational near $\pi/2$, $\delta$ a small positive rational and $\rho=2^{1/N}$. The frequencies remain rationally independent by the power basis.

If each relative frequency differs from $\pi/2$ by at most $\varepsilon$, the matrix at time $t$ changes in operator norm by at most $t\varepsilon\sqrt N$ before the factor $2/N$. Indeed the matrix of edge rows changes by at most $t\varepsilon$ in operator norm since its rows have disjoint supports, and the Walsh matrix of signs has norm $\sqrt N$. Deleting rows cannot increase this bound. Combining times $2,3$ gives a bound of $\sqrt{13N}\varepsilon$. Thus $g\ge(2/N)(1-\sqrt{13N}\varepsilon)$ in both cases, with arbitrarily small $\varepsilon$. The hypotheses of the rank results still hold.
\end{proof}

This approximation controls the effect of one loss in the $2$ specified experiments. The program \texttt{vectors.py} checks both optima at orders $2,4,8$. With the same frequencies, other choices of contrasts or of amplitude measurements can have very small least singular values.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.015) to (9,1.015);
\node[anchor=east] at (-0.025,1.015) {$0.5$};
\draw[black!17] (0,2.03) to (9,2.03);
\node[anchor=east] at (-0.025,2.03) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (3,0) to (3,-0.065);
\node[anchor=north] at (3,-0.07) {$0.05$};
\draw[black!55] (6,0) to (6,-0.065);
\node[anchor=north] at (6,-0.07) {$0.1$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$0.15$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.03);
\node[anchor=west] at (9.02,0) {$\varepsilon$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.03) (0.06,2.0154) (0.12,2.0007) (0.18,1.9861) (0.24,1.9714) (0.3,1.9568) (0.36,1.9422) (0.42,1.9275) (0.48,1.9129) (0.54,1.8983) (0.6,1.8836) (0.66,1.869) (0.72,1.8543) (0.78,1.8397) (0.84,1.8251) (0.9,1.8104) (0.96,1.7958) (1.02,1.7811) (1.08,1.7665) (1.14,1.7519) (1.2,1.7372) (1.26,1.7226) (1.32,1.708) (1.38,1.6933) (1.44,1.6787) (1.5,1.664) (1.56,1.6494) (1.62,1.6348) (1.68,1.6201) (1.74,1.6055) (1.8,1.5908) (1.86,1.5762) (1.92,1.5616) (1.98,1.5469) (2.04,1.5323) (2.1,1.5177) (2.16,1.503) (2.22,1.4884) (2.28,1.4737) (2.34,1.4591) (2.4,1.4445) (2.46,1.4298) (2.52,1.4152) (2.58,1.4005) (2.64,1.3859) (2.7,1.3713) (2.76,1.3566) (2.82,1.342) (2.88,1.3274) (2.94,1.3127) (3,1.2981) (3.06,1.2834) (3.12,1.2688) (3.18,1.2542) (3.24,1.2395) (3.3,1.2249) (3.36,1.2102) (3.42,1.1956) (3.48,1.181) (3.54,1.1663) (3.6,1.1517) (3.66,1.137) (3.72,1.1224) (3.78,1.1078) (3.84,1.0931) (3.9,1.0785) (3.96,1.0639) (4.02,1.0492) (4.08,1.0346) (4.14,1.0199) (4.2,1.0053) (4.26,0.9907) (4.32,0.976) (4.38,0.9614) (4.44,0.9467) (4.5,0.9321) (4.56,0.9175) (4.62,0.9028) (4.68,0.8882) (4.74,0.8736) (4.8,0.8589) (4.86,0.8443) (4.92,0.8296) (4.98,0.815) (5.04,0.8004) (5.1,0.7857) (5.16,0.7711) (5.22,0.7564) (5.28,0.7418) (5.34,0.7272) (5.4,0.7125) (5.46,0.6979) (5.52,0.6833) (5.58,0.6686) (5.64,0.654) (5.7,0.6393) (5.76,0.6247) (5.82,0.6101) (5.88,0.5954) (5.94,0.5808) (6,0.5661) (6.06,0.5515) (6.12,0.5369) (6.18,0.5222) (6.24,0.5076) (6.3,0.493) (6.36,0.4783) (6.42,0.4637) (6.48,0.449) (6.54,0.4344) (6.6,0.4198) (6.66,0.4051) (6.72,0.3905) (6.78,0.3758) (6.84,0.3612) (6.9,0.3466) (6.96,0.3319) (7.02,0.3173) (7.08,0.3027) (7.14,0.288) (7.2,0.2734) (7.26,0.2587) (7.32,0.2441) (7.38,0.2295) (7.44,0.2148) (7.5,0.2002) (7.56,0.1855) (7.62,0.1709) (7.68,0.1563) (7.74,0.1416) (7.8,0.127) (7.86,0.1124) (7.92,0.0977) (7.98,0.0831) (8.04,0.0684) (8.1,0.0538) (8.16,0.0392) (8.22,0.0245) (8.28,0.0099) (8.34,0) (8.4,0) (8.46,0) (8.52,0) (8.58,0) (8.64,0) (8.7,0) (8.76,0) (8.82,0) (8.88,0) (8.94,0) (9,0)};
\draw[glowblue,line width=1.1pt] (9.65,1.6565) to (10.32,1.6565);
\node[anchor=west] at (10.45,1.6565) {$N=4$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.03) (0.06,2.0093) (0.12,1.9886) (0.18,1.9679) (0.24,1.9472) (0.3,1.9265) (0.36,1.9058) (0.42,1.8851) (0.48,1.8644) (0.54,1.8437) (0.6,1.823) (0.66,1.8023) (0.72,1.7816) (0.78,1.7609) (0.84,1.7402) (0.9,1.7195) (0.96,1.6988) (1.02,1.6781) (1.08,1.6574) (1.14,1.6367) (1.2,1.616) (1.26,1.5953) (1.32,1.5746) (1.38,1.5539) (1.44,1.5332) (1.5,1.5124) (1.56,1.4917) (1.62,1.471) (1.68,1.4503) (1.74,1.4296) (1.8,1.4089) (1.86,1.3882) (1.92,1.3675) (1.98,1.3468) (2.04,1.3261) (2.1,1.3054) (2.16,1.2847) (2.22,1.264) (2.28,1.2433) (2.34,1.2226) (2.4,1.2019) (2.46,1.1812) (2.52,1.1605) (2.58,1.1398) (2.64,1.1191) (2.7,1.0984) (2.76,1.0777) (2.82,1.057) (2.88,1.0363) (2.94,1.0156) (3,0.9949) (3.06,0.9742) (3.12,0.9535) (3.18,0.9328) (3.24,0.9121) (3.3,0.8914) (3.36,0.8707) (3.42,0.85) (3.48,0.8293) (3.54,0.8086) (3.6,0.7879) (3.66,0.7672) (3.72,0.7465) (3.78,0.7258) (3.84,0.7051) (3.9,0.6844) (3.96,0.6637) (4.02,0.643) (4.08,0.6223) (4.14,0.6016) (4.2,0.5809) (4.26,0.5602) (4.32,0.5395) (4.38,0.5188) (4.44,0.4981) (4.5,0.4773) (4.56,0.4566) (4.62,0.4359) (4.68,0.4152) (4.74,0.3945) (4.8,0.3738) (4.86,0.3531) (4.92,0.3324) (4.98,0.3117) (5.04,0.291) (5.1,0.2703) (5.16,0.2496) (5.22,0.2289) (5.28,0.2082) (5.34,0.1875) (5.4,0.1668) (5.46,0.1461) (5.52,0.1254) (5.58,0.1047) (5.64,0.084) (5.7,0.0633) (5.76,0.0426) (5.82,0.0219) (5.88,0.0012) (5.94,0) (6,0) (6.06,0) (6.12,0) (6.18,0) (6.24,0) (6.3,0) (6.36,0) (6.42,0) (6.48,0) (6.54,0) (6.6,0) (6.66,0) (6.72,0) (6.78,0) (6.84,0) (6.9,0) (6.96,0) (7.02,0) (7.08,0) (7.14,0) (7.2,0) (7.26,0) (7.32,0) (7.38,0) (7.44,0) (7.5,0) (7.56,0) (7.62,0) (7.68,0) (7.74,0) (7.8,0) (7.86,0) (7.92,0) (7.98,0) (8.04,0) (8.1,0) (8.16,0) (8.22,0) (8.28,0) (8.34,0) (8.4,0) (8.46,0) (8.52,0) (8.58,0) (8.64,0) (8.7,0) (8.76,0) (8.82,0) (8.88,0) (8.94,0) (9,0)};
\draw[glowgold,line width=1.1pt] (9.65,1.1165) to (10.32,1.1165);
\node[anchor=west] at (10.45,1.1165) {$N=8$};
\draw[sea,line width=1.1pt] plot coordinates {(0,2.03) (0.06,2.0007) (0.12,1.9714) (0.18,1.9422) (0.24,1.9129) (0.3,1.8836) (0.36,1.8543) (0.42,1.8251) (0.48,1.7958) (0.54,1.7665) (0.6,1.7372) (0.66,1.708) (0.72,1.6787) (0.78,1.6494) (0.84,1.6201) (0.9,1.5908) (0.96,1.5616) (1.02,1.5323) (1.08,1.503) (1.14,1.4737) (1.2,1.4445) (1.26,1.4152) (1.32,1.3859) (1.38,1.3566) (1.44,1.3274) (1.5,1.2981) (1.56,1.2688) (1.62,1.2395) (1.68,1.2102) (1.74,1.181) (1.8,1.1517) (1.86,1.1224) (1.92,1.0931) (1.98,1.0639) (2.04,1.0346) (2.1,1.0053) (2.16,0.976) (2.22,0.9467) (2.28,0.9175) (2.34,0.8882) (2.4,0.8589) (2.46,0.8296) (2.52,0.8004) (2.58,0.7711) (2.64,0.7418) (2.7,0.7125) (2.76,0.6833) (2.82,0.654) (2.88,0.6247) (2.94,0.5954) (3,0.5661) (3.06,0.5369) (3.12,0.5076) (3.18,0.4783) (3.24,0.449) (3.3,0.4198) (3.36,0.3905) (3.42,0.3612) (3.48,0.3319) (3.54,0.3027) (3.6,0.2734) (3.66,0.2441) (3.72,0.2148) (3.78,0.1855) (3.84,0.1563) (3.9,0.127) (3.96,0.0977) (4.02,0.0684) (4.08,0.0392) (4.14,0.0099) (4.2,0) (4.26,0) (4.32,0) (4.38,0) (4.44,0) (4.5,0) (4.56,0) (4.62,0) (4.68,0) (4.74,0) (4.8,0) (4.86,0) (4.92,0) (4.98,0) (5.04,0) (5.1,0) (5.16,0) (5.22,0) (5.28,0) (5.34,0) (5.4,0) (5.46,0) (5.52,0) (5.58,0) (5.64,0) (5.7,0) (5.76,0) (5.82,0) (5.88,0) (5.94,0) (6,0) (6.06,0) (6.12,0) (6.18,0) (6.24,0) (6.3,0) (6.36,0) (6.42,0) (6.48,0) (6.54,0) (6.6,0) (6.66,0) (6.72,0) (6.78,0) (6.84,0) (6.9,0) (6.96,0) (7.02,0) (7.08,0) (7.14,0) (7.2,0) (7.26,0) (7.32,0) (7.38,0) (7.44,0) (7.5,0) (7.56,0) (7.62,0) (7.68,0) (7.74,0) (7.8,0) (7.86,0) (7.92,0) (7.98,0) (8.04,0) (8.1,0) (8.16,0) (8.22,0) (8.28,0) (8.34,0) (8.4,0) (8.46,0) (8.52,0) (8.58,0) (8.64,0) (8.7,0) (8.76,0) (8.82,0) (8.88,0) (8.94,0) (9,0)};
\draw[sea,line width=1.1pt] (9.65,0.5765) to (10.32,0.5765);
\node[anchor=west] at (10.45,0.5765) {$N=16$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 27.}} Guaranteed fraction of the optimal gain at times $2,3$ for a complex star. The curves show the lower bounds, truncated at zero.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\section{Roots of unity and stability}

For the independence of rows in Theorem~\ref{A} and of the columns associated to edges in Theorem~\ref{C}, the Lindemann-Weierstrass theorem \cite{LW} separates the exponentials in a determinant. For finitely many integer times one can also choose diagonal unitaries of finite order. All phases then belong to one finite group of roots of unity.

A phase setting has two distinct costs. We must be able to set the phases with the available controls, and we must be able to distinguish the resulting readings in the presence of errors. A determinant can be nonzero and still be too small to serve the second purpose.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Phases of finite order]\label{cyc}
Use the same Walsh matrix at all times. Take distinct positive integer times at most $M$, requiring that each nonzero difference determine its ordered pair of times whenever this hypothesis is needed. Put
$$B=2(N-1)M+1,\quad p>B^N\ \text{prime},\qquad D_t'=\operatorname{Diag}(\zeta_p^{\,t B^j})_{0\le j<N}, \qquad \zeta_p=e^{2\pi i/p}$$
Replacing $D_t$ by $D_t'=(D_1')^t$ preserves the rank conclusions of Theorems~\ref{A}, \ref{B} and \ref{C} and Corollary~\ref{D}.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Remove the common normalization factors and use separate columns for $C_{ij}$ and $C_{ji}$ on complex edges as in Section~\ref{forest}. Each determinant is a Laurent polynomial with integer coefficients in the diagonal entries of $D_1$. For each desired rank there is a minor of that size which is nonzero as a formal polynomial, since the original phases make it nonzero. Its exponents in each variable lie between $-(N-1)M$ and $(N-1)M$.

Indeed in a minor of the amplitude measurements each index occurs at most once. At a given vertex a real edge contributes at most $M$ in absolute value. If both columns of a complex edge occur, their exponents contribute a difference of times, again bounded by $M$. A vertex meets at most $N-1$ edges. In a minor for one shift of a complete setting, each vertex contributes at most one positive and one negative occurrence in the directed case, and at most one occurrence in the real case.

Multiply by a monomial so all exponents lie in $\{0,\ldots,B-1\}$. Substituting $X^{B^j}$ for the $j$th variable separates monomials by uniqueness of base-$B$ expansion. The resulting nonzero integer polynomial has degree at most $B^N-1<p-1$. It cannot vanish at $\zeta_p$, whose minimal polynomial has degree $p-1$ by Eisenstein after translating $1+X+\ldots+X^{p-1}$ by one. This proves all required lower bounds on rank. The upper bounds are independent of the phases.
\end{proof}

Proposition~\ref{cyc} can require a large prime. For a smaller example take $N=4$, times $1,2,4$ and phases $\zeta_{17}^{\,t a_j}$ with $a=(0,1,4,11)$ in binary index order. The exact test in \texttt{check\_VIII.py} verifies that all $495$ choices of $4$ rows of the $3$ matrices $F\operatorname{Diag}(\zeta_{17}^{\,t a_j})$ give rank $4$.

For each of the following forests we can retain any subset of the $12$ readings. The same program checks the kernel dimension in Theorem~\ref{C} for all $2^{12}=4096$ choices.
$$\begin{array}{|c|r|r|}\hline
\text{Edges} & \text{Insufficient subsets} & \text{Sharp threshold}\\
 \hline
01^1,02^1,03^1 &79&3\\
01^2,02^2,03^2 &1694&7\\
01^2,23^1 &721&9\\
01^1,12^2,23^1 &694&7\\
\hline
\end{array}$$
Here $ij^k$ denotes the pair $\{i,j\}$ with $k$ real parameters. The last column gives the least number of readings ensuring recovery for every subset of that size. In the final row the colors are $1,3,1$ in binary index order. Adjoining zero to $\{1,3\}$ does not give a subgroup, since $1+3=2$ in these coordinates. We therefore use Theorem~\ref{C} directly. The program \texttt{vectors.py} recovers the $4$ counts of insufficient subsets and the thresholds from the character ranks alone.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!27,fill=white] (0,1.3) circle (1.06);
\filldraw[black!48] (1.06,1.3) circle (0.042);
\filldraw[black!48] (0.9884,1.6829) circle (0.042);
\filldraw[black!48] (0.7833,2.0141) circle (0.042);
\filldraw[black!48] (0.4725,2.2489) circle (0.042);
\filldraw[black!48] (0.0978,2.3555) circle (0.042);
\filldraw[black!48] (-0.2901,2.3195) circle (0.042);
\filldraw[black!48] (-0.6388,2.1459) circle (0.042);
\filldraw[black!48] (-0.9012,1.858) circle (0.042);
\filldraw[black!48] (-1.042,1.4948) circle (0.042);
\filldraw[black!48] (-1.042,1.1052) circle (0.042);
\filldraw[black!48] (-0.9012,0.742) circle (0.042);
\filldraw[black!48] (-0.6388,0.4541) circle (0.042);
\filldraw[black!48] (-0.2901,0.2805) circle (0.042);
\filldraw[black!48] (0.0978,0.2445) circle (0.042);
\filldraw[black!48] (0.4725,0.3511) circle (0.042);
\filldraw[black!48] (0.7833,0.5859) circle (0.042);
\filldraw[black!48] (0.9884,0.9171) circle (0.042);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.3) to (1.06,1.3);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1.3) to (0.9884,1.6829);
\draw[sea,line width=1.1pt,->,>=stealth] (0,1.3) to (0.0978,2.3555);
\draw[violetink,line width=1.1pt,->,>=stealth] (0,1.3) to (-0.6388,0.4541);
\node[] at (0,-0.15) {$t=1$};
\filldraw[draw=black!27,fill=white] (4.55,1.3) circle (1.06);
\filldraw[black!48] (5.61,1.3) circle (0.042);
\filldraw[black!48] (5.5384,1.6829) circle (0.042);
\filldraw[black!48] (5.3333,2.0141) circle (0.042);
\filldraw[black!48] (5.0225,2.2489) circle (0.042);
\filldraw[black!48] (4.6478,2.3555) circle (0.042);
\filldraw[black!48] (4.2599,2.3195) circle (0.042);
\filldraw[black!48] (3.9112,2.1459) circle (0.042);
\filldraw[black!48] (3.6488,1.858) circle (0.042);
\filldraw[black!48] (3.508,1.4948) circle (0.042);
\filldraw[black!48] (3.508,1.1052) circle (0.042);
\filldraw[black!48] (3.6488,0.742) circle (0.042);
\filldraw[black!48] (3.9112,0.4541) circle (0.042);
\filldraw[black!48] (4.2599,0.2805) circle (0.042);
\filldraw[black!48] (4.6478,0.2445) circle (0.042);
\filldraw[black!48] (5.0225,0.3511) circle (0.042);
\filldraw[black!48] (5.3333,0.5859) circle (0.042);
\filldraw[black!48] (5.5384,0.9171) circle (0.042);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.55,1.3) to (5.61,1.3);
\draw[glowgold,line width=1.1pt,->,>=stealth] (4.55,1.3) to (5.3333,2.0141);
\draw[sea,line width=1.1pt,->,>=stealth] (4.55,1.3) to (3.508,1.4948);
\draw[violetink,line width=1.1pt,->,>=stealth] (4.55,1.3) to (4.2599,2.3195);
\node[] at (4.55,-0.15) {$t=2$};
\filldraw[draw=black!27,fill=white] (9.1,1.3) circle (1.06);
\filldraw[black!48] (10.16,1.3) circle (0.042);
\filldraw[black!48] (10.0884,1.6829) circle (0.042);
\filldraw[black!48] (9.8833,2.0141) circle (0.042);
\filldraw[black!48] (9.5725,2.2489) circle (0.042);
\filldraw[black!48] (9.1978,2.3555) circle (0.042);
\filldraw[black!48] (8.8099,2.3195) circle (0.042);
\filldraw[black!48] (8.4612,2.1459) circle (0.042);
\filldraw[black!48] (8.1988,1.858) circle (0.042);
\filldraw[black!48] (8.058,1.4948) circle (0.042);
\filldraw[black!48] (8.058,1.1052) circle (0.042);
\filldraw[black!48] (8.1988,0.742) circle (0.042);
\filldraw[black!48] (8.4612,0.4541) circle (0.042);
\filldraw[black!48] (8.8099,0.2805) circle (0.042);
\filldraw[black!48] (9.1978,0.2445) circle (0.042);
\filldraw[black!48] (9.5725,0.3511) circle (0.042);
\filldraw[black!48] (9.8833,0.5859) circle (0.042);
\filldraw[black!48] (10.0884,0.9171) circle (0.042);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.1,1.3) to (10.16,1.3);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.1,1.3) to (9.1978,2.3555);
\draw[sea,line width=1.1pt,->,>=stealth] (9.1,1.3) to (10.0884,0.9171);
\draw[violetink,line width=1.1pt,->,>=stealth] (9.1,1.3) to (8.1988,0.742);
\node[] at (9.1,-0.15) {$t=4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 28.}} Phases on the $17$th roots of unity. Blue, gold, green and violet correspond to sites $0,1,2,3$ in the same order for all masks.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Linear independence alone gives no uniform control of the inverse. For instance, for a real star with $N\ge4$, keep the same detector at $N-1$ distinct rational times and let these times converge to one positive time. All rows coincide in the limit. The smallest singular value tends to zero although the matrices remain invertible before the limit.

The same problem occurs at integer times for the original frequencies. By compactness of the torus of diagonal unitaries, a subsequence of the integer powers of $D_1$ converges. Taking successive disjoint groups of $N-1$ terms of this subsequence gives a limiting matrix of rank at most one.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.51) to (9,0.51);
\node[anchor=east] at (-0.025,0.51) {$0.25$};
\draw[black!17] (0,1.02) to (9,1.02);
\node[anchor=east] at (-0.025,1.02) {$0.5$};
\draw[black!17] (0,1.53) to (9,1.53);
\node[anchor=east] at (-0.025,1.53) {$0.75$};
\draw[black!17] (0,2.04) to (9,2.04);
\node[anchor=east] at (-0.025,2.04) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$0.25$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$0.5$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$0.75$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$1$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.04);
\node[anchor=west] at (9.02,0) {$s$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.09,0.0046) (0.18,0.0093) (0.27,0.0142) (0.36,0.0191) (0.45,0.0241) (0.54,0.0292) (0.63,0.0344) (0.72,0.0397) (0.81,0.0451) (0.9,0.0506) (0.99,0.0562) (1.08,0.0618) (1.17,0.0676) (1.26,0.0735) (1.35,0.0794) (1.44,0.0855) (1.53,0.0917) (1.62,0.0979) (1.71,0.1042) (1.8,0.1107) (1.89,0.1172) (1.98,0.1238) (2.07,0.1306) (2.16,0.1374) (2.25,0.1443) (2.34,0.1513) (2.43,0.1584) (2.52,0.1655) (2.61,0.1728) (2.7,0.1802) (2.79,0.1876) (2.88,0.1951) (2.97,0.2028) (3.06,0.2105) (3.15,0.2183) (3.24,0.2262) (3.33,0.2341) (3.42,0.2422) (3.51,0.2503) (3.6,0.2586) (3.69,0.2669) (3.78,0.2752) (3.87,0.2837) (3.96,0.2922) (4.05,0.3009) (4.14,0.3096) (4.23,0.3183) (4.32,0.3272) (4.41,0.3361) (4.5,0.3451) (4.59,0.3542) (4.68,0.3633) (4.77,0.3725) (4.86,0.3818) (4.95,0.3911) (5.04,0.4005) (5.13,0.41) (5.22,0.4195) (5.31,0.4291) (5.4,0.4388) (5.49,0.4485) (5.58,0.4582) (5.67,0.468) (5.76,0.4779) (5.85,0.4878) (5.94,0.4978) (6.03,0.5078) (6.12,0.5179) (6.21,0.528) (6.3,0.5381) (6.39,0.5483) (6.48,0.5586) (6.57,0.5688) (6.66,0.5791) (6.75,0.5894) (6.84,0.5998) (6.93,0.6102) (7.02,0.6206) (7.11,0.6311) (7.2,0.6415) (7.29,0.652) (7.38,0.6625) (7.47,0.6731) (7.56,0.6836) (7.65,0.6942) (7.74,0.7047) (7.83,0.7153) (7.92,0.7259) (8.01,0.7365) (8.1,0.7471) (8.19,0.7577) (8.28,0.7683) (8.37,0.7788) (8.46,0.7894) (8.55,0.8) (8.64,0.8106) (8.73,0.8211) (8.82,0.8316) (8.91,0.8422) (9,0.8527)};
\draw[glowblue,line width=1.1pt] (9.65,1.392) to (10.32,1.392);
\node[anchor=west] at (10.45,1.392) {$\sigma_2$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0) (0.09,0) (0.18,0.0002) (0.27,0.0004) (0.36,0.0008) (0.45,0.0012) (0.54,0.0018) (0.63,0.0025) (0.72,0.0034) (0.81,0.0043) (0.9,0.0055) (0.99,0.0067) (1.08,0.0082) (1.17,0.0097) (1.26,0.0115) (1.35,0.0134) (1.44,0.0156) (1.53,0.0179) (1.62,0.0204) (1.71,0.0231) (1.8,0.026) (1.89,0.0292) (1.98,0.0325) (2.07,0.0361) (2.16,0.04) (2.25,0.0441) (2.34,0.0485) (2.43,0.0531) (2.52,0.058) (2.61,0.0632) (2.7,0.0687) (2.79,0.0745) (2.88,0.0806) (2.97,0.087) (3.06,0.0938) (3.15,0.1009) (3.24,0.1083) (3.33,0.1161) (3.42,0.1243) (3.51,0.1328) (3.6,0.1418) (3.69,0.1511) (3.78,0.1608) (3.87,0.171) (3.96,0.1816) (4.05,0.1926) (4.14,0.2041) (4.23,0.216) (4.32,0.2284) (4.41,0.2414) (4.5,0.2548) (4.59,0.2687) (4.68,0.2831) (4.77,0.2981) (4.86,0.3136) (4.95,0.3296) (5.04,0.3463) (5.13,0.3635) (5.22,0.3813) (5.31,0.3997) (5.4,0.4188) (5.49,0.4385) (5.58,0.4588) (5.67,0.4798) (5.76,0.5015) (5.85,0.5239) (5.94,0.5469) (6.03,0.5708) (6.12,0.5953) (6.21,0.6206) (6.3,0.6467) (6.39,0.6735) (6.48,0.7012) (6.57,0.7296) (6.66,0.7589) (6.75,0.7891) (6.84,0.8201) (6.93,0.852) (7.02,0.8848) (7.11,0.9185) (7.2,0.9532) (7.29,0.9888) (7.38,1.0254) (7.47,1.063) (7.56,1.1016) (7.65,1.1412) (7.74,1.1819) (7.83,1.2236) (7.92,1.2665) (8.01,1.3104) (8.1,1.3555) (8.19,1.4017) (8.28,1.4491) (8.37,1.4977) (8.46,1.5475) (8.55,1.5986) (8.64,1.6509) (8.73,1.7045) (8.82,1.7594) (8.91,1.8156) (9,1.8732)};
\draw[glowgold,line width=1.1pt] (9.65,0.852) to (10.32,0.852);
\node[anchor=west] at (10.45,0.852) {$100\sigma_3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 29.}} Smaller singular values of the real star at $N=4$ with $\lambda_j=2^{j/4}$. We retain detector $0$ at times $1,1+s,1+2s$. Even magnified $100$ times, the weakest direction is hard to see near $s=0$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

How many settings suffice if we want a uniform bound on the inverse? Fickus and Mixon \cite{FM} study the condition numbers of frames after arbitrary erasures. Salanevich and Strachan \cite{SS} obtain bounds uniform in the erased set for unions of mutually unbiased bases and for Gabor frames. Here the readings come in orthonormal bases, and a single mask controls all the rows in a basis. For intensities, \cite{HM2} gives bounds under individual losses with a number of settings proportional to the real dimension of the model, for a fixed alphabet and a fixed margin below the critical loss fraction. This dimension is $N(N-1)$ for the full off-diagonal problem. We can work with far fewer masks when the surviving settings are complete.

Take $N\ge2$ and $L$ settings. We now choose the entries $z_{tj}$ of $D_t$ independently, uniformly on the circle or uniformly among the $Q$th roots of unity. Thus the masks need no longer be powers of a single mask.

For a single input $v$ the intensities have the form
$$|(FD_tv)_x|^2=(FD_tvv^*D_t^*F^*)_{xx}$$
and are known as coded diffraction patterns. For a fixed signal, Cand\`es, Li and Soltanolkotabi \cite{CLS} use PhaseLift to recover $vv^*$ from $O(\log^4 N)$ complete random patterns. Gross, Krahmer and Kueng \cite{GKK} obtain $O(\log^2 N)$ in odd dimension with known norm. The modulations in these results can also change the amplitudes. We use only phases. After subtracting the trace contribution we ask for a linear estimate valid for every covariance on the prescribed off-diagonal support, even if some entire patterns are lost.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!28,fill=white] (0,1) circle (0.76);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1) to (0.76,1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1) to (-0.76,1);
\filldraw[draw=black!28,fill=white] (2.01,1) circle (0.76);
\draw[glowgold,line width=1.1pt,->,>=stealth] (2.01,1) to (2.77,1);
\node[] at (1.01,-0.21) {$Q=2$};
\filldraw[draw=black!28,fill=white] (4.6,1) circle (0.76);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.6,1) to (5.36,1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.6,1) to (4.22,1.6582);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.6,1) to (4.22,0.3418);
\filldraw[draw=black!28,fill=white] (6.61,1) circle (0.76);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.61,1) to (7.37,1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.61,1) to (6.23,1.6582);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.61,1) to (6.23,0.3418);
\node[] at (5.61,-0.21) {$Q=3$};
\filldraw[draw=black!28,fill=white] (9.2,1) circle (0.76);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.2,1) to (9.96,1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.2,1) to (9.2,1.76);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.2,1) to (8.44,1);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.2,1) to (9.2,0.24);
\filldraw[draw=black!28,fill=white] (11.21,1) circle (0.76);
\draw[glowgold,line width=1.1pt,->,>=stealth] (11.21,1) to (11.97,1);
\draw[glowgold,line width=1.1pt,->,>=stealth] (11.21,1) to (10.45,1);
\node[] at (10.21,-0.21) {$Q=4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 30.}} The possible phases $z$ in blue and their squares in gold. For $Q=2$ the square is fixed. For $Q=3,4$ its mean vanishes, allowing the two orientations of a complex bond to be distinguished.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Loss of whole settings]\label{whole}
Use the normalized Fourier matrix $F$ of a finite abelian group of order $N$, with $Q\ge3$ in the finite case. For a prescribed set $\mathcal E$ of unknown positions as in Section~\ref{blocks}, put
$$M=\max_{s\ne0}m_s,\qquad r=\#\{s\ne0\mid m_s>0\}$$
Assume $r>0$. There are absolute constants $K,c,\delta>0$ such that for $L\ge K(M+\log(2r))$, with probability at least $1-e^{-cL}$ we have
$$\frac{L}{2N}\|C\|_F^2\le\sum_{t\in S}\|y_t\|_2^2\le\frac{5L}{4N}\|C\|_F^2$$
for every $C=C^*$ supported on $\mathcal E$ and every set $S$ of at least $(1-\delta)L$ settings. Here $y_t$ is the diagonal of $FD_t C D_t^* F^*$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $J_s=\{j\mid (j,j+s)\in\mathcal E\}$. By the Fourier calculation in Theorem~\ref{B} and Parseval's identity we have
$$\|y_t\|_2^2=\frac1N\sum_{s\ne0}|X_{ts}(a_s)|^2,\qquad X_{ts}(a)=\sum_{j\in J_s}z_{tj}\bar z_{t,j+s}a_j$$
where $a_s=(C_{j,j+s})_{j\in J_s}$. Fix an active shift $s$ and a unit vector $a\in\mathbb C^{J_s}$. The phase products in the sum are orthogonal. Indeed $E(z_{tj})=0$ handles pairs of different edges, and $E(z_{tj}^2)=0$ handles the opposite orientations of one edge when $2s=0$. Thus $E|X_{ts}(a)|^2=1$.

The arrows $j\to j+s$ lie on disjoint cycles. Even counting the $2$ arrows of a cycle of length $2$ separately, we can divide the arrows into $3$ classes with disjoint endpoints within each class. For $X=X_{ts}(a)$ this gives
$$E\exp(\operatorname{Re}(\bar w X))\le\exp(3|w|^2/2)$$
for $w\in\mathbb C$. Indeed within each class the summands are independent, and a centered real variable bounded in absolute value by $b$ has exponential mean at most $\cosh b\le e^{b^2/2}$ by convexity. Apply this with $b=3|w a_j|$ and combine the classes by H\"older's inequality. Averaging over $w$ with independent real and imaginary parts of law $\mathcal N(0,1/6)$ gives $E\exp(|X|^2/12)\le2$.

For $Z=|X|^2-1$ this implies $E e^{uZ}\le e^{K_0u^2}$ for $|u|\le1/24$ and an absolute $K_0$, by Taylor expansion and the uniform bound on $E(Z^2e^{|Z|/24})$. Independence over the settings and the exponential Markov inequality with a small fixed $|u|$ of either sign give
$$P\left(\left|\sum_{t\in S}|X_{ts}(a)|^2-\#S\right|\ge\frac{\#S}8\right)\le2e^{-c_0L}$$
for $\#S\ge L/2$ and an absolute $c_0>0$.

For each shift take a $1/4$-net on the unit sphere with at most $9^{2M}$ points, by packing disjoint balls of radius $1/8$. The number of ways to omit at most $\delta L$ settings is at most $\delta^{-\delta L}(1+\delta)^L$, by the binomial formula. Taking $\delta<1/2$ small and $K$ large makes the sum of the failure bounds over the nets, shifts and sets at most $e^{-cL}$. For the Gram matrix divided by $\#S$ minus the identity, the largest absolute quadratic form on the net is at least half the operator norm, by approximating a unit eigenvector. Hence
$$\frac34\#S\,\|a\|_2^2\le\sum_{t\in S}|X_{ts}(a)|^2\le\frac54\#S\,\|a\|_2^2$$
for all $a$. Taking $\delta\le1/3$ and summing over the shifts proves the claim.
\end{proof}

For the full model $M=N$, so the number of settings has the optimal order by Theorem~\ref{B}. On the cyclic group at $N=31$ and $L=124$, \texttt{stable.py} gives $0.2707$ for the squared least gain in units of $L/N$. A greedy search deleting $6$ settings from this sample gives $0.1956$ in the same units. Here opposite shifts give conjugate blocks up to column order, so a minimizing vector on one block can be used along with its conjugate on the other. The search gives an upper estimate for the minimum over deletions.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Settings used} & \textcolor{glowblue}{Squared gain in units of $L/N$} & \textcolor{glowblue}{Relative to full sample}\\
\hline
$124$ & $0.2707$ & $1$\\
\hline
$118$ & $0.1956$ & $0.723$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 10.}} The cyclic test at $N=31$. The second row describes one greedy deletion of $6$ entire settings.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For individual losses we return to amplitudes. Fix arbitrary normalized complex Hadamard matrices $H_t$ and put $U_t=H_tD_t$. Write $Bv$ for the list of all $NL$ coordinates of $U_tv$, so $\|Bv\|_2^2=L\|v\|_2^2$. A few large coordinates can account for much of the loss. We measure the excess over a threshold $b/\sqrt N$ by
$$f(v)=\left(\sum_{t,x}\left(|(U_tv)_x|-\frac b{\sqrt N}\right)_+^2\right)^{1/2}$$
where $b>0$. This is the distance from $Bv$ to a product of disks. The benefit of the disks is that we can add the input coordinates in groups, paying for the squared norm of each group.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=glowblue,fill=glowblue!9] (0,1.24) circle (1.07);
\draw[glowblue] (0,1.24) to (1.07,1.24);
\node[] at (0.56,0.98) {$b/\sqrt N$};
\draw[glowblue,line width=1.1pt] (0,1.24) to (-0.4715,1.5778);
\filldraw[violetink] (-0.4715,1.5778) circle (0.076);
\node[] at (0,-0.19) {Inside};
\filldraw[draw=glowblue,fill=glowblue!9] (4.5,1.24) circle (1.07);
\draw[glowblue] (4.5,1.24) to (5.57,1.24);
\node[] at (5.06,0.98) {$b/\sqrt N$};
\draw[glowblue,line width=1.1pt] (4.5,1.24) to (3.6301,1.8631);
\filldraw[violetink] (3.6301,1.8631) circle (0.076);
\node[] at (4.5,-0.19) {Boundary};
\filldraw[draw=glowblue,fill=glowblue!9] (9,1.24) circle (1.07);
\draw[glowblue] (9,1.24) to (10.07,1.24);
\node[] at (9.56,0.98) {$b/\sqrt N$};
\draw[glowblue,line width=1.1pt] (9,1.24) to (8.1301,1.8631);
\draw[glowgold,line width=2.1pt] (8.1301,1.8631) to (7.5204,2.2998);
\filldraw[violetink] (7.5204,2.2998) circle (0.076);
\node[] at (9,-0.19) {Outside};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 31.}} Contribution of one detector to $f(v)$. Only the part in gold extends beyond the disk and contributes to the sum of squares.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{disks}
Suppose $Q\ge2$ in the finite case. Let $u,w$ have disjoint supports and norms at most $1$. Fix the mask entries on the support of $u$. Then
$$E\big(f(u+w)^2\mid D_t\text{ on the support of }u\big)\le f(u)^2+\frac{16L}{b^2}\|w\|_2^2$$
where the expectation averages the remaining entries at all settings.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
At one output coordinate write $a=(Bu)_{tx}$ and $Y=(Bw)_{tx}$. By flatness and independence,
$$E(Y)=0,\qquad E|Y|^2=\sigma^2=\frac{\|w\|_2^2}N,\qquad E|Y|^4\le3\sigma^4$$
since only indices occurring at least twice contribute to the fourth moment, with at most $3$ pairings. When $|a|\ge b/(2\sqrt N)$, estimate the new squared distance using the point of the disk nearest to $a$. Its expected increase is at most $\sigma^2$. There are at most $4NL/b^2$ such coordinates by the norm identity for $Bu$.

At all other coordinates the squared distance vanishes for $|Y|\le b/(2\sqrt N)$ and is at most $|Y|^2$ otherwise. Its mean is therefore at most $4N E|Y|^4/b^2\le12\sigma^2/b^2$. Adding the bounds gives the assertion.
\end{proof}

This estimate concerns a fixed pair of inputs. To make it uniform, the useful observation is that the sensitivity to the new phases depends only on the largest new coefficient.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Loss of individual coordinates]\label{scalar}
There is an absolute $K$ such that for $L\ge K\log^2(2N)$, with $Q\ge2$ in the finite case, the following holds with probability at least $1-1/N^2$. After any deletion of at most $\eta NL$ coordinates, with $\eta=1/65536$, the remaining map satisfies
$$\frac78L\|v\|_2^2\le\|B_Rv\|_2^2\le L\|v\|_2^2$$
for every $v\in\mathbb C^N$. In particular the least squares inverse has norm at most $\sqrt{8/(7L)}$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
With $u,w$ as in Lemma~\ref{disks}, condition on the phases belonging to $u$. As a function of the new mask entries, $f(u+w)$ is convex and Lipschitz with constant $\|w\|_\infty$. Indeed distance to a convex set is convex and $1$-Lipschitz. For changes $\Delta z_{tj}$ on these sites the difference of the outputs satisfies
$$\|\Delta B w\|_2^2=\sum_{t,j}|\Delta z_{tj}|^2|w_j|^2$$
by unitarity at each setting. Writing $P_u,E_u$ for conditional probability and expectation, Talagrand's convex concentration inequality for independent variables in the unit disk, as in Ledoux \cite{Led}, gives
$$P_u\left(f(u+w)>E_u(f(u+w))+s\|w\|_\infty\right)\le K_1e^{-c_1s^2}$$
for $s>0$ and absolute constants $K_1,c_1>0$. We may replace this mean by the square root of the bound in Lemma~\ref{disks}. The resulting failure estimate holds also after averaging over the earlier phases.

Round the real and imaginary parts of a unit vector toward zero to multiples of $1/(64\sqrt N)$. The resulting vector $v'$ has norm at most $1$ and the error has norm at most $1/32$. In decreasing order of modulus split $v'$ into successive blocks $w_q$ of lengths $m=2^q$, starting at $q=0$ and shortening the last block as needed. Put $u_q=\sum_{i<q}w_i$. For a given $m$ the pair $(u_q,w_q)$ involves fewer than $2m$ coordinates with at most $K_2N$ choices of each complex value. Thus there are at most $(K_3N^2)^{2m}$ pairs, counting the sites as well.

Use $s=K_4\sqrt{m\log(2N)}$ in the concentration bound. Taking $K_4$ large makes the sum of the failure bounds at this length at most $(2N)^{-4m}$. Summing over the lengths gives failure probability less than $1/(2N^2)$. Outside this event we have simultaneously
$$f(u_q+w_q)\le\left(f(u_q)^2+\frac{16L}{b^2}\|w_q\|_2^2\right)^{1/2}+K_4\sqrt{m\log(2N)}\,\|w_q\|_\infty$$
for every block of every rounded vector.

The map $x\to\sqrt{x^2+d}$ is $1$-Lipschitz for $d\ge0$. Thus the last errors add, while the terms involving $\|w_q\|_2^2$ add under the square root. For $q>0$ each of the $m/2$ preceding entries has modulus at least $\|w_q\|_\infty$. Hence
$$\sum_q 2^{q/2}\|w_q\|_\infty\le1+\sqrt2\sum_q\|w_q\|_2\le K_5\sqrt{\log(2N)}$$
by Cauchy-Schwarz, and iteration from $f(0)=0$ gives $f(v')\le4\sqrt L/b+K_6\log(2N)$.

For any deleted set $D$ of size at most $\eta NL$, approximate $Bv'$ by a nearest point of the product of disks. Its restriction to $D$ has norm at most $b\sqrt{\eta L}$. Including the rounding error, we get
$$\|(Bv)|_D\|_2\le\sqrt L\left(\frac1{32}+\frac4b+b\sqrt\eta\right)+K_6\log(2N)$$
for every unit $v$. With $b=32$ and $K$ large the right side is at most $5\sqrt L/16$, whose square is less than $L/8$. Subtracting from the full energy proves the theorem.
\end{proof}

The fraction in the proof is conservative. On Walsh matrices with $N=256$ and $L=16$, the search in \texttt{stable.py} finds retained energy fractions of about $0.83,0.64,0.49$ after deleting $40,204,409$ coordinates from the same sample. Each search alternates between selecting the largest coordinates and a power iteration on those rows. Each trial gives an upper bound for the corresponding minimum before rounding.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[sea] (0,1.5) rectangle (7.434,1.93);
\fill[glowgold!70] (7.434,1.5) rectangle (9,1.93);
\node[anchor=east] at (-0.14,1.715) {$40$ lost};
\node[anchor=west] at (9.1,1.715) {$0.83$};
\fill[sea] (0,0.83) rectangle (5.733,1.26);
\fill[glowgold!70] (5.733,0.83) rectangle (9,1.26);
\node[anchor=east] at (-0.14,1.045) {$204$ lost};
\node[anchor=west] at (9.1,1.045) {$0.64$};
\fill[sea] (0,0.16) rectangle (4.41,0.59);
\fill[glowgold!70] (4.41,0.16) rectangle (9,0.59);
\node[anchor=east] at (-0.14,0.375) {$409$ lost};
\node[anchor=west] at (9.1,0.375) {$0.49$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 32.}} Energy carried by the surviving amplitudes in green and the deleted readings in gold. Each row comes from a separate search on the same $4096$ coordinates.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We can also use the amplitude estimate for the contrasts in Section~\ref{magnet}. For a complex table put $h_t=\sqrt N H_t$ and choose a center $a$. Write $c_j=C_{aj}$ for $j\ne a$, and take $v_a=0$, $v_j=\bar c_j$ elsewhere. Half the change in intensity on reversing the sign at $a$, with the original reading taken first, is
$$d_t(x)=\frac2{\sqrt N}\operatorname{Re}\left(\overline{h_t(x,a)z_{ta}}\,(U_tv)_x\right)$$
since only the cross terms at $a$ survive. This formula allows $H_t$ to vary with $t$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Stars]
Under the assumptions of Theorem~\ref{scalar}, with $K$ sufficiently large and $Q\ge3$ in the finite case, the same masks work with probability at least $1-1/N^2$ for every choice of center. For a real or complex star, after any deletion of at most $\eta NL$ contrasts, the least singular value from the real coordinates of the entries $c_j$ to the retained contrasts is at least $\sqrt{L/(2N)}$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Omit the factor $2/\sqrt N$ and denote by $P_t$ the real Gram matrix of the map at one setting, on the $2(N-1)$ real coordinates of a complex star. Then $0\le P_t\le I$ by unitarity. The phase at $a$ is independent of $U_tv$ since $v_a=0$. Averaging over this phase alone gives $E(P_t)=I/2$ since $E(z_{ta}^2)=0$.

The matrices $W_t=2P_t-I$ are independent centered self-adjoint contractions. In the expansion of the expected trace of $(\sum_t W_t)^{2p}$ every word with an index occurring just once vanishes by conditioning. The other words have at most $p$ distinct indices, so there are at most $L^pp^{2p}$ of them, by listing $p$ labels with repetitions allowed and choosing one for each position. Each trace has absolute value at most $2N$. Thus
$$P\left(\left\|\sum_t W_t\right\|\ge L/2\right)\le 2N\left(\frac{4p^2}L\right)^p$$
by bounding the largest absolute eigenvalue to the power $2p$ by the trace. With $p=\lceil4\log(2N)\rceil$ and $K$ large, summing over all centers gives failure probability at most $1/(2N^2)$.

We now have $\sum_t P_t\ge LI/4$. The lost squared norm before restoring the factor is at most the lost amplitude energy, bounded by $L\|c\|_2^2/8$ on the event in the proof of Theorem~\ref{scalar}. Restoring the factor gives the asserted lower bound, also on restriction to real entries.
\end{proof}

The choice of center requires its own sign reversal. At $N=256$ and $L=16$, \texttt{star.py} gives a least singular value of about $0.93$ in units of $\sqrt{L/N}$ for the complex star on the Walsh table. Alternating between the weakest direction and deletion of the $81$ largest contrasts in absolute value gives about $0.83$ in the same units, again a search result.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Complex star} & \textcolor{glowblue}{Contrasts} & \textcolor{glowblue}{Least gain in units of $\sqrt{L/N}$}\\
\hline
All & $4096$ & $0.93$\\
\hline
After search & $4015$ & $0.83$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 11.}} One center on the Walsh table of order $256$. The values measure sensitivity to a change in the bond vector.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

How short can a family with a fixed loss fraction be? For Walsh matrices a small affine subspace on which all masks are nearly constant gives an obstruction even for unrestricted phases.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Fix $0<\alpha,\gamma<1$. Suppose $H_t=F_{\mathbb F_2^d}/\sqrt N$ at every setting, with $N=2^d$. If the $L$ masked bases satisfy $\|B_Rv\|_2^2\ge\gamma L\|v\|_2^2$ for all $v$ after every deletion of at most $\alpha NL$ coordinates, then $L\ge c_{\alpha,\gamma}\log N$ for a constant $c_{\alpha,\gamma}>0$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Choose an integer $r$ with $2^{-r}\le\alpha$ and divide the circle into $J$ arcs of length less than $\sqrt\gamma$. At least a fraction $J^{-L}$ of the sites have the same list of arcs across the masks. Denote this set by $A$ and its density by $\rho$.

For independent uniform binary vectors $x,h_1,\ldots,h_r$, the probability that all $x+\sum_{i\in I}h_i$, with $I\subset\{1,\ldots,r\}$, belong to $A$ is at least $\rho^{2^r}$. Indeed after fixing the first $r-1$ directions the starting points $x,x+h_r$ are independent and uniform. The conditional probability is the square of the corresponding density for $r-1$ directions, so induction follows by Jensen's inequality. Dependence of the directions has probability at most $(2^r-1)/N$, by testing all nonempty sums.

If $J^{-L2^r}>2^r/N$, the set $A$ therefore contains a translate of a subspace $V$ of dimension $r$. Take the normalized indicator of this translate as input. Its Walsh transform is supported on $V^\perp$, of size $N/2^r$. Each masked input is within $\sqrt\gamma$ of a constant phase times the original input. Deleting $V^\perp$ at each setting leaves squared norm strictly below $\gamma L$, a contradiction. Thus $L2^r\log J\ge\log N-r\log 2$, which proves the bound since $L\ge1$.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-2.52,0) rectangle (-1.9121,0.6658);
\fill[glowblue] (-1.89,0) rectangle (-1.2821,0.6658);
\fill[glowblue] (-1.26,0) rectangle (-0.6521,0.6658);
\fill[glowblue] (-0.63,0) rectangle (-0.022,0.6658);
\fill[black!9] (0,0) rectangle (0.6079,0.6658);
\fill[black!9] (0.63,0) rectangle (1.2379,0.6658);
\fill[black!9] (1.26,0) rectangle (1.868,0.6658);
\fill[black!9] (1.89,0) rectangle (2.498,0.6658);
\node[] at (0,-0.35) {Input support};
\fill[sea] (4.33,0) rectangle (4.9379,0.6658);
\fill[black!9] (4.96,0) rectangle (5.5679,0.6658);
\fill[black!9] (5.59,0) rectangle (6.1979,0.6658);
\fill[black!9] (6.22,0) rectangle (6.828,0.6658);
\fill[sea] (6.85,0) rectangle (7.4579,0.6658);
\fill[black!9] (7.48,0) rectangle (8.088,0.6658);
\fill[black!9] (8.11,0) rectangle (8.718,0.6658);
\fill[black!9] (8.74,0) rectangle (9.348,0.6658);
\node[] at (6.85,-0.35) {Mode support};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 33.}} At order $8$ an input constant on the first $4$ sites and zero elsewhere has Walsh support $\{0,4\}$. With masks constant there, losing the same $2$ channels each time hides this input.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The lower bound already uses the same deleted detectors in every setting. For a finite alphabet one can obtain an obstruction even to exact recovery. Suppose the phases are $Q$th roots of unity and the readings must determine every vector after losing a fraction $2^{-r}$, where $1\le r\le d$. Then
$$Q^{(L-1)(2^r-1)}\ge\frac{N}{2^r-1}$$
Indeed absorb the first mask into the input. The lists of the other $L-1$ phases divide the sites into at most $Q^{L-1}$ classes of densities $\rho_j$. The probability that the entire affine cube in the proof lies in a single class is at least
$$\sum_j\rho_j^{2^r}\ge Q^{-(L-1)(2^r-1)}$$
by convexity. Within each class every mask is constant. Thus a cube with independent directions would give a nonzero vector with zero retained data. Comparing with the probability of dependent directions gives the inequality. In particular at half loss we need $Q^{L-1}\ge N$, since in this case even $2$ sites with identical lists are forbidden.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{question}
Can we replace $\log^2(2N)$ by $\log(2N)$ in Theorem~\ref{scalar}, allowing a change of the absolute constants?
\end{question}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For the Walsh table, a positive answer even for independent sign masks would determine the order of the minimum number of settings.

A logarithmic count also occurs in phase retrieval. Huang and Li \cite{CDP} obtain recovery by PhaseLift with high probability from $O(\log N)$ random masks for a signal fixed in advance. Here we measure the amplitudes themselves, and the same masks must work for all vectors and all allowed deletions of individual readings.

\section{Intensities in prime dimension}\label{sep}

We now allow every off-diagonal entry of a self-adjoint matrix $C$ to vary. We use the individual intensities themselves. Each such intensity is a diagonal entry of $U_t C U_t^*$ in the notation of Proposition~\ref{projections}. The unknown entries have indices $(i,j)$ with $i\ne j$. If the phases at the sites are $\theta_j$, the phase difference attached to $(i,j)$ is $\theta_i-\theta_j$. These differences sum to zero around every cycle. Thus the independence of the differences on a forest no longer holds.

For instance, take three sites with angles $0,\pi/2,\pi$. The oriented differences around the triangle are $-\pi/2,-\pi/2,\pi$. Turning one spin changes two differences at once. The unknown correlations on the three sides can nevertheless be independent parameters. We must separate them with controls obeying this constraint.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.15pt] (0,2.51) to (1.0046,0.77);
\draw[glowblue,line width=1.15pt] (1.0046,0.77) to (-1.0046,0.77);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (0,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (1.0046,0.77) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (-1.0046,0.77) {$2$};
\node[] at (0,-0.38) {Independent differences};
\draw[glowblue,line width=1.15pt] (6.725,2.51) to (7.7296,0.77);
\draw[glowblue,line width=1.15pt] (7.7296,0.77) to (5.7204,0.77);
\draw[glowgold,line width=1.15pt] (5.7204,0.77) to (6.725,2.51);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (6.725,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (7.7296,0.77) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (5.7204,0.77) {$2$};
\node[] at (6.725,-0.38) {Forced difference};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 34.}} The last bond closes the loop. Its phase factor is the inverse product of the other $2$ along the oriented cycle.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Write $n\ge2$ for the number of sites and $L\ge1$ for the number of settings. We use algebraic times $a_t$ in place of the earlier rational times. For $0\le t<L$ and $0\le j<n$ put
$$\rho=2^{1/(nL)},\quad \lambda_j=\rho^j,\quad a_t=\rho^{nt},\quad D_t=\operatorname{Diag}\big(\exp(\mathrm{i}a_t\lambda_j)\big)_{j=0}^{n-1},\quad U_t=H_tD_t$$
Here each $H_t$ is a normalized complex Hadamard matrix with algebraic entries. All the $U_t$ are flat. If $H_t=H$ is fixed, the relative matrices $U_tU_u^*=H D_tD_u^*H^*$ are diagonal in the basis of columns of $H$, so they commute. The $U_t$ themselves need not commute.

We assume that $Tr\,C$ is known. Write $C=A+\operatorname{Diag}(\operatorname{diag} C)$, where $A$ has zero diagonal. At detector $r$ all entries of row $r$ of $U_t$ have squared modulus $1/n$, so
$$(U_t C U_t^*)_{rr}=\frac{Tr\, C}{n}+(U_t A U_t^*)_{rr}$$
Thus the unknown belongs to the real vector space $\mathcal V$ of zero-diagonal self-adjoint matrices, of dimension $d=n(n-1)$. For a family $R=(R_t)$ of retained detector sets, put $r_t=|R_t|$ and consider the real linear map
$$\Phi_R:\mathcal V\to\bigoplus_{t=0}^{L-1}\mathbb R^{R_t},\qquad \Phi_R(A)=\big((U_t A U_t^*)_{rr}\big)_{t,\ r\in R_t}$$
Write $q(R)=\operatorname{rank}_{\mathbb R}\Phi_R$. By Proposition~\ref{projections} this is the dimension of the real span of $U_t^*e_re_r^*U_t-I/n$ over the retained pairs $(t,r)$. Recovery amounts to $q(R)=d$. For each $t$ the sum of all $n$ readings of $A$ is zero, so even a complete setting gives at most $n-1$ independent linear forms. Consequently
$$q(R)\le\min\{d,c(R)\},\qquad c(R)=\sum_t\min(r_t,n-1)$$
In particular, losing just one reading of a complete setting costs no information, since the missing value is the negative sum of the others. We ask when the bound is attained.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{$t\backslash j$} & \textcolor{glowblue}{$0$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$}\\
\hline
$0$ & $0$ & $1$ & $2$ & $3$\\
\hline
$1$ & $4$ & $5$ & $6$ & $7$\\
\hline
$2$ & $8$ & $9$ & $10$ & $11$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 12.}} Exponents of $\rho$ in the products $a_t\lambda_j$ for $n=4$ and $L=3$. Each integer from $0$ through $11$ occurs once.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The complexification of $\mathcal V$ consists of all complex matrices with zero diagonal, by taking self-adjoint real and imaginary parts. The rank over $\mathbb C$ of the complexified map is $q(R)$. We can therefore work in the basis of matrix units indexed by all ordered pairs $(i,j)$ with $i\ne j$. Replacing the phases in $D_t$ by variables $Z_{tj}$ and their conjugates by inverses, the matrix of the map has entries
$$B(Z)_{(t,r),(i,j)}=H_t(r,i)\overline{H_t(r,j)}Z_{ti}Z_{tj}^{-1}$$
To prove that a minor is nonzero it suffices to find one nonzero coefficient in these variables.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Specialization of the phases]\label{laurent}
A Laurent polynomial in the $Z_{tj}$ with algebraic coefficients vanishes at $Z_{tj}=\exp(\mathrm{i}a_t\lambda_j)$ if and only if it is identically zero. In particular $q(R)$ is the largest order of a minor of $B(Z)$ having a nonzero Laurent coefficient.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The $a_t\lambda_j$ are the powers $\rho^k$ for $0\le k<nL$, linearly independent over $\mathbb Q$ by Eisenstein's criterion at $2$ applied to $X^{nL}-2$. Distinct Laurent monomials therefore give exponentials of distinct algebraic numbers. These exponentials are linearly independent over the algebraic numbers by Lindemann-Weierstrass \cite{LW}. Apply this to each minor.
\end{proof}

For any fixed finite list of spatial tables, every nonzero Laurent minor is nonzero off a proper zero set on the phase torus. This set has Haar measure zero by induction on the variables, applying the one-variable root count away from the zero set of one nonzero coefficient. Thus the same formal arguments hold simultaneously for almost every choice of phases. This also works for any fixed countable collection of prescribed subspaces of zero-diagonal self-adjoint matrices, with arbitrary bases. One can even keep the separated frequencies and times in Section~\ref{sep}, replacing the angles by $s a_t\lambda_j$. Distinct monomials then have distinct real frequencies as functions of $s$. A Vandermonde determinant of derivatives at zero proves independence of the exponentials, so the excluded values of $s$ for finitely many minors form a finite set on any compact interval.

The order of the quantifiers is necessary. Given the controls first, taking $H_t=H D_t^*$ for a fixed flat $H$ makes all implemented bases equal, and full repeated settings have rank at most $n-1$.

For the cyclic Fourier matrix, a column indexed by $(i,j)$ has a particularly simple form at each time. Apart from the phase factor and a constant, it is the Fourier column indexed by $-\ell$, with $\ell=j-i$ in $\mathbb Z_n$. In prime dimension all square Fourier minors are nonzero.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Prime dimension]\label{E}
Let $n$ be prime and $H_t=F$ with $F_{rj}=n^{-1/2}e^{2\pi\mathrm{i} rj/n}$. For every family of retained detector sets we have
$$q(R)=\min\{d,c(R)\}$$
For $L\ge n$ the smallest number of readings whose deletion can prevent recovery is $n(L-n)+2$. Equivalently, this is the minimum number of positions where the complete lists of readings of $2$ distinct matrices in $\mathcal V$ differ. For $n=4$ the rank formula can fail for the cyclic Fourier matrix whatever diagonal phases are chosen.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
First take exactly $d$ rows with $r_t\le n-1$ at every time. We want a nonzero coefficient in the determinant of $B(Z)$. Order the columns by listing, for $i=0,1,\ldots,n-1$ in turn, the pairs
$$(i,i+1),\ (i,i+2),\ \ldots,\ (i,i+n-1)$$
with addition modulo $n$. Divide this list into consecutive parts of lengths $r_t$ in order of time. A part of length zero is allowed.

Expand the determinant along the groups of rows at the different times. Each term in this Laplace expansion assigns $r_t$ columns to time $t$. After factoring out the phases, the coefficient of the term is, up to sign, a product of determinants. For our assignment the shifts $\ell$ within each part are distinct, since the shifts repeat with period $n-1$. Thus each determinant is a nonzero multiple of a Fourier minor with rows $R_t$ and columns $-\ell$. The prime Fourier minor theorem of Chebotarev, in the proof of Tao \cite{Tao}, gives its invertibility.

We must show that no other assignment gives the same monomial. Regard a pair $(i,j)$ as an arrow from $i$ to $j$. For a fixed $t$ the exponent of $Z_{ti}$ counts arrows leaving $i$ minus arrows entering $i$. The sum of the positive exponents is at most $r_t$, with equality precisely when no index occurs both as a source and as a target. In case of equality the exponents give the separate numbers of arrows leaving and entering each index.

A part with a single source is therefore determined by its exponents. A part meeting $2$ lists consists of the end of the list at $i$ and the beginning of the list at $i+1$. It omits shift $1$ at $i$ and shift $n-1$ at $i+1$, so there is no arrow between the $2$ sources. Here again the positive exponents sum to $r_t$.

Proceed by induction over the times. Once the earlier parts are fixed, this part uses every remaining arrow from $i$. Its exponent at $i$ forces all of them. After subtracting their contributions from the exponents, the targets of the arrows from $i+1$ are determined. This proves uniqueness. Permutations within one part have already been summed in the corresponding determinant. Lemma~\ref{laurent} now gives rank $d$.

If $c(R)\ge d$, select $d$ rows with at most $n-1$ per time. If $c(R)<d$, keep $\min(r_t,n-1)$ rows per time and introduce extra times with new formal variables and at most $n-1$ rows each, until there are $d$ rows. The preceding argument gives a nonzero formal determinant. The original chosen rows are therefore independent over the rational function field in their own variables, since any dependence would persist in the larger field. A minor of order $c(R)$ is nonzero, and Lemma~\ref{laurent} applies to it.

For $L\ge n$ let $e_t=n-r_t$ be the number of deleted readings at time $t$. The first deletion at a time leaves the contribution to $c(R)$ unchanged. For failure we need $c(R)<d$, or equivalently
$$\sum_t\max(e_t-1,0)\ge (L-n)(n-1)+1$$
Each summand is at most $n-1$. At least $L-n+1$ must therefore be positive, so $\sum_t e_t\ge n(L-n)+2$. Deleting $L-n$ complete settings and $2$ readings of another attains this bound. The retained lists agree precisely when the deleted positions include all those where the lists differ. For positive inputs one can add a small multiple of a nonzero difference matrix to a positive scalar identity, preserving the trace and the same set of differing positions.

Finally take $n=4$ and retain detectors $0,2$ at each of $6$ times. The Fourier factors of their $2$ rows are proportional to $1$ and $(-1)^\ell$. Their sum involves only shift $2$, with $4$ unknown entries after complexification. Their difference involves the odd shifts, with $8$ unknown entries but only $6$ equations. Thus $q(R)\le4+6=10$ although $c(R)=12$. This argument works for every choice of phases.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Retained per setting} & \textcolor{glowblue}{Readings} & \textcolor{glowblue}{Capacity} & \textcolor{glowblue}{Rank}\\
\hline
$5,5,5,5,0$ & $20$ & $16$ & $16$\\
\hline
$5,5,5,3,2$ & $20$ & $17$ & $17$\\
\hline
$4,4,4,4,4$ & $20$ & $20$ & $20$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 13.}} Prime cyclic array with $n=5$. The same number of readings can leave $4$, $3$ or no undetermined real parameters.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\section{Arbitrary Hadamard bases}

We return to $U_t=H_tD_t$, allowing the normalized complex Hadamard matrices $H_t$ with algebraic entries to vary with $t$. The finite masks in \cite{HM2} give simultaneous independence of amplitude rows and recovery from single detectors on a fixed model. We ask for these properties and recovery from almost complete settings with the same explicit evolution. We use the same diagonal matrices $D_t$ for $2$ linear problems. In one we seek a vector $x$ from some coordinates of the vectors $U_tx$. In the other we seek $A\in\mathcal V$ from some diagonal entries of the matrices $U_t A U_t^*$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Vector and matrix recovery]\label{F}
With the phases of Lemma~\ref{laurent}, the following assertions hold simultaneously whenever the indicated observations are available.
\begin{enumerate}[itemsep=1pt,parsep=0pt]
\item Choose any $n$ distinct pairs $(t,r)$. The corresponding rows of the matrices $U_t$ form a basis of $\mathbb C^n$.
\item Choose any $n$ settings and retain at least $n-1$ diagonal entries of $U_t A U_t^*$ at each. These entries determine $A$.
\item Suppose $A$ lies in a real subspace of $\mathcal V$ of dimension $b$ with a basis of matrices having algebraic entries. At each of any $b$ different settings, choose one diagonal entry of $U_t A U_t^*$. These $b$ numbers determine $A$. The same holds for any known translate of the subspace. If $L\ge b>0$ and we choose one detector per setting, the minimum number of positions where the readings of $2$ distinct matrices differ is $L-b+1$.
\end{enumerate}
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For the first assertion the assignment in the proof of Theorem~\ref{A} supplies a partition of the columns with nonzero spatial minors. Their signed product is the coefficient of the monomial recording the columns assigned at each time. The present times need not be rational. Lemma~\ref{laurent} preserves this nonzero determinant for the present phases.

For the second assertion retain $n-1$ rows at each of $n$ times. Assign a different index $i$ to each time and give it all the columns $(i,j)$ with $j\ne i$ of $B(Z)$. The exponent $n-1$ of $Z_{ti}$ forces this entire choice. After factoring out the phases, the determinant at this time is
$$\left(\prod_{r\in R_t}H_t(r,i)\right)\det\overline{H_t}[R_t,\mathbb Z_n-\{i\}]$$
up to a sign. The last determinant is a cofactor up to sign, and is nonzero since the inverse of $\overline{H_t}$ has no zero entries. Thus the product gives a nonzero coefficient. Lemma~\ref{laurent} proves the assertion.

For the third assertion fix one detector at one time and first allow the phases to vary over $\mathbb T^n$. The resulting real linear forms span the dual of the given subspace. Indeed if all these forms vanish on a matrix, the formula for $B(Z)$ gives a sum of distinct characters $Z_{ti}Z_{tj}^{-1}$ vanishing on the torus. By orthogonality each coefficient vanishes. Since all entries of $H_t$ are nonzero, every off-diagonal entry of the matrix is zero.

For the chosen $b$ detectors at different times we can therefore choose the phases successively so that each new form lies outside the span of its predecessors. The determinant in the given basis is a nonzero Laurent polynomial with algebraic coefficients. Lemma~\ref{laurent} gives independence for the prescribed $D_t$ themselves. A known translation contributes known readings which we subtract. Agreement at $b$ positions forces equality of the matrices, while imposing $b-1$ zero readings on their difference leaves a nonzero solution. This proves the last assertion.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!9] (-1.15,1.84) rectangle (-0.7061,2.2839);
\fill[glowblue] (-0.69,1.84) rectangle (-0.2461,2.2839);
\fill[glowblue] (-0.23,1.84) rectangle (0.2139,2.2839);
\fill[glowblue] (0.23,1.84) rectangle (0.6739,2.2839);
\fill[glowblue] (0.69,1.84) rectangle (1.1339,2.2839);
\fill[black!9] (-1.15,1.38) rectangle (-0.7061,1.8239);
\fill[glowblue] (-0.69,1.38) rectangle (-0.2461,1.8239);
\fill[glowblue] (-0.23,1.38) rectangle (0.2139,1.8239);
\fill[glowblue] (0.23,1.38) rectangle (0.6739,1.8239);
\fill[glowblue] (0.69,1.38) rectangle (1.1339,1.8239);
\fill[black!9] (-1.15,0.92) rectangle (-0.7061,1.3639);
\fill[glowblue] (-0.69,0.92) rectangle (-0.2461,1.3639);
\fill[glowblue] (-0.23,0.92) rectangle (0.2139,1.3639);
\fill[glowblue] (0.23,0.92) rectangle (0.6739,1.3639);
\fill[glowblue] (0.69,0.92) rectangle (1.1339,1.3639);
\fill[black!9] (-1.15,0.46) rectangle (-0.7061,0.9039);
\fill[glowblue] (-0.69,0.46) rectangle (-0.2461,0.9039);
\fill[glowblue] (-0.23,0.46) rectangle (0.2139,0.9039);
\fill[glowblue] (0.23,0.46) rectangle (0.6739,0.9039);
\fill[glowblue] (0.69,0.46) rectangle (1.1339,0.9039);
\fill[black!9] (-1.15,0) rectangle (-0.7061,0.4439);
\fill[glowblue] (-0.69,0) rectangle (-0.2461,0.4439);
\fill[glowblue] (-0.23,0) rectangle (0.2139,0.4439);
\fill[glowblue] (0.23,0) rectangle (0.6739,0.4439);
\fill[glowblue] (0.69,0) rectangle (1.1339,0.4439);
\node[] at (0,-0.35) {One silent detector};
\fill[black!9] (3.4167,1.84) rectangle (3.8606,2.2839);
\fill[glowblue] (3.8767,1.84) rectangle (4.3206,2.2839);
\fill[glowblue] (4.3367,1.84) rectangle (4.7806,2.2839);
\fill[glowblue] (4.7967,1.84) rectangle (5.2406,2.2839);
\fill[glowblue] (5.2567,1.84) rectangle (5.7006,2.2839);
\fill[glowblue] (3.4167,1.38) rectangle (3.8606,1.8239);
\fill[black!9] (3.8767,1.38) rectangle (4.3206,1.8239);
\fill[glowblue] (4.3367,1.38) rectangle (4.7806,1.8239);
\fill[glowblue] (4.7967,1.38) rectangle (5.2406,1.8239);
\fill[glowblue] (5.2567,1.38) rectangle (5.7006,1.8239);
\fill[glowblue] (3.4167,0.92) rectangle (3.8606,1.3639);
\fill[glowblue] (3.8767,0.92) rectangle (4.3206,1.3639);
\fill[black!9] (4.3367,0.92) rectangle (4.7806,1.3639);
\fill[glowblue] (4.7967,0.92) rectangle (5.2406,1.3639);
\fill[glowblue] (5.2567,0.92) rectangle (5.7006,1.3639);
\fill[glowblue] (3.4167,0.46) rectangle (3.8606,0.9039);
\fill[glowblue] (3.8767,0.46) rectangle (4.3206,0.9039);
\fill[glowblue] (4.3367,0.46) rectangle (4.7806,0.9039);
\fill[black!9] (4.7967,0.46) rectangle (5.2406,0.9039);
\fill[glowblue] (5.2567,0.46) rectangle (5.7006,0.9039);
\fill[glowblue] (3.4167,0) rectangle (3.8606,0.4439);
\fill[glowblue] (3.8767,0) rectangle (4.3206,0.4439);
\fill[glowblue] (4.3367,0) rectangle (4.7806,0.4439);
\fill[glowblue] (4.7967,0) rectangle (5.2406,0.4439);
\fill[black!9] (5.2567,0) rectangle (5.7006,0.4439);
\node[] at (4.5667,-0.35) {Rotating loss};
\fill[glowblue] (7.9833,1.84) rectangle (8.4272,2.2839);
\fill[black!9] (8.4433,1.84) rectangle (8.8872,2.2839);
\fill[glowblue] (8.9033,1.84) rectangle (9.3472,2.2839);
\fill[glowblue] (9.3633,1.84) rectangle (9.8072,2.2839);
\fill[glowblue] (9.8233,1.84) rectangle (10.2672,2.2839);
\fill[glowblue] (7.9833,1.38) rectangle (8.4272,1.8239);
\fill[glowblue] (8.4433,1.38) rectangle (8.8872,1.8239);
\fill[glowblue] (8.9033,1.38) rectangle (9.3472,1.8239);
\fill[black!9] (9.3633,1.38) rectangle (9.8072,1.8239);
\fill[glowblue] (9.8233,1.38) rectangle (10.2672,1.8239);
\fill[black!9] (7.9833,0.92) rectangle (8.4272,1.3639);
\fill[glowblue] (8.4433,0.92) rectangle (8.8872,1.3639);
\fill[glowblue] (8.9033,0.92) rectangle (9.3472,1.3639);
\fill[glowblue] (9.3633,0.92) rectangle (9.8072,1.3639);
\fill[glowblue] (9.8233,0.92) rectangle (10.2672,1.3639);
\fill[glowblue] (7.9833,0.46) rectangle (8.4272,0.9039);
\fill[black!9] (8.4433,0.46) rectangle (8.8872,0.9039);
\fill[glowblue] (8.9033,0.46) rectangle (9.3472,0.9039);
\fill[glowblue] (9.3633,0.46) rectangle (9.8072,0.9039);
\fill[glowblue] (9.8233,0.46) rectangle (10.2672,0.9039);
\fill[glowblue] (7.9833,0) rectangle (8.4272,0.4439);
\fill[glowblue] (8.4433,0) rectangle (8.8872,0.4439);
\fill[glowblue] (8.9033,0) rectangle (9.3472,0.4439);
\fill[black!9] (9.3633,0) rectangle (9.8072,0.4439);
\fill[glowblue] (9.8233,0) rectangle (10.2672,0.4439);
\node[] at (9.1333,-0.35) {Irregular losses};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 35.}} Retention patterns at $n=5$, with settings in rows. For the algebraic choice of phases all three suffice even when the Hadamard matrix changes with the setting.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

All $3$ assertions use the same frequencies $\lambda_j$ and times $a_t$, each in $[1,2)$. Their bounded size gives no bound on the precision required to distinguish the readings.

For example, let $D:X\to\mathbb C^n\otimes Y$ be an injective linear map and write $B$ for the matrix whose rows are the retained rows of the $U_t$. If there are at least $n$ such rows, then $(B\otimes I_Y)D$ is injective by Theorem~\ref{F}. Suppose also that $D(X)$ meets $v\otimes Y$ nontrivially for every nonzero $v$. With fewer than $n$ rows, take a nonzero $v\in\ker B$. The intersection produces a nonzero vector in the kernel of $(B\otimes I_Y)D$.

In the last part of Theorem~\ref{F} the observations may all come from the same detector label. Requiring the unitaries themselves to commute changes this conclusion.

For one observable followed under the powers of a unitary, Merkel, Riofr\'io, Flammia and Deutsch \cite{Mer} find at least $n-2$ invisible directions among traceless self-adjoint matrices. The diagonal in the eigenbasis of the unitary stays fixed. Rall and Wolf \cite{RW} also show why one expectation under unitary evolution cannot determine an arbitrary state for $n>2$. Our unknown already has zero diagonal in the site basis. Let us see why the obstruction persists for flat unitaries and how it depends on the number of detector labels.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Parameters $b$} & \textcolor{glowblue}{Settings $L$} & \textcolor{glowblue}{Minimum distance} & \textcolor{glowblue}{Tolerable losses}\\
\hline
$1$ & $12$ & $12$ & $11$\\
\hline
$4$ & $12$ & $9$ & $8$\\
\hline
$9$ & $12$ & $4$ & $3$\\
\hline
$12$ & $12$ & $1$ & $0$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 14.}} One reading per setting on a known algebraic subspace. The required detector can stay at the same site.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Commuting measurements]
Let $n\ge2$ and let the $U_t$ be pairwise commuting flat unitaries. If the readings use only $k$ distinct detector labels, then on the real space $\mathcal V$ of zero-diagonal self-adjoint matrices we have
$$\dim_{\mathbb R}\ker\Phi_R\ge n-1-k$$
In particular one fixed detector cannot suffice for $n\ge3$. If the $U_t$ have a common orthonormal eigenbasis with all entries of modulus $1/\sqrt n$, then $\dim_{\mathbb R}\ker\Phi_R\ge n-1$ even with every detector at every setting.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Choose a common orthonormal eigenbasis and consider the traceless self-adjoint matrices $X$ diagonal in that basis. They form a real space of dimension $n-1$. Removing the diagonal in the original coordinates gives an injective map on this space. Indeed a diagonal matrix $\operatorname{Diag}(v)$ commuting with a flat unitary $U$ satisfies $(v_i-v_j)U_{ij}=0$ for all $i,j$, so it is scalar. Its trace then forces it to vanish.

Put $A=X-\operatorname{Diag}(\operatorname{diag}X)$. The removed diagonal contributes zero to every reading by flatness and trace zero. Since $U_t X U_t^*=X$, we get
$$(U_t A U_t^*)_{rr}=X_{rr}$$
Thus the readings impose at most $k$ real linear equations on a space of dimension $n-1$. If the common eigenbasis is flat, each $X_{rr}$ already equals $Tr\,X/n=0$, so the entire space is invisible.
\end{proof}

For the commuting Fourier-diagonal mixers of \cite{HM3}, the separate Fourier reference reads the diagonal of $X$ in the common eigenbasis, since the argument uses a flat eigenbasis and then $A=X$. This explains why the reference matters even with all detectors present. The bound $n-1$ for a common flat eigenbasis is sharp even if only one detector is used.

In physical terms, a stationary population in the common eigenbasis gives the same output each time. If that basis is flat, changing the populations at fixed total weight has no effect at any detector. Measuring directly in that basis supplies precisely the missing populations.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Quadratic mixers]\label{quadratic}
Let $p$ be an odd prime, $\omega=\exp(2\pi\mathrm{i}/p)$ and $F$ the normalized Fourier matrix of $\mathbb Z_p$. The $p(p-1)$ matrices
$$U_{ac}=F\operatorname{Diag}(\omega^{aj^2+cj})_{j\in\mathbb Z_p}F^*,\qquad a\in\mathbb Z_p-\{0\},\quad c\in\mathbb Z_p$$
are commuting flat unitaries. For any one fixed detector the readings on $\mathcal V$ have rank $(p-1)^2$. Retaining all detectors gives the same rank.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The matrices commute by construction. Each entry is $p^{-1}\sum_j\omega^{aj^2+bj}$ for some $b$. In the squared modulus of the sum write the $2$ indices as $j+s,j$. For $s\ne0$ the sum over $j$ vanishes since $2as\ne0$. Thus the squared modulus of the sum is $p$.

Varying $c$ at one detector $x$ gives every detector $x+c$ of $U_{a0}$. For a matrix $A$ in the kernel put $X=F^*AF$. Fourier inversion of the zero readings gives, for $s\ne0$,
$$\sum_j\omega^{-2asj-as^2}X_{j,j+s}=0$$
This holds also at $a=0$ since $\operatorname{diag}A=0$. As $a$ varies, the frequencies $-2as$ run through $\mathbb Z_p$, so $X$ is diagonal. Conversely every traceless real diagonal $X$ gives $A=FXF^*$ of zero diagonal in the kernel. The kernel thus has dimension $p-1$, giving rank $p(p-1)-(p-1)=(p-1)^2$.
\end{proof}

At $p=7$ the $42$ settings give rank $36$ on the $42$ real parameters. The program \texttt{vectors.py} verifies this at $1,3,7$ detector labels by reduction modulo $29$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowgold] (0,1.71) rectangle (1.5247,2.4144);
\fill[glowblue] (1.58,1.71) rectangle (3.1047,2.4144);
\fill[glowblue] (0,0.98) rectangle (1.5247,1.6845);
\fill[glowgold] (1.58,0.98) rectangle (3.1047,1.6845);
\fill[glowblue] (0,0.25) rectangle (1.5247,0.9544);
\fill[glowblue] (1.58,0.25) rectangle (3.1047,0.9544);
\node[] at (1.58,-0.12) {$p=3$};
\fill[glowgold] (4.4,2.002) rectangle (5.1623,2.4247);
\fill[sea] (5.19,2.002) rectangle (5.9524,2.4247);
\fill[sea] (5.98,2.002) rectangle (6.7424,2.4247);
\fill[sea] (6.77,2.002) rectangle (7.5324,2.4247);
\fill[sea] (4.4,1.564) rectangle (5.1623,1.9867);
\fill[glowgold] (5.19,1.564) rectangle (5.9524,1.9867);
\fill[sea] (5.98,1.564) rectangle (6.7424,1.9867);
\fill[sea] (6.77,1.564) rectangle (7.5324,1.9867);
\fill[sea] (4.4,1.126) rectangle (5.1623,1.5487);
\fill[sea] (5.19,1.126) rectangle (5.9524,1.5487);
\fill[glowgold] (5.98,1.126) rectangle (6.7424,1.5487);
\fill[sea] (6.77,1.126) rectangle (7.5324,1.5487);
\fill[sea] (4.4,0.688) rectangle (5.1623,1.1107);
\fill[sea] (5.19,0.688) rectangle (5.9524,1.1107);
\fill[sea] (5.98,0.688) rectangle (6.7424,1.1107);
\fill[glowgold] (6.77,0.688) rectangle (7.5324,1.1107);
\fill[sea] (4.4,0.25) rectangle (5.1623,0.6727);
\fill[sea] (5.19,0.25) rectangle (5.9524,0.6727);
\fill[sea] (5.98,0.25) rectangle (6.7424,0.6727);
\fill[sea] (6.77,0.25) rectangle (7.5324,0.6727);
\node[] at (5.98,-0.12) {$p=5$};
\fill[glowgold] (8.8,2.1271) rectangle (9.3082,2.4291);
\fill[violetink] (9.3267,2.1271) rectangle (9.8349,2.4291);
\fill[violetink] (9.8533,2.1271) rectangle (10.3616,2.4291);
\fill[violetink] (10.38,2.1271) rectangle (10.8882,2.4291);
\fill[violetink] (10.9067,2.1271) rectangle (11.4149,2.4291);
\fill[violetink] (11.4333,2.1271) rectangle (11.9416,2.4291);
\fill[violetink] (8.8,1.8143) rectangle (9.3082,2.1162);
\fill[glowgold] (9.3267,1.8143) rectangle (9.8349,2.1162);
\fill[violetink] (9.8533,1.8143) rectangle (10.3616,2.1162);
\fill[violetink] (10.38,1.8143) rectangle (10.8882,2.1162);
\fill[violetink] (10.9067,1.8143) rectangle (11.4149,2.1162);
\fill[violetink] (11.4333,1.8143) rectangle (11.9416,2.1162);
\fill[violetink] (8.8,1.5014) rectangle (9.3082,1.8033);
\fill[violetink] (9.3267,1.5014) rectangle (9.8349,1.8033);
\fill[glowgold] (9.8533,1.5014) rectangle (10.3616,1.8033);
\fill[violetink] (10.38,1.5014) rectangle (10.8882,1.8033);
\fill[violetink] (10.9067,1.5014) rectangle (11.4149,1.8033);
\fill[violetink] (11.4333,1.5014) rectangle (11.9416,1.8033);
\fill[violetink] (8.8,1.1886) rectangle (9.3082,1.4905);
\fill[violetink] (9.3267,1.1886) rectangle (9.8349,1.4905);
\fill[violetink] (9.8533,1.1886) rectangle (10.3616,1.4905);
\fill[glowgold] (10.38,1.1886) rectangle (10.8882,1.4905);
\fill[violetink] (10.9067,1.1886) rectangle (11.4149,1.4905);
\fill[violetink] (11.4333,1.1886) rectangle (11.9416,1.4905);
\fill[violetink] (8.8,0.8757) rectangle (9.3082,1.1776);
\fill[violetink] (9.3267,0.8757) rectangle (9.8349,1.1776);
\fill[violetink] (9.8533,0.8757) rectangle (10.3616,1.1776);
\fill[violetink] (10.38,0.8757) rectangle (10.8882,1.1776);
\fill[glowgold] (10.9067,0.8757) rectangle (11.4149,1.1776);
\fill[violetink] (11.4333,0.8757) rectangle (11.9416,1.1776);
\fill[violetink] (8.8,0.5629) rectangle (9.3082,0.8648);
\fill[violetink] (9.3267,0.5629) rectangle (9.8349,0.8648);
\fill[violetink] (9.8533,0.5629) rectangle (10.3616,0.8648);
\fill[violetink] (10.38,0.5629) rectangle (10.8882,0.8648);
\fill[violetink] (10.9067,0.5629) rectangle (11.4149,0.8648);
\fill[glowgold] (11.4333,0.5629) rectangle (11.9416,0.8648);
\fill[violetink] (8.8,0.25) rectangle (9.3082,0.5519);
\fill[violetink] (9.3267,0.25) rectangle (9.8349,0.5519);
\fill[violetink] (9.8533,0.25) rectangle (10.3616,0.5519);
\fill[violetink] (10.38,0.25) rectangle (10.8882,0.5519);
\fill[violetink] (10.9067,0.25) rectangle (11.4149,0.5519);
\fill[violetink] (11.4333,0.25) rectangle (11.9416,0.5519);
\node[] at (10.38,-0.12) {$p=7$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 36.}} Counting the $p(p-1)$ real parameters for commuting quadratic mixers. Gold counts the $p-1$ invisible independent population differences, the other squares count the rank.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\section{Minimum rank for cyclic groups}

For a composite $n$, different choices of detectors can give different ranks even if the number of readings at every time is prescribed. We can nevertheless compute the minimum rank when only the total number of readings is given.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Cyclic Fourier matrices]\label{H}
Let $n\ge2$ and $U_t=FD_t$ with $F$ the normalized cyclic Fourier matrix and $D_t$ as in Lemma~\ref{laurent}. For every $L$ and every choice of $m=\sum_t|R_t|$ readings we have
$$\min\{d,m-[m/n]\}\le q(R)\le\min\{d,c(R)\}$$
where $[m/n]$ denotes the integer part of $m/n$. For each $m$ the lower bound is attained by some choice of readings.

If $L\ge n$, any $n^2-1$ distinct readings determine $A\in\mathcal V$. The minimum number of positions where the complete lists of readings of $2$ distinct matrices differ is
$$d_{\min}=n(L-n)+2$$
No family of $L$ flat unitaries can increase this minimum.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Suppose first that $m\le n^2-1$. Order the readings by time, arbitrarily within each time. We assign to reading number $a$, with $1\le a\le m$, the pair
$$(i,i+\ell),\qquad a=ni+\ell,\qquad 0\le\ell<n$$
where $i+\ell$ is taken modulo $n$. Thus the index $i$ runs through successive rows of the unknown matrix and the shift $\ell$ runs cyclically through $0,\ldots,n-1$, starting at $1$ in the first row. We temporarily include the diagonal pairs to maintain this order. Exactly $[m/n]$ pairs have $\ell=0$.

At any one time $t$ the $k=|R_t|$ assigned shifts are consecutive modulo $n$. Before inserting the phases and up to a common normalization, the corresponding $k$ columns on the retained rows are
$$\big(e^{-2\pi\mathrm{i} r\ell/n}\big)_{r\in R_t,\ \ell\text{ assigned at }t}$$
Factoring the initial power from each row gives a Vandermonde matrix on the distinct numbers $e^{-2\pi\mathrm{i} r/n}$, even when the shifts pass through zero. After deleting the column for $\ell=0$ if present, the remaining columns are independent. Choose as many rows in $R_t$ as there are remaining columns to give a nonzero square minor. The empty determinant is one.

Consider the minor of $B(Z)$ given by all these chosen rows and all assigned off-diagonal pairs. Its order is $m-[m/n]$. The Laplace expansion by times gives the signed product of the chosen Fourier minors, up to normalization, for the assignment just constructed. We show that its monomial determines the assignment uniquely.

Proceed by induction over the times. As in Theorem~\ref{E}, view $(i,j)$ as an arrow from $i$ to $j$. When all arrows at a time have a common source, the exponent at this source equals their number, forcing every arrow to start there. The negative exponents then determine the targets. An empty set requires no choice.

If a time uses $2$ sources, they are $i,i+1$. Its list of at most $n$ consecutive pairs uses the end of row $i$ and the beginning of row $i+1$. Thus it cannot reach shift $n-1$ in row $i+1$. There is no arrow from $i+1$ to $i$. The exponent at $i$ equals the number of arrows from $i$ still available in the chosen minor, since all earlier assignments are fixed and this time exhausts row $i$.

Matching that exponent forces every remaining arrow from $i$ and forbids any arrow entering $i$. Subtract their contributions from the exponent vector. The remaining arrows now have a single source, so they too are forced. The permutations within a time were already summed in its Fourier minor.

Lemma~\ref{laurent} proves the lower bound through $m=n^2-1$, where it reaches $d$. For larger $m$ we can simply keep $n^2-1$ readings.

To attain the minimum take $[m/n]$ complete settings and put any remaining readings in a single additional setting. The zero sum in each complete setting bounds the rank by $m-[m/n]$, as well as by $d$. This argument works for any family of unitaries on $\mathcal V$. At $m=n^2-2$ the bound is $d-1$. Thus $2$ distinct matrices can agree at $n^2-2$ positions, whereas for our Fourier family agreement at $n^2-1$ positions forces equality. Subtracting $n^2-2$ from $nL$ gives the asserted minimum and its optimality.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!9] (-3.09,1.08) rectangle (-2.096,1.6011);
\fill[glowblue] (-2.06,1.08) rectangle (-1.066,1.6011);
\fill[glowblue] (-1.03,1.08) rectangle (-0.036,1.6011);
\fill[glowblue] (0,1.08) rectangle (0.994,1.6011);
\fill[glowblue] (1.03,1.08) rectangle (2.024,1.6011);
\fill[glowblue] (2.06,1.08) rectangle (3.054,1.6011);
\fill[glowgold] (-3.09,0.54) rectangle (-2.096,1.0611);
\fill[glowgold] (-2.06,0.54) rectangle (-1.066,1.0611);
\fill[glowgold] (-1.03,0.54) rectangle (-0.036,1.0611);
\fill[glowgold] (0,0.54) rectangle (0.994,1.0611);
\fill[sea] (1.03,0.54) rectangle (2.024,1.0611);
\fill[sea] (2.06,0.54) rectangle (3.054,1.0611);
\fill[sea] (-3.09,0) rectangle (-2.096,0.5211);
\fill[sea] (-2.06,0) rectangle (-1.066,0.5211);
\fill[violetink] (-1.03,0) rectangle (-0.036,0.5211);
\fill[violetink] (0,0) rectangle (0.994,0.5211);
\fill[violetink] (1.03,0) rectangle (2.024,0.5211);
\fill[violetink] (2.06,0) rectangle (3.054,0.5211);
\node[] at (0,-0.35) {$\ell=0,\ 1,\ 2,\ 3,\ 4,\ 5$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 37.}} Consecutive assignments for $n=6$ with $17$ readings in groups of $5,4,4,4$. Rows index sources, columns index shifts. The first column costs $2$ readings of shift zero, leaving a minor of order $15$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Theorem~\ref{H} computes the minimum at a prescribed total $m$. The stronger equality $q(R)=\min(d,c(R))$ of Theorem~\ref{E} also holds for some individual choices of detectors in composite dimension.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Sites $n$} & \textcolor{glowblue}{Settings $L$} & \textcolor{glowblue}{Any readings sufficient} & \textcolor{glowblue}{Distance}\\
\hline
$4$ & $4$ & $15$ & $2$\\
\hline
$4$ & $6$ & $15$ & $10$\\
\hline
$6$ & $9$ & $35$ & $20$\\
\hline
$8$ & $12$ & $63$ & $34$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 15.}} Worst case for cyclic sites. Losing $1$ fewer readings than the distance still permits exact recovery.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Indeed, suppose that at each time we can choose $\min(r_t,n-1)$ retained rows of $F$ such that every square minor using all these rows is nonzero. The argument of Theorem~\ref{E} applies. If $c(R)>d$, shorten the parts in the list of ordered pairs to obtain $d$ columns in all. In each part the Fourier columns with the assigned shifts are independent on the previously chosen rows, since they extend to a nonsingular square matrix on those rows. We can therefore choose a smaller square minor. If $c(R)<d$, take the initial $c(R)$ ordered pairs and use the same uniqueness argument.

Consecutive detector labels satisfy the required condition by the Vandermonde determinant. For cyclic groups of prime power order, Alexeev, Cahill and Mixon \cite{ACM} give an exact characterization. For every divisor of $n$, the numbers of chosen labels in the different residue classes modulo that divisor must differ by at most one. This characterizes the nonvanishing of the Fourier minors in the sufficient condition. An individual intensity map may have the required rank even when that condition fails.

\Needspace{6\baselineskip}

\section{Subgroups and individual ranks}\label{chain}

Let $G$ be a finite abelian group of order $n$. It is convenient here to use the transpose of $F_G/\sqrt n$, so that the columns are indexed by $G$ and the rows by its character group $\widehat G$. At each time use the normalized Fourier matrix
$$H_t(\chi,x)=\frac{\chi(x)}{\sqrt n}$$
with any fixed ordering of $G$ in the choice of diagonal unitaries $D_t$ of Section~\ref{sep}. In the complexified problem, the entry $A_{x,x+u}$ has coefficient
$$\frac{1}{n}\overline{\chi(u)}\,\frac{Z_{tx}}{Z_{t,x+u}}$$
at detector $\chi$. Here $u$ runs through the nonzero shifts $G^\times=G-\{0\}$.

Which shifts can we distinguish if the available characters form a subgroup $\Gamma$? The characters in $\Gamma$ have the same values at $u$ and $v$ precisely when $u-v$ belongs to the annihilator
$$\Gamma^\perp=\{w\in G:\chi(w)=1\text{ for all }\chi\in \Gamma\}$$
Thus the cosets of $\Gamma^\perp$ group the shifted diagonals of $A$ according to the readings available at this time.

On a ring of $8$ sites suppose all odd detectors are out of service. The surviving labels form $\Gamma=\{0,2,4,6\}$ and we have $\Gamma^\perp=\{0,4\}$. Compare the separations $1$ and $5$. At detector $k$ the ratio of their spatial phases is
$$\exp\left(-\frac{2\pi i k(5-1)}{8}\right)=(-1)^k$$
so every surviving detector sees the same phase for the two separations. Any one of the missing detectors would give opposite phases. Choosing more even detectors can improve the signal but cannot distinguish these two separations by their spatial phases alone.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!9] (-1.66,2.17) rectangle (-1.2595,2.4691);
\fill[glowblue] (-1.245,2.17) rectangle (-0.8445,2.4691);
\fill[black!9] (-0.83,2.17) rectangle (-0.4295,2.4691);
\fill[black!9] (-0.415,2.17) rectangle (-0.0145,2.4691);
\fill[black!9] (0,2.17) rectangle (0.4005,2.4691);
\fill[glowblue] (0.415,2.17) rectangle (0.8155,2.4691);
\fill[black!9] (0.83,2.17) rectangle (1.2305,2.4691);
\fill[black!9] (1.245,2.17) rectangle (1.6455,2.4691);
\fill[black!9] (-1.66,1.86) rectangle (-1.2595,2.1591);
\fill[black!9] (-1.245,1.86) rectangle (-0.8445,2.1591);
\fill[glowblue] (-0.83,1.86) rectangle (-0.4295,2.1591);
\fill[black!9] (-0.415,1.86) rectangle (-0.0145,2.1591);
\fill[black!9] (0,1.86) rectangle (0.4005,2.1591);
\fill[black!9] (0.415,1.86) rectangle (0.8155,2.1591);
\fill[glowblue] (0.83,1.86) rectangle (1.2305,2.1591);
\fill[black!9] (1.245,1.86) rectangle (1.6455,2.1591);
\fill[black!9] (-1.66,1.55) rectangle (-1.2595,1.8492);
\fill[black!9] (-1.245,1.55) rectangle (-0.8445,1.8492);
\fill[black!9] (-0.83,1.55) rectangle (-0.4295,1.8492);
\fill[glowblue] (-0.415,1.55) rectangle (-0.0145,1.8492);
\fill[black!9] (0,1.55) rectangle (0.4005,1.8492);
\fill[black!9] (0.415,1.55) rectangle (0.8155,1.8492);
\fill[black!9] (0.83,1.55) rectangle (1.2305,1.8492);
\fill[glowblue] (1.245,1.55) rectangle (1.6455,1.8492);
\fill[glowblue] (-1.66,1.24) rectangle (-1.2595,1.5392);
\fill[black!9] (-1.245,1.24) rectangle (-0.8445,1.5392);
\fill[black!9] (-0.83,1.24) rectangle (-0.4295,1.5392);
\fill[black!9] (-0.415,1.24) rectangle (-0.0145,1.5392);
\fill[glowblue] (0,1.24) rectangle (0.4005,1.5392);
\fill[black!9] (0.415,1.24) rectangle (0.8155,1.5392);
\fill[black!9] (0.83,1.24) rectangle (1.2305,1.5392);
\fill[black!9] (1.245,1.24) rectangle (1.6455,1.5392);
\fill[black!9] (-1.66,0.93) rectangle (-1.2595,1.2291);
\fill[glowblue] (-1.245,0.93) rectangle (-0.8445,1.2291);
\fill[black!9] (-0.83,0.93) rectangle (-0.4295,1.2291);
\fill[black!9] (-0.415,0.93) rectangle (-0.0145,1.2291);
\fill[black!9] (0,0.93) rectangle (0.4005,1.2291);
\fill[glowblue] (0.415,0.93) rectangle (0.8155,1.2291);
\fill[black!9] (0.83,0.93) rectangle (1.2305,1.2291);
\fill[black!9] (1.245,0.93) rectangle (1.6455,1.2291);
\fill[black!9] (-1.66,0.62) rectangle (-1.2595,0.9191);
\fill[black!9] (-1.245,0.62) rectangle (-0.8445,0.9191);
\fill[glowblue] (-0.83,0.62) rectangle (-0.4295,0.9191);
\fill[black!9] (-0.415,0.62) rectangle (-0.0145,0.9191);
\fill[black!9] (0,0.62) rectangle (0.4005,0.9191);
\fill[black!9] (0.415,0.62) rectangle (0.8155,0.9191);
\fill[glowblue] (0.83,0.62) rectangle (1.2305,0.9191);
\fill[black!9] (1.245,0.62) rectangle (1.6455,0.9191);
\fill[black!9] (-1.66,0.31) rectangle (-1.2595,0.6091);
\fill[black!9] (-1.245,0.31) rectangle (-0.8445,0.6091);
\fill[black!9] (-0.83,0.31) rectangle (-0.4295,0.6091);
\fill[glowblue] (-0.415,0.31) rectangle (-0.0145,0.6091);
\fill[black!9] (0,0.31) rectangle (0.4005,0.6091);
\fill[black!9] (0.415,0.31) rectangle (0.8155,0.6091);
\fill[black!9] (0.83,0.31) rectangle (1.2305,0.6091);
\fill[glowblue] (1.245,0.31) rectangle (1.6455,0.6091);
\fill[glowblue] (-1.66,0) rectangle (-1.2595,0.2991);
\fill[black!9] (-1.245,0) rectangle (-0.8445,0.2991);
\fill[black!9] (-0.83,0) rectangle (-0.4295,0.2991);
\fill[black!9] (-0.415,0) rectangle (-0.0145,0.2991);
\fill[glowblue] (0,0) rectangle (0.4005,0.2991);
\fill[black!9] (0.415,0) rectangle (0.8155,0.2991);
\fill[black!9] (0.83,0) rectangle (1.2305,0.2991);
\fill[black!9] (1.245,0) rectangle (1.6455,0.2991);
\node[] at (0,-0.35) {Even detector};
\fill[black!9] (5.19,2.17) rectangle (5.5905,2.4691);
\fill[glowblue] (5.605,2.17) rectangle (6.0055,2.4691);
\fill[black!9] (6.02,2.17) rectangle (6.4205,2.4691);
\fill[black!9] (6.435,2.17) rectangle (6.8355,2.4691);
\fill[black!9] (6.85,2.17) rectangle (7.2505,2.4691);
\fill[glowgold] (7.265,2.17) rectangle (7.6655,2.4691);
\fill[black!9] (7.68,2.17) rectangle (8.0805,2.4691);
\fill[black!9] (8.095,2.17) rectangle (8.4955,2.4691);
\fill[black!9] (5.19,1.86) rectangle (5.5905,2.1591);
\fill[black!9] (5.605,1.86) rectangle (6.0055,2.1591);
\fill[glowblue] (6.02,1.86) rectangle (6.4205,2.1591);
\fill[black!9] (6.435,1.86) rectangle (6.8355,2.1591);
\fill[black!9] (6.85,1.86) rectangle (7.2505,2.1591);
\fill[black!9] (7.265,1.86) rectangle (7.6655,2.1591);
\fill[glowgold] (7.68,1.86) rectangle (8.0805,2.1591);
\fill[black!9] (8.095,1.86) rectangle (8.4955,2.1591);
\fill[black!9] (5.19,1.55) rectangle (5.5905,1.8492);
\fill[black!9] (5.605,1.55) rectangle (6.0055,1.8492);
\fill[black!9] (6.02,1.55) rectangle (6.4205,1.8492);
\fill[glowblue] (6.435,1.55) rectangle (6.8355,1.8492);
\fill[black!9] (6.85,1.55) rectangle (7.2505,1.8492);
\fill[black!9] (7.265,1.55) rectangle (7.6655,1.8492);
\fill[black!9] (7.68,1.55) rectangle (8.0805,1.8492);
\fill[glowgold] (8.095,1.55) rectangle (8.4955,1.8492);
\fill[glowgold] (5.19,1.24) rectangle (5.5905,1.5392);
\fill[black!9] (5.605,1.24) rectangle (6.0055,1.5392);
\fill[black!9] (6.02,1.24) rectangle (6.4205,1.5392);
\fill[black!9] (6.435,1.24) rectangle (6.8355,1.5392);
\fill[glowblue] (6.85,1.24) rectangle (7.2505,1.5392);
\fill[black!9] (7.265,1.24) rectangle (7.6655,1.5392);
\fill[black!9] (7.68,1.24) rectangle (8.0805,1.5392);
\fill[black!9] (8.095,1.24) rectangle (8.4955,1.5392);
\fill[black!9] (5.19,0.93) rectangle (5.5905,1.2291);
\fill[glowgold] (5.605,0.93) rectangle (6.0055,1.2291);
\fill[black!9] (6.02,0.93) rectangle (6.4205,1.2291);
\fill[black!9] (6.435,0.93) rectangle (6.8355,1.2291);
\fill[black!9] (6.85,0.93) rectangle (7.2505,1.2291);
\fill[glowblue] (7.265,0.93) rectangle (7.6655,1.2291);
\fill[black!9] (7.68,0.93) rectangle (8.0805,1.2291);
\fill[black!9] (8.095,0.93) rectangle (8.4955,1.2291);
\fill[black!9] (5.19,0.62) rectangle (5.5905,0.9191);
\fill[black!9] (5.605,0.62) rectangle (6.0055,0.9191);
\fill[glowgold] (6.02,0.62) rectangle (6.4205,0.9191);
\fill[black!9] (6.435,0.62) rectangle (6.8355,0.9191);
\fill[black!9] (6.85,0.62) rectangle (7.2505,0.9191);
\fill[black!9] (7.265,0.62) rectangle (7.6655,0.9191);
\fill[glowblue] (7.68,0.62) rectangle (8.0805,0.9191);
\fill[black!9] (8.095,0.62) rectangle (8.4955,0.9191);
\fill[black!9] (5.19,0.31) rectangle (5.5905,0.6091);
\fill[black!9] (5.605,0.31) rectangle (6.0055,0.6091);
\fill[black!9] (6.02,0.31) rectangle (6.4205,0.6091);
\fill[glowgold] (6.435,0.31) rectangle (6.8355,0.6091);
\fill[black!9] (6.85,0.31) rectangle (7.2505,0.6091);
\fill[black!9] (7.265,0.31) rectangle (7.6655,0.6091);
\fill[black!9] (7.68,0.31) rectangle (8.0805,0.6091);
\fill[glowblue] (8.095,0.31) rectangle (8.4955,0.6091);
\fill[glowblue] (5.19,0) rectangle (5.5905,0.2991);
\fill[black!9] (5.605,0) rectangle (6.0055,0.2991);
\fill[black!9] (6.02,0) rectangle (6.4205,0.2991);
\fill[black!9] (6.435,0) rectangle (6.8355,0.2991);
\fill[glowgold] (6.85,0) rectangle (7.2505,0.2991);
\fill[black!9] (7.265,0) rectangle (7.6655,0.2991);
\fill[black!9] (7.68,0) rectangle (8.0805,0.2991);
\fill[black!9] (8.095,0) rectangle (8.4955,0.2991);
\node[] at (6.85,-0.35) {Odd detector};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 38.}} Bonds of shifts $1$ and $5$ in the correlation matrix, before masking. Colors indicate the relative phase after dividing by the phase of shift $1$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Detector sets given by cosets]\label{I}
Suppose every nonempty $R_t$ is a coset of a subgroup $\Gamma_t\subset\widehat G$, and any $2$ of these subgroups are comparable by inclusion. At each such time partition $G^\times$ by the cosets of $(\Gamma_t)^\perp$, omitting the empty set. Collect all distinct parts $B$ and include $G^\times$ itself. Let $a(B)$ count the times when $B$ is a part, and let $\mathcal C(B)$ consist of the maximal members properly contained in $B$.

Starting with the smallest parts, define
$$\kappa(B)=\min\left\{n|B|,\ a(B)+\sum_{B'\in\mathcal C(B)}\kappa(B')\right\}$$
Then $q(R)=\kappa(G^\times)$. In particular, if all $L$ sets are cosets of a fixed subgroup of order $h$, then
$$q(R)=\min\{L,n(n/h-1)\}+(h-1)\min\{L,n^2/h\}$$
Among finite abelian groups of order at least $2$, the equality $q(R)=\min(d,c(R))$ holds for all $L$ and all choices of the sets $R_t$ exactly in prime order.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Suppose $R_t=\gamma \Gamma$. Apply the Fourier transform on $\Gamma$ to these readings. For a coset $u_0+\Gamma^\perp$ give the row at $\gamma\eta$ the weight $\eta(u_0)/|\Gamma|$, for $\eta\in \Gamma$. Apart from the common factor $1/n$, the coefficient of $A_{x,x+u}$ in the resulting row is
$$\frac1{|\Gamma|}\sum_{\eta\in \Gamma}\eta(u_0-u)\overline{\gamma(u)}\frac{Z_{tx}}{Z_{t,x+u}} ={\bf1}_{u\in u_0+\Gamma^\perp}\overline{\gamma(u)}\frac{Z_{tx}}{Z_{t,x+u}}$$
Indeed translation of the summation variable shows that the average of $\eta(u_0-u)$ vanishes unless $u_0-u\in \Gamma^\perp$. Summing this average over $u\in G$ gives $|\Gamma^\perp|=n/|\Gamma|$. The $|\Gamma|$ weight vectors for the distinct cosets are mutually orthogonal, so the change of rows is invertible. A coset containing no nonzero shift gives a zero row.

Over the rational function field in the phase variables, each part $B$ now gives one row at each of its $a(B)$ occurrences. It acts on the $n|B|$ entries $A_{x,x+u}$ with $u\in B$. As the phases at that time vary, the row spans the whole dual of this coordinate space. Indeed the ratios $Z_{tx}/Z_{t,x+u}$ for distinct ordered pairs are distinct Laurent monomials, and each character factor is nonzero.

The partitions refine one another because inclusion of subgroups reverses inclusion of their annihilators. The sets in $\mathcal C(B)$ are disjoint, so the ranks already obtained on them add. Now include the $a(B)$ rows for $B$ one at a time. The variables of each new row are absent from all earlier rows for $B$ and its proper parts, since a partition containing $B$ cannot also contain a proper part of $B$.

As long as the preceding rows have rank less than $n|B|$, there is a nonzero vector in their common kernel over the field of their variables. Pairing it with the new row gives a nonzero Laurent polynomial by the distinct monomials above. Thus each new row increases the rank by one until the dimension $n|B|$ is reached. Disjoint parts can share variables at the same time without affecting this argument, since their coordinate spaces form a direct sum and extending the field preserves rank. This proves the recursion. Lemma~\ref{laurent} preserves the rank upon substituting the phases of $D_t$.

For a fixed $\Gamma$, the coset containing zero contributes $n/h-1$ nonzero shifts and each of the other $h-1$ cosets contributes $n/h$. This gives the stated formula, including $h=1,n$. For composite $n$ take a subgroup of order $1<h<n$, for example one generated by an element of prime order. With $L=n(n-1)/h$ we have $c(R)=d$, whereas
$$q(R)=d-(n-n/h)<d$$
The upper bound from the sizes of the parts holds for every choice of phases. For prime order the group is cyclic and Theorem~\ref{E} applies.
\end{proof}

For instance, on $\mathbb Z_4$ the $2$ detectors $0,2$ give the parts $\{2\}$ and $\{1,3\}$. With $6$ settings the ranks are $\min(6,4)=4$ and $\min(6,8)=6$. This gives equality in the bound of $10$ for the example in the proof of Theorem~\ref{E}.

For cosets of one fixed proper subgroup of size $h>1$, exactly $n^2/h$ settings are necessary and sufficient for full recovery. When $L\ge n^2/h$, any $L-n^2/h$ whole settings may be removed. Losing individual readings at several times can have a different effect.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.57) to (9,0.57);
\node[anchor=east] at (-0.025,0.57) {$14$};
\draw[black!17] (0,1.14) to (9,1.14);
\node[anchor=east] at (-0.025,1.14) {$28$};
\draw[black!17] (0,1.71) to (9,1.71);
\node[anchor=east] at (-0.025,1.71) {$42$};
\draw[black!17] (0,2.28) to (9,2.28);
\node[anchor=east] at (-0.025,2.28) {$56$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$8$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$16$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$24$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$32$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,2.28);
\node[anchor=west] at (9.02,0) {$L$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.2812,0.0814) (0.5625,0.1629) (0.8438,0.2443) (1.125,0.3257) (1.4062,0.4071) (1.6875,0.4886) (1.9688,0.57) (2.25,0.6514) (2.5312,0.7329) (2.8125,0.8143) (3.0938,0.8957) (3.375,0.9771) (3.6562,1.0586) (3.9375,1.14) (4.2188,1.2214) (4.5,1.3029) (4.7812,1.3843) (5.0625,1.4657) (5.3438,1.5471) (5.625,1.6286) (5.9062,1.71) (6.1875,1.7914) (6.4688,1.8729) (6.75,1.9543) (7.0312,1.995) (7.3125,2.0357) (7.5938,2.0764) (7.875,2.1171) (8.1562,2.1579) (8.4375,2.1986) (8.7188,2.2393) (9,2.28)};
\draw[glowblue,line width=1.1pt] (9.65,1.794) to (10.32,1.794);
\node[anchor=west] at (10.45,1.794) {$h=2$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0) (0.2812,0.1629) (0.5625,0.3257) (0.8438,0.4886) (1.125,0.6514) (1.4062,0.8143) (1.6875,0.9771) (1.9688,1.14) (2.25,1.3029) (2.5312,1.425) (2.8125,1.5471) (3.0938,1.6693) (3.375,1.7914) (3.6562,1.9136) (3.9375,2.0357) (4.2188,2.1579) (4.5,2.28) (4.7812,2.28) (5.0625,2.28) (5.3438,2.28) (5.625,2.28) (5.9062,2.28) (6.1875,2.28) (6.4688,2.28) (6.75,2.28) (7.0312,2.28) (7.3125,2.28) (7.5938,2.28) (7.875,2.28) (8.1562,2.28) (8.4375,2.28) (8.7188,2.28) (9,2.28)};
\draw[glowgold,line width=1.1pt] (9.65,1.254) to (10.32,1.254);
\node[anchor=west] at (10.45,1.254) {$h=4$};
\draw[sea,line width=1.1pt] plot coordinates {(0,0) (0.2812,0.285) (0.5625,0.57) (0.8438,0.855) (1.125,1.14) (1.4062,1.425) (1.6875,1.71) (1.9688,1.995) (2.25,2.28) (2.5312,2.28) (2.8125,2.28) (3.0938,2.28) (3.375,2.28) (3.6562,2.28) (3.9375,2.28) (4.2188,2.28) (4.5,2.28) (4.7812,2.28) (5.0625,2.28) (5.3438,2.28) (5.625,2.28) (5.9062,2.28) (6.1875,2.28) (6.4688,2.28) (6.75,2.28) (7.0312,2.28) (7.3125,2.28) (7.5938,2.28) (7.875,2.28) (8.1562,2.28) (8.4375,2.28) (8.7188,2.28) (9,2.28)};
\draw[sea,line width=1.1pt] (9.65,0.714) to (10.32,0.714);
\node[anchor=west] at (10.45,0.714) {$h=8$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 39.}} Rank at order $8$ with a single coset of $h$ detectors at each setting. The change in slope occurs when the block containing shift zero runs out of unknowns.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{A finite rank test.}

We can compute $q(R)$ for arbitrary sets $R_t$ by evaluating finitely many matrices at roots of unity. The point is to decide whether some minor is a nonzero Laurent polynomial. Distinct terms of its determinant can involve the same powers of the phases, so their signs matter.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A finite rank formula]\label{J}
Let $G$ be a finite abelian group of order $n$, $m=\sum_t|R_t|$ and $Q=2n-1$. For each choice of $Q$th roots of unity $z_{tx}$ with $z_{t0}=1$, form the $m$ by $d$ matrix
$$B(z)_{(t,\chi),(x,y)}=\chi(x-y)z_{tx}/z_{ty},\qquad \chi\in R_t,\quad x\ne y$$
With $[v^k]$ denoting the coefficient of $v^k$, the real rank for the diagonal unitaries of Section~\ref{sep} is
$$q(R)=\max\bigg\{k:\ [v^k]\sum_z\det(I_m+vB(z)B(z)^*)>0\bigg\}$$
This is also the largest rank attainable for these readings by any choice of diagonal unitaries with the same Fourier matrix.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Only phase ratios occur, so we may set the phase at $0$ equal to one at each time. In a minor, the exponent of $z_{tx}$ counts how often $x$ occurs as the first index at time $t$ minus how often it occurs as the second index. Both counts are at most $n-1$. Thus distinct exponents in $[-(n-1),n-1]$ remain distinct modulo $Q$.

The distinct Laurent monomials in the minor therefore give distinct characters of the product of the cyclic groups of $Q$th roots. By orthogonality, the average squared modulus of the minor over all choices of $z$ equals the sum of the squared moduli of its Laurent coefficients. This average is positive precisely when the minor is formally nonzero.

By multilinearity the coefficient of $v^k$ in $\det(I_m+vBB^*)$ is the sum of the principal minors of order $k$ of $BB^*$. Cauchy-Binet gives
$$[v^k]\det(I_m+vBB^*)=\sum_{|I|=|J|=k}|\det B[I,J]|^2$$
The test thus detects the largest order of a formally nonzero minor. By Lemma~\ref{laurent} that minor survives the substitution of the phases of $D_t$. All larger minors vanish identically, giving the upper bound for any other choice of phases.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Sites} & \textcolor{glowblue}{Range of exponents for one variable} & \textcolor{glowblue}{Grid order}\\
\hline
$3$ & $-2,\ldots,2$ & $5$\\
\hline
$4$ & $-3,\ldots,3$ & $7$\\
\hline
$8$ & $-7,\ldots,7$ & $15$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 16.}} The grid of roots distinguishes all possible exponents in one minor. An overall site phase can be fixed independently at each setting.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The sum over $z$ allows a different choice for each pattern of readings. Theorem~\ref{J} does not require that one choice of $Q$th roots work for all patterns simultaneously.

\smallskip
\noindent\textit{Coefficients of a minor.} Fix $k$ ordered pairs $E$ and row sets $S_t\subset R_t$ with $\sum_t|S_t|=k$. In the Laplace expansion by groups of rows, split $E$ into sets $E_t$ of the prescribed sizes. Regard $(x,y)$ as an arrow from $x$ to $y$. Its contribution to the exponents at time $t$ is $+1$ at $x$ and $-1$ at $y$. Write $\operatorname{div}E_t$ for the sum of these vectors, so the entry at any vertex counts outgoing arrows minus incoming arrows. Its value at $0$ is determined by the other entries.

The coefficient of a given list of exponent vectors $b_t$ is
$$\sum_{\substack{E=\bigsqcup_t E_t,\ |E_t|=|S_t|\\
\operatorname{div}E_t=b_t\ \forall t}}
\operatorname{sgn}(E_0,\ldots,E_{L-1})
\prod_t\det\big[\chi(x-y)\big]_{\chi\in S_t,\ (x,y)\in E_t}$$
The sign is that of the permutation listing the columns in time order and preserving their original order within each $E_t$. These sums belong to the cyclotomic field of order equal to the exponent of $G$, so one can test for zero by reduction modulo the cyclotomic polynomial. For full recovery take $k=d$ and $E$ equal to all ordered pairs of distinct vertices. Some choice of the rows and exponents must give a nonzero sum, and this condition suffices. A single nonzero term need not suffice when several terms have the same exponents.

\smallskip
\noindent\textit{An upper bound from the shifts.} For $S\subset G^\times$ put $V_t(S)=[\overline{\chi(u)}]_{\chi\in R_t,\ u\in S}$ and
$$b(R)=\min_{S\subset G^\times}\left(n(n-1-|S|)+\sum_t\operatorname{rank} V_t(S)\right)$$
Then $q(R)\le b(R)$. Indeed at time $t$ the columns for the shifts in $S$ lie in the span of the columns of $V_t(S)$, and there are $n(n-1-|S|)$ other columns. Taking $S=\emptyset$ gives $d$. Taking $S=G^\times$ gives $c(R)$, since removing the constant column of the Fourier matrix leaves any $n-1$ rows independent by the cofactor formula.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{conjecture}[Rank from the shifts]\label{shifts}
For every finite abelian group $G$ of order $n\ge2$ and every family of retained detector sets, the Fourier measurements with the phases of Lemma~\ref{laurent} satisfy
$$q(R)=\min_{S\subset G^\times}\left(n(n-1-|S|)+\sum_t\operatorname{rank}V_t(S)\right)$$
Thus the upper bound from the restricted characters is attained.
\end{conjecture}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

This is the analogue of Question~\ref{cycles} for arbitrary finite abelian groups with all off-diagonal entries unknown. By Lemma~\ref{rado}, $b(R)$ is the largest number of ordered pairs assignable to times so that the corresponding columns of each character matrix are independent. Indeed each shift occurs $n$ times, and in computing a deficiency one can include all copies of every shift present. Such an assignment gives a nonzero product of minors. The difficulty is to prevent cancellation with other assignments having the same exponent vectors.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Cases of equality and the minimum rank]
Conjecture~\ref{shifts} holds in prime order and for the cosets of nested subgroups in Theorem~\ref{I}. If it holds for every pattern on a given group $G$, then the minimum rank and the deletion threshold of Theorem~\ref{H} hold for $G$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For prime order Theorem~\ref{E} gives $q(R)=\min(d,c(R))$, so both inequalities in $q(R)\le b(R)\le\min(d,c(R))$ are equalities.

In the notation of Theorem~\ref{I}, $\operatorname{rank}V_t(S)$ counts the parts of the partition at time $t$ meeting $S$. Indeed columns in the same part are proportional and representatives of distinct parts are orthogonal. Therefore
$$b(R)=\min_{S\subset G^\times}\left(n|G^\times-S|+\sum_{B:\,B\cap S\ne\emptyset}a(B)\right)$$
Minimize inside a part $B$, including the terms for $B$ and all its subparts. Leaving $B$ empty costs $n|B|$. Meeting $B$ costs at least $a(B)$ plus the separate minima on the disjoint maximal proper parts. If this second value is smaller, combine their minimizing sets and include all points of $B$ outside these parts. This union meets $B$, since an empty union would already cost at least $n|B|$. Thus the minimum satisfies precisely the recursion for $\kappa(B)$, proving equality.

For the conditional assertion let $m=\sum_t r_t\le n^2-1$ and put $s=|S|$. The submatrix $V_t(S)/\sqrt n$ of a unitary has rank at least its squared Frobenius norm $r_ts/n$. Hence
$$b(R)\ge\min_{0\le s\le n-1}\left(n(n-1-s)+\frac{ms}{n}\right)=m-\frac mn$$
The minimum is at $s=n-1$ since $m<n^2$. Under the conjecture, integrality gives $q(R)\ge m-[m/n]$. At $m=n^2-1$ this gives $d$, so larger sets also suffice. Taking complete settings and at most one partial setting attains the minimum by the zero sum of a complete setting. The deletion threshold follows as in Theorem~\ref{H}.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Shifts $S$ in $\mathbb Z_4$} & \textcolor{glowblue}{Outside $S$} & \textcolor{glowblue}{Spatial contribution} & \textcolor{glowblue}{Sum}\\
\hline
$\emptyset$ & $12$ & $0$ & $12$\\
\hline
$\{2\}$ & $8$ & $6$ & $14$\\
\hline
$\{1,3\}$ & $4$ & $6$ & $10$\\
\hline
$\{1,2,3\}$ & $0$ & $12$ & $12$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 17.}} Some choices in the shift bound with detectors $0,2$ retained at $6$ settings. The odd shifts alone attain the minimum $10$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The tests use random detector sets, sets built from cosets and a grid of multiplicities in order $4$. The programs \texttt{field\_ranks.py}, \texttt{structured.py} and \texttt{conj.py} certify equality in all $14408$ tests. In $969$ tests $q(R)<\min(d,c(R))$, with a maximum difference of $5$.

For example, in $\mathbb Z_8$ let $O$ and $E$ be the odd and even labels. Take $7$ copies of $O$, $3$ of $E$, $2$ of $O\cup\{0\}$ and one of $E\cup\{1\}$, in that order. We have $d=56$ and $c(R)=55$. For $S=\{1,2,3,5,6,7\}$ the columns for $u$ and $u+4$ agree up to sign on each parity class. There are $3$ independent columns there and adjoining one detector of the opposite parity raises the rank to $4$. Thus
$$q(R)\le 8+10\cdot3+3\cdot4=50$$
For the reverse inequality \texttt{structured.py} evaluates $B(z)$ modulo $30089$ with $\chi_r(x)=14004^{rx}$ and $z_{tx}=(x+1)^t$ for $0\le t\le12$ and $0\le x\le7$. Since $14004^4=-1\ (30089)$ the character substitution is valid. The rank is $50$, so some minor of order $50$ is a nonzero Laurent polynomial and Lemma~\ref{laurent} applies.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!9] (-4.08,2.376) rectangle (-3.0957,2.5671);
\fill[glowblue] (-3.06,2.376) rectangle (-2.0757,2.5671);
\fill[black!9] (-2.04,2.376) rectangle (-1.0557,2.5671);
\fill[glowblue] (-1.02,2.376) rectangle (-0.0357,2.5671);
\fill[black!9] (0,2.376) rectangle (0.9843,2.5671);
\fill[glowblue] (1.02,2.376) rectangle (2.0043,2.5671);
\fill[black!9] (2.04,2.376) rectangle (3.0243,2.5671);
\fill[glowblue] (3.06,2.376) rectangle (4.0443,2.5671);
\fill[black!9] (-4.08,2.178) rectangle (-3.0957,2.3691);
\fill[glowblue] (-3.06,2.178) rectangle (-2.0757,2.3691);
\fill[black!9] (-2.04,2.178) rectangle (-1.0557,2.3691);
\fill[glowblue] (-1.02,2.178) rectangle (-0.0357,2.3691);
\fill[black!9] (0,2.178) rectangle (0.9843,2.3691);
\fill[glowblue] (1.02,2.178) rectangle (2.0043,2.3691);
\fill[black!9] (2.04,2.178) rectangle (3.0243,2.3691);
\fill[glowblue] (3.06,2.178) rectangle (4.0443,2.3691);
\fill[black!9] (-4.08,1.98) rectangle (-3.0957,2.1711);
\fill[glowblue] (-3.06,1.98) rectangle (-2.0757,2.1711);
\fill[black!9] (-2.04,1.98) rectangle (-1.0557,2.1711);
\fill[glowblue] (-1.02,1.98) rectangle (-0.0357,2.1711);
\fill[black!9] (0,1.98) rectangle (0.9843,2.1711);
\fill[glowblue] (1.02,1.98) rectangle (2.0043,2.1711);
\fill[black!9] (2.04,1.98) rectangle (3.0243,2.1711);
\fill[glowblue] (3.06,1.98) rectangle (4.0443,2.1711);
\fill[black!9] (-4.08,1.782) rectangle (-3.0957,1.9731);
\fill[glowblue] (-3.06,1.782) rectangle (-2.0757,1.9731);
\fill[black!9] (-2.04,1.782) rectangle (-1.0557,1.9731);
\fill[glowblue] (-1.02,1.782) rectangle (-0.0357,1.9731);
\fill[black!9] (0,1.782) rectangle (0.9843,1.9731);
\fill[glowblue] (1.02,1.782) rectangle (2.0043,1.9731);
\fill[black!9] (2.04,1.782) rectangle (3.0243,1.9731);
\fill[glowblue] (3.06,1.782) rectangle (4.0443,1.9731);
\fill[black!9] (-4.08,1.584) rectangle (-3.0957,1.7751);
\fill[glowblue] (-3.06,1.584) rectangle (-2.0757,1.7751);
\fill[black!9] (-2.04,1.584) rectangle (-1.0557,1.7751);
\fill[glowblue] (-1.02,1.584) rectangle (-0.0357,1.7751);
\fill[black!9] (0,1.584) rectangle (0.9843,1.7751);
\fill[glowblue] (1.02,1.584) rectangle (2.0043,1.7751);
\fill[black!9] (2.04,1.584) rectangle (3.0243,1.7751);
\fill[glowblue] (3.06,1.584) rectangle (4.0443,1.7751);
\fill[black!9] (-4.08,1.386) rectangle (-3.0957,1.5771);
\fill[glowblue] (-3.06,1.386) rectangle (-2.0757,1.5771);
\fill[black!9] (-2.04,1.386) rectangle (-1.0557,1.5771);
\fill[glowblue] (-1.02,1.386) rectangle (-0.0357,1.5771);
\fill[black!9] (0,1.386) rectangle (0.9843,1.5771);
\fill[glowblue] (1.02,1.386) rectangle (2.0043,1.5771);
\fill[black!9] (2.04,1.386) rectangle (3.0243,1.5771);
\fill[glowblue] (3.06,1.386) rectangle (4.0443,1.5771);
\fill[black!9] (-4.08,1.188) rectangle (-3.0957,1.3791);
\fill[glowblue] (-3.06,1.188) rectangle (-2.0757,1.3791);
\fill[black!9] (-2.04,1.188) rectangle (-1.0557,1.3791);
\fill[glowblue] (-1.02,1.188) rectangle (-0.0357,1.3791);
\fill[black!9] (0,1.188) rectangle (0.9843,1.3791);
\fill[glowblue] (1.02,1.188) rectangle (2.0043,1.3791);
\fill[black!9] (2.04,1.188) rectangle (3.0243,1.3791);
\fill[glowblue] (3.06,1.188) rectangle (4.0443,1.3791);
\fill[glowblue] (-4.08,0.99) rectangle (-3.0957,1.1811);
\fill[black!9] (-3.06,0.99) rectangle (-2.0757,1.1811);
\fill[glowblue] (-2.04,0.99) rectangle (-1.0557,1.1811);
\fill[black!9] (-1.02,0.99) rectangle (-0.0357,1.1811);
\fill[glowblue] (0,0.99) rectangle (0.9843,1.1811);
\fill[black!9] (1.02,0.99) rectangle (2.0043,1.1811);
\fill[glowblue] (2.04,0.99) rectangle (3.0243,1.1811);
\fill[black!9] (3.06,0.99) rectangle (4.0443,1.1811);
\fill[glowblue] (-4.08,0.792) rectangle (-3.0957,0.9831);
\fill[black!9] (-3.06,0.792) rectangle (-2.0757,0.9831);
\fill[glowblue] (-2.04,0.792) rectangle (-1.0557,0.9831);
\fill[black!9] (-1.02,0.792) rectangle (-0.0357,0.9831);
\fill[glowblue] (0,0.792) rectangle (0.9843,0.9831);
\fill[black!9] (1.02,0.792) rectangle (2.0043,0.9831);
\fill[glowblue] (2.04,0.792) rectangle (3.0243,0.9831);
\fill[black!9] (3.06,0.792) rectangle (4.0443,0.9831);
\fill[glowblue] (-4.08,0.594) rectangle (-3.0957,0.7851);
\fill[black!9] (-3.06,0.594) rectangle (-2.0757,0.7851);
\fill[glowblue] (-2.04,0.594) rectangle (-1.0557,0.7851);
\fill[black!9] (-1.02,0.594) rectangle (-0.0357,0.7851);
\fill[glowblue] (0,0.594) rectangle (0.9843,0.7851);
\fill[black!9] (1.02,0.594) rectangle (2.0043,0.7851);
\fill[glowblue] (2.04,0.594) rectangle (3.0243,0.7851);
\fill[black!9] (3.06,0.594) rectangle (4.0443,0.7851);
\fill[glowblue] (-4.08,0.396) rectangle (-3.0957,0.5871);
\fill[glowblue] (-3.06,0.396) rectangle (-2.0757,0.5871);
\fill[black!9] (-2.04,0.396) rectangle (-1.0557,0.5871);
\fill[glowblue] (-1.02,0.396) rectangle (-0.0357,0.5871);
\fill[black!9] (0,0.396) rectangle (0.9843,0.5871);
\fill[glowblue] (1.02,0.396) rectangle (2.0043,0.5871);
\fill[black!9] (2.04,0.396) rectangle (3.0243,0.5871);
\fill[glowblue] (3.06,0.396) rectangle (4.0443,0.5871);
\fill[glowblue] (-4.08,0.198) rectangle (-3.0957,0.3891);
\fill[glowblue] (-3.06,0.198) rectangle (-2.0757,0.3891);
\fill[black!9] (-2.04,0.198) rectangle (-1.0557,0.3891);
\fill[glowblue] (-1.02,0.198) rectangle (-0.0357,0.3891);
\fill[black!9] (0,0.198) rectangle (0.9843,0.3891);
\fill[glowblue] (1.02,0.198) rectangle (2.0043,0.3891);
\fill[black!9] (2.04,0.198) rectangle (3.0243,0.3891);
\fill[glowblue] (3.06,0.198) rectangle (4.0443,0.3891);
\fill[glowblue] (-4.08,0) rectangle (-3.0957,0.1911);
\fill[glowblue] (-3.06,0) rectangle (-2.0757,0.1911);
\fill[glowblue] (-2.04,0) rectangle (-1.0557,0.1911);
\fill[black!9] (-1.02,0) rectangle (-0.0357,0.1911);
\fill[glowblue] (0,0) rectangle (0.9843,0.1911);
\fill[black!9] (1.02,0) rectangle (2.0043,0.1911);
\fill[glowblue] (2.04,0) rectangle (3.0243,0.1911);
\fill[black!9] (3.06,0) rectangle (4.0443,0.1911);
\node[] at (0,-0.35) {Detectors $0$ to $7$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 40.}} Exactly $55$ retained readings on $8$ sites, drawn one setting per row. Only the last $3$ settings mix the two parities. The rank drops by $5$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{One choice of roots of unity for all patterns.} Let $M=(n-1)L$, $B_0=2n-1$, $A_0=B_0^M-1$ and enumerate the free variables by $0\le j<M$. Take a power $Q_0$ of $2$ with $Q_0>2n A_0$ and a primitive $Q_0$th root $\xi$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Assigning the $j$th variable the value $\xi^{B_0^j}$ preserves the rank of every pattern simultaneously.
\end{proposition}

\begin{proof}
Multiply each nonzero minor by a monomial shifting every exponent by $n-1$. The exponents of each term are now base-$B_0$ digits. Substituting $X^{B_0^j}$ for the $j$th variable gives distinct powers of $X$ of degrees at most $A_0$. The resulting polynomial is nonzero over the field $K$ generated by the character values. Since these values are $n$th roots of unity, $[K:\mathbb Q]\le n$. By the tower law
$$[K(\xi):K]\ge Q_0/(2n)> A_0$$
using the degree $Q_0/2$ of a primitive root of order a power of $2$. Thus the polynomial remains nonzero at $\xi$, as required.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The bound on $Q_0$ serves only to prove existence. The worst rank in cyclic groups in Theorem~\ref{H} uses no assumption on minors in prime order. The classification in Theorem~\ref{I} uses the prime case of Theorem~\ref{E}.

\smallskip
\noindent\textit{An assignment criterion for individual patterns.} There is an affirmative result for arbitrary detector sets with no subgroup assumptions.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Coloring times]\label{timing}
Take sets of shifts $D'_t\subset G^\times$ independent on $R_t$, with each shift used at most $n$ times and $\sum_t|D'_t|=b(R)$. Such sets exist. Discard sets of size at most one, and optionally one further set. Join $2$ remaining times if their shift sets intersect. If this graph admits a proper coloring with $n$ colors, then Conjecture~\ref{shifts} holds for the pattern. In particular it holds with at most $n+1$ times having $2$ or more readings, irrespective of the number of other times.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Use the maximizing assignment described after Conjecture~\ref{shifts}. Repeated shifts at one time would give proportional columns, so the assigned shifts give the required sets. Identify colors with elements $x\in G$. At a colored time use the arrows $(x,x+u)$ with $x$ its color and $u\in D'_t$. No arrow repeats. For each shift, distribute its remaining occurrences among distinct unused sources for that shift, possible by the bound $n$. Spatial independence is unaffected.

Choose nonsingular spatial minors on these assignments. At each colored time the exponent of the chosen source equals the number of rows in the minor at this time. Thus every arrow starts there, and the other exponents identify its targets. A single arrow is also determined by its divergence. The one remaining time receives precisely the columns left over. Hence the product of the chosen minors is a nonzero Laurent coefficient. Lemma~\ref{laurent} finishes the proof. For the last assertion the coloring needs at most $n$ distinct colors after one time is removed.
\end{proof}

The argument allows a choice between common source and common target independently at each of the colored times. In that version one must check directly that no ordered pair is repeated. For a list of arbitrary normalized Hadamard matrices one obtains the same lower bound from any list of distinct directed columns with nonsingular spatial minors for which all but one time have a common source or target within that time. It is the replacement of assigned arrows by others of the same shift without rechecking those minors that uses the character table.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.15pt,->,>=stealth,shorten >=6.5pt] (0,2.51) to (1.16,1.35);
\draw[glowblue,line width=1.15pt,->,>=stealth,shorten >=6.5pt] (0,2.51) to (0,0.19);
\draw[glowblue,line width=1.15pt,->,>=stealth,shorten >=6.5pt] (0,2.51) to (-1.16,1.35);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (0,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (1.16,1.35) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (0,0.19) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (-1.16,1.35) {$3$};
\node[] at (0,-0.38) {Source at $0$};
\draw[glowgold,line width=1.15pt,->,>=stealth,shorten >=6.5pt] (7.885,1.35) to (6.725,2.51);
\draw[glowgold,line width=1.15pt,->,>=stealth,shorten >=6.5pt] (6.725,0.19) to (6.725,2.51);
\draw[glowgold,line width=1.15pt,->,>=stealth,shorten >=6.5pt] (5.565,1.35) to (6.725,2.51);
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (6.725,2.51) {$0$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (7.885,1.35) {$1$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (6.725,0.19) {$2$};
\node[circle,draw=black!65,fill=white,inner sep=.65pt,minimum size=4.2mm] at (5.565,1.35) {$3$};
\node[] at (6.725,-0.38) {Target at $0$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 41.}} On these stars the exponent at $0$ is respectively $3$ and $-3$. Reversing every arrow interchanges the signs of the exponents.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We can now settle the first composite order for all patterns, including those outside nested families of cosets.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[The $2$ groups of order $4$]\label{orderfour}
Conjecture~\ref{shifts} holds for $\mathbb Z_4$ and $\mathbb Z_2^2$ for any number of settings. In particular it holds for every group of order at most $5$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Choose the independent sets $D'_t$ of Proposition~\ref{timing}. If at most $5$ have size at least $2$, that proposition applies. Otherwise the bound of $12$ on the total forces exactly $6$ sets of size $2$ and no singletons. Each shift occurs $4$ times. Hence each of the $3$ possible pairs occurs twice.

Write $ij$ for the arrow from $i$ to $j$, using $3=1+2$ in the binary group. The following assignments use only sources or only targets as centers at the respective times.
$$\begin{array}{|c|cc|cc|cc|}\hline
D'_t & \{1,2\}&\{1,2\}&\{1,3\}&\{1,3\}&\{2,3\}&\{2,3\}\\
 \hline
\mathbb Z_4 &01,02&30,20&12,10&23,21&31,32&13,03\\
\mathbb Z_2^2 &01,02&10,20&23,21&32,12&31,30&13,03\\
 \hline
\end{array}$$
In either row every arrow occurs once. The exponent at the center forces both arrows to leave it or both to enter it. The other exponents then determine the $2$ endpoints. Thus the product of the chosen spatial minors survives in the determinant. This proves equality. The binary case also follows from Corollary~\ref{allfour} on taking the complete graph with complex entries. The remaining orders are prime.
\end{proof}

The program \texttt{four.py} checks both assignments. The freedom to choose among all arrows of a given shift is significant. We examine what happens when some entries are known.

\smallskip
\noindent\textit{Phases on sites and phases on pairs.} Take arbitrary normalized Hadamard matrices $H_t$ and a set $E$ of ordered pairs of distinct sites. For $J\subset E$ put
$$A_t(J)=\left[H_t(x,i)\overline{H_t(x,j)}\right]_{x\in R_t,\,(i,j)\in J},\qquad b_E(R)=\min_{J\subset E}\left(|E|-|J|+\sum_t\operatorname{rank}A_t(J)\right)$$
and let $q_E(R)$ be the generic complex rank obtained by multiplying each column $(i,j)$ at time $t$ by $z_{ti}/z_{tj}$ and stacking the matrices. For symmetric $E$ this is the real rank on the corresponding self-adjoint matrices by complexification. If the multiplier of each ordered pair were free at every time, the rank would be $b_E(R)$ by Lemma~\ref{rado} and expansion in the independent variables. In particular $q_E(R)\le b_E(R)$.

For the full set of ordered pairs and one Fourier table, the equality $q_E(R)=b_E(R)$ is Conjecture~\ref{shifts}. For a Walsh table and symmetric support this is the complex case of Question~\ref{cycles}, by grouping all columns of the same shift. The programs \texttt{tables.py} and \texttt{graphs.py} compare the $2$ ranks by reduction modulo primes. All $4770$ comparisons agree. There is also a reason to consider the equality for full support even when the tables vary.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
For $E$ consisting of all $d=n(n-1)$ ordered pairs of distinct sites we have
$$b_E(R)\ge\min\{d,m-[m/n]\},\qquad m=\sum_t|R_t|$$
Consequently equality of the $2$ ranks on full support for all patterns in a given order would imply the minimum rank and the deletion threshold of Theorem~\ref{H} for arbitrary Hadamard tables of that order with generic phases.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For $J\subset E$ let $C$ be the largest number of its arrows with a common source. Then $|J|\le nC$. The corresponding $C$ columns at time $t$ form a conjugated restriction of $H_t$ up to invertible row factors. Their rank is at least $|R_t|C/n$ by the squared Frobenius norm bound. Hence the expression to be minimized is at least
$$d-nC+mC/n\ge\min\{d,m-m/n\}$$
by taking the endpoints $0,n-1$ for $C$. Integrality gives the assertion. Complete settings and at most one partial setting give the matching upper bound on the minimum by the trace constraint.
\end{proof}

For a proper support, the equality can fail even with a single Fourier table. The obstruction is visible when one setting separates the rows of an unknown rectangular block and another separates its columns.

Consider two disjoint sets of sites and suppose only their mutual correlations are unknown. By illuminating one set with a given phase vector and resolving the other, we can learn a matrix times a vector. Exchanging the roles of the sets gives a row measurement. Both experiments tell us the same scalar when we project at both ends. Counting this scalar twice would overstate the information.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A rectangular support]\label{rect}
Let $a,b\ge2$ and use the Fourier table of $G=\mathbb Z_a\times\mathbb Z_b\times\mathbb Z_3$. Put
$$X=\{(i,0,0):i\in\mathbb Z_a\},\qquad Y=\{(0,j,1):j\in\mathbb Z_b\},\qquad E=(X\times Y)\cup(Y\times X)$$
Retain the detectors $(p,0,h)$ for all $p\in\mathbb Z_a$ and $h=0,1$ at each of $u$ settings. At each of $v$ further settings retain $(0,q,h)$ for all $q\in\mathbb Z_b$ and $h=0,1$. For $1\le u\le b$ and $1\le v\le a$ the $2$ ranks are
$$q_E(R)=2(au+bv-uv),\qquad b_E(R)=2\min(ab,au+bv)$$
In particular for $a=b=2$ and $u=v=1$ the actual rank is $6$ in place of $8$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $w=e^{2\pi\mathrm i/3}$. At either type of setting the $2$ orientations have factors $w^{-h}$ and $w^h$. The $2$ columns of these factors at $h=0,1$ are independent, so an invertible operation separates the $2$ orientations. Consider the block $B$ from $X$ to $Y$. At a setting of the first type, Fourier inversion in $p$ separates its rows. After removal of the nonzero source phases we have the vector
$$B y_t,\qquad y_t(j)=z_{t,(0,j,1)}^{-1}$$
Similarly a setting of the second type gives $x_t^tB$ with $x_t(i)=z_{t,(i,0,0)}$. Write $Y_0$ for the matrix of the $u$ columns $y_t$ and $X_0$ for that of the $v$ rows $x_t^t$. Generically their ranks are $u,v$, respectively, as witnessed by columns or rows of Fourier matrices. The kernel consists of maps
$$B:\mathbb C^b/\operatorname{ran}Y_0\to\ker X_0$$
of dimension $(b-u)(a-v)$. Equivalently, $BY_0$ and $X_0B$ share the $uv$ entries of $X_0BY_0$. The reverse orientation gives the same rank, since its coefficients are conjugate on the torus. This proves the first formula.

For independent pair multipliers the $2$ orientations still separate. On $X\times Y$ let a subset meet $r$ rows and $s$ columns. Its spatial ranks at the $2$ types of times are $r$ and $s$ by the same Fourier inversion. Its size is at most $rs$, with equality on a rectangle. Thus the maximum deficiency in this orientation is
$$\max_{0\le r\le a,\,0\le s\le b}(rs-ur-vs)=\max(0,ab-ua-vb)$$
by maximizing successively at the endpoints. This proves the other formula.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.28,1.56) rectangle (-0.6624,2.0618);
\fill[black!9] (-0.64,1.56) rectangle (-0.0224,2.0618);
\fill[black!9] (0,1.56) rectangle (0.6176,2.0618);
\fill[black!9] (0.64,1.56) rectangle (1.2576,2.0618);
\fill[glowblue] (-1.28,1.04) rectangle (-0.6624,1.5418);
\fill[black!9] (-0.64,1.04) rectangle (-0.0224,1.5418);
\fill[black!9] (0,1.04) rectangle (0.6176,1.5418);
\fill[black!9] (0.64,1.04) rectangle (1.2576,1.5418);
\fill[glowblue] (-1.28,0.52) rectangle (-0.6624,1.0218);
\fill[black!9] (-0.64,0.52) rectangle (-0.0224,1.0218);
\fill[black!9] (0,0.52) rectangle (0.6176,1.0218);
\fill[black!9] (0.64,0.52) rectangle (1.2576,1.0218);
\fill[glowblue] (-1.28,0) rectangle (-0.6624,0.5018);
\fill[black!9] (-0.64,0) rectangle (-0.0224,0.5018);
\fill[black!9] (0,0) rectangle (0.6176,0.5018);
\fill[black!9] (0.64,0) rectangle (1.2576,0.5018);
\node[] at (0,-0.35) {$By$};
\fill[glowgold] (3.2867,1.56) rectangle (3.9043,2.0618);
\fill[glowgold] (3.9267,1.56) rectangle (4.5443,2.0618);
\fill[glowgold] (4.5667,1.56) rectangle (5.1843,2.0618);
\fill[glowgold] (5.2067,1.56) rectangle (5.8243,2.0618);
\fill[black!9] (3.2867,1.04) rectangle (3.9043,1.5418);
\fill[black!9] (3.9267,1.04) rectangle (4.5443,1.5418);
\fill[black!9] (4.5667,1.04) rectangle (5.1843,1.5418);
\fill[black!9] (5.2067,1.04) rectangle (5.8243,1.5418);
\fill[black!9] (3.2867,0.52) rectangle (3.9043,1.0218);
\fill[black!9] (3.9267,0.52) rectangle (4.5443,1.0218);
\fill[black!9] (4.5667,0.52) rectangle (5.1843,1.0218);
\fill[black!9] (5.2067,0.52) rectangle (5.8243,1.0218);
\fill[black!9] (3.2867,0) rectangle (3.9043,0.5018);
\fill[black!9] (3.9267,0) rectangle (4.5443,0.5018);
\fill[black!9] (4.5667,0) rectangle (5.1843,0.5018);
\fill[black!9] (5.2067,0) rectangle (5.8243,0.5018);
\node[] at (4.5667,-0.35) {$x^tB$};
\fill[violetink] (7.8533,1.56) rectangle (8.4709,2.0618);
\fill[glowgold] (8.4933,1.56) rectangle (9.1109,2.0618);
\fill[glowgold] (9.1333,1.56) rectangle (9.7509,2.0618);
\fill[glowgold] (9.7733,1.56) rectangle (10.3909,2.0618);
\fill[glowblue] (7.8533,1.04) rectangle (8.4709,1.5418);
\fill[black!9] (8.4933,1.04) rectangle (9.1109,1.5418);
\fill[black!9] (9.1333,1.04) rectangle (9.7509,1.5418);
\fill[black!9] (9.7733,1.04) rectangle (10.3909,1.5418);
\fill[glowblue] (7.8533,0.52) rectangle (8.4709,1.0218);
\fill[black!9] (8.4933,0.52) rectangle (9.1109,1.0218);
\fill[black!9] (9.1333,0.52) rectangle (9.7509,1.0218);
\fill[black!9] (9.7733,0.52) rectangle (10.3909,1.0218);
\fill[glowblue] (7.8533,0) rectangle (8.4709,0.5018);
\fill[black!9] (8.4933,0) rectangle (9.1109,0.5018);
\fill[black!9] (9.1333,0) rectangle (9.7509,0.5018);
\fill[black!9] (9.7733,0) rectangle (10.3909,0.5018);
\node[] at (9.1333,-0.35) {Overlap};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 42.}} One orientation of a $4$ by $4$ rectangle after choosing bases adapted to the two probes. The purple entry is common to the row and the column, leaving $9$ independent invisible entries.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

The loss can be exactly a quarter of the predicted rank. Indeed put $x=u/b$ and $y=v/a$. The relative loss is
$$\frac{b_E(R)-q_E(R)}{b_E(R)}=\begin{cases}
xy/(x+y)&\text{if }x+y\le1\\
(1-x)(1-y)&\text{if }x+y\ge1
\end{cases}$$
The first expression is at most $(x+y)/4$ and the second at most $(2-x-y)^2/4$. Thus equality with $1/4$ holds precisely for $u=b/2$ and $v=a/2$, possible for every pair of even orders $a,b$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (9,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.97) to (9,0.97);
\node[anchor=east] at (-0.025,0.97) {$0.125$};
\draw[black!17] (0,1.94) to (9,1.94);
\node[anchor=east] at (-0.025,1.94) {$0.25$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.25,0) to (2.25,-0.065);
\node[anchor=north] at (2.25,-0.07) {$0.25$};
\draw[black!55] (4.5,0) to (4.5,-0.065);
\node[anchor=north] at (4.5,-0.07) {$0.5$};
\draw[black!55] (6.75,0) to (6.75,-0.065);
\node[anchor=north] at (6.75,-0.07) {$0.75$};
\draw[black!55] (9,0) to (9,-0.065);
\node[anchor=north] at (9,-0.07) {$1$};
\draw[black!55] (0,0) to (9,0);
\draw[black!55] (0,0) to (0,1.94);
\node[anchor=west] at (9.02,0) {$x$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.09,0.0388) (0.18,0.0776) (0.27,0.1164) (0.36,0.1552) (0.45,0.194) (0.54,0.2328) (0.63,0.2716) (0.72,0.3104) (0.81,0.3492) (0.9,0.388) (0.99,0.4268) (1.08,0.4656) (1.17,0.5044) (1.26,0.5432) (1.35,0.582) (1.44,0.6208) (1.53,0.6596) (1.62,0.6984) (1.71,0.7372) (1.8,0.776) (1.89,0.8148) (1.98,0.8536) (2.07,0.8924) (2.16,0.9312) (2.25,0.97) (2.34,1.0088) (2.43,1.0476) (2.52,1.0864) (2.61,1.1252) (2.7,1.164) (2.79,1.2028) (2.88,1.2416) (2.97,1.2804) (3.06,1.3192) (3.15,1.358) (3.24,1.3968) (3.33,1.4356) (3.42,1.4744) (3.51,1.5132) (3.6,1.552) (3.69,1.5908) (3.78,1.6296) (3.87,1.6684) (3.96,1.7072) (4.05,1.746) (4.14,1.7848) (4.23,1.8236) (4.32,1.8624) (4.41,1.9012) (4.5,1.94) (4.59,1.8632) (4.68,1.7879) (4.77,1.7142) (4.86,1.642) (4.95,1.5714) (5.04,1.5023) (5.13,1.4348) (5.22,1.3689) (5.31,1.3045) (5.4,1.2416) (5.49,1.1803) (5.58,1.1205) (5.67,1.0623) (5.76,1.0057) (5.85,0.9506) (5.94,0.8971) (6.03,0.8451) (6.12,0.7946) (6.21,0.7457) (6.3,0.6984) (6.39,0.6526) (6.48,0.6084) (6.57,0.5657) (6.66,0.5246) (6.75,0.485) (6.84,0.447) (6.93,0.4105) (7.02,0.3756) (7.11,0.3422) (7.2,0.3104) (7.29,0.2801) (7.38,0.2514) (7.47,0.2243) (7.56,0.1987) (7.65,0.1746) (7.74,0.1521) (7.83,0.1311) (7.92,0.1117) (8.01,0.0939) (8.1,0.0776) (8.19,0.0629) (8.28,0.0497) (8.37,0.038) (8.46,0.0279) (8.55,0.0194) (8.64,0.0124) (8.73,0.007) (8.82,0.0031) (8.91,0.0008) (9,0)};
\draw[glowblue,line width=1.1pt] (9.65,1.067) to (10.32,1.067);
\node[anchor=west] at (10.45,1.067) {$x=y$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 43.}} Fraction of the projected rank lost to the common measurements in a balanced rectangle. The largest loss occurs at half coverage in both directions.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For the directed problem alone one can keep just $X\times Y$, replace the third factor by $\mathbb Z_2$ and use only $h=0$. For $a=b=2$ and $u=v=1$ this gives ranks $3$ and $4$ with just $2$ detectors at each of $2$ settings on the Walsh table of order $8$. The support in that example is directed. The self-adjoint example uses a character of order $3$ to separate the $2$ orientations. Neither example settles Question~\ref{cycles} or Conjecture~\ref{shifts}. The program \texttt{rectangle.py} checks the $2$ rank calculations.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{question}
When every off-diagonal entry is unknown, do site phases attain $b_E(R)$ for arbitrary prescribed normalized Hadamard matrices and all retained detector sets?
\end{question}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\section{Rank bounds from the counts}\label{packing}

For $U_t=H_tD_t$ we now keep only the numbers $r_t=\#R_t$ of readings. The normalized Hadamard matrices $H_t$ of order $n$ can vary arbitrarily with $t$. We fix them before choosing generic phases, or use algebraic entries and the phases of Lemma~\ref{laurent}. The rank of the complexified measurement matrix is $q(R)$ by Section~\ref{sep}. With $d=n(n-1)$ and $m=\sum_t r_t$ put
$$Q(m)=\min\{d,m-[m/n]\}$$
as in the cyclic case of Theorem~\ref{H}. Taking as many complete settings as possible and at most one partial setting gives rank at most $Q(m)$ by the trace constraint. We seek the reverse inequality for every pattern.

We can often count the working detectors before we know which ones they are. At a given time this tells us the dimension available for measuring spin amplitudes. To apply it to correlations, fix the first end of a bond. Dividing by the nonzero amplitude of that end leaves an ordinary measurement at the second end. This is the reason for grouping the unknowns in stars.

The entries of row $i$ of the unknown matrix correspond to the star $S_i=\{(i,j)\mid j\ne i\}$. Use any $k$ distinct sources and let $E$ be the union of their stars. For $J\subset E$ put
$$A_t(J)=\big[H_t(x,i)\overline{H_t(x,j)}\big]_{x\in R_t,\ (i,j)\in J},\qquad h_r(c)=\left\lceil\frac{rc}{n}\right\rceil$$
so $A_t(J)$ is the spatial matrix before introducing the phases. At each time restrict the available arrows to a set $P_t\subset E$. We can omit times and order those used for elimination as we wish.

The following choices make the phase exponents determine the assignment of arrows. With $c_i=\#(J\cap S_i)$ the last column gives the number $b_t$ of columns guaranteed in a single star.
\begin{center}
\begin{tabular}{|l|c|c|}\hline
Choice & $P_t$ & $b_t$\\
 \hline
Single source & $S_i$ & $c_i$\\
Eliminate $i$ & $S_i\cup(S_j-\{(j,i)\})$ & $\max(c_i,c_j-1)$\\
Last time & $\bigcup_{i\in I}S_i$ & $\max_{i\in I}c_i$\\
 \hline
\end{tabular}
\end{center}

In the middle case $i\ne j$ and no later set $P_t$ may use source $i$. In the last case $I$ is any nonempty subset of our sources. Only one time in the entire minor may use this last rule.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!9] (-1.42,1.844) rectangle (-0.8719,2.2889);
\fill[glowblue] (-0.852,1.844) rectangle (-0.3039,2.2889);
\fill[glowblue] (-0.284,1.844) rectangle (0.2641,2.2889);
\fill[glowblue] (0.284,1.844) rectangle (0.8321,2.2889);
\fill[glowblue] (0.852,1.844) rectangle (1.4001,2.2889);
\fill[black!9] (-1.42,1.383) rectangle (-0.8719,1.8279);
\fill[black!9] (-0.852,1.383) rectangle (-0.3039,1.8279);
\fill[black!9] (-0.284,1.383) rectangle (0.2641,1.8279);
\fill[black!9] (0.284,1.383) rectangle (0.8321,1.8279);
\fill[black!9] (0.852,1.383) rectangle (1.4001,1.8279);
\fill[black!9] (-1.42,0.922) rectangle (-0.8719,1.3669);
\fill[black!9] (-0.852,0.922) rectangle (-0.3039,1.3669);
\fill[black!9] (-0.284,0.922) rectangle (0.2641,1.3669);
\fill[black!9] (0.284,0.922) rectangle (0.8321,1.3669);
\fill[black!9] (0.852,0.922) rectangle (1.4001,1.3669);
\fill[black!9] (-1.42,0.461) rectangle (-0.8719,0.9059);
\fill[black!9] (-0.852,0.461) rectangle (-0.3039,0.9059);
\fill[black!9] (-0.284,0.461) rectangle (0.2641,0.9059);
\fill[black!9] (0.284,0.461) rectangle (0.8321,0.9059);
\fill[black!9] (0.852,0.461) rectangle (1.4001,0.9059);
\fill[black!9] (-1.42,0) rectangle (-0.8719,0.4449);
\fill[black!9] (-0.852,0) rectangle (-0.3039,0.4449);
\fill[black!9] (-0.284,0) rectangle (0.2641,0.4449);
\fill[black!9] (0.284,0) rectangle (0.8321,0.4449);
\fill[black!9] (0.852,0) rectangle (1.4001,0.4449);
\node[] at (0,-0.35) {Single source};
\fill[black!9] (3.1467,1.844) rectangle (3.6948,2.2889);
\fill[glowblue] (3.7147,1.844) rectangle (4.2628,2.2889);
\fill[glowblue] (4.2827,1.844) rectangle (4.8308,2.2889);
\fill[glowblue] (4.8507,1.844) rectangle (5.3988,2.2889);
\fill[glowblue] (5.4187,1.844) rectangle (5.9668,2.2889);
\fill[black!9] (3.1467,1.383) rectangle (3.6948,1.8279);
\fill[black!9] (3.7147,1.383) rectangle (4.2628,1.8279);
\fill[glowgold] (4.2827,1.383) rectangle (4.8308,1.8279);
\fill[glowgold] (4.8507,1.383) rectangle (5.3988,1.8279);
\fill[glowgold] (5.4187,1.383) rectangle (5.9668,1.8279);
\fill[black!9] (3.1467,0.922) rectangle (3.6948,1.3669);
\fill[black!9] (3.7147,0.922) rectangle (4.2628,1.3669);
\fill[black!9] (4.2827,0.922) rectangle (4.8308,1.3669);
\fill[black!9] (4.8507,0.922) rectangle (5.3988,1.3669);
\fill[black!9] (5.4187,0.922) rectangle (5.9668,1.3669);
\fill[black!9] (3.1467,0.461) rectangle (3.6948,0.9059);
\fill[black!9] (3.7147,0.461) rectangle (4.2628,0.9059);
\fill[black!9] (4.2827,0.461) rectangle (4.8308,0.9059);
\fill[black!9] (4.8507,0.461) rectangle (5.3988,0.9059);
\fill[black!9] (5.4187,0.461) rectangle (5.9668,0.9059);
\fill[black!9] (3.1467,0) rectangle (3.6948,0.4449);
\fill[black!9] (3.7147,0) rectangle (4.2628,0.4449);
\fill[black!9] (4.2827,0) rectangle (4.8308,0.4449);
\fill[black!9] (4.8507,0) rectangle (5.3988,0.4449);
\fill[black!9] (5.4187,0) rectangle (5.9668,0.4449);
\node[] at (4.5667,-0.35) {Elimination};
\fill[black!9] (7.7133,1.844) rectangle (8.2615,2.2889);
\fill[glowblue] (8.2813,1.844) rectangle (8.8295,2.2889);
\fill[glowblue] (8.8493,1.844) rectangle (9.3975,2.2889);
\fill[glowblue] (9.4173,1.844) rectangle (9.9655,2.2889);
\fill[glowblue] (9.9853,1.844) rectangle (10.5335,2.2889);
\fill[glowgold] (7.7133,1.383) rectangle (8.2615,1.8279);
\fill[black!9] (8.2813,1.383) rectangle (8.8295,1.8279);
\fill[glowgold] (8.8493,1.383) rectangle (9.3975,1.8279);
\fill[glowgold] (9.4173,1.383) rectangle (9.9655,1.8279);
\fill[glowgold] (9.9853,1.383) rectangle (10.5335,1.8279);
\fill[sea] (7.7133,0.922) rectangle (8.2615,1.3669);
\fill[sea] (8.2813,0.922) rectangle (8.8295,1.3669);
\fill[black!9] (8.8493,0.922) rectangle (9.3975,1.3669);
\fill[sea] (9.4173,0.922) rectangle (9.9655,1.3669);
\fill[sea] (9.9853,0.922) rectangle (10.5335,1.3669);
\fill[black!9] (7.7133,0.461) rectangle (8.2615,0.9059);
\fill[black!9] (8.2813,0.461) rectangle (8.8295,0.9059);
\fill[black!9] (8.8493,0.461) rectangle (9.3975,0.9059);
\fill[black!9] (9.4173,0.461) rectangle (9.9655,0.9059);
\fill[black!9] (9.9853,0.461) rectangle (10.5335,0.9059);
\fill[black!9] (7.7133,0) rectangle (8.2615,0.4449);
\fill[black!9] (8.2813,0) rectangle (8.8295,0.4449);
\fill[black!9] (8.8493,0) rectangle (9.3975,0.4449);
\fill[black!9] (9.4173,0) rectangle (9.9655,0.4449);
\fill[black!9] (9.9853,0) rectangle (10.5335,0.4449);
\node[] at (9.1333,-0.35) {Last setting};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 44.}} Allowed ordered pairs for $5$ sites. In the middle panel exclusion of the backward arrow frees the exponent of the first source from cancellation.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Eliminating sources]\label{pack}
With these choices we have
$$\begin{aligned}
q(R)&\ge k(n-1)+\min_{J\subset E}\left(\sum_t\operatorname{rank}A_t(J\cap P_t)-\#J\right)\\
&\ge k(n-1)+\min_{(c_i)}\left(\sum_t h_{r_t}(b_t)-\sum_i c_i\right)
\end{aligned}$$
where the last minimum is over integers $0\le c_i\le n-1$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Set the columns outside $P_t$ to zero at time $t$. By Lemma~\ref{rado} the first expression on the right is the maximum number of distinct arrows assignable to times with independent columns at each time. Choose such an assignment and as many rows at each time as assigned columns, giving a nonsingular minor there. In the determinant of the resulting minor of the original matrix the product of these determinants occurs up to sign. We must check that its monomial specifies the assignment even among competitors ignoring all the restrictions.

The monomial contributed at time $t$ is the product of $Z_{ti}Z_{tj}^{-1}$ over its assigned arrows $(i,j)$. At a single source the exponent of its phase equals the number of arrows used at this time. Matching this exponent forces every source, and the negative exponents then determine the targets. In the middle case the exponent at $i$ is the entire number of arrows from $i$ still available in the chosen minor. Indeed no arrow at this time enters $i$ and no later time uses it as a source. This forces all these arrows and forbids any entering $i$. Subtract their exponent vectors. The remaining arrows at this time have the single source $j$ and are forced as before. At the last time the unused arrows are prescribed. This proves uniqueness and hence the first inequality by specialization.

For a fixed source $i$, divide the rows by the factors $H_t(x,i)$. The resulting submatrix of $\bar H_t$ has operator norm at most one and, for $b_t$ columns, squared Frobenius norm $r_t b_t/n$. Its rank is at least $h_{r_t}(b_t)$, proving the second inequality.
\end{proof}

For instance, partition the times into $n$ groups with totals $m_i$ and assign each group to one star. Then
$$q(R)\ge\sum_i\min(m_i,n-1)$$
since $n-1-c+\lceil m_i c/n\rceil\ge\min(m_i,n-1)$. Indeed for $m_i\ge n-1$ the ceiling is at least $c$, and otherwise $(n-m_i)(n-c)>0$ gives the claim.

If the positive counts $\min(r_t,n-1)$ divide $n-1$ and form a chain under divisibility, group them in decreasing order into sums of $n-1$. The space left in an unfinished sum is a multiple of the next count. Thus $q(R)=\min(d,c(R))$, stopping after $n$ complete groups if necessary. If instead the positive $r_t$ divide $n$ and form such a chain, use groups of sum $n$. This gives $q(R)\ge Q(m)$. In particular any $n^2-1$ readings suffice in Walsh order if each positive count is a power of $2$, without conditions on the detector labels.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{Counts by star} & \textcolor{glowblue}{Readings} & \textcolor{glowblue}{Rank}\\
\hline
$5$ & $(4),(2,2),(2,1,1),(1,1,1,1)$ & $16$ & $16$\\
\hline
$7$ & $(6),(3,3),(3,1,1,1)$ & $18$ & $18$\\
\hline
$9$ & $(8),(4,4),(4,2,2)$ & $24$ & $24$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 18.}} Each group fills one whole star. When the divisibility condition holds, the order in which the detector lists were recorded is immaterial.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

For arbitrary counts we first consider $m=kn-1$ with $1\le k\le n$. Arrange the times in any order along $k$ consecutive lists of $n$ slots, one list per star. Leave the first slot empty and give each time $r_t$ successive slots. Each time lies inside one star or crosses a single boundary. Eliminate the single sources first, then the crossings from one end. At a crossing write $a,b$ for the numbers of slots on the left and right and $c,v$ for the corresponding star variables. Elimination from the left gives
$$(a+b)\max(c,v-1)\ge ac+bv-b$$
so relative to $(ac+bv)/n$ we lose at most $b/n$. Elimination from the right costs at most $a/n$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Bounds in every order]\label{universal}
With $k=\min(n,[m/n]+1)$ we have
$$q(R)\ge Q(m)-[k/2]$$
under the phase assumptions above. At $m=kn-1$ we have $q(R)\ge Q(m)$ if, after reserving one setting, the other counts fit into $k$ groups of capacity $n$. In particular this holds for at most $k+1$ nonempty settings. For $L=n,n+1$ the minimum Hamming distance is $n(L-n)+2$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
At $m=kn-1$ choose the direction giving the smaller total loss. The sum of the reference values $(ac+bv)/n$ at the crossings and $r_t c_i/n$ at times within one star is $\sum_i c_i-c_1/n$, numbering our stars from $1$. There is at most one crossing per boundary and $a+b\le n$. Relative to $\sum_i c_i$ the loss including the empty slot is at most
$$\frac{k-1}{2}+\frac{n-1}{n}$$
whose integer part is at most $[k/2]$. Apply Proposition~\ref{pack}.

For $m<n^2$ we can append $kn-1-m$ formal readings, each at a new time, then delete them at a rank cost of at most their number. The target drops by exactly this amount since
$$k(n-1)-(kn-1-m)=m-[m/n]$$
and the surviving minor involves only the original variables. For $m\ge n^2$ retain $n^2-1$ readings. This proves the general bound.

For the sharper assertion let $m_i$ be the group totals, $r$ the reserved count and $C=\max_i c_i$. Use single stars in the groups and all $k$ stars at the reserved time, eliminated last. Then
$$\sum_i\frac{m_i c_i}{n}+\frac{rC}{n}\ge\sum_i c_i-\frac Cn$$
since $\sum_i(n-m_i)=r+1$. As $C<n$, integrality gives the claim. With at most $k+1$ settings each unreserved time can have its own star. For $L=n,n+1$ this covers any $n^2-1$ readings. The trace obstruction at $n^2-2$ readings in Theorem~\ref{H} gives the stated distance.
\end{proof}

The same augmentation argument reduces the sharp bound to $m=kn-1$ whenever appending single readings at new times and deleting surplus readings preserve the hypotheses. To handle these totals we separate the times into short lists of counts, always omitting zeros.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.24,1.765) {$1$};
\fill[black!13] (0,1.45) rectangle (1.3417,2.08);
\fill[glowblue] (1.3638,1.45) rectangle (8.1605,2.08);
\node[white] at (4.7731,1.765) {$5$};
\fill[glowgold] (8.1825,1.45) rectangle (10.888,2.08);
\node[white] at (9.5463,1.765) {$2$};
\node[anchor=east] at (-0.24,1.04) {$2$};
\fill[glowgold] (0,0.725) rectangle (5.433,1.355);
\node[white] at (2.7275,1.04) {$4$};
\fill[sea] (5.455,0.725) rectangle (10.888,1.355);
\node[white] at (8.1825,1.04) {$4$};
\node[anchor=east] at (-0.24,0.315) {$3$};
\fill[violetink] (0,0) rectangle (4.0693,0.63);
\node[white] at (2.0456,0.315) {$3$};
\fill[glowblue!76] (4.0913,0) rectangle (10.888,0.63);
\node[white] at (7.5006,0.315) {$5$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 45.}} At $m=23$ the readings fit into $3$ lists of length $8$ with one empty slot. The settings of widths $6$ and $3$ cross a boundary. Numbers inside the lists count occupied slots of a single color.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Reduction to shorter lists]\label{countblocks}
From counts of sum $kn-1$ remove successively nonempty blocks of sum divisible by $n$, minimal for inclusion, until none remains. Each removed block has sum $jn$ and at most $n$ terms. The remainder has sum $j'n-1$ and becomes such a minimal block on adjoining a $1$. Call $j,j'$ the respective heights.

It suffices to obtain
$$\sum_t h_{r_t}(b_t)\ge\sum_i c_i$$
separately for each part, using as many stars as its height and allowing a reserved last time only in the remainder. The same holds with the actual ranks in Proposition~\ref{pack}.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
A proper nonempty sublist of sum divisible by $n$ after adjoining the $1$ would give such a sublist of the remainder, by taking the complement if necessary. In a minimal block the partial sums before the last term, including zero, are distinct modulo $n$. Thus there are at most $n$ terms. The heights sum to $k$. Use disjoint stars and times for the parts, and add the inequalities in Proposition~\ref{pack}. We can eliminate the removed blocks first since no later part uses their sources.
\end{proof}

The removed blocks are the minimal zero-sum sequences over $\mathbb Z_n$. We regard a sequence as a multiset and represent the residues by $1,\ldots,n$, so that the singleton $(n)$ is allowed. The remainders come from the minimal sequences containing a $1$, by deleting one such term. The height counts the stars needed in the given coordinates. The minimum height over all multiplications by units is called the index.

This distinction matters even for long sequences. When the length of a minimal sequence exceeds $n/2+1$, deleting one term leaves a zero-sum-free sequence of length greater than $n/2$. By Savchev and Chen \cite{SC} some unit makes the sum of its least positive representatives less than $n$. Restoring the deleted term in these coordinates gives a positive multiple of $n$ strictly below $2n$. Thus the index is one. For instance in $\mathbb Z_7$ multiplication by $5$ takes $(3,3,3,3,2)$ to $(1,1,1,1,3)$. For the original detector counts we still have to fill $2$ stars.

Give a removed block $j$ lists of $n$ slots without any empty slot. In the remainder the adjoined $1$ again means an empty slot at the start. In either part every internal boundary has a crossing, since otherwise the nonempty suffix would have sum divisible by $n$. A part of height one works by the single star estimate. For larger heights the counts in a removed block are at most $n-1$ and those in the remainder at most $n-2$. Indeed a count $n-1$ in the latter would leave a nonempty sum divisible by $n$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Short lists]\label{cert}
The inequality in Lemma~\ref{countblocks} can always be obtained for removed blocks of height $j\le3$, remainders of height $j'\le2$ and remainders with at most $j'+1$ terms.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For $2\le j\le3$ the better direction costs at most $(j-1)(n-1)/(2n)<1$. For $j'=2$ leave the only crossing until last and use both stars without an excluded edge. The crossing costs nothing and the empty slot costs at most $(n-1)/n$. Integrality settles both cases. For the last assertion reserve one time and use the group estimate in Theorem~\ref{universal}.
\end{proof}

We give an application independent of any enumeration. If each count is small, then so are the heights of the blocks. The only other difficulty is the empty slot. We can transfer its cost to a star with the smallest number of selected columns.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Counts for $n=6$} & \textcolor{glowblue}{Sum} & \textcolor{glowblue}{Height} & \textcolor{glowblue}{Kind}\\
\hline
$2,4$ & $6$ & $1$ & Removed\\
\hline
$4,4,4$ & $12$ & $2$ & Removed\\
\hline
$3,2$ & $5$ & $1$ & Remainder\\
\hline
$4,4,3$ & $11$ & $2$ & Remainder\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 19.}} Examples of minimal blocks and remainders. Each remainder acquires one empty position before its height is calculated.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Few readings per setting]\label{few}
Let $s\ge1$ be an integer with $s(s-1)^2<n$. Suppose that at every time
$$r_t\le s\qquad\text{or}\qquad r_t\ge n-1$$
under the phase assumptions of Theorem~\ref{universal}. Then $q(R)\ge Q(m)$. In particular any $n^2-1$ readings of this kind determine the matrix $A$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
First suppose all counts are at most $s$. Reduce to $m=kn-1$ as above. The heights in Lemma~\ref{countblocks} are at most $s$, since each minimal block, including the augmented remainder, has at most $n$ terms of size at most $s$.

Eliminate from the left. At a crossing the loss before division by $n$ is bounded by
$$ac+bv-(a+b)\max(c,v-1)\le
\begin{cases}
b&\text{if }v>c\\
-b(c-v)&\text{if }v\le c
\end{cases}$$
with $1\le b\le s-1$. Thus in a removed block the total loss is at most $(j-1)(s-1)/n\le(s-1)^2/n<1$. There is no integer deficit.

In the remainder take $c_p=\min_i c_i$. The empty slot costs $c_1/n$, but every decreasing step before $p$ gains at least $(c_i-c_{i+1})/n$. Since
$$c_1-\sum_{i<p}\max(c_i-c_{i+1},0)\le c_p$$
the total loss is at most $(c_p+(s-1)^2)/n$. For $c_p\le n-n/s$ this is less than one. Otherwise $r_t(n-c_i)<n$ for all times and stars in this part. Even at a crossing the left star gives $h_{r_t}(c_i)=r_t$. The sum is $j'n-1\ge j'(n-1)\ge\sum_i c_i$. This proves the required inequality in both cases.

Now set aside the $f$ full settings and the $g$ settings with $n-1$ readings. Assign one star to each, obtaining full rank at once if $f+g\ge n$. Otherwise write $m_0$ for the number of remaining readings and use the small counts argument on the other $n-f-g$ stars. We can stop at $(n-f-g)n-1$ readings there. The resulting bound is
$$q(R)\ge\min\{d,(f+g)(n-1)+m_0-[m_0/n]\}$$
since all these assignments use disjoint stars. This is at least $Q(m)$. Indeed $m=fn+g(n-1)+m_0$, and $[m/n]\ge f+[m_0/n]$.
\end{proof}

For instance $s=2,3,4$ work for $n>2,12,36$ respectively. No condition on the frequency of the different counts is needed. For larger counts the ceilings can make a difference. Fix an order of the times in one part of Lemma~\ref{countblocks}. The test is to minimize $\sum_t h_{r_t}(b_t)-\sum_i c_i$. For a setting contained in one star add $h_r(c)$ to the current cost $F(c)$, initialized at $-c$ on the first star. At a crossing of width $r$ use
$$F'(v)=-v+\min_{0\le c<n}\{F(c)+h_r(b(c,v))\}$$
where $b(c,v)=\max(c,v-1)$ for elimination from the left. This takes the minimum over the variables already passed. For $c\ge v$ minimize $F(c)+h_r(c)$, and for $c<v$ add $h_r(v-1)$ to the minimum of $F(c)$, omitting this case at $v=0$. Thus lists of successive minima from either end suffice. A final minimum of zero certifies the list. A positive minimum is impossible since the zero vector gives zero.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Small counts through $s$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$}\\
\hline
First order from the inequality & $3$ & $13$ & $37$ & $81$ & $151$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 20.}} The sufficient condition $s(s-1)^2<n$. Settings with at least $n-1$ retained outputs can be included as well.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

In the remainder one can also reserve a crossing and eliminate toward it from both ends. In the same recursion use
$$\max(c,v-1),\qquad\max(c,v),\qquad\max(c-1,v)$$
before, at and after the reserved crossing, respectively. The recursion always runs from the left, independently of the order of elimination in the determinant.

The actual spatial ranks may succeed even where the first test fails. We give one example with $2$ stars, where Proposition~\ref{cert} also applies.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A gain in the spatial rank]\label{small}
At $n=36$ with counts $20,24,27$ in this order, the minimum for elimination from the left is $-1$. The corresponding minimum with actual ranks is zero for a suitable choice of the $2$ sources.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $u=\max(c,v-1)$. The cost is
$$\left\lceil\frac{2u}{3}\right\rceil-[4c/9]-[v/4]\ge\left\lceil\frac{2u}{3}\right\rceil-[4u/9]-[(u+1)/4]$$
since the middle time crosses. The right side is at least $-(u+9)/36$. For $u=27,\ldots,35$ its values are $-1,0,1,0,0,0,0,0,0$, so the only negative case is $(c,v)=(27,28)$.

By Lemma~\ref{strict}, choose sources $i,j$ whose columns in the last table are nonorthogonal on its $27$ retained rows. Make this choice before considering $J$. If $(j,i)$ is absent from $J$, all $28$ selected columns of the second star are allowed at the crossing, giving $h_{24}(28)=19$ instead of $18$. Otherwise the targets selected in that star include $i$ and exclude $j$. Since $27\cdot28/36=21$, Lemma~\ref{strict} gives rank at least $22$ instead of $21$ at the last time. Either gain suffices.
\end{proof}

The programs \texttt{pack.cpp} and \texttt{packing.cpp} use the first test through orders $35$ and $42$ respectively. The latter leaves $11$ remainders for a refinement by spatial ranks, including the example above. The program \texttt{repaired.py} checks the deficient vectors and the gains for these lists. One can avoid inspecting the spatial matrices altogether by allowing a reserved time.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.24,1.04) {$1$};
\fill[black!13] (0,0.725) rectangle (0.2811,1.355);
\fill[glowblue] (0.3031,0.725) rectangle (6.3422,1.355);
\node[white] at (3.3336,1.04) {$20$};
\fill[glowgold] (6.3642,0.725) rectangle (10.888,1.355);
\node[white] at (8.6371,1.04) {$15$};
\node[anchor=east] at (-0.24,0.315) {$2$};
\fill[glowgold] (0,0) rectangle (2.7055,0.63);
\node[white] at (1.3638,0.315) {$9$};
\fill[sea] (2.7275,0) rectangle (10.888,0.63);
\node[white] at (6.8187,0.315) {$27$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 46.}} The order $36$ example. The middle setting occupies $15$ positions on the first list and $9$ on the second. Its interaction with the last setting matters for the rank estimate.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

There is a distinction between reserving a crossing and reserving an arbitrary time. At $n=54$ consider the remainder
$$(42,45,45,45,45,47),\qquad 42+4\cdot45+47=5\cdot54-1$$
of height $5$. Indeed the deficits from $54$ sum to $55$ and every proper nonempty sublist of deficits sums to less than $54$. The program \texttt{order54.py} takes the best minimum over all $30$ orders, first eliminating from the left and then trying all $4$ choices of a reserved crossing in each order. Both best minima are $-1$. Yet reserving the time of width $42$ leaves just $5$ times for $5$ stars, proving the bound by Proposition~\ref{cert}.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Count certificates through order $60$]\label{fifty}
For $2\le n\le60$, arbitrary normalized Hadamard tables and the phase choices of Theorem~\ref{universal}, the minimum rank for $m$ readings is
$$\min_{\sum_t r_t=m}q(R)=Q(m)$$
for every $0\le m\le nL$. For $L\ge n$ any $n^2-1$ readings determine $A$ and the optimal minimum Hamming distance is $n(L-n)+2$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
It suffices to check Lemma~\ref{countblocks} for every multiset of height greater than one. The programs \texttt{extend.cpp} and \texttt{longer.cpp} generate nondecreasing lists with counts from $1$ to $n-1$ for a removed block and $1$ to $n-2$ for a remainder. Start with $M=\{0\}$, the set of residues of subset sums including the empty sum. On appending $r$ replace it by
$$M\cup(M+r)\subset\mathbb Z_n$$
so a new nonempty zero sum occurs precisely when $n-r$ belonged to the old set.

For a removed block accept the first zero sum only if the total is divisible by $n$. It must then use the whole list. Otherwise the complement would also give a nonempty zero sum and one of the $2$ sums would have occurred before the last term. For a remainder forbid nonempty zero sums throughout. Stop when the total has residue $n-1$. If this residue occurs for a subset earlier, discard the list, since completing it would require a nonempty zero sum in the complement. This enumerates every required multiset. The length bound of Lemma~\ref{countblocks} also proves termination.

For orders through $50$ the program \texttt{extend.cpp} tries up to $400$ orders with elimination from the left, then for a remainder up to $200$ orders with a reserved crossing. The program \texttt{extensions.py} checks all $26$ certificates using the latter test by minimizing in reverse order. For orders $51$ to $60$ the program \texttt{longer.cpp} first applies Proposition~\ref{cert}, then uses limits of $20000$ and $2000$ orders respectively. It also allows the grouping test of Theorem~\ref{universal} on a remainder. These are searches for a single certificate per list. The chosen permutations affect the search, but every accepted certificate uses only integer arithmetic. An unresolved list stops the calculation.

For example, at $n=60$ the program reserves the second crossing in the remainder $(1,40,45,45,48)$ of height $3$. After the empty slot the first $2$ times fit in the first star. The $2$ times of width $45$ cross the successive boundaries, and the last time stays in the third star. Thus for star variables $c,v,w$ the inequality reads
$$h_1(c)+h_{40}(c)+h_{45}(\max(c,v-1))+h_{45}(\max(v,w))+h_{48}(w)\ge c+v+w$$
and the program \texttt{order54.py} independently checks that the minimum difference is zero. This was the only use of a reserved crossing in the search through orders $51$ to $60$. The grouping test was never needed after the initial shortcuts.

Here are the numbers of lists of height greater than one. In the first range every list went through the integer tests. In the second range we give separately those settled directly by Proposition~\ref{cert} and those requiring a search. We obtain
$$\begin{array}{|c|l|r|r|}\hline
\text{Orders}&\text{Method}&\text{Removed blocks}&\text{Remainders}\\
 \hline
2\text{-}50&\text{Integer tests}&88736269&10673552\\
 \hline
51\text{-}60&\text{Short lists}&87391037&6695215\\
51\text{-}60&\text{Integer tests}&436586996&49314705\\
 \hline
\end{array}$$
with no unresolved list. Thus $q(R)\ge Q(m)$ by the reduction and augmentation arguments. Complete settings followed by at most one partial setting attain the bound. The distance and its optimality follow from the same trace obstruction as in Theorem~\ref{H}.
\end{proof}

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.24,1.765) {$1$};
\fill[black!13] (0,1.45) rectangle (0.1598,2.08);
\fill[glowblue] (0.1818,1.45) rectangle (0.3417,2.08);
\fill[glowgold] (0.3637,1.45) rectangle (7.615,2.08);
\node[white] at (4.0003,1.765) {$40$};
\fill[sea] (7.637,1.45) rectangle (10.888,2.08);
\node[white] at (9.2735,1.765) {$18$};
\node[anchor=east] at (-0.24,1.04) {$2$};
\fill[sea] (0,0.725) rectangle (4.8875,1.355);
\node[white] at (2.4547,1.04) {$27$};
\fill[violetink] (4.9095,0.725) rectangle (10.888,1.355);
\node[white] at (7.9097,1.04) {$33$};
\node[anchor=east] at (-0.24,0.315) {$3$};
\fill[violetink] (0,0) rectangle (2.16,0.63);
\node[white] at (1.091,0.315) {$12$};
\fill[glowblue!76] (2.182,0) rectangle (10.888,0.63);
\node[white] at (6.546,0.315) {$48$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 47.}} At order $60$ the gold setting ends at position $42$ in the first list, including the empty slot. The reserved violet setting covers $33$ and $12$ slots on successive lists.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

We can now remove the restriction on the order in Theorem~\ref{few} for a fixed range of small counts.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}\label{six}
In every order $n$, with the same phase assumptions, we have $q(R)\ge Q(m)$ if no setting keeps between $7$ and $n-2$ readings inclusive.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Use Theorem~\ref{fifty} through order $50$ and Theorem~\ref{few} with $s=6$ for $n>150$. For $51\le n\le150$ the program \texttt{small.cpp} enumerates the blocks and remainders of height greater than one with counts at most $6$, taking the terms in decreasing order with repetitions allowed. The first integer test succeeds in this order on all $57116$ blocks and $1751$ remainders. Lemma~\ref{countblocks} gives the bound for small counts. Settings with at least $n-1$ readings are added on separate stars as in Theorem~\ref{few}.
\end{proof}

A different argument works when the counts agree, regardless of their size. For one run of settings of width $r$, represent the stars by intervals $[in,(i+1)n)$ and the settings by $[tr,(t+1)r)$, starting at zero. Use the stars met by each setting, eliminating from the left at every crossing.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Equal widths]\label{rot}
Write $Lr=an+b$, $0\le b<n$, for $L$ such settings. We can assign at least $c_i$ units to each complete star $i$ and at least $c_a-(n-1-b)$ to the last star if $b>0$, charging at most $h_r(b_t)$ to each setting $t$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
In each setting put $r$ marks labeled $1,\ldots,r$ at the positions
$$tr+(kn\bmod r),\qquad 1\le k\le r$$
keeping multiplicities. In star $i$ put $u=h_r(c_i)$. Use all marks with labels $1,\ldots,u$ except the mark of label $u$ in a setting crossing into this star, if that mark lies in this star. For $u=0$ use none. At a crossing the left part uses labels at most $h_r(c_i)$ and the right part uses labels at most $h_r(c_{i+1})-1\le h_r(c_{i+1}-1)$ when nonempty. No label occurs twice in a setting. Thus the charge is admissible.

Extend the settings indefinitely and write $A=n/r$. For a complete star the initial number of marks with label at most $u$ is
$$\sum_{k=1}^u\big(\lceil(i+1-k)A\rceil-\lceil(i-k)A\rceil\big) =\lceil iA\rceil-\lceil(i-u)A\rceil\ge[uA]\ge c_i$$
since the positions of label $k$ are congruent to $kn$ modulo $r$. If we discard the last label in the incoming setting, then $0<\{iA\}\le\{uA\}$, where braces denote fractional parts. The ceiling difference is then $[uA]+1$, covering this loss.

For $b>0$ delete the suffix $[Lr,(a+1)n)$. With $g=\gcd(r,n)$, each multiple of $g$ carries exactly $g$ marks and both endpoints are multiples of $g$. Thus $n-b$ marks disappear. If $u<r$, label $r$ at $Lr$ was unused, so at most $n-b-1$ used marks disappear. If $u=r$, the last label is at offset zero and is never discarded. All $b$ remaining marks count, which suffices since $c_a\le n-1$.
\end{proof}

The program \texttt{extensions.py} checks this allocation in the residue positions of a star through order $31$. We may restart the construction on disjoint groups of stars.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (1.76,0) rectangle (2.59,0.59);
\node[white] at (2.17,0.295) {$1$};
\fill[glowblue] (0.88,0) rectangle (1.71,0.59);
\node[white] at (1.29,0.295) {$2$};
\fill[glowblue] (0,0) rectangle (0.83,0.59);
\node[white] at (0.41,0.295) {$3$};
\fill[glowgold] (4.4,0) rectangle (5.23,0.59);
\node[white] at (4.81,0.295) {$1$};
\fill[glowgold] (3.52,0) rectangle (4.35,0.59);
\node[white] at (3.93,0.295) {$2$};
\fill[glowgold] (2.64,0) rectangle (3.47,0.59);
\node[white] at (3.05,0.295) {$3$};
\fill[sea] (7.04,0) rectangle (7.87,0.59);
\node[white] at (7.45,0.295) {$1$};
\fill[sea] (6.16,0) rectangle (6.99,0.59);
\node[white] at (6.57,0.295) {$2$};
\fill[sea] (5.28,0) rectangle (6.11,0.59);
\node[white] at (5.69,0.295) {$3$};
\fill[violetink] (9.68,0) rectangle (10.51,0.59);
\node[white] at (10.09,0.295) {$1$};
\fill[violetink] (8.8,0) rectangle (9.63,0.59);
\node[white] at (9.21,0.295) {$2$};
\fill[violetink] (7.92,0) rectangle (8.75,0.59);
\node[white] at (8.33,0.295) {$3$};
\draw[black!55] (0,0.82) to (4.35,0.82);
\node[] at (2.2,1.15) {Star $1$};
\draw[black!55] (4.4,0.82) to (8.75,0.82);
\node[] at (6.6,1.15) {Star $2$};
\draw[black!55] (8.8,0.82) to (10.51,0.82);
\node[] at (9.68,1.15) {Star $3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 48.}} Marks in $4$ successive settings of width $3$ at order $5$. Positions are counted from zero. The residue rule places the labels in order $3,2,1$ and leaves $2$ positions of a partial star.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Equal counts and mixtures]\label{balanced}
Under the phase assumptions of Theorem~\ref{universal}, if all positive counts coincide then $q(R)\ge Q(m)$ in every order. More generally, group the positive counts by value and write $m_j=na_j+b_j$ for the total in group $j$, with $0\le b_j<n$. Put $a=\sum_j a_j$. If $a\ge n$ then $q(R)=d$. Otherwise
$$q(R)\ge a(n-1)+\sum_{j\in J}b_j$$
for every set $J$ of at most $n-a$ groups. In particular full recovery follows when each $m_j$ is divisible by $n$ and $m\ge n^2$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
By Lemma~\ref{rot} each complete star costs zero deficit in Proposition~\ref{pack}. A partial star of length $b$ costs at most $n-1-b$. We can stop after any number of complete stars, even inside a setting. In that case keep its physical count $r$ and assign it only to the last complete star. The marks used there obey the single star bound. Use consecutive disjoint stars for the groups, keeping all complete stars and the partial stars in $J$, stopping at $n$ stars if necessary. This gives the inequality, including the case of one group.
\end{proof}

For $r\mid n$ take the cyclic Fourier table at each setting and the $r$ rows indexed by multiples of $n/r$. Transforming these readings separates $i-j$ modulo $r$. Each nonzero residue has $n^2/r$ coordinates and residue zero has $n^2/r-n$ off-diagonal coordinates. Thus for $L=n^2/r-1$ settings the rank is at most
$$(r-1)L+n^2/r-n=d-r+1=Q(n^2-r)$$
with equality by Theorem~\ref{balanced}. This gives sharp examples for Theorem~\ref{few} whenever $r\le s$. For arbitrary numbers of settings at $r=1$ the stronger equality $q(R)=\min(d,m)$ follows by assigning at most $n-1$ settings per star. For mixed counts at $n=5$, totals $8$ and $17$ in groups of widths $2$ and $1$ give $19$ by the grouping estimate. The exact rank is $20$ by Theorem~\ref{few} with $s=2$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Sites} & \textcolor{glowblue}{Width} & \textcolor{glowblue}{Settings} & \textcolor{glowblue}{Readings} & \textcolor{glowblue}{Minimum rank}\\
\hline
$6$ & $2$ & $17$ & $34$ & $29$\\
\hline
$8$ & $4$ & $15$ & $60$ & $53$\\
\hline
$9$ & $3$ & $26$ & $78$ & $70$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 21.}} Equal widths dividing the order, with one setting fewer than $n^2/r$. The subgroup choice realizes the minimum.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Counting the blocks.} There is an independent way to check the size of the search in Theorem~\ref{fifty}. Let $M(n)$ count the minimal zero-sum multisets in $\mathbb Z_n$, including the singleton zero. Finklea, Moore, Ponomarenko and Turner \cite{FMPT} count these multisets in their study of polynomial invariants of the cyclic shift. The multisets of height one are exactly the ordinary partitions of $n$, including $(n)$. Thus the number of removed blocks of height at least $2$ is
$$M(n)-p(n)$$
where $p(n)$ is the partition function. For example, at order $39$ we should find $1709230-31185=1678045$ blocks.

The program \texttt{fullbins.py} adds back the partitions in each order from $2$ to $60$. The totals agree with the entries of OEIS A002956 through order $39$. The comparison with the longer table in \cite{FMPT} gives exactly one discrepancy, at order $57$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{$n$} & \textcolor{glowblue}{Height $\ge2$} & \textcolor{glowblue}{$p(n)$} & \textcolor{glowblue}{$M(n)$} & \textcolor{glowblue}{Count in \cite{FMPT}}\\
\hline
$39$ & $1678045$ & $31185$ & $1709230$ & $1709230$\\
\hline
$57$ & $63049771$ & $614154$ & \textcolor{sea}{$63663925$} & $63662925$\\
\hline
$60$ & $84987912$ & $966467$ & $85954379$ & $85954379$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 22.}} The second and third columns add up to $M(n)$. At order $57$ we can distinguish the last two entries by counting orbits, without enumerating the blocks.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A check modulo $3$]\label{modthree}
Suppose that $u^2+u+1=0\ (n)$ and put $h=\gcd(u-1,n)$. Then
$$M(n)=M(h)+\frac{n-h}{3}\quad (3)$$
In particular $M(57)=1\ (3)$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Multiplication by $u$ has cube equal to the identity and fixes a subgroup of order $h$. Its orbits on the minimal multisets have size $1$ or $3$. The multisets supported on the fixed subgroup contribute $M(h)$ fixed points. Any other fixed multiset must contain an entire orbit
$$\{a,ua,u^2a\}$$
of size $3$. This orbit sums to zero, so it exhausts the multiset. Conversely every such orbit is minimal, since none of its terms is zero and a zero-sum pair would force the remaining term to vanish. This gives exactly $(n-h)/3$ more fixed points.

For $n=57$ take $u=7$, so $1+7+49=57$ and $h=3$. At order $3$ the lists are $(0),(1,2),(1,1,1),(2,2,2)$ in residue notation. Thus the number of fixed multisets is $4+18=22$, whereas $63662925$ is divisible by $3$.
\end{proof}

To check the exact value, delete the largest term of a minimal multiset other than $(0)$. What remains is a nonempty zero-sum-free list. Conversely, for such a list $a_1\le\ldots\le a_k$ in $\{1,\ldots,56\}$ let $x$ be the least positive representative of $-\sum_i a_i$ modulo $57$. Appending $x$ gives a minimal multiset. Indeed a proper zero sum containing $x$ would leave a nonempty zero sum in the original list. Count this completion precisely when $x\ge a_k$. Even in case of equality, deletion of a largest term gives a unique sorted list.

The program \texttt{recount.cpp} builds these lists in increasing order with repetitions. Starting with $U=\{0\}$, keep the negatives of all subset sums modulo $57$. Append $a$ only when $a\notin U$ and replace $U$ by $U\cup(U-a)$. Adding the singleton zero to the counts by length gives
$$M(57)=63663925=10304201+52745570+614154$$
where the last expression comes independently from the two counts of \texttt{longer.cpp} and the partition number. The rank certificates use neither the published counts nor this comparison.

\section{Cosets, finite controls and mixed losses}

A count gives no information on the positions of the detectors. With character tables we can exploit several whole cosets in a single setting. We use the notation of Section~\ref{chain}. The ordering of the sources in the determinant argument is now chosen separately on each part of the transform.

For a ring, a whole coset can be read by taking every $g$th detector, starting at an arbitrary offset. Two such scans at different offsets sample the same separations with different relative phases. We can retain a variable number of these scans at each setting.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-4.86,1.18) rectangle (-4.0784,1.7493);
\fill[black!9] (-4.05,1.18) rectangle (-3.2684,1.7493);
\fill[black!9] (-3.24,1.18) rectangle (-2.4584,1.7493);
\fill[glowblue] (-2.43,1.18) rectangle (-1.6484,1.7493);
\fill[black!9] (-1.62,1.18) rectangle (-0.8384,1.7493);
\fill[black!9] (-0.81,1.18) rectangle (-0.0283,1.7493);
\fill[glowblue] (0,1.18) rectangle (0.7817,1.7493);
\fill[black!9] (0.81,1.18) rectangle (1.5916,1.7493);
\fill[black!9] (1.62,1.18) rectangle (2.4017,1.7493);
\fill[glowblue] (2.43,1.18) rectangle (3.2117,1.7493);
\fill[black!9] (3.24,1.18) rectangle (4.0217,1.7493);
\fill[black!9] (4.05,1.18) rectangle (4.8316,1.7493);
\fill[glowblue] (-4.86,0.59) rectangle (-4.0784,1.1593);
\fill[glowgold] (-4.05,0.59) rectangle (-3.2684,1.1593);
\fill[black!9] (-3.24,0.59) rectangle (-2.4584,1.1593);
\fill[glowblue] (-2.43,0.59) rectangle (-1.6484,1.1593);
\fill[glowgold] (-1.62,0.59) rectangle (-0.8384,1.1593);
\fill[black!9] (-0.81,0.59) rectangle (-0.0283,1.1593);
\fill[glowblue] (0,0.59) rectangle (0.7817,1.1593);
\fill[glowgold] (0.81,0.59) rectangle (1.5916,1.1593);
\fill[black!9] (1.62,0.59) rectangle (2.4017,1.1593);
\fill[glowblue] (2.43,0.59) rectangle (3.2117,1.1593);
\fill[glowgold] (3.24,0.59) rectangle (4.0217,1.1593);
\fill[black!9] (4.05,0.59) rectangle (4.8316,1.1593);
\fill[glowblue] (-4.86,0) rectangle (-4.0784,0.5693);
\fill[glowgold] (-4.05,0) rectangle (-3.2684,0.5693);
\fill[sea] (-3.24,0) rectangle (-2.4584,0.5693);
\fill[glowblue] (-2.43,0) rectangle (-1.6484,0.5693);
\fill[glowgold] (-1.62,0) rectangle (-0.8384,0.5693);
\fill[sea] (-0.81,0) rectangle (-0.0283,0.5693);
\fill[glowblue] (0,0) rectangle (0.7817,0.5693);
\fill[glowgold] (0.81,0) rectangle (1.5916,0.5693);
\fill[sea] (1.62,0) rectangle (2.4017,0.5693);
\fill[glowblue] (2.43,0) rectangle (3.2117,0.5693);
\fill[glowgold] (3.24,0) rectangle (4.0217,0.5693);
\fill[sea] (4.05,0) rectangle (4.8316,0.5693);
\node[] at (0,-0.35) {Detector labels in cyclic order};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 49.}} Sampling every third detector on a ring of $12$ sites. The rows contain $1,2,3$ cosets, each of size $4$. The site phases are fixed within a row.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

In this example we have $24$ readings in all. The last row contains a complete basis, so its sum is prescribed by the trace. If we transfer a coset from the last row to the first, choosing one absent there, the three rows have $8$ readings each. Does this change recover the lost parameter?

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Unions of detector cosets]\label{unions}
Use the character table of any finite abelian group $G$. Fix $\Gamma\le\widehat G$ of order $h\ge2$, set $g=n/h$ and let every $R_t$ be an arbitrary union of $b_t$ distinct cosets of $\Gamma$. Write $M=\sum_t b_t$. Under Lemma~\ref{laurent} the minimum rank at fixed $m=hM$ within these patterns is
$$\min\{d,m-[m/n]\}$$
If $g$ is prime, each such individual pattern has rank
$$(h-1)\min(M,ng)+ \min\left(n(g-1),\sum_t\min(b_t,g-1)\right)$$
In this case the upper bound $b(R)$ of Section~\ref{chain} is exact. It is also exact for arbitrary $g$ whenever
$$\max_t\min(b_t,g-1)\le h$$
This includes all coset unions for $h\ge g-1$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $A_0=\Gamma^\perp$ and apply the transform in Section~\ref{chain} separately within each observed coset. For each coset $B$ of $A_0$ one obtains $b_t$ rows per time with columns indexed by $(x,x+u)$, $u\in B-\{0\}$. For the unpunctured coset these rows, restricted to one source and ignoring phases, are a row restriction of a character table of $A_0$ up to row scalings. Indeed writing $u=u_0+w$ with $w\in A_0$ gives the entries $\overline{\gamma(u_0)}\overline{\gamma(w)}$, and the coset representatives $\gamma$ restrict to distinct characters. The punctured coset simply omits the column $w=0$ when $u_0=0$. The different blocks have disjoint supports, so their ranks add even though their phases agree. Each has its own determinant test and can reserve its own last time.

First suppose $B\ne A_0$. Order the sources so that, for every consecutive pair $x,y$ except possibly one, $x-y\notin B$. To construct the order put $b=B\in G/A_0$. If $b$ has order at least $3$, list quotient points along successive translates by $b$ within each coset of $\langle b\rangle$, and concatenate. The backward differences within one list are $-b\ne b$, and the others lie outside $\langle b\rangle$. If $b$ has order $2$ and the quotient has at least $4$ points, take one point of each pair in order, then their partners in the same order. No neighbors are partners. For a quotient of size $2$ the single transition between its $2$ points is exceptional. In every case replace each quotient point with its whole list of sites in any order. Within a list all differences are zero in the quotient.

Take $M=ng$ first. There are $n$ source lists of $g$ slots and $ng$ true edges. Fill these lists with time intervals of lengths $b_t\le g$. Use one star for each interior interval and both adjacent stars for each crossing. In the absence of an exceptional transition, no backward edge between successive sources is even in the column set, so the elimination rule above applies from the left. For a quotient of size $2$, reserve the crossing of the exceptional transition for last, if present. In this case all other neighbors have differences outside $B$ in both directions. At an exact boundary without a crossing, the $2$ chains can be treated independently.

For any subset of columns let $c_x$ be its number in star $x$. A time filling $a$ slots at $x$ and $b'$ slots at $y$ has spatial rank at least
$$(a+b')\max(c_x,c_y)/g\ \ge\ (a c_x+b'c_y)/g$$
by the flat character table bound. Single lists satisfy the corresponding one-term bound. Summing over slots gives at least $\sum_x c_x$ and hence full rank. If $M<ng$ add fictitious times of at most $g$ rows to reach equality and then delete them. If $M>ng$, discard surplus cosets first. Thus each such block has rank exactly $\min(M,ng)$.

For $B=A_0$ the case $g=1$ is empty. For $g\ge2$ take an order of the sites alternating between quotient classes, for example by cycling through all $h$ classes $g$ times. No backward edge is present at any boundary. For $M=kg-1$, $1\le k\le n$, take the first $k$ sources and use $g$ slots per source with a single initial dummy slot. The previous rank sum now loses at most $(g-1)/g$ from that slot, so integrality proves rank at least $k(g-1)$. Augmentation and deletion give at least
$$\min\{n(g-1),M-[M/g]\}$$
This proves the lower bound after summing all blocks. Concentrating the observed cosets in complete times with a single possible remainder attains the bound by the trace constraint.

If $g$ is prime, order the $g-1$ nonzero shifts of $A_0$ identically at each source. Cut that repeated list into intervals of lengths $\min(b_t,g-1)$, truncating the last used interval at the last available edge. Every interval has distinct shifts, so the prime minor theorem \cite{Tao} gives independence on enough surviving rows. The same source order rules out all backward edges. The Laurent expansion therefore gives exactly the capped formula for this block, since no time contributes more than $g-1$ independent rows there. For the smaller shift test the upper bounds from the empty set, all shifts, $A_0-\{0\}$ and its complement are the $4$ possible sums of one term chosen in each of the $2$ minima of Theorem~\ref{unions}. Indeed the restricted spatial ranks at a single time are respectively $0$, $(h-1)b_t+\min(b_t,g-1)$, $\min(b_t,g-1)$ and $(h-1)b_t$. This proves exactness for prime $g$.

For the last assertion of Theorem~\ref{unions} only the punctured cell needs analysis. Write $P=A_0-\{0\}$. At time $t$ let $W_t$ be the character submatrix with columns in $P$ and rows the selected representatives restricted to $A_0$. By the representative argument in Proposition~\ref{pack}, now applied to $n$ identical copies of each shift column, the maximum number of shift copies that can be assigned independently at their respective times is
$$B=\min_{S\subset P}\left(n(|P|-|S|)+\sum_t{\operatorname{rank}} W_t[:,S]\right)$$
Indeed the deficit in that argument is maximized by including all copies of every shift present in the tested subset, since adding identical copies leaves the spatial ranks unchanged. The independent representatives can be specialized to separate embedded copies by multilinearity. Consequently we have subsets $D_t\subset P$ with total size $B$, independent at time $t$, and each shift occurs at most $n$ times. The hypothesis gives $|D_t|\le h$.

We must assign a physical source to each occurrence without introducing cancellation. Build a bipartite graph with times on one side and $g$ auxiliary vertices for each shift on the other. Distribute the occurrences of any shift among its $g$ vertices with at most $h$ per vertex, possible since $n=hg$. The maximum degree is at most $h$. Color the edges properly with $h$ colors. For completeness, add isolated vertices to equalize the part sizes and add edges, allowing repetitions, to fill every degree to $h$. Total missing degrees on the $2$ sides agree. For any subset of the left side, counting its incident edges gives at least as many neighbors as vertices in the subset. A perfect matching follows by the representative proof in Lemma~\ref{rado} applied to coordinate subspaces spanned by the neighbors, with multilinear expansion to select distinct coordinates. Remove this matching and repeat down to degree zero. Restricting the colors to the original graph gives the required coloring.

Identify the colors with the $h$ site cosets of $A_0$. For each shift and color choose distinct sources in that coset for its occurrences. This is possible since there are $g$ auxiliary vertices per shift, each using the color at most once. Assign edge $(x,x+u)$ to an occurrence of $u$ with chosen source $x$. The edges are distinct, and both endpoints stay inside one coset. At each time the assigned edges use different cosets. Their divergence thus has a single positive and negative entry in each active coset. Any assignment with that divergence must use at least one edge in each such coset. The prescribed block length then forces exactly one in each and the endpoints are determined. The product of nonsingular spatial minors for the $D_t$ survives, proving rank at least $B$. The reverse bound is the shift test on this block.

Finally the rank of each nonzero cell is $\min(M,ng)$. In the shift bound on $G$ use a minimizing $S$ as above together with either all shifts outside $A_0$ if $M<ng$, or none otherwise. The spatial row transform at each time separates the selected cells, so the upper bound is exactly $B+(h-1)\min(M,ng)$. This also covers $P=\emptyset$ and proves Theorem~\ref{unions}.
\end{proof}

For the ring of $12$ sites we have $h=4$, $g=3$ and $M=6$. The first term in the rank is $3\cdot6=18$. The second is $1+2+2=5$ for the three rows pictured above, and $2+2+2=6$ after the move. Thus we recover exactly one parameter, with the same number of readings.

We can compare both choices with a measurement using only $2$ exposures. Label the $12$ channels by $0,\ldots,11$. Wire together channels in the same residue class modulo $3$, so each switch controls $4$ readings. Suppose the budget is $6$ switch activations, hence $24$ readings. Using all the switches twice wastes $2$ readings, since in each complete exposure their sum is the known total intensity. The rank is then $18+2+2=22$. With a third exposure we can distribute the activations as $1+2+3$ or $2+2+2$. In the latter case the theorem gives
$$3\cdot 6+2+2+2=24$$
so all $24$ readings are independent on the space of off-diagonal correlations.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[glowblue] (0,1.48) circle (0.118);
\filldraw[glowgold] (0.33,1.48) circle (0.118);
\filldraw[sea] (0.66,1.48) circle (0.118);
\filldraw[glowblue] (0.99,1.48) circle (0.118);
\filldraw[glowgold] (1.32,1.48) circle (0.118);
\filldraw[sea] (1.65,1.48) circle (0.118);
\filldraw[glowblue] (1.98,1.48) circle (0.118);
\filldraw[glowgold] (2.31,1.48) circle (0.118);
\filldraw[sea] (2.64,1.48) circle (0.118);
\filldraw[glowblue] (2.97,1.48) circle (0.118);
\filldraw[glowgold] (3.3,1.48) circle (0.118);
\filldraw[sea] (3.63,1.48) circle (0.118);
\filldraw[glowblue] (0,0.87) circle (0.118);
\filldraw[glowgold] (0.33,0.87) circle (0.118);
\filldraw[sea] (0.66,0.87) circle (0.118);
\filldraw[glowblue] (0.99,0.87) circle (0.118);
\filldraw[glowgold] (1.32,0.87) circle (0.118);
\filldraw[sea] (1.65,0.87) circle (0.118);
\filldraw[glowblue] (1.98,0.87) circle (0.118);
\filldraw[glowgold] (2.31,0.87) circle (0.118);
\filldraw[sea] (2.64,0.87) circle (0.118);
\filldraw[glowblue] (2.97,0.87) circle (0.118);
\filldraw[glowgold] (3.3,0.87) circle (0.118);
\filldraw[sea] (3.63,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (0,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (0.33,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (0.66,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (0.99,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (1.32,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (1.65,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (1.98,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (2.31,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (2.64,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (2.97,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (3.3,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (3.63,0.26) circle (0.118);
\node[] at (1.82,-0.38) {$22$ independent};
\filldraw[glowblue] (4.68,1.48) circle (0.118);
\filldraw[glowgold] (5.01,1.48) circle (0.118);
\filldraw[sea] (5.34,1.48) circle (0.118);
\filldraw[glowblue] (5.67,1.48) circle (0.118);
\filldraw[glowgold] (6,1.48) circle (0.118);
\filldraw[sea] (6.33,1.48) circle (0.118);
\filldraw[glowblue] (6.66,1.48) circle (0.118);
\filldraw[glowgold] (6.99,1.48) circle (0.118);
\filldraw[sea] (7.32,1.48) circle (0.118);
\filldraw[glowblue] (7.65,1.48) circle (0.118);
\filldraw[glowgold] (7.98,1.48) circle (0.118);
\filldraw[sea] (8.31,1.48) circle (0.118);
\filldraw[glowblue] (4.68,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (5.01,0.87) circle (0.118);
\filldraw[sea] (5.34,0.87) circle (0.118);
\filldraw[glowblue] (5.67,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (6,0.87) circle (0.118);
\filldraw[sea] (6.33,0.87) circle (0.118);
\filldraw[glowblue] (6.66,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (6.99,0.87) circle (0.118);
\filldraw[sea] (7.32,0.87) circle (0.118);
\filldraw[glowblue] (7.65,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (7.98,0.87) circle (0.118);
\filldraw[sea] (8.31,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (4.68,0.26) circle (0.118);
\filldraw[glowgold] (5.01,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (5.34,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (5.67,0.26) circle (0.118);
\filldraw[glowgold] (6,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (6.33,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (6.66,0.26) circle (0.118);
\filldraw[glowgold] (6.99,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (7.32,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (7.65,0.26) circle (0.118);
\filldraw[glowgold] (7.98,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (8.31,0.26) circle (0.118);
\node[] at (6.5,-0.38) {$23$ independent};
\filldraw[glowblue] (9.36,1.48) circle (0.118);
\filldraw[glowgold] (9.69,1.48) circle (0.118);
\filldraw[draw=black!20,fill=white] (10.02,1.48) circle (0.118);
\filldraw[glowblue] (10.35,1.48) circle (0.118);
\filldraw[glowgold] (10.68,1.48) circle (0.118);
\filldraw[draw=black!20,fill=white] (11.01,1.48) circle (0.118);
\filldraw[glowblue] (11.34,1.48) circle (0.118);
\filldraw[glowgold] (11.67,1.48) circle (0.118);
\filldraw[draw=black!20,fill=white] (12,1.48) circle (0.118);
\filldraw[glowblue] (12.33,1.48) circle (0.118);
\filldraw[glowgold] (12.66,1.48) circle (0.118);
\filldraw[draw=black!20,fill=white] (12.99,1.48) circle (0.118);
\filldraw[glowblue] (9.36,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (9.69,0.87) circle (0.118);
\filldraw[sea] (10.02,0.87) circle (0.118);
\filldraw[glowblue] (10.35,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (10.68,0.87) circle (0.118);
\filldraw[sea] (11.01,0.87) circle (0.118);
\filldraw[glowblue] (11.34,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (11.67,0.87) circle (0.118);
\filldraw[sea] (12,0.87) circle (0.118);
\filldraw[glowblue] (12.33,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (12.66,0.87) circle (0.118);
\filldraw[sea] (12.99,0.87) circle (0.118);
\filldraw[draw=black!20,fill=white] (9.36,0.26) circle (0.118);
\filldraw[glowgold] (9.69,0.26) circle (0.118);
\filldraw[sea] (10.02,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (10.35,0.26) circle (0.118);
\filldraw[glowgold] (10.68,0.26) circle (0.118);
\filldraw[sea] (11.01,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (11.34,0.26) circle (0.118);
\filldraw[glowgold] (11.67,0.26) circle (0.118);
\filldraw[sea] (12,0.26) circle (0.118);
\filldraw[draw=black!20,fill=white] (12.33,0.26) circle (0.118);
\filldraw[glowgold] (12.66,0.26) circle (0.118);
\filldraw[sea] (12.99,0.26) circle (0.118);
\node[] at (11.18,-0.38) {$24$ independent};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 50.}} Three allocations of $24$ readings at $n=12$. Rows are different settings and colors indicate switches. A full row costs one independent reading. White circles denote unused detectors.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
The program \texttt{ranks.py} checks the coset formula for prime $g$ on $125$ patterns in orders $6,8,9,10$. It also checks the lower bound of Theorem~\ref{fifty} on $700$ mixed patterns in order $6$.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Settings for $n=6$} & \textcolor{glowblue}{Cosets per setting} & \textcolor{glowblue}{Readings} & \textcolor{glowblue}{Rank}\\
\hline
$6$ & $3$ & $36$ & $30$\\
\hline
$9$ & $2$ & $36$ & $30$\\
\hline
$18$ & $1$ & $36$ & $30$\\
\hline
$5$ & $3$ & $30$ & $25$\\
\hline
$15$ & $1$ & $30$ & $27$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 23.}} Single and multiple cosets of size $2$, so that $g=3$ is prime. At $30$ readings the single cosets give $2$ more independent observations.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip

\noindent\textit{A lower bound for any certified singular value.} Take arbitrary normalized Hadamard matrices fixed before the phases. Here we use the normalization of Section~\ref{sep}. Define $D_0=2(n-1)$, $v=(n-1)L$ and $C_Q=(D_0+1)(Q/2)^{D_0}$ for any integer $Q\ge2$.

To put the size of the problem in perspective, consider $3$ sites and $5$ phase settings. There are $15$ possible readings and $6$ real unknowns for a self-adjoint off-diagonal matrix. Even the patterns with at most $6$ readings already number
$$15+105+455+1365+3003+5005=9948$$
Some give redundant equations, for instance any triple consisting of one complete setting. The phase controls are shared by all these patterns. It is the same stock of $10$ adjustable angles that must work whatever the surviving readings. We distinguish maximizing the number of observable directions from keeping the response in each of these directions large enough to measure.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Common finite controls]
One choice of $Q$th roots realizes the maximum rank of every pattern simultaneously if
$$Q>D_0\sum_{j=1}^{\min(nL,d)}\binom{nL}{j}$$
More quantitatively, take $b$ patterns of $m$ rows, each certified to have rank at least $s\ge1$ by the count bound of Proposition~\ref{pack}, including elimination from either end and at most one final unrestricted time per minor. Put $p=m+d-s$ and
$$a=\left(\frac{p!}{p^p n^{3p}(d-s)!(m-s)!\binom ds\binom ms L^s}\right)^{1/2}$$
If $Q>bD_0$, a single grid point gives all these restrictions an $s$th largest singular value at least
$$aC_Q^{-v}\,K^{-(s-1)},\qquad K=\min\left(\sqrt L,\sqrt{\frac{s(n-1)}{n(s-1)}}\right)$$
with $K=1$ when $s=1$. In particular take $s=d$, $m=n^2-1$, $b=\binom{nL}{m}$ for $2\le n\le60$ and $L\ge n$ by the count certificates of Theorem~\ref{fifty}.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Set the first phase equal to one at each time. Multiplication by a monomial makes each minor a polynomial of individual degree at most $D_0$ without changing its modulus. Given $b$ such polynomials each with some coefficient of modulus at least $a>0$, we can keep every value at least $aC_Q^{-v}$ in modulus on a common grid point. Indeed, for each polynomial fix its chosen exponents in the last $v-1$ variables and consider the resulting coefficient as a polynomial in the first. At most $D_0$ grid points can give modulus strictly below $a/C_Q$. Otherwise interpolate at $D_0+1$ such points. Each Lagrange numerator has absolute coefficient sum at most $2^{D_0}$, and each denominator has modulus at least $(4/Q)^{D_0}$ by the chord bound $2\sin(\pi/Q)\ge4/Q$. This contradicts the coefficient bound. Avoid the union of all exceptional points and repeat with threshold $a/C_Q$ for the next variable. Taking one minor per formally independent nonempty row set and their common positive minimum coefficient bound proves the first assertion, since every row set contains a basis.

Fix one pattern for the quantitative part. For each directed edge $e$ and allowed time $t$ let $w_{et}\in\mathbb C^m$ be its unphased column on that time, extended by zeros on all other times. Form the $d$ positive semidefinite matrices
$$P_e=\left(\sum_{t\ {\rm allowed}}w_{et}w_{et}^*\right)\oplus I_{d-s}$$
and append $m-s$ copies of $I_m\oplus0_{d-s}$. This gives $p$ matrices $P_i$ of order $p$.

For every $j$ list positions the $j$th largest eigenvalue of their sum is at least $n^{-3}$. If there is an appended matrix and an edge matrix, the sum dominates $I_p$. If only appended matrices occur use $j\le m$. With edges only, the auxiliary coordinates contribute $d-s$ eigenvalues of size $j$. On the physical block at time $t$ keep $b_t$ allowed columns from a common source, using $c_i$ for the edge counts in the chosen subset. After scaling by $\sqrt n$ this matrix is a contraction with squared Frobenius norm $r_t b_t/n$. For $u_t=\lceil r_t b_t/n\rceil>0$, the first $u_t-1$ squared singular values sum to at most $u_t-1$, leaving at least $1/n$ in at most $n$ terms. Thus the $u_t$th squared singular value before scaling is at least $n^{-3}$. Restoring columns increases the row Gram matrix in the positive semidefinite order. The count bound gives $\sum_t u_t\ge j-(d-s)$ as required.

For $x_i>0$ list the variables in decreasing order. The $j$th eigenvalue of $\sum_i x_iP_i$ is at least $n^{-3}$ times the $j$th variable by retaining the corresponding first $j$ matrices. Consequently $f(x)=\det(\sum_i x_iP_i)$ has capacity $\inf_{x_i>0,\,\prod_i x_i=1}f(x)\ge n^{-3p}$. By Cauchy-Binet each coefficient is a sum of squared moduli, hence positive whenever the corresponding minors do not all vanish. The sum of the matrices is positive definite. Conjugating by its inverse square root shows that all roots in the all-ones direction are real, and the positive orthant is in the positive cone. Thus the hyperbolic polynomial inequality of Gurvits \cite{Gur} gives
$$[x_1\ldots x_p]f(x)\ge\frac{p!}{p^p n^{3p}}$$
In Cauchy-Binet each position supplies one column. Exactly $d-s$ edge positions must supply distinct auxiliary coordinates, and all $m-s$ appended positions must supply distinct physical coordinates. Expanding on these coordinates leaves a determinant on $s$ physical rows and $s$ edges, each edge assigned to one allowed time. Thus the coefficient is $(d-s)!(m-s)!$ times the sum of these squared absolute determinants over at most $\binom ds\binom ms L^s$ choices. At least one determinant has modulus at least $a$. Its block assignment is unique at its exponents by the elimination rule, so it gives an actual Laurent coefficient of that minor.

Apply the grid argument to these minors. Each full setting is a contraction from the Frobenius norm to the Euclidean norm by unitary conjugation and diagonal restriction, so the square minor has operator norm at most $\sqrt L$. Each row also has squared norm at most $d/n^2=(n-1)/n$. The arithmetic-geometric mean inequality on the first $s-1$ squared singular values gives the second estimate in $K$. Dividing the determinant bound by $K^{s-1}$ bounds the last singular value of the minor and hence the $s$th largest of the pattern. Directed coordinates and an orthonormal basis of self-adjoint matrices are related by a unitary change of coordinates. For $m=n^2-1$ the count certificates of Theorem~\ref{fifty} give $s=d$ throughout the stated range.
\end{proof}

The bound is uniform in the tables, although the grid point may depend on them. Its size can be far below a practical noise tolerance.

\smallskip
\noindent\textit{An example with phases of order $101$.} Take $n=3$, $L=5$, $H_t=F$, $\xi=e^{2\pi\mathrm{i}/101}$ and diagonal entries $(1,\xi^a,\xi^b)$ with successive pairs
$$(83,61),\ (89,35),\ (36,25),\ (9,8),\ (32,69)$$
Any $3$ rows chosen from these $5$ matrices $U_t$ form a basis of $\mathbb C^3$. For real symmetric matrices any $3$ settings with one detector each determine the off-diagonal part. For self-adjoint matrices all $3915$ choices of $6$ readings with at most $2$ per setting determine that part.

Indeed, after clearing the Fourier normalization, map the primitive roots of orders $3$ and $101$ to the corresponding powers of the primitive root $2$ modulo the prime $1213213$. This is a homomorphism on the cyclotomic ring of order $303$ since the orders are coprime and the images have the stated exact orders. Conjugates of roots are evaluated by inversion.

The script \texttt{check\_XI.py} verifies that all the indicated determinants are nonzero after reduction. For self-adjoint matrices the trace constraint and discarding extra observations then give the recovery criterion for every choice of readings. This construction gives $101$ as an upper bound on the minimum level.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[draw=black!29,fill=white] (0,1.31) circle (1.03);
\draw[sea,line width=1.1pt,->,>=stealth] (0,1.31) to (1,1.31);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,1.31) to (0.4359,0.41);
\draw[glowgold,line width=1.1pt,->,>=stealth] (0,1.31) to (-0.7941,0.7023);
\node[] at (0,-0.11) {$(83,61)$};
\filldraw[draw=black!29,fill=white] (2.7,1.31) circle (1.03);
\draw[sea,line width=1.1pt,->,>=stealth] (2.7,1.31) to (3.7,1.31);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.7,1.31) to (3.4341,0.6309);
\draw[glowgold,line width=1.1pt,->,>=stealth] (2.7,1.31) to (2.13,2.1316);
\node[] at (2.7,-0.11) {$(89,35)$};
\filldraw[draw=black!29,fill=white] (5.4,1.31) circle (1.03);
\draw[sea,line width=1.1pt,->,>=stealth] (5.4,1.31) to (6.4,1.31);
\draw[glowblue,line width=1.1pt,->,>=stealth] (5.4,1.31) to (4.78,2.0946);
\draw[glowgold,line width=1.1pt,->,>=stealth] (5.4,1.31) to (5.4156,2.3099);
\node[] at (5.4,-0.11) {$(36,25)$};
\filldraw[draw=black!29,fill=white] (8.1,1.31) circle (1.03);
\draw[sea,line width=1.1pt,->,>=stealth] (8.1,1.31) to (9.1,1.31);
\draw[glowblue,line width=1.1pt,->,>=stealth] (8.1,1.31) to (8.9473,1.8411);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.1,1.31) to (8.9787,1.7874);
\node[] at (8.1,-0.11) {$(9,8)$};
\filldraw[draw=black!29,fill=white] (10.8,1.31) circle (1.03);
\draw[sea,line width=1.1pt,->,>=stealth] (10.8,1.31) to (11.8,1.31);
\draw[glowblue,line width=1.1pt,->,>=stealth] (10.8,1.31) to (10.3923,2.2231);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.8,1.31) to (10.3923,0.3969);
\node[] at (10.8,-0.11) {$(32,69)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 51.}} The $5$ settings on $3$ sites on the grid of order $101$. The two movable phases are particularly close in the fourth setting. The test certifies independence, with no numerical tolerance implied.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Mixed detector losses.} There is a second way of using stars that avoids a uniformity assumption on the numbers of surviving detectors. It separates the times at which only flatness is needed from those at which a small restricted minor must survive. In particular the latter minor may have considerably smaller order than the number of readings at that time. Full spark here refers to column independence for a given row restriction, as in \cite{ACM}. We do not assume a common table or a common column order adapted to the tables.

Put $p_t=\min(r_t,n-1)$ and, for $0\le a\le p_t$, put
$$\delta_t(a)=a-\min_{|J|=a}\operatorname{rank}H_t[R_t,J]$$
In particular $\delta_t(0)=\delta_t(1)=0$ when the arguments are defined. A bound independent of the tables is $\delta_t(a)\le a-\lceil ar_t/n\rceil$ by the contraction estimate. The rank assumptions here are those for the phases in Theorem~\ref{universal}.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Filling the remaining stars]\label{fill32}
Choose integers $0\le l_t\le p_t$ of total $s\le d$. Omit zero lengths. Allow all retained rows in the independence tests. Assign some times to single stars, with total assigned length $u_i\le n-1$ at star $i$. Put $w_i=n-1-u_i$. No additional minor condition is imposed at these times. Choose a common ordering of the remaining nonempty stars, concatenate their lists of $w_i$ positions and insert the other time intervals consecutively from the beginning in any order. For each such time $t$ let $f_t$ be its length in its first star. For each remaining star put
$$b_j=\begin{cases}w_j&\text{if }u_j>0,\\ w_j-1&\text{if }u_j=0.\end{cases}$$
At a crossing into star $j$ require $b_j\ge l_t$. In particular no time can cross twice. Then
$$q(R)\ge s-\sum_{t\ {\rm inserted}}\varepsilon_t$$
Here $\varepsilon_t=\delta_t(f_t)$ without a crossing, and at a crossing
$$\varepsilon_t=\max\left(\delta_t(f_t),\, l_t-\min_{|J|=b_j}\operatorname{rank} H_t[R_t,J]\right)$$
Thus $w_j=l_t$ is allowed at a crossing whenever $u_j>0$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
First select independent spatial columns for all the times assigned to single stars, with distinct targets at any given star. To justify the prescribed individual lengths, choose arbitrary subsets of $l_t$ rows at those times. For any $c$ columns of a star, the sum of their restricted ranks is at least $\lceil u_i c/n\rceil\ge u_i+c-(n-1)$, since $(n-u_i)(n-c)>0$. The representative argument of Proposition~\ref{pack} gives $u_i$ distinct edges. No time receives more than its row count, so each receives its prescribed number.

Suppose a crossing goes from source $i$ to source $j$ with $u_j>0$. We can arrange that the backward edge $(j,i)$ has already been selected at a time assigned to $j$ alone. If target $i$ is missing, choose any such time. Its $l_t$ selected columns form a basis on the $l_t$ chosen rows. The column for $(j,i)$ is nonzero by flatness. Expand it in this basis and exchange it for a column with nonzero coefficient. Independence is preserved, and all targets at $j$ remain distinct since $i$ was unused. Each receiving star has just one predecessor, so these exchanges can be made independently.

Read the remaining lists in the chosen order, keeping a pool of the unused edges at each source. At time $t$ take any $f_t$ edges in its first pool and remove them from the pool, retaining a maximal independent subset of size $f_t-e_t$ in that time's detector space. Here $0\le e_t\le\delta_t(f_t)$ since the common source gives invertible row scalings and conjugation of the restricted columns. The other $e_t$ edges are discarded permanently. If the interval crosses into star $j$, the second pool is untouched except for the initial single-star choices. Excluding the backward edge leaves exactly $b_j$ available targets. Indeed this edge has already been used if $u_j>0$, whereas for $u_j=0$ we must set it aside. The spatial rank on these $b_j$ targets is at least $l_t-\varepsilon_t$ by the same row scaling argument. Extend the independent set from the first pool by as many independent edges of the second pool as possible, up to $l_t-f_t$. This gives total size at least
$$\min\{l_t-e_t,l_t-\varepsilon_t\}=l_t-\varepsilon_t$$
Consume exactly $l_t-f_t$ positions in the second pool by discarding arbitrary additional unused edges if necessary. This maintains the prescribed pool sizes for the next step.

Choose nonsingular row minors on the retained columns. In the Laurent expansion the initial single-star assignments are forced first, since their source exponents equal the number of columns at the respective times. For the remaining times the $2$-source elimination of Proposition~\ref{pack} applies. Discarded edges do not belong to the chosen minor. Thus the product of the chosen determinants survives.
\end{proof}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Arbitrary mixed counts with full spark restrictions]\label{mixed32}
For all orders and arbitrary count patterns, $q(R)=\min(d,c(R))$ if every row restriction with $2\le r_t\le n-2$ has full column spark, that is, every $r_t$ of its columns are independent. The conclusion remains true if the full spark condition is imposed only on the inserted times of a feasible zero-defect construction of total length $\min(d,c(R))$. In particular, if $2\le r\le n-2$, arbitrary restrictions may first be assigned in bins of capacity $n-1-r$ per star, provided all remaining times have full spark and length at most $r$. Complete stars of capacity $n-1$ can also be filled separately before using these bins.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Shorten the lengths if necessary to reach $\min(d,c(R))$, keeping all the retained rows for the tests. First allocate times of length $n-1$ to complete stars. A restriction with $r_t\ge n-1$ has every $n-1$ columns independent by the cofactor identity, so it also qualifies if shortened. Every unused star has $n-1$ positions and every remaining length is at most $n-2$. Thus every crossing satisfies the bound in Theorem~\ref{fill32}. Full spark eliminates both defect terms.

For the bin construction keep the complete stars and the assigned bins. Their total is at most $d$, so only the inserted lengths need be shortened. At a crossing into a star with a nonempty bin we have
$$b_j=w_j=n-1-u_j\ge n-1-(n-1-r)=r$$
by the exchange in the proof of Theorem~\ref{fill32}. For an empty bin we have $b_j=n-2\ge r$. Both bounds suffice since $l_t\le r$, even when the bin is full and $l_t=r$. The trace upper bound gives equality.
\end{proof}

For example, take any even $n\ge6$ and put $r=n/2-1$. In each of $n$ cyclic Fourier settings retain the even detector labels. These restrictions fail full spark since columns separated by $n/2$ agree there. Assign one setting to each star. This fills its bin of capacity $n-1-r=n/2$ and leaves $r$ positions. Now insert settings of lengths at most $r$ with consecutive cyclic Fourier detectors, allowing different starting labels. The Vandermonde determinant gives full spark. Any such list of total length $nr$ recovers all $d$ parameters from exactly $d$ readings, whereas the unrestricted minimum at this total is only $d-(n-1)$.

To see the equality case at every crossing, choose $1\le a<r$ and insert the lengths
$$a,\underbrace{r,\ldots,r}_{n-1},r-a$$
in this order. Each interval of length $r$ fills the last $r-a$ positions of one star and takes the first $a$ positions of the next. At all $n-1$ crossings we have $w_j=l_t=r$. The program \texttt{fullbins.py} checks $60$ such determinants in orders $6,8,10,12$.

The program \texttt{ranks.py} checks $60$ mixed patterns with consecutive detectors in order $8$. One can certify a particular insertion without testing full spark. After the initial single-star assignments, process the proposed pools as in Theorem~\ref{fill32}. At each step test independence of the actual first columns and, if needed, rank at least $l_t$ on the union of these columns with the available second columns excluding the backward edge. These tests suffice by basis extension. A successful run only requires polynomially many field operations. A failed run may depend on ordering or on discarded choices and gives no upper bound on rank.

For $4\mid n$ and $n\ge8$ another choice in the mixed Fourier example is to insert $n$ times of length $n/2-2$ followed by $n$ times of length $1$. The script \texttt{check3.py} implements this last test for these three runs. For orders $8,12,16,52,64,100$ the ranks certified are respectively $56,132,240,2652,4032,9900$. At order $100$ there are $95$ crossings. In each order reduce the unnormalized table modulo a prime $p$ with $n\mid p-1$, sending a primitive complex root to an element of order $n$ and conjugation on roots to inversion. As the cyclotomic polynomial vanishes at that element, nonvanishing of a reduced minor proves nonvanishing before reduction. Only local spatial minors enter the computation. Their product gives a nonzero Laurent coefficient by elimination.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (-1.712,0.64) rectangle (-1.299,1.2576);
\fill[black!9] (-1.284,0.64) rectangle (-0.871,1.2576);
\fill[glowblue] (-0.856,0.64) rectangle (-0.443,1.2576);
\fill[black!9] (-0.428,0.64) rectangle (-0.015,1.2576);
\fill[glowblue] (0,0.64) rectangle (0.413,1.2576);
\fill[black!9] (0.428,0.64) rectangle (0.841,1.2576);
\fill[glowblue] (0.856,0.64) rectangle (1.269,1.2576);
\fill[black!9] (1.284,0.64) rectangle (1.697,1.2576);
\fill[glowblue] (-1.712,0) rectangle (-1.299,0.6176);
\fill[black!9] (-1.284,0) rectangle (-0.871,0.6176);
\fill[glowblue] (-0.856,0) rectangle (-0.443,0.6176);
\fill[black!9] (-0.428,0) rectangle (-0.015,0.6176);
\fill[glowblue] (0,0) rectangle (0.413,0.6176);
\fill[black!9] (0.428,0) rectangle (0.841,0.6176);
\fill[glowblue] (0.856,0) rectangle (1.269,0.6176);
\fill[black!9] (1.284,0) rectangle (1.697,0.6176);
\node[] at (0,-0.35) {Even};
\fill[black!9] (2.8547,0.64) rectangle (3.2677,1.2576);
\fill[glowblue] (3.2827,0.64) rectangle (3.6957,1.2576);
\fill[glowblue] (3.7107,0.64) rectangle (4.1237,1.2576);
\fill[black!9] (4.1387,0.64) rectangle (4.5517,1.2576);
\fill[black!9] (4.5667,0.64) rectangle (4.9797,1.2576);
\fill[black!9] (4.9947,0.64) rectangle (5.4077,1.2576);
\fill[black!9] (5.4227,0.64) rectangle (5.8357,1.2576);
\fill[black!9] (5.8507,0.64) rectangle (6.2637,1.2576);
\fill[black!9] (2.8547,0) rectangle (3.2677,0.6176);
\fill[black!9] (3.2827,0) rectangle (3.6957,0.6176);
\fill[black!9] (3.7107,0) rectangle (4.1237,0.6176);
\fill[black!9] (4.1387,0) rectangle (4.5517,0.6176);
\fill[black!9] (4.5667,0) rectangle (4.9797,0.6176);
\fill[glowblue] (4.9947,0) rectangle (5.4077,0.6176);
\fill[glowblue] (5.4227,0) rectangle (5.8357,0.6176);
\fill[black!9] (5.8507,0) rectangle (6.2637,0.6176);
\node[] at (4.5667,-0.35) {Consecutive};
\fill[black!9] (7.4213,0.64) rectangle (7.8344,1.2576);
\fill[black!9] (7.8493,0.64) rectangle (8.2624,1.2576);
\fill[glowblue] (8.2773,0.64) rectangle (8.6904,1.2576);
\fill[black!9] (8.7053,0.64) rectangle (9.1184,1.2576);
\fill[black!9] (9.1333,0.64) rectangle (9.5464,1.2576);
\fill[black!9] (9.5613,0.64) rectangle (9.9744,1.2576);
\fill[black!9] (9.9893,0.64) rectangle (10.4024,1.2576);
\fill[black!9] (10.4173,0.64) rectangle (10.8304,1.2576);
\fill[black!9] (7.4213,0) rectangle (7.8344,0.6176);
\fill[black!9] (7.8493,0) rectangle (8.2624,0.6176);
\fill[black!9] (8.2773,0) rectangle (8.6904,0.6176);
\fill[black!9] (8.7053,0) rectangle (9.1184,0.6176);
\fill[black!9] (9.1333,0) rectangle (9.5464,0.6176);
\fill[black!9] (9.5613,0) rectangle (9.9744,0.6176);
\fill[glowblue] (9.9893,0) rectangle (10.4024,0.6176);
\fill[black!9] (10.4173,0) rectangle (10.8304,0.6176);
\node[] at (9.1333,-0.35) {Single};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 52.}} Two settings from each of the three runs at order $8$. With $8$ settings in each run, the selected widths $4,2,1$ account for all $56$ real coordinates.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

Optimizing the defect bound over insertions gives a deterministic estimate for each pattern. It can be combined with the count bounds of Section~\ref{packing}. Small singular values can still make exact inversion unstable. The algebraic basis assumption in Theorem~\ref{F} also matters. Any given scalar reading vanishes on a nonzero direction in $\mathcal V$. On the line spanned by that direction one reading at this detector cannot determine the input.

$2$ problems remain for full support. Do restricted characters give the exact rank for every pattern on a finite abelian group, as in Conjecture~\ref{shifts}? Is $\min(d,m-[m/n])$ the minimum rank for arbitrary Hadamard matrices in every order? Theorem~\ref{J} gives a finite test for each group. Theorem~\ref{fifty} settles the second problem through order $60$. The rectangular example in Theorem~\ref{rect} shows why a proof by assigning independent phases to the ordered pairs needs another argument to pass to phases at the sites.

\section{Computational checks}

The programs are available on the authors' GitHub pages. Use Python $3.12$ with assertions enabled. From the directory containing the programs, install the packages with \texttt{python3 -m pip install -r requirements.txt} and run \texttt{python3 -B run.py}. The checks use NumPy $2.3.5$, SymPy $1.14.0$ and a C++17 compiler. The script compares $25$ CPU outputs with the corresponding logs, byte for byte. The greedy searches in \texttt{stable.py} and \texttt{star.py} can follow different paths with other numerical libraries. Their floating point estimates enter no proof. Run \texttt{python3 -B check3.py} separately for the $6$ mixed counts.

For Theorem~\ref{mixedsupport}, the program \texttt{mixed.py} builds the real measurement matrix from the $2$ Hermitian directions on each unordered pair of modes. It checks $6648$ patterns on cyclic groups of orders $3$ to $7$ with the zero mode absent and on the support $\{1,2,3\}$ at order $6$. It includes all detector subsets at the partial setting, followed by one detector per additional setting with successive labels starting at $0$. The phases are sampled from the $1009$th roots of unity with fixed seeds. The absolute rank tolerances are $10^{-8}$ for the character restrictions and $10^{-9}$ for the measurement matrices. These numerical comparisons illustrate the formula. Separately, the same program works modulo $t^4-t^2+1$ for a primitive $12$th root $t$. It tests all $Q^4$ choices of the $2$ pairs of phase ratios for $1\le Q\le4$ against all $6$ relative detector positions in the $6$-site problem. The numbers of choices that work for every relative position are $0,0,0,104$, respectively.

The program \texttt{check3.py} verifies the selected spatial minors in the mixed-count construction at orders $8,12,16,52,64,100$.

For the full bins in Corollary~\ref{mixed32}, \texttt{fullbins.py} tests the entire determinant. In each order $n=6,8,10,12$ it uses one common list of $2n+1$ masks, with exponents drawn from $0,\ldots,65519$ using seed $n$. In the inserted settings $t=0,\ldots,n$ the consecutive labels start at $ht$ modulo $n$, with $1\le h\le6$. We take all $1\le a<r$. The program maps a primitive $65520$th root to the generator $17$ of $\mathbb F_{65521}^\times$, so the Fourier root maps to $17^{65520/n}$. Conjugation on roots becomes inversion. Omitting the common factor $1/n$ in each row, we obtain full ranks $30,56,90,132$ for $6,12,18,24$ patterns respectively.

\smallskip
\noindent\textit{Walsh matrices.} The program \texttt{check\_VIII.py} requires only the standard library of Python $3.10$ or later. For the finite example in order $4$, substitute $64\in\mathbb F_{103}$ for $\zeta_{17}$. This defines a ring homomorphism on $\mathbb Z[\zeta_{17}]$ because $64$ has order $17$ modulo $103$. The code checks the orders and primality.

After removing common scalar factors, the program uses separate columns for $C_{ij}$ and $C_{ji}$ when $C_{ij}$ is complex. A minor which is nonzero after reduction was already nonzero over $\mathbb C$. This gives the lower bounds on rank. The upper bounds use the restricted Walsh matrices in Theorem~\ref{C}. Their ranks are unchanged modulo $103$ because every minor of the unnormalized Walsh matrix of order $4$ has absolute value at most $16$ by Hadamard's inequality.

The program also tests all $15$ nonempty supports, $3$ shifts, $2$ symmetry classes and $8$ subsets of times for the matrices of shifted diagonals. The program verifies the Gram matrix following one deletion at orders $2,4,8,16$. Only the finite example depends on this computation. It gives no minimality assertion for the order of the roots of unity.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Nonempty supports} & \textcolor{glowblue}{Shifts} & \textcolor{glowblue}{Symmetry classes} & \textcolor{glowblue}{Time subsets} & \textcolor{glowblue}{Cases}\\
\hline
$15$ & $3$ & $2$ & $8$ & $720$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 24.}} Factorization of the shifted diagonal test on $4$ sites. Even the empty set of times is included.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Vectors and graphs.} In \texttt{vectors.py} the smallest singular value among $6000$ samples of $6$ rows from $3$ deformed Hadamard bases is about $0.00247$. The program also compares the optimal gain $2/N$ with $300$ random trials per case at $N=2,4,8$. These are numerical illustrations. For Proposition~\ref{quadratic} at $p=7$ it sends the primitive seventh root to $16$ modulo $29$ and finds rank $36$.

For the $1900$ forests in \texttt{vectors.py} and the $2000$ unrestricted graphs in \texttt{cycles.py}, the programs evaluate the phase variables at nonzero residues modulo $2^{31}-1$, using inverses for conjugates. A nonzero minor certifies generic rank. Every Walsh minor in these tests has absolute value at most $8^4$, so the character ranks are exact. These tests concern independent phases. They give no general answer to Question~\ref{cycles}.

\smallskip
\noindent\textit{Fourier matrices.} In \texttt{check\_XI.py} the order $3$ example has $5$ settings and $15$ readings. The program checks all $455$ choices of $3$ rows for the vector problem. For real symmetric matrices it tests all $270$ ways to retain one detector at each of $3$ distinct settings. For the self-adjoint problem it tests all $3915$ choices of $6$ readings with at most $2$ per setting. Of the $32768$ subsets of the $15$ readings, exactly $26644$ determine the off-diagonal entries.

The program also checks the example with detectors $0,2$ in order $4$. For each order from $2$ to $10$ it tests all consecutive intervals of shifts and all corresponding choices of rows used in the proof of Theorem~\ref{H}. It checks the rank recursion for several chains of subgroups and compares the signed coefficients in Theorem~\ref{J} with independent evaluations on a finite grid of phases.

\smallskip
\noindent\textit{Rank from the shifts.} For Conjecture~\ref{shifts} the checks compare a lower bound from a specialization of the phase variables with the exact upper bound $b(R)$. A drop means that the rank is strictly less than $\min(d,c(R))$. We obtain
\begin{center}
\begin{tabular}{|l|r|r|r|}\hline
Program & Tests & Drops & Largest drop\\
 \hline
\texttt{field\_ranks.py} & $2670$ & $5$ & $1$\\
\texttt{structured.py} & $6300$ & $946$ & $5$\\
\texttt{conj.py} & $5438$ & $18$ & $2$\\
 \hline
Total & $14408$ & $969$ & $5$\\
 \hline
\end{tabular}
\end{center}

The first sample uses random detector sets on all abelian groups of orders $3$ to $9$. The second uses cosets, unions and perturbations at orders $4,6,8,9$. The third varies the multiplicities of detector sets on $\mathbb Z_4$ and $\mathbb Z_2^2$. The counts refer to tests, allowing repetitions. Separately, \texttt{field\_ranks.py} verifies full rank in $220$ trials with $n^2-1$ readings, and \texttt{structured.py} verifies the explicit rank $50$ example in order $8$.

For a group of exponent $e$ take the first prime $P>30000$ with $P=1\ (e)$. Substitute a primitive $e$th root modulo $P$ for the complex root and nonzero residues for the phases in $B(z)$. A nonzero minor after substitution gives a lower bound by Lemma~\ref{laurent}. To compute the upper bound we need the complex ranks of $V_t(S)$. Take the maximum of the modular ranks over all primitive $e$th roots, stopping if full rank is attained.

Indeed if a minor vanishes at all those roots then its polynomial is divisible modulo $P$ by the cyclotomic polynomial, which splits with distinct roots. Thus its value in $\mathbb Z[\zeta_e]$ is divisible by $P$. If nonzero, its absolute field norm is at least $P^{\varphi(e)}$, where $\varphi$ is Euler's function. Yet every conjugate has absolute value at most $9^{9/2}=19683$ by Hadamard's inequality. This contradiction proves the rank test. The resulting equality is exact for each tested pattern.

\smallskip
\noindent\textit{Stability.} The program \texttt{stable.py} uses independent uniform circle phases. For complete cyclic Fourier settings it forms the matrices of the shifted diagonals in Theorem~\ref{whole} at $N=16,31$ with $L/N=1,2,4,8$. It compares minimum and maximum squared gains before and after a search for damaging deletions. The Walsh amplitude tests use $N=16,64,256$ and $L=4,8,16$. The real matrix in \texttt{star.py} has cosine and negative sine blocks, with the column of the center omitted. Its least singular value is computed before and after removing contrasts for $L=8,16$. For a fixed table and masks all comparisons use the same sample. The searches give examples of losses. They neither minimize over every deleted set nor enter the proofs.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.33,0) rectangle (0.71,0.001);
\fill[glowgold] (0.75,0) rectangle (1.13,0.001);
\node[] at (0.73,-0.33) {$1$};
\fill[glowblue] (1.47,0) rectangle (1.85,0.4932);
\fill[glowgold] (1.89,0) rectangle (2.27,0.3487);
\node[] at (1.87,-0.33) {$2$};
\fill[glowblue] (2.61,0) rectangle (2.99,1.4555);
\fill[glowgold] (3.03,0) rectangle (3.41,1.0631);
\node[] at (3.01,-0.33) {$4$};
\fill[glowblue] (3.75,0) rectangle (4.13,2.294);
\fill[glowgold] (4.17,0) rectangle (4.55,1.7062);
\node[] at (4.15,-0.33) {$8$};
\draw[black!35] (0,0) to (4.96,0);
\node[anchor=east] at (-0.06,0) {$0$};
\draw[black!35] (0,1.2125) to (4.96,1.2125);
\node[anchor=east] at (-0.06,1.2125) {$0.25$};
\draw[black!35] (0,2.425) to (4.96,2.425);
\node[anchor=east] at (-0.06,2.425) {$0.5$};
\node[] at (2.55,2.77) {$N=16$};
\fill[glowblue] (6.99,0) rectangle (7.37,0.0005);
\fill[glowgold] (7.41,0) rectangle (7.79,0);
\node[] at (7.39,-0.33) {$1$};
\fill[glowblue] (8.13,0) rectangle (8.51,0.4443);
\fill[glowgold] (8.55,0) rectangle (8.93,0.2667);
\node[] at (8.53,-0.33) {$2$};
\fill[glowblue] (9.27,0) rectangle (9.65,1.3129);
\fill[glowgold] (9.69,0) rectangle (10.07,0.9487);
\node[] at (9.67,-0.33) {$4$};
\fill[glowblue] (10.41,0) rectangle (10.79,2.1301);
\fill[glowgold] (10.83,0) rectangle (11.21,1.5893);
\node[] at (10.81,-0.33) {$8$};
\draw[black!35] (6.66,0) to (11.62,0);
\node[anchor=east] at (6.6,0) {$0$};
\draw[black!35] (6.66,1.2125) to (11.62,1.2125);
\node[anchor=east] at (6.6,1.2125) {$0.25$};
\draw[black!35] (6.66,2.425) to (11.62,2.425);
\node[anchor=east] at (6.6,2.425) {$0.5$};
\node[] at (9.21,2.77) {$N=31$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 53.}} Cyclic Fourier settings at $L/N=1,2,4,8$. The minimum squared gain, multiplied by $N/L$, is shown before the search in blue and after deletion in gold. Both bars at $L=N$ are too small to resolve on this scale.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Site phases.} For Proposition~\ref{orderfour}, \texttt{four.py} checks the shifts, the center of each pair and the use of all $12$ directed pairs. The tests in \texttt{tables.py} and \texttt{graphs.py} compare $2$ modular ranks on the same pattern. One matrix uses a quotient of phases at each ordered pair. The other uses a separate multiplier at each pair and time. The $2020$ and $2750$ tests include Fourier, Walsh and other Hadamard matrices of orders $4,6,8,12$. There are $396$ cases in which the independent multipliers give rank below the minimum of the support size and the sum of the capped detector counts. These are sample comparisons over finite fields. Equality after specialization need not imply equality of the generic ranks.

The program \texttt{rectangle.py} uses the Fourier rows themselves, omitting a common scalar. It evaluates roots of unity of the required orders modulo $1009$, with inverses for conjugate phases. For Theorem~\ref{rect} it checks all $81$ choices of $2\le a,b\le4$, $1\le u\le b$ and $1\le v\le a$. The $2$ ranks differ in $36$ cases, including $6$ against $8$ at order $12$ and $24$ against $32$ at order $48$. In the directed example at order $8$ they are $3$ and $4$. The specializations give lower bounds. The matching upper bounds follow from the rectangular calculation.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{Support} & \textcolor{glowblue}{Site phases} & \textcolor{glowblue}{Independent pair factors}\\
\hline
$8$ & Directed & $3$ & $4$\\
\hline
$12$ & Both directions & $6$ & $8$\\
\hline
$48$ & Both directions & $24$ & $32$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 25.}} Rectangular examples attaining a quarter loss. The site phases are constrained because the same site can occur on several bonds.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Counts and cosets.} For Theorem~\ref{fifty} the integer tests through order $50$ use \texttt{extend.cpp}. The runner calls \texttt{longer.cpp} separately for each order $51$ to $60$, restarting the permutation generator each time. The $2$ counts of lists include the cases settled by Proposition~\ref{cert}. The remaining $436586996$ blocks and $49314705$ remainders passed the integer tests. The program \texttt{order54.py} checks the failure of both crossing tests for the specified list of order $54$, and verifies the reserved crossing used at order $60$. For Corollary~\ref{six}, \texttt{small.cpp} uses the same residue recursion with counts at most $6$ in decreasing order, for $51\le n\le150$.

For the comparison associated with Proposition~\ref{modthree}, \texttt{fullbins.py} takes the block counts from \texttt{packing.log}, \texttt{extend.log} and \texttt{longer.log}, checking the overlap. It computes the partition numbers by adding one allowed part size at a time. The separate enumeration in \texttt{recount.cpp} uses no input files and reports the count at each length from $1$ to $57$.

The independent program \texttt{ranks.py} tests $700$ patterns in order $6$ with a choice among $4$ tables at each time. For $17,23,29,35$ readings its least observed ranks are $15,20,25,30$. It also checks the coset formula of Theorem~\ref{unions} in $125$ examples in orders $6,8,9,10$ and the rank of Corollary~\ref{mixed32} for $60$ patterns of consecutive detectors in order $8$. These checks use finite field specialization with a prime congruent to one modulo the order of the roots.

\par\addvspace{6.5pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Readings} & \textcolor{glowblue}{$17$} & \textcolor{glowblue}{$23$} & \textcolor{glowblue}{$29$} & \textcolor{glowblue}{$35$}\\
\hline
Least rank observed & $15$ & $20$ & $25$ & $30$\\
\hline
Remaining parameters & $15$ & $10$ & $5$ & $0$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 26.}} Order $6$ with a variable mixing table. At each total the largest observed ambiguity has dimension $30-Q(m)$.
\end{minipage}
\end{minipage}\par\addvspace{6.5pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Alternative rank checks.} The program \texttt{pack.cpp} applies the first integer test through order $35$. The program \texttt{packing.cpp} covers $15269019$ blocks and $2018340$ remainders through order $42$. For this search the program \texttt{repaired.py} checks the $11$ exceptional lists and both alternatives for each of the $20$ deficits, as illustrated in Proposition~\ref{small}. The proof of Theorem~\ref{fifty} uses the integer certificates independently of this refinement.

\noindent\textit{Other assignments.} The program \texttt{extensions.py} independently checks all $26$ second-stage certificates through order $50$. It exhausts the $8936$ profiles of Corollary~\ref{allfour}, a finite proof independent of the $1500$ samples at order $4$. The same program checks $1771$ unordered triples of unit vectors and differences on $6$ coordinates, allowing every same-type rival on those coordinates, for Theorem~\ref{chains}. It also checks $128215$ choices of order, width, star position and variable, including every nonempty partial suffix deletion at setting boundaries, for Lemma~\ref{rot}. These last $2$ finite checks illustrate the arguments and are not used as proofs in unrestricted dimension.

\medskip
\noindent\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}